\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.72in,centering]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing,fit}
\usepackage{enumitem,booktabs}
\usepackage[bookmarksnumbered,colorlinks=true,linkcolor=teal!55!black,citecolor=teal!55!black,urlcolor=teal!55!black]{hyperref}
\hypersetup{pdftitle={Global Chain Decompositions in q,t-Catalan Combinatorics},pdfauthor={Aakash Gurung, Kyungyong Lee, Li Li, Nicholas A. Loehr},pdfsubject={Global chains of partitions, rational slopes and nested lattice paths},pdfkeywords={global chains, local chains, q,t-Catalan, area, dinv, deficit, rational slopes, nests}}
\setlist[enumerate]{leftmargin=2em,itemsep=.22em,topsep=.35em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Problem}
\newcommand{\ar}{\operatorname{area}}
\newcommand{\di}{\operatorname{dinv}}
\newcommand{\df}{\operatorname{defc}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\dinv}{\operatorname{dinv}}
\newcommand{\defc}{\operatorname{defc}}
\newcommand{\len}{\ell}
\newcommand{\DV}{\mathcal{DV}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\DeclareMathOperator{\TI}{TI}
\DeclareMathOperator{\Def}{Def}
\newcommand{\mind}{\mathrm{min}_{\Delta}}
\DeclareMathOperator{\Cat}{Cat}
\DeclareMathOperator{\NU}{NU}
\DeclareMathOperator{\ND}{ND}
\DeclareMathOperator{\dv}{DV}
\DeclareMathOperator{\dpp}{DP}
\newcommand{\DP}{\mathcal{DP}}
\DeclareMathOperator{\tail}{TAIL}
\newcommand{\zH}{\widetilde\zeta_H}
\newcommand{\zT}{\widetilde\zeta_T}

\newcommand{\cP}{\mathcal P}

\newcommand{\zz}{\varnothing}
\newcommand{\NN}{\mathbb Z_{\ge0}}

\definecolor{ink}{HTML}{273C46}
\definecolor{sea}{HTML}{24796F}
\definecolor{pale}{HTML}{DDEEE9}
\newcommand{\gridshape}[1]{\foreach \w [count=\i] in {#1}{\foreach \j in {1,...,\w}{\draw[gray!65,line width=.35pt] (\j-1,1-\i) rectangle ++(1,-1);}}}
\newcommand{\solidshape}[1]{\foreach \w [count=\i] in {#1}{\foreach \j in {1,...,\w}{\filldraw[fill=pale,draw=sea!75!black,line width=.45pt] (\j-1,1-\i) rectangle ++(1,-1);}}}
\makeatletter
\AddToHook{env/enumerate/before}{\if@inlabel\leavevmode\fi}
\makeatother

\title[Global chain decompositions]{Global Chain Decompositions in \texorpdfstring{$q,t$}{q,t}-Catalan Combinatorics}
\author[A. Gurung]{Aakash Gurung}
\address{Department of Mathematics, The University of Alabama,
  Tuscaloosa, AL 35487, USA}
\email{agurung3@crimson.ua.edu}
\author[K. Lee]{Kyungyong Lee}
\address{Department of Mathematics, The University of Alabama,
  Tuscaloosa, AL 35487, USA}
\email{klee94@ua.edu}
\author[L. Li]{Li Li}
\address{Department of Mathematics and Statistics, Oakland University,
  Rochester, MI 48309-4479, USA}
\email{li2345@oakland.edu}
\author[N. A. Loehr]{Nicholas A. Loehr}
\address{Department of Mathematics, Virginia Tech,
  Blacksburg, VA 24061-1026, USA}
\email{nloehr@vt.edu}
\date{12 December 2026}

\begin{document}
\begin{abstract}
We prove the global chain conjecture of Han, Lee, Li and Loehr, which explains the symmetry of the \(q,t\)-Catalan polynomials by pairing chains of partitions whose contributions to \(\mathrm{Cat}_n(q,t)\) are interchanged by \(q\leftrightarrow t\) for every \(n\). Our construction proceeds by induction on the deficit. The successor map of Han, Lee, Li and Loehr cuts the partitions of each deficit into runs, maximal sequences of repeated successors, and we join these runs into chains. To do this we pair the partitions where the runs begin, using the chains of smaller deficit, and the partitions where the runs end, using a signed count. The construction extends to rational Dyck paths at every positive rational slope and to constant-label nests of \(r\) paths in the slope-one Loehr--Warrington dens of \((W^r,r^{B-r})\) for \(W,B\ge r\). We also give polynomial-time algorithms for finding the next partition in a chain and computing the resulting involution on Dyck paths, at slope one and at each fixed slope \(m\) and \(1/m\), where \(m\) is a positive integer.
\end{abstract}
\maketitle
\renewcommand{\thepart}{\Roman{part}}
\tableofcontents

\clearpage
\part{Global chains and the two reflections}\label{part:theory}
\section{Introduction}\label{sec:intro}

\subsection{The \texorpdfstring{$q,t$}{q,t}-Catalan polynomials}

Garsia and Haiman introduced the \(q,t\)-Catalan numbers \(\Cat_n(q,t)\) as a sum, over the partitions of \(n\), of rational functions coming from Macdonald polynomials and diagonal harmonics \cite{GH96,Haiman}, and since conjugating the partition exchanges \(q\) and \(t\) in each term, the symmetry \(\Cat_n(q,t)=\Cat_n(t,q)\) is visible there \cite[\S1.1]{LLL16}. Haglund conjectured a formula by area and bounce on Dyck paths \cite{Hag03}, which Garsia and Haglund proved with symmetric functions \cite{GH01,GH}, and Haiman's \(\dinv\) statistic, paired with area, gives the same polynomial \cite{HL05,HHLRU,Hag}. So a bijection on Dyck paths exchanging area and \(\dinv\) must exist, and the problem is to construct one combinatorially \cite{Gil20}. Hawkes gave an involution on the Dyck paths of each semilength exchanging area and \(\dinv\) \cite[Theorem~1]{HawkesSymmetry}, and Baek, Hwang, La and Yang a bijection using labelled terms of the Garsia--Haiman formula \cite[Theorem~1.1]{BHLYBijection}; both use the Garsia--Milne involution principle \cite{GaMi}. Baek, Hwang, La and Yang also gave an elementary proof of the Garsia--Haiman formula, without Macdonald polynomials \cite{BHLYFormula}. The Dyck vector of a path of semilength \(n\) records the number of whole cells between the path and the diagonal in each row, from bottom to top.

\begin{definition}\label{def:qtcat}
For \(n\ge1\), \(\DV_n\) is the set of \emph{Dyck vectors} \(w=(w_1,\ldots,w_n)\), with \(w_1=0\) and \(0\le w_{i+1}\le w_i+1\). Put \(\area(w)=\sum_iw_i\), \(\dinv(w)=\#\{i<j:w_i-w_j\in\{0,1\}\}\), the \emph{deficit} \(\defc(w)=\tbinom n2-\area(w)-\dinv(w)\), and \(\Cat_n(q,t)=\sum_{w\in\DV_n}q^{\area(w)}t^{\dinv(w)}\).
\end{definition}

\subsection{Global chains}

Let \(\Delta_n=(n-1,n-2,\ldots,1)\) be the staircase partition. The cells of \(\Delta_n\) between a Dyck path and the top left corner form a partition \(\gamma\) (Definition~\ref{def:dyck-partition} and Figure~\ref{fig:class-staircase}), and \(\area_n(\gamma)\) counts the cells of \(\Delta_n\) outside \(\gamma\). The \emph{minimum triangle height} \(\mind(\gamma)\) is the least positive \(n\) with \(\gamma\subseteq\Delta_n\). For example, \(w=(0,1,2,2,0,1,1)\), the Dyck vector of \(\gamma=(5,4,4,1)\) in \(\Delta_7\), has area \(7\), and ten of its \(21\) pairs \(i<j\) have \(w_i-w_j\in\{0,1\}\), so \(\dinv(w)=10\) and \(\defc(w)=21-7-10=4\).  The \(\dinv\) and deficit of the Dyck vector of \(\gamma\) in \(\Delta_n\) do not depend on \(n\) (Lemma~\ref{lem:basic}); we call them \(\dinv(\gamma)\) and \(\defc(\gamma)\), and we have \(\Cat_n(q,t)=\sum_{\mind(\gamma)\le n}q^{\area_n(\gamma)}t^{\dinv(\gamma)}\) and \(\area_n(\gamma)+\dinv(\gamma)=\binom n2-\defc(\gamma)\), as in \cite{HLLL22}. So the set \(\Def(k)\) of partitions of deficit \(k\) gives exactly the monomials of degree \(\binom n2-k\), and it suffices to prove the symmetry of each homogeneous part with \(k\) fixed and \(n\) varying.

For every \(j\ge0\), the number of partitions of deficit \(k\) and \(\dinv\) \(j\) is at most the number \(p(k)\) of partitions of \(k\), with equality once \(j\ge k\) \cite[Theorem~2.20]{HLLL22}, which rests on a theorem of Loehr and Warrington \cite{LW}; see also \cite[Theorem~1.3]{LLL13}. Motivated by this, Lee, Li and Loehr asked for a single construction that works at every semilength at once \cite{LLL16}: decompose \(\Def(k)\) into \(p(k)\) chains of consecutive \(\dinv\), and pair them so that in every staircase, exchanging area and \(\dinv\) takes the statistics of the members of one chain of a pair to those of the other. We call two such chains \emph{opposite}. The successor map \(\NU_1\) of Definition~\ref{def:nu} keeps the deficit and raises \(\dinv\) by one, and for each \(\mu\vdash k\) it generates an infinite sequence \(\tail(\mu)\) in \(\Def(k)\) from the \emph{tail initiator} \(\TI(\mu)\) of Definition~\ref{def:tails} \cite{LLL16,HLLL22}. For sets \(\cC_\mu\subseteq\Def(k)\) and \(n>0\), the part of \(\Cat_n(q,t)\) that comes from \(\cC_\mu\) is, as in \cite{HLLL22},
\begin{equation}\label{eq:catnmu}
 \Cat_{n,\mu}(q,t)=\sum\nolimits_{\gamma\in\cC_\mu,\ \mind(\gamma)\le n}q^{\area_n(\gamma)}t^{\dinv(\gamma)},
\end{equation}
and the global chain conjecture of Han, Lee, Li and Loehr makes the question precise.

\begin{conjecture}[{\cite[Conjecture~2.2]{HLLL20}}]\label{conj:global}
For every \(k\ge0\) there are an involution \(\mu\mapsto\mu^*\) on the partitions of \(k\) and a family of sets \(\cC_\mu\), indexed by \(\mu\vdash k\), with the following properties.
\begin{enumerate}
\item The sets \(\cC_\mu\) are pairwise disjoint and their union is \(\Def(k)\).
\item The \(\dinv\) values on \(\cC_\mu\) are the integers \(i\ge\ell(\mu^*)\), each occurring once, where \(\ell(\mu^*)\) is the number of parts of \(\mu^*\).
\item Each \(\cC_\mu\) contains \(\tail(\mu)\) and is closed under \(\NU_1\) wherever \(\NU_1\) is defined.
\item For every \(n>0\), \(\Cat_{n,\mu^*}(q,t)=\Cat_{n,\mu}(t,q)\).
\end{enumerate}
\end{conjecture}

Condition (4) is the \emph{opposite property}, and it involves only the members that fit in \(\Delta_n\). Examples~\ref{ex:join} and~\ref{ex:pair} check it in \(\Delta_5\) for the three chains of deficit \(3\).

Lee, Li and Loehr reported computer constructions through deficit \(9\) \cite{LLL16}, and Han, Lee, Li and Loehr reached deficit \(11\) using local chains \cite{HLLL20}. Their local-to-global theorem \cite[Theorem~3.10]{HLLL20} gives the conjecture from the local-chain conditions of \cite[Conjecture~3.9]{HLLL20}. They later introduced a second successor map and used it to add opposite chains for the flagpole partitions \(\mu\), informally those ending in many parts equal to \(1\), and, at a new deficit, for the generalized flagpole partitions whose needed chains are already in the collection \cite[Theorems~6.4, 6.5 and~8.4]{HLLL22}. Here we prove Conjecture~\ref{conj:global} for every deficit (Theorem~\ref{thmB}).

\subsection{Construction of the global chains}\label{subsec:intro-construction}

We build the chains from the \emph{arrows} \(\gamma\to\NU_1\gamma\) of the successor, which cut each \(\Def(k)\) into \emph{runs}, the maximal sequences of partitions joined by arrows. Between the staircases
\(\Delta_n\) and \(\Delta_{n+1}\) we add the \(n\) cells of the next diagonal one at a time, starting in the first row and going down, and the partitions obtained in this way, one of each size \(H\), are the \emph{regions} \(D_H\) (Section~\ref{subsec:intro-rational}). A partition has \emph{least area} \(s\) if the first region containing the partition has exactly \(s\) cells outside the partition, and along an arrow the least area stays constant while \(\dinv\) rises by one (Theorem~\ref{thm:legal}). A partition of deficit \(k\) and \(\dinv\) \(j\) has \(j+k\) cells, so a region \(D_H\) containing it has \(H-k-j\) cells outside it, and if its least area is \(s\), it lies in \(D_H\) exactly when \(j+s\le H-k\).
We call a pair \((j,s)\) a \emph{site}, and at the site \((j,s)\) we compare the partitions of least area \(s\) and \(\dinv\) \(j-1\), on the left, with those of \(\dinv\) \(j\), on the right: we keep the arrows between them, and then match, one to one and in any way (every choice works in Theorem~\ref{thmA}), as many of the remaining partitions on the left as possible with remaining partitions on the right. Joining the runs by these matches gives maximal sequences, our \emph{local chains}, along which \(\dinv\) rises by one and the least area is constant. The first member of a local chain is its \emph{head}. A local chain is either \emph{infinite}, as the one containing a tail, or finite, and the last member of a finite local chain is its \emph{end}. A head of \(\dinv\) \(j\) and least area \(s\) lies at the site \((j,s)\), where it is unmatched on the right, and an end of \(\dinv\) \(j\) lies at \((j+1,s)\), where it is unmatched on the left.

A \emph{head reflection} \(\zH\) is an involution on the heads that sends the heads at each site \((j,s)\) to heads at the reflected site \((s,j)\), and an \emph{end reflection} \(\zT\) does the same for the ends. Any bijections between reflected sites give them once these sites carry equally many heads and equally many ends. This holds when each region \(D_H\) has as many partitions of deficit \(k\) and \(\dinv\) \(j\) as of \(\dinv\) \(H-k-j\) (Lemma~\ref{lem:endpoint-count}), which the count of Theorem~\ref{thmE} proves (Proposition~\ref{prop:rational-signed-count}); this is its only use in the construction. In the ordinary case, that is, at slope one, the head reflection comes from the chains of smaller deficit without the count (Section~\ref{sec:smaller}), so there the count is needed only for the ends. For a local chain \(L\) we write \(\zH L\) for the local chain whose head is the image of the head of \(L\), and, if \(L\) is finite, \(\zT L\) for the one whose end is the image of the end of \(L\). To join \(L\) to the next local chain, we apply \(\zT\) to the end of \(L\), which gives the end of \(\zT L\), and then \(\zH\) to the head of \(\zT L\). This gives the head of the next local chain \(\Phi(L)=\zH\zT L\), and the step from \(L\) to \(\Phi(L)\) is a \emph{join}.

For example, in the ordinary case at deficit \(3\), the join after the local chain \(L_d=\bigl([0,0,1,2,1],[0,1,2,3,2,0]\bigr)\) (brackets denote partitions, Definition~\ref{def:dyck-partition}) passes back along the local chain \(L_c=\bigl([0,0,1,2,2],[0,1,2,3,3,0]\bigr)\) and reaches \(\tail((2,1))\). We follow it member by member in the proof of Theorem~\ref{thm:rank-reflect}(ii). In Figure~\ref{fig:sites}, we see its sites, and in Figure~\ref{fig:chains-plane}, the joins in two further chains. Two chains are \emph{opposite} in a family of regions if they satisfy condition (4) with each region in place of \(\Delta_n\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=5.4mm,y=5.4mm,font=\small]
\begin{scope}
\draw[gray!25,line width=.3pt] (0,0) grid[xstep=1,ystep=1] (8,5);
\draw[->,gray!70] (0,0)--(8.7,0) node[right] {\(j\)};
\draw[->,gray!70] (0,0)--(0,5.7) node[above] {\(s\)};
\draw[gray!70,dashed] (0,0)--(5,5);
\draw[gray!70,densely dotted,line width=.7pt] (2,5)--(7,0);
\fill[ink] (1,4) circle (2.6pt);
\draw[ink,line width=1pt] (2,2)--(3,2);
\foreach \p in {(2,2),(3,2)} \fill[ink] \p circle (2.6pt);
\draw[ink,line width=1pt,->] (4,1)--(8.6,1);
\foreach \p in {(4,1),(5,1),(6,1),(7,1),(8,1)} \fill[ink] \p circle (2.6pt);
\foreach \p in {(2,4),(4,2)} \draw[ink,line width=.6pt] \p circle (2.8pt);
\draw[->,sea,line width=.7pt] (1.2,3.75) to[out=-70,in=120] (1.9,2.3);
\draw[->,sea,line width=.7pt] (3.2,1.8) to[out=-60,in=150] (3.85,1.2);
\node[above,ink] at (1,4.1) {\(L_a\)};
\node[above,ink] at (2.5,2.1) {\(L_b\)};
\node[above,ink] at (6,1.1) {\(\tail((2))\)};
\end{scope}
\begin{scope}[xshift=6.3cm]
\draw[gray!25,line width=.3pt] (0,0) grid[xstep=1,ystep=1] (9,7);
\draw[->,gray!70] (0,0)--(9.7,0) node[right] {\(j\)};
\draw[->,gray!70] (0,0)--(0,7.7) node[above] {\(s\)};
\draw[gray!70,dashed] (0,0)--(7,7);
\draw[gray!70,densely dotted,line width=.7pt] (0,7)--(7,0);
\draw[ink,line width=1pt] (1,6)--(2,6);
\foreach \p in {(1,6),(2,6)} \fill[ink] \p circle (2.6pt);
\draw[ink,line width=1pt] (3,3)--(5,3);
\foreach \p in {(3,3),(4,3),(5,3)} \fill[ink] \p circle (2.6pt);
\draw[ink,line width=1pt,->] (6,1)--(9.6,1);
\foreach \p in {(6,1),(7,1),(8,1),(9,1)} \fill[ink] \p circle (2.6pt);
\foreach \p in {(3,6),(6,3)} \draw[ink,line width=.6pt] \p circle (2.8pt);
\draw[->,sea,line width=.7pt] (2.2,5.75) to[out=-70,in=120] (2.9,3.3);
\draw[->,sea,line width=.7pt] (5.2,2.8) to[out=-60,in=150] (5.85,1.2);
\node[above,ink] at (1.5,6.1) {\(L_a\)};
\node[above,ink] at (4,3.1) {\(L_b\)};
\node[above,ink] at (7.5,1.1) {\(\tail((3))\)};
\end{scope}
\end{tikzpicture}
\caption{Left: the chain \(\cC_{(2)}\) of deficit \(2\) at slope \(4/7\) (Section~\ref{subsec:intro-rational}). Right: in the ordinary case, the chain \(\cC_{(3)}\) of deficit \(3\). Each member is at its dinv \(j\) and least area \(s\). The open circles are the sites of the ends, and the curved arrows are the joins. The members on or below the dotted line \(j+s=7\) are those in \(D_9\) on the left and in \(\Delta_5=D_{10}\) on the right, since \(H-k=7\) in both cases. Each chain is opposite to itself (Example~\ref{ex:join}).}\label{fig:chains-plane}
\end{figure}

\begin{maintheorem}[Theorem~\ref{thm:rank-reflect}]\label{thmA}
Let \(d\ge1\), and let a set \(X\) of objects of one deficit \(k\), with nonnegative integer \(\dinv\), be covered by increasing finite regions \(R_H\) whose sizes \(H\) form a progression \(H_0,H_0+d,H_0+2d,\ldots\), with \(H-k-\dinv(x)\ge0\) for \(x\in R_H\). The value of \(H-k-\dinv(x)\) in the first region containing \(x\) is the least area of \(x\). Let \(\nu\) be an injective partial map that raises \(\dinv\) by \(d\) and keeps the least area, and form the local chains as above, with \(\nu\) in place of \(\NU_1\) and \(\dinv\) \(j-d\) in place of \(j-1\). Suppose that in every region \(R_H\) the numbers of elements of \(\dinv\) \(j\) and of \(\dinv\) \(H-k-j\) agree. Then a head reflection \(\zH\) and an end reflection \(\zT\) exist. If every finite local chain \(L\) is followed by \(\Phi(L)=\zH\zT L\), the local chains form disjoint \emph{chains of step \(d\)}, along which \(\dinv\) rises by \(d\) from each member to the next; they cover \(X\), contain every arrow of \(\nu\), and each ends with an infinite local chain. If \(L_0,\ldots,L_m\) are the local chains of a chain \(C\), then \(\zH L_m,\ldots,\zH L_0\) are the local chains of a chain \(C^*\), and \(C\) and \(C^*\) are opposite in every region.
\end{maintheorem}

\subsection{Rational slopes}\label{subsec:intro-rational}

A rational Dyck path of coprime width \(a\) and height \(b\) runs from \((0,0)\) to \((a,b)\) by north and east steps above the diagonal \cite{Bizley}. The area between the path and the diagonal and the diagonal inversion statistic give the two exponents of the rational \(q,t\)-Catalan polynomial \cite{GM,GM2,ALW}. The shuffle theorem for paths under any line gives the symmetry of this polynomial \cite[\S1.3(iv) and Corollary 5.5.5]{BHMPS}. Hawkes gave a conjectured formula for it \cite{Hawkes}.

We work at the slope \(b/a\), and we write \(x=a/b\) only as an index, as in \(\NU_x\). We order the cells of the quarter plane by the weight \(ai+bj\) of the cell \((i,j)\) in row \(i\) and column \(j\), with ties broken by increasing row index. The first \(H\) cells form a partition \(D_H\), the region of size \(H\). At slope one these are the regions of Section~\ref{subsec:intro-construction}. The rational successor \(\NU_x\) moves every cell of a partition to the next cell of the quarter plane in this order and adds the first cell \((1,1)\), and the rational predecessor \(\ND_x\) undoes it (Section~\ref{subsec:nux}). At slope one they are \(\NU_1\) and \(\ND_1\).

\begin{maintheorem}[Theorem~\ref{thm:rational-chains}]\label{thmB}
Let \(a,b\) be coprime positive integers and \(k\ge0\). The partitions of deficit \(k\) at slope \(b/a\) are the disjoint union of chains \(\cC_\mu\), \(\mu\vdash k\), with consecutive \(\dinv\) values, and there is an involution \(\mu\mapsto\mu^*\), with the following properties. Each \(\cC_\mu\) contains every arrow of \(\NU_x\) at its members and the tail \(\tail(\mu)\), and it begins at \(\dinv\) \(\ell(\mu^*)\). For every region \(D_H\), exchanging \(q\) and \(t\) takes the sum of \(q^{H-|\gamma|}t^{\dinv(\gamma)}\) over the members \(\gamma\) of \(\cC_\mu\) in \(D_H\) to the same sum for \(\cC_{\mu^*}\). For \(k=0\) the single chain \(D_0,D_1,\ldots\) is opposite to itself. At slope one these chains satisfy Conjecture~\ref{conj:global}, which is therefore true for every deficit.
\end{maintheorem}

In particular the region \(D_H\) with \(H=(a-1)(b-1)/2\) is the rational triangle of the cells with \(ai+bj<ab\). Its partitions \(\gamma\) are cut out by the rational Dyck paths of width \(a\) and height \(b\), with area \(H-|\gamma|\) and the \(\dinv\) of Section~\ref{subsec:onepath}, so Theorem~\ref{thmB} splits the rational \(q,t\)-Catalan polynomial into the sums for the chains, exchanged in pairs by \(q\leftrightarrow t\).

\subsection{Nested lattice paths}

Blasiak, Haiman, Morse, Pun and Seelinger introduced \emph{dens}, which fix the endpoints and upper bounds of several lattice paths, and \emph{nests}, tuples of nested paths in a den, and proved the symmetry of the corresponding polynomials \cite{BHMPSLW}; their formula proves the conjecture of Loehr and Warrington on nested Dyck paths \cite{LWnest}. We use the \emph{constant-label nests}, with the same positive label on every south step, and the \emph{LW dens}, given by a partition \cite[Definition~4.1.1]{BHMPSLW} and recalled in Section~\ref{sec:nests}. At slope one, in the LW den of the partition \((W^r,r^{B-r})\) with \(W,B\ge r\), the nests have \(r\) paths and are the tuples of \(r\) nested partitions inside a region \(D_T\) whose size depends on \(W\), \(B\) and \(r\) (Proposition~\ref{prop:square-caps}). At slope one the successor on all paths applies \(\NU_1\) to every partition of the tuple at once, and it raises \(\dinv\) by \(r\) (Theorem~\ref{thm:square-successor}).

\begin{maintheorem}[Corollary~\ref{cor:square-stride}, Proposition~\ref{prop:nest-tree} and Theorem~\ref{thm:square-unit}]\label{thmC}
Let \(r\ge1\) and \(k\ge0\), and consider the constant-label nests of \(r\) paths at slope one, in the LW dens of the partitions \((W^r,r^{B-r})\) with \(W,B\ge r\).
\begin{enumerate}
\item The nests of deficit \(k\) are the disjoint union of chains of step \(r\) that contain every arrow of the successor on all paths, with an involution \(C\mapsto C^*\) such that \(C\) and \(C^*\) are opposite in every den. Both reflections can be computed by deleting the last cell of a nest repeatedly until a nest is reached from which the partner is obtained by adding cells; at positive deficit, for a head or an end at a site \((j,s)\) with \(j\ne s\), this nest has smaller deficit.
\item The nests of deficit \(k\) are also the disjoint union of chains of step one, each opposite to itself in every den.
\end{enumerate}
\end{maintheorem}

\subsection{Polynomial time}

\begin{maintheorem}[Theorems~\ref{thm:poly} and~\ref{thm:poly-integer}]\label{thmD}
There are global chains as in Conjecture~\ref{conj:global} with the following property. For a partition of deficit \(k\) given by its Dyck vector of length \(n\), the next member of its chain, its previous member or the fact that it has none, and the member of the opposite chain that is exchanged with it in \(\Delta_n\), are computed in time polynomial in \(n\). More generally, fix an integer \(m\ge1\) and the slope \(m\) or \(1/m\). There are opposite chains as in Theorem~\ref{thmB} for which, for a partition of deficit \(k\) in \(D_H\), the same three operations in \(D_H\) take time \(H^{O(m)}\).
\end{maintheorem}

The algorithm counts the Dyck vectors with a given initial segment instead of listing them (Section~\ref{sec:computation}), and Section~\ref{subsec:benchmark} compares its moves, defined there, with those of our implementations of the maps of Hawkes and of Baek, Hwang, La and Yang. Unlike those maps, ours come from local chains, whose construction does not depend on \(n\).

\subsection{Counting, construction and evaluation}

\begin{maintheorem}[Theorem~\ref{thm:capcount}]\label{thmE}
In every den, the number of constant-label nests with area \(A\) and \(\dinv\) \(D\), for the two statistics of \cite{BHMPSLW} recalled in Section~\ref{sec:nests}, equals the number with area \(D\) and \(\dinv\) \(A\). The equality is given by a finite signed matching: an involution without fixed points that keeps weights and reverses signs, on the disjoint union of two finite sets whose objects carry a sign \(\pm\) and a weight, a monomial in \(q\), \(t\) and further variables (Section~\ref{subsec:signed-sets}).
\end{maintheorem}

The signed set behind Theorem~\ref{thmE} (Appendix~\ref{app:counts}) was motivated by the area--bounce proposal of Cainelli, Luccioli, Iraci and Paolini and their OpenAI collaborators for Problem~2 of their benchmark qtBench \cite[Section~6 and Table~2]{CLIP}.

Lee and Li bounded the coefficients of \(\Cat_n(q,t)\) by partition numbers and found where the bounds are attained \cite{LeeLi}, and Hawkes exchanged area and \(\dinv\) on each of the sets of Dyck paths with \(\defc\le\min(\area,\dinv)\) and with \(\defc\le 2n-8\) \cite{HawkesRegion}; see also \cite{HawkesSkeleton}. Baek, Hwang, La and Yang showed that no semilength-preserving map in a class of maps they define, which contains Haglund's zeta map \cite{Hag}, can exchange area and \(\dinv\) \cite{BHLYObstruction}. At rational slopes the zeta map is a sweep map \cite{ALWsweep}, and Thomas and Williams proved that sweep maps are bijective \cite{TW}; see also \cite{CDH,GX,WXZ}. The rational shuffle conjecture for parking functions \cite{ALW,GMV,BGLX} was proved by Mellit \cite{Mellit}, extending Carlsson and Mellit \cite{CM}. Gorsky and Mazin gave a bijective proof of the rational symmetry for \(\min(a,b)\le3\) \cite{GM2}, and Kaliszewski and Li gave another for \((3,n)\) \cite{KL}. Xin and Zhang gave a bijective proof for \(\vec k\)-Dyck paths with three parts \cite{XZ}. Lee, Li and Loehr used chains for higher \(q,t\)-Catalan polynomials of height at most four and for rational triangles of height four \cite{LLL14}; the higher statistics are due to Loehr \cite{Loehr05}.

\section{Dyck partitions, successor maps and global chains}\label{sec:background}\label{sec:global}

\subsection{Dyck vectors and Dyck partitions}

Throughout, \(\gamma\) and \(\lambda\) denote partitions, \(w\) and \(v\) denote Dyck vectors, and \(\mu\vdash k\) denotes the label of a chain of deficit \(k\). Our indices start at $1$, juxtaposition denotes concatenation, and $a^r$ denotes $r$ copies of $a$.
For a word $U$ of integers, $U+c$ means that $c$ is added to every entry, and $U^+=U+1$.
We include the empty word in $\DV_0$, with area, $\dinv$ and deficit zero, while a vector representing a partition always has positive length.

\begin{definition}\label{def:leader}
The \emph{leader} of a nonempty Dyck vector $w$ is the last entry of its longest initial segment $0,1,\ldots,a$.
If $w$ has a second zero, we denote its position by $f$ and say that $w$ has its \emph{second zero at} $f$.
\end{definition}

\begin{definition}\label{def:dyck-partition}
For \(n\ge1\) let \(\DP_n\) be the set of partitions
\(\gamma\subseteq\Delta_n\).
The maps
\[
 \dv_n:\DP_n\longrightarrow\DV_n,
 \qquad
 \dpp_n:\DV_n\longrightarrow\DP_n
\]
are given by
\begin{equation}\label{eq:dv}
 \begin{aligned}
 \dv_n(\gamma)&=(0-\gamma_n,1-\gamma_{n-1},\ldots,n-1-\gamma_1),\\
 \dpp_n(w)&=(n-1-w_n,n-2-w_{n-1},\ldots,0-w_1),
 \end{aligned}
\end{equation}
padding \(\gamma\) with zeros and omitting the zero parts of
\(\dpp_n(w)\). The formulas are inverse.

For \(m>\ell(\gamma)\) the first formula also defines
\(\dv_m(\gamma)\), even if \(\gamma\) does not fit in \(\Delta_m\).
Its output is then a \emph{quasi-Dyck vector}: a sequence
\(w=(w_1,\ldots,w_m)\) of integers with \(w_1=0\) and
\(w_{i+1}\le w_i+1\). The formula for \(\dpp_m\) recovers its
partition, denoted \([w]\). Two quasi-Dyck vectors represent the
same partition exactly when they differ by repetitions of
\(w\mapsto0w^+\) or its inverse \cite[Proposition~2.2]{HLLL22}.
Since \(\dv_m(\gamma)\) is nonnegative exactly when \(\gamma\subseteq\Delta_m\), the least such \(m\) is
\(\mind(\gamma)\), and \(\dv_{\mind(\gamma)}(\gamma)\) is the \emph{reduced Dyck vector} of \(\gamma\).
\end{definition}

For the partition \(\gamma=(5,4,4,1)\) of Section~\ref{sec:intro}, the vector \(\dv_6(\gamma)=(0,1,1,-1,0,0)\) has a negative entry and \(\dv_7(\gamma)=(0,1,2,2,0,1,1)\), so \(\mind(\gamma)=7\). In Figure~\ref{fig:class-staircase}, we see \(\gamma\) at lengths seven and eight.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.45]
\fill[blue!20] (0,1) rectangle (1,2);
\fill[blue!20] (0,2) rectangle (1,3);
\fill[blue!20] (1,2) rectangle (2,3);
\fill[gray!35] (0,3) rectangle (1,4);
\fill[blue!20] (1,3) rectangle (2,4);
\fill[blue!20] (2,3) rectangle (3,4);
\fill[gray!35] (0,4) rectangle (1,5);
\fill[gray!35] (1,4) rectangle (2,5);
\fill[gray!35] (2,4) rectangle (3,5);
\fill[gray!35] (3,4) rectangle (4,5);
\fill[gray!35] (0,5) rectangle (1,6);
\fill[gray!35] (1,5) rectangle (2,6);
\fill[gray!35] (2,5) rectangle (3,6);
\fill[gray!35] (3,5) rectangle (4,6);
\fill[blue!20] (4,5) rectangle (5,6);
\fill[gray!35] (0,6) rectangle (1,7);
\fill[gray!35] (1,6) rectangle (2,7);
\fill[gray!35] (2,6) rectangle (3,7);
\fill[gray!35] (3,6) rectangle (4,7);
\fill[gray!35] (4,6) rectangle (5,7);
\fill[blue!20] (5,6) rectangle (6,7);
\draw[step=1, gray!45, very thin] (0,0) grid (7,7);
\draw[dashed, gray] (0,0) -- (7,7);
\draw[line width=1.3pt] (0,0) -- (0,1) -- (0,2) -- (0,3) -- (1,3) -- (1,4) -- (4,4) -- (4,5) -- (4,6) -- (5,6) -- (5,7) -- (7,7);
\node[anchor=west, font=\scriptsize] at (7.1,0.5) {$0$};
\node[anchor=west, font=\scriptsize] at (7.1,1.5) {$1$};
\node[anchor=west, font=\scriptsize] at (7.1,2.5) {$2$};
\node[anchor=west, font=\scriptsize] at (7.1,3.5) {$2$};
\node[anchor=west, font=\scriptsize] at (7.1,4.5) {$0$};
\node[anchor=west, font=\scriptsize] at (7.1,5.5) {$1$};
\node[anchor=west, font=\scriptsize] at (7.1,6.5) {$1$};
\node[below, font=\scriptsize] at (3.5,-0.25) {\(0,1,2,2,0,1,1\)};
\fill[blue!20] (11,1) rectangle (12,2);
\fill[blue!20] (11,2) rectangle (12,3);
\fill[blue!20] (12,2) rectangle (13,3);
\fill[blue!20] (11,3) rectangle (12,4);
\fill[blue!20] (12,3) rectangle (13,4);
\fill[blue!20] (13,3) rectangle (14,4);
\fill[gray!35] (11,4) rectangle (12,5);
\fill[blue!20] (12,4) rectangle (13,5);
\fill[blue!20] (13,4) rectangle (14,5);
\fill[blue!20] (14,4) rectangle (15,5);
\fill[gray!35] (11,5) rectangle (12,6);
\fill[gray!35] (12,5) rectangle (13,6);
\fill[gray!35] (13,5) rectangle (14,6);
\fill[gray!35] (14,5) rectangle (15,6);
\fill[blue!20] (15,5) rectangle (16,6);
\fill[gray!35] (11,6) rectangle (12,7);
\fill[gray!35] (12,6) rectangle (13,7);
\fill[gray!35] (13,6) rectangle (14,7);
\fill[gray!35] (14,6) rectangle (15,7);
\fill[blue!20] (15,6) rectangle (16,7);
\fill[blue!20] (16,6) rectangle (17,7);
\fill[gray!35] (11,7) rectangle (12,8);
\fill[gray!35] (12,7) rectangle (13,8);
\fill[gray!35] (13,7) rectangle (14,8);
\fill[gray!35] (14,7) rectangle (15,8);
\fill[gray!35] (15,7) rectangle (16,8);
\fill[blue!20] (16,7) rectangle (17,8);
\fill[blue!20] (17,7) rectangle (18,8);
\draw[step=1, gray!45, very thin] (11,0) grid (19,8);
\draw[dashed, gray] (11,0) -- (19,8);
\draw[line width=1.3pt] (11,0) -- (11,1) -- (11,2) -- (11,3) -- (11,4) -- (12,4) -- (12,5) -- (15,5) -- (15,6) -- (15,7) -- (16,7) -- (16,8) -- (19,8);
\node[anchor=west, font=\scriptsize] at (19.1,0.5) {$0$};
\node[anchor=west, font=\scriptsize] at (19.1,1.5) {$1$};
\node[anchor=west, font=\scriptsize] at (19.1,2.5) {$2$};
\node[anchor=west, font=\scriptsize] at (19.1,3.5) {$3$};
\node[anchor=west, font=\scriptsize] at (19.1,4.5) {$3$};
\node[anchor=west, font=\scriptsize] at (19.1,5.5) {$1$};
\node[anchor=west, font=\scriptsize] at (19.1,6.5) {$2$};
\node[anchor=west, font=\scriptsize] at (19.1,7.5) {$2$};
\node[below, font=\scriptsize] at (15.0,-0.25) {\(0,1,2,3,3,1,2,2\)};
\end{tikzpicture}

\caption{The vectors \(w=(0,1,2,2,0,1,1)\) and \(0w^+=(0,1,2,3,3,1,2,2)\) represent the same partition, whose cells are gray. The blue cells give the area in each staircase.}
\label{fig:class-staircase}
\end{figure}

\begin{lemma}\label{lem:basic}
Let $w\in\DV_n$ represent $\gamma$, with $n\ge1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Formula~\eqref{eq:dv} recovers $w$ from $\gamma$, and $|\gamma|=\binom n2-\area(w)$.
\item The vectors $w$ and $0w^+$ have the same partition, $\dinv$ and deficit.
\item If $\gamma\ne\emptyset$, then $\mind(\gamma)=\max_{1\le i\le\ell(\gamma)}(\gamma_i+i)$, and $\mind(\emptyset)=1$.
\item A Dyck vector is reduced if and only if $n=1$ or it has a zero at a position at least $2$.
\item If $a$ is the leader of $w$, then $\ell(\gamma)=n-1-a$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{(1)} The numbers \((j-1)-w_j\) are nonnegative and weakly increasing; read from \(j=n\) down they are the parts of \(\gamma\) followed by zeros, so \(|\gamma|=\binom n2-\area(w)\). \textbf{(2)} Position \(j+1\) of \(0w^+\) gives \((j-1)-w_j\); the new zero forms no \(\dinv\) pair, and \(\binom n2\) and the area both rise by \(n\). \textbf{(3)} A nonempty \(\gamma\) fits in the staircase of height \(n\) exactly when \(\gamma_i+i\le n\) for every positive part, and \(\emptyset\) first fits at \(n=1\). \textbf{(4)} For \(n\ge2\), a shorter representative exists exactly when \(w=0v^+\) for a Dyck vector \(v\), that is, when \(w_i>0\) for all \(i\ge2\). \textbf{(5)} By (1), the zeros among the numbers \((j-1)-w_j\) are those with \(j\le a+1\).
\end{proof}

\begin{definition}\label{def:Def}
By Lemma~\ref{lem:basic}, all Dyck vectors representing $\gamma$ have the same $\dinv$ and deficit. We denote them by $\dinv(\gamma)$ and $\defc(\gamma)$. For $n\ge\mind\gamma$ let
$\area_n(\gamma)=\area\dv_n(\gamma)$. Put $\Def(k)=\{\gamma:\defc(\gamma)=k\}$. Thus
$\area_n(\gamma)+\dinv(\gamma)=\binom n2-k$ for $\gamma\in\Def(k)$.
\end{definition}

\begin{lemma}[{\cite[Proposition~2.3]{HLLL22}}]\label{lem:pair}\label{def:deficit-pair}
For $w\in\DV_n$ and a position $j$, let $d_j(w)$ count the indices $i<j$ for which either $w_i\ge w_j+2$, or $w_i<w_j$ and the value $w_i$ also occurs at some position before $i$. Then
\[
\defc(w)=\sum_{j=1}^nd_j(w),\qquad
d_j(w)=\#\{i<j:w_i<w_j\}-w_j+\#\{i<j:w_i\ge w_j+2\}\ge0.
\]
\end{lemma}

\begin{proof}
Since \(w_1=0\) and the entries rise by at most one, each value \(0,\ldots,w_j-1\) occurs before position \(j\), so exactly \(w_j\) of the \(i<j\) with \(w_i<w_j\) are leftmost occurrences of their value, which gives the formula for \(d_j\). The sum is \cite[Proposition~2.3]{HLLL22}, with the pairs grouped by their right position \(j\).
\end{proof}

\subsection{Regions at a rational slope}\label{subsec:onepath}
Fix coprime positive integers \(a,b\) and put \(x=a/b\). A partition \(\lambda=(\lambda_1,\lambda_2,\ldots)\) is drawn in rows from top to bottom and columns from left to right, both starting at one, and \(\lambda'_j\) are its column heights. Order the positive cells by increasing \((ai+bj,i)\), in lexicographic order. Write \(u_1,u_2,\ldots\) for this list and \(D_H=\{u_1,\ldots,u_H\}\), with \(D_0=\zz\). The cell above or to the left of a cell has smaller weight, so each \(D_H\) is a partition. We call it the \emph{region} of size \(H\); it plays the role of the staircase \(\Delta_n\). We use all regions, including those that contain only some of the cells of one weight. The arm \(A\) and leg \(L\) of a cell count the cells strictly to its right and strictly below it in \(\lambda\). Define \(\dinv(\lambda)\) to count the cells satisfying
\begin{equation}
                 -b<bA-aL\le a .                         \label{eq:hook}
\end{equation}
Equivalently \(A/(L+1)\le x<(A+1)/L\), with upper bound \(+\infty\) for \(L=0\). This is the statistic \(h^+_{x}\) of Loehr and Warrington \cite{LW}, used as the rational dinv in \cite[\S6]{LLL14}, and we call \(\dinv(\lambda)\) the \emph{\(\dinv\)} of \(\lambda\) at slope \(b/a\) and a hook satisfying \eqref{eq:hook} \emph{counted}. Put
\[
 k(\lambda)=|\lambda|-\dinv(\lambda),\qquad
 \ar_H(\lambda)=H-|\lambda|\quad(\lambda\subseteq D_H).
\]
We call \(k(\lambda)\) the \emph{deficit} of \(\lambda\) at slope \(b/a\). It counts the cells of \(\lambda\) whose hook is not counted, so \(k(\lambda)\ge0\), and \(\ar_H(\lambda)+\dinv(\lambda)=H-k(\lambda)\), as in Definition~\ref{def:Def}. The analogue of \(\mind\) is the \emph{first fitting size} \(N(\lambda)=\min\{H:\lambda\subseteq D_H\}\), and we call \(c(\lambda)=N(\lambda)-|\lambda|\), the area of \(\lambda\) in its first region, the \emph{least area} of \(\lambda\). For \(\zz\), \(N\) and \(c\) are zero.

\emph{At slope one.} At slope one the cells are ordered by \(i+j\), with increasing row index breaking ties, so \(\Delta_n=(n-1,n-2,\ldots,1)\) is the region \(D_{\binom n2}\).
The hook condition \eqref{eq:hook} becomes \(A-L\in\{0,1\}\), the cell form of the ordinary \(\di\) statistic \cite{Hag}, \cite[\S2.2]{HLLL22}, and \(\ar_{\binom n2}(\lambda)=\binom n2-|\lambda|\) is the ordinary area at height \(n\). Thus at slope one \(\dinv(\lambda)\) is the ordinary \(\dinv\) and \(k(\lambda)=\defc(\lambda)\), and \(N(\lambda)\le\binom n2\) exactly when \(\mind(\lambda)\le n\).

The least area is read from the reduced Dyck vector. Let \(\lambda\ne\zz\) have reduced vector \(w\) of length \(h\), with second zero at \(f\). By \eqref{eq:dv}, \(w_{h+1-i}=h-i-\lambda_i\), so besides the first zero, the zeros of \(w\) are at the positions \(h+1-i\) of the rows \(i<h\) whose last cell \((i,\lambda_i)\) lies on the antidiagonal \(i+j=h\), and the second zero comes from the largest such row, \(i=h+1-f\). Since \(\lambda\subseteq\Delta_h\), these are the cells of \(\lambda\) on that antidiagonal, and the cells of the antidiagonal follow the \(\binom{h-1}2\) cells of \(\Delta_{h-1}\) in increasing row order. So the last cell of \(\lambda\) is the one in the largest such row \(h+1-f\), the \((h+1-f)\)-th of the antidiagonal, and
\begin{equation}\label{eq:least-area-one}
 N(\lambda)=\tbinom{h-1}2+h+1-f,\qquad c(\lambda)=N(\lambda)-\Bigl(\tbinom h2-\area(w)\Bigr)=\area(w)-(f-2).
\end{equation}
For example, \([0,0,1,2,3]\), \([0,1,0,1,2]\) and \([0,0,0,0,1]\) have least areas \(6\), \(3\) and \(1\).

The analogue of Lemma~\ref{lem:pair} describes the deficit by pairs of cells, as Le Mogne and Pons do in the setting of Bergeron and Mazin \cite{BM}, \cite[Definition 3.4 and Proposition 3.6]{LMP}. For a partition, a positive cell is \emph{occupied} if it lies in the partition and \emph{missing}, or a \emph{hole}, otherwise. The \emph{northwest intersection} of two cells is the cell in the upper of their rows and the left of their columns, and their \emph{southeast intersection} is the cell in the lower row and the right column.

\begin{lemma}\label{lem:witness}
An occupied cell has an uncounted hook if and only if it is the northwest intersection of a missing cell \(z\) and an occupied cell \(z'\) that comes after \(z\) in the cell order. Such cells \(z\) and \(z'\) are incomparable: neither lies weakly northwest of the other. In particular \(D_m\) is the unique partition of size \(m\) and deficit zero.
\end{lemma}
\begin{proof}
Write \(R_i=ai+b\lambda_i\) and \(C_j=a\lambda'_j+bj\) for the weights of the ends of row \(i\) and column \(j\). The hook at \((i,j)\) counts exactly when
\[
                   R_i\le C_j+a,\qquad C_j<R_i+b.
\]
Indeed \(bA-aL=R_i-C_j\), and \(C_j+a\), \(R_i+b\) are the weights of the missing cells \(z_1=(\lambda'_j+1,j)\) and \(z_2=(i,\lambda_i+1)\). As equal weights are ordered by rows, the row end \((i,\lambda_i)\), in a smaller row than \(z_1\), comes after \(z_1\) exactly when \(R_i>C_j+a\), that is, when the first inequality fails. The column end \((\lambda'_j,j)\) is a different cell in a weakly larger row than \(z_2\), so it comes after \(z_2\) exactly when \(C_j\ge R_i+b\), when the second fails. In both cases \((i,j)\) is the northwest intersection of the missing cell and the occupied end. Conversely, let a hole \(z\) come before an occupied cell \(z'\), with northwest intersection \((i,j)\). If \(z\) is southwest of \(z'\), then \(z\) is in column \(j\) and \(z'\) in row \(i\), and \(z_1\), the first missing cell of column \(j\), is weakly above \(z\), so in the cell order
\[
 z_1\le z<z'\le(i,\lambda_i),
\]
and the first inequality fails. If \(z\) is northeast of \(z'\), then in the same way \(z_2\le z<z'\le(\lambda'_j,j)\), and the second fails. The two cells are incomparable: \(z'\) is not weakly southeast of the hole \(z\), as the diagram is a partition, and not weakly northwest of \(z\), as it comes later and weights increase to the south and east. Since regions are initial segments of the cell order, the hole belongs to every region containing the diagram. Finally, a set of \(m\) cells with no hole before an occupied cell consists of the first \(m\) cells, so it is \(D_m\).
\end{proof}

\subsection{The maps \texorpdfstring{$\NU_1$ and $\ND_1$}{NU1 and ND1}}

We use the next-up and next-down maps $\NU_1$ and $\ND_1$ of \cite[\S2.4]{HLLL22}.

\begin{definition}\label{def:nu}
The domains of $\NU_1$ and $\ND_1$ are
\[
 \mathcal D_1=\{\emptyset\}\cup\{\gamma\ne\emptyset:\gamma_1\le\ell(\gamma)+2\},
 \qquad \mathcal C_1=\{\delta\ne\emptyset:\delta_1\ge\ell(\delta)\}.
\]
For $\gamma\in \mathcal D_1\setminus\{\emptyset\}$ put
\[
 \NU_1(\gamma)=(\ell(\gamma)+1,\gamma_1-1,\ldots,\gamma_{\ell(\gamma)}-1),
\]
with zero parts omitted, and $\NU_1(\emptyset)=(1)$. For $\delta\in \mathcal C_1$ put
\[
 \ND_1(\delta)=(\delta_2+1,\ldots,\delta_{\ell(\delta)}+1,1^{\delta_1-\ell(\delta)}).
\]
A partition is \emph{$\NU_1$-initial} if $\ND_1$ is undefined there, and \emph{$\NU_1$-final} if $\NU_1$ is undefined there.
When referring to $\NU_1$, we abbreviate these terms to \emph{initial} and \emph{final}.
\end{definition}

\begin{lemma}[{\cite[Lemma~2.3]{LLL16}, \cite[Propositions~2.8, 2.10 and~2.12]{HLLL22}}]\label{lem:nu}
The map $\NU_1:\mathcal D_1\to \mathcal C_1$ is a bijection with inverse $\ND_1$, and it preserves the deficit and raises $\dinv$ by one.
Let $v$ be a Dyck vector of a nonempty partition $[v]$, with
leader $a$ and last entry $e$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\NU_1[v]$ is defined exactly when $a\le e+2$. It is the partition $[u]$ of the quasi-Dyck vector $u$ obtained from $v$ by deleting the entry
      $a$ at position $a+1$ and appending $a-1$; for $a=0$ the appended entry is $-1$, and $0u^+$ is a Dyck vector of $[u]$.
\item $\ND_1[v]$ is defined exactly when $a\ge e$. Its Dyck vector is obtained by deleting the last entry and inserting $e+1$ immediately after the leftmost remaining $e$.
\end{enumerate}
\end{lemma}

For $v$ of length $n$, $[v]$ has first part $n-1-e$ and $n-1-a$ parts (Lemma~\ref{lem:basic}), so (1) and (2) restate the domains $\mathcal D_1$ and $\mathcal C_1$. For $v=(0,1,2,2,0,1,1)$, rule (1) removes the leader $2$ and appends $1$, which gives $(0,1,2,0,1,1,1)$ and $\NU_1(5,4,4,1)=(5,4,3,3)$, as we see in Figure~\ref{fig:nu1}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.4cm,y=0.4cm,>=stealth]
\fill[blue!20] (0,1) rectangle (1,2);
\fill[orange!45] (0,2) rectangle (1,3);
\fill[orange!45] (1,2) rectangle (2,3);
\fill[gray!35] (0,3) rectangle (1,4);
\fill[blue!20] (1,3) rectangle (2,4);
\fill[blue!20] (2,3) rectangle (3,4);
\fill[gray!35] (0,4) rectangle (1,5);
\fill[gray!35] (1,4) rectangle (2,5);
\fill[gray!35] (2,4) rectangle (3,5);
\fill[gray!35] (3,4) rectangle (4,5);
\fill[gray!35] (0,5) rectangle (1,6);
\fill[gray!35] (1,5) rectangle (2,6);
\fill[gray!35] (2,5) rectangle (3,6);
\fill[gray!35] (3,5) rectangle (4,6);
\fill[blue!20] (4,5) rectangle (5,6);
\fill[gray!35] (0,6) rectangle (1,7);
\fill[gray!35] (1,6) rectangle (2,7);
\fill[gray!35] (2,6) rectangle (3,7);
\fill[gray!35] (3,6) rectangle (4,7);
\fill[gray!35] (4,6) rectangle (5,7);
\fill[blue!20] (5,6) rectangle (6,7);
\draw[step=1,gray!45,very thin] (0,0) grid (7,7);
\draw[dashed,gray] (0,0) -- (7,7);
\draw[line width=1.2pt,black] (0,0) -- (0,1) -- (0,2) -- (0,3) -- (1,3) -- (1,4) -- (4,4) -- (4,5) -- (4,6) -- (5,6) -- (5,7) -- (7,7);
\node[anchor=west,font=\scriptsize] at (7.1,0.5) {$0$};
\node[anchor=west,font=\scriptsize] at (7.1,1.5) {$1$};
\node[anchor=west,font=\scriptsize,text=orange!70!black] at (7.1,2.5) {$\mathbf{2}$};
\node[anchor=west,font=\scriptsize] at (7.1,3.5) {$2$};
\node[anchor=west,font=\scriptsize] at (7.1,4.5) {$0$};
\node[anchor=west,font=\scriptsize] at (7.1,5.5) {$1$};
\node[anchor=west,font=\scriptsize] at (7.1,6.5) {$1$};
\node[below,font=\scriptsize,align=center,inner sep=2pt] at (3.5,-0.1) {\(0,1,2,2,0,1,1\)\\$(\area,\dinv)=(7,10)$};
\fill[blue!20] (11,1) rectangle (12,2);
\fill[blue!20] (11,2) rectangle (12,3);
\fill[blue!20] (12,2) rectangle (13,3);
\fill[gray!35] (11,3) rectangle (12,4);
\fill[gray!35] (12,3) rectangle (13,4);
\fill[gray!35] (13,3) rectangle (14,4);
\fill[gray!35] (11,4) rectangle (12,5);
\fill[gray!35] (12,4) rectangle (13,5);
\fill[gray!35] (13,4) rectangle (14,5);
\fill[blue!20] (14,4) rectangle (15,5);
\fill[gray!35] (11,5) rectangle (12,6);
\fill[gray!35] (12,5) rectangle (13,6);
\fill[gray!35] (13,5) rectangle (14,6);
\fill[gray!35] (14,5) rectangle (15,6);
\fill[blue!20] (15,5) rectangle (16,6);
\fill[gray!35] (11,6) rectangle (12,7);
\fill[gray!35] (12,6) rectangle (13,7);
\fill[gray!35] (13,6) rectangle (14,7);
\fill[gray!35] (14,6) rectangle (15,7);
\fill[gray!35] (15,6) rectangle (16,7);
\fill[orange!45] (16,6) rectangle (17,7);
\draw[step=1,gray!45,very thin] (11,0) grid (18,7);
\draw[dashed,gray] (11,0) -- (18,7);
\draw[line width=1.2pt,black] (11,0) -- (11,1) -- (11,2) -- (11,3) -- (14,3) -- (14,4) -- (14,5) -- (15,5) -- (15,6) -- (16,6) -- (16,7) -- (18,7);
\node[anchor=west,font=\scriptsize] at (18.1,0.5) {$0$};
\node[anchor=west,font=\scriptsize] at (18.1,1.5) {$1$};
\node[anchor=west,font=\scriptsize] at (18.1,2.5) {$2$};
\node[anchor=west,font=\scriptsize] at (18.1,3.5) {$0$};
\node[anchor=west,font=\scriptsize] at (18.1,4.5) {$1$};
\node[anchor=west,font=\scriptsize] at (18.1,5.5) {$1$};
\node[anchor=west,font=\scriptsize,text=orange!70!black] at (18.1,6.5) {$\mathbf{1}$};
\node[below,font=\scriptsize,align=center,inner sep=2pt] at (14.5,-0.1) {\(0,1,2,0,1,1,1\)\\$(\area,\dinv)=(6,11)$};
\draw[->] (8.25,3.5) -- node[above,font=\scriptsize] {$\NU_1$} (10.7,3.5);
\end{tikzpicture}
\caption{The step $\NU_1(5,4,4,1)=(5,4,3,3)$ on Dyck vectors of length $7$.}\label{fig:nu1}
\end{figure}

The \emph{run} of $\gamma$ consists of all defined $\NU_1^t(\gamma)$, $t\in\mathbb Z$, in increasing $\dinv$, where negative powers are iterates of $\ND_1$; it may be finite or infinite. To specify the infinite part of the global chain with label \(\mu\), we start the successor at the Dyck vector of zeros and ones determined by the multiplicities of \(\mu\).

\begin{definition}[{\cite[Definition~2.14]{HLLL22}}]\label{def:tails}
For $\mu=(r^{e_r},\ldots,1^{e_1})\ne\emptyset$ with $e_r>0$ put $B_\mu=0\,1^{e_1}0\,1^{e_2}\cdots0\,1^{e_r}$, and let $B_\emptyset$ be the empty word. The \emph{tail initiator} of $\mu$ and its \emph{$\NU_1$-tail} are
\[
\TI(\mu)=[0B_\mu],\qquad \tail(\mu)=(\NU_1^t\TI(\mu))_{t\ge0}.
\]
\end{definition}

For example, \(\TI((3))=[0,0,0,0,1]\), \(\TI((2,1))=[0,0,1,0,1]\) and \(\TI((1,1,1))=[0,0,1,1,1]\). The tails are infinite and pairwise disjoint \cite[Theorems~2.16--2.17]{HLLL22}; we prove this at every slope in Theorem~\ref{thm:tails}.

\subsection{The maps \texorpdfstring{$\NU_x$ and $\ND_x$}{NUx and NDx}}\label{subsec:nux}\label{subsec:onediagram}
At slope one, passing to the next cell in the order moves each cell outside the first column one row down and one column left, while a first-column cell \((i,1)\) goes to \((1,i+1)\). Thus shifting all occupied cells of a partition \(\lambda\) with \(\ell\) nonempty rows and adding \((1,1)\) gives the rows \(\ell+1,\lambda_1-1,\ldots,\lambda_\ell-1\), the row formula for \(\NU_1\) of Definition~\ref{def:nu}, including the empty partition, and they form a partition exactly when \(\ell+1\ge\lambda_1-1\). At other slopes we shift in the cell order of that slope.

\begin{definition}\label{def:rational-successor}
Let \(u_1,u_2,\ldots\) be the cells in the order of
Section~\ref{subsec:onepath} and put \(\sigma(u_i)=u_{i+1}\).
For a partition \(\lambda\) and a nonempty partition \(\eta\),
respectively, form
\begin{equation}\label{eq:shift}
  P(\lambda)=\{u_1\}\cup\{\sigma(z):z\in\lambda\},
  \qquad Q(\eta)=\{u_i:u_{i+1}\in\eta\}.
\end{equation}
Let \(\mathcal D_x\) be the partitions for which \(P(\lambda)\)
is a partition, and let \(\mathcal C_x\) be the nonempty
partitions for which \(Q(\eta)\) is a partition. The
\emph{rational successor} and \emph{rational predecessor} are
\[
 \NU_x:\mathcal D_x\longrightarrow\mathcal C_x,\quad
 \lambda\longmapsto P(\lambda),\qquad
 \ND_x:\mathcal C_x\longrightarrow\mathcal D_x,\quad
 \eta\longmapsto Q(\eta).
\]
\(\NU_x\)-initial and \(\NU_x\)-final are defined as for \(\NU_1\).
\end{definition}

Since \(\sigma\) is injective and never gives \(u_1\), we have \(Q(P(\lambda))=\lambda\), and since each nonempty partition contains \(u_1\), we have \(P(Q(\eta))=\eta\). So \(P(\lambda)\in\mathcal C_x\) and \(Q(\eta)\in\mathcal D_x\), and \(\NU_x\) and \(\ND_x\) are inverse bijections; at slope one they are \(\NU_1\) and \(\ND_1\) by the row formula above.

\begin{example}\label{ex:successor}
At slope \(4/7\), that is, \(x=7/4\), the partition \((4)\) occupies the positions \(1,2,4,6\) in Figure~\ref{fig:successor74}, and shifting them and inserting \(1\) gives the positions \(1,2,3,5,7\) of \((2,2,1)\). By \eqref{eq:hook} the counted cells of \((4)\) are in columns \(3,4\), and those of \((2,2,1)\) in rows \(2,3\), so \(\dinv\) rises from \(2\) to \(3\) with deficit \(2\), and the least areas \(N(\lambda)-|\lambda|\), where \(N(\lambda)\) is the last occupied position, are \(6-4=7-5=2\). For \((1,1,1)\), at positions \(1,3,7\), the shift gives \(1,2,4,8\), which contains \(8=(2,3)\) but not \(3=(2,1)\), so the successor is undefined.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=7mm,y=7mm,font=\small]
\begin{scope}
\gridshape{5,3,1}
\solidshape{4}
\foreach \i/\j/\n in {1/1/1,1/2/2,2/1/3,1/3/4,2/2/5,1/4/6,3/1/7,2/3/8,1/5/9} \node at (\j-.5,.5-\i) {\(\n\)};
\end{scope}
\draw[->,>=Stealth,ink,line width=.8pt] (5.4,-1.15)--(7.55,-1.15)
   node[midway,above] {\(\NU_x\)};
\draw[<-,>=Stealth,sea!80!black,line width=.8pt] (5.4,-1.85)--(7.55,-1.85)
   node[midway,below] {\(\ND_x\)};
\begin{scope}[xshift=5.6cm]
\gridshape{5,3,1}
\solidshape{2,2,1}
\foreach \i/\j/\n in {1/1/1,1/2/2,2/1/3,1/3/4,2/2/5,1/4/6,3/1/7,2/3/8,1/5/9} \node at (\j-.5,.5-\i) {\(\n\)};
\end{scope}
\end{tikzpicture}
\caption{The rational successor and predecessor at slope \(4/7\), with the positions in the cell order of \(D_9=(5,3,1)\).}\label{fig:successor74}
\end{figure}

\begin{lemma}\label{prop:nu}
Suppose \(P(\lambda)\) is a partition. Then \(|P(\lambda)|=|\lambda|+1\) and \(N(P(\lambda))=N(\lambda)+1\), and removing \(u_1\) from \(P(\lambda)\) and moving every other cell back one position recovers \(\lambda\).
\end{lemma}
\begin{proof}
The cell \(u_1\) is added and every position rises by one, so the largest position of a cell, which is \(N\), rises by one too.
\end{proof}

\begin{lemma}\label{lem:crossings}
Let \(v_0,\ldots,v_n\) and \(t\) be real numbers with \(t\ne v_i\) for all \(i\), and let \([P]\) be \(1\) if \(P\) holds and \(0\) otherwise. Then \(\#\{i:v_{i-1}<t<v_i\}-\#\{i:v_{i-1}>t>v_i\}=[v_n>t]-[v_0>t]\), since the terms \([v_i>t]-[v_{i-1}>t]\) telescope.
\end{lemma}

\begin{lemma}[{cf.\ \cite[Theorem~2.11]{GM}}]\label{lem:holeincrement}
Give cells weights \(pi+qj\) with positive real \(p,q\) of irrational ratio, and use the hook convention at slope \(q/p\). For a diagram with missing weights \(V\), let \(h=\min V\). Filling the first missing cell increases dinv by
\begin{equation}\label{eq:holeincrement}
       \#(V\cap[h+p,h+p+q))-\#(V\cap[h,h+q)).
\end{equation}
\end{lemma}
\begin{proof}
Write the first hole as \(z=(r,c)\), and as in Lemma~\ref{lem:witness}, with \(p,q\) in place of \(a,b\), let \(R_i=pi+q\lambda_i\) and \(C_j=p\lambda'_j+qj\) be the weights of the ends of row \(i\) and column \(j\), allowing \(\lambda'_j=0\). Translation by one row adds \(p\) to the weight and takes missing cells to missing cells, so it injects \(V\cap[h,h+q)\) into \(V\cap[h+p,h+p+q)\). If a missing cell of the second window is not in the image, the cell directly above it, of weight in \([h,h+q)\), is occupied or does not exist, so the missing cell is the first one, \((\lambda'_j+1,j)\), of its column \(j\), of weight \(C_j+p\), and it lies in the window exactly when \(C_j\in[h,h+q)\). Column \(c\) contributes nothing, as its first missing cell is \(z\), so \(C_c=h-p\). Thus \eqref{eq:holeincrement} counts the columns \(j\ne c\) with \(C_j\in[h,h+q)\).

By Lemma~\ref{lem:witness} the uncounted hooks are the northwest intersections of a missing cell and a later occupied cell. Filling \(z\) creates no such pair, since \(z\) is the only new occupied cell and no missing cell precedes it, so no hook becomes uncounted. The added cell has arm and leg zero, so its hook counts. The other hooks that change are those of the cells \((r,j)\), \(j<c\), whose row end moves from weight \(h-q\) to \(h\), and of the cells \((i,c)\), \(i<r\), whose column end moves from \(h-p\) to \(h\). By the two hook inequalities of Lemma~\ref{lem:witness}, the first become counted exactly when \(C_j\in[h,h+q)\) and the second exactly when \(R_i\in(h,h+p]\), so filling \(z\) raises the dinv by
\[
 1+\#\{j<c:C_j\in[h,h+q)\}+\#\{i<r:R_i\in(h,h+p]\}.
\]

It remains to show that the columns \(j>c\) with \(C_j\in[h,h+q)\) are one more than the rows \(i<r\) with \(R_i\in(h,h+p]\). Since \(z\) is the first hole, every row \(i<r\) reaches column \(c\), and column \(c\) ends at \((r-1,c)\). Walk along the boundary of the diagram from this end: for \(j=c+1,c+2,\ldots\), go north in column \(j-1\) up to row \(\lambda'_j\) and then one step east to the end \((\lambda'_j,j)\) of column \(j\), on the axis \(\lambda'_j=0\) after the diagram. Each row \(i<r\) is left once, by a north step from its end, which lowers the weight from \(R_i\) to \(R_i-p\) and so crosses \(h\) downwards exactly when \(R_i\in(h,h+p]\). Each east step raises the weight from \(C_j-q\) to \(C_j\), so it crosses \(h\) upwards exactly when \(C_j\in[h,h+q)\). No point of the walk has weight \(h\), since \(z\) is not on it and \(p/q\) is irrational. The walk starts at weight \(h-p<h\) and ends on the axis above \(h\), so Lemma~\ref{lem:crossings} gives the claim, and the increment is the number of columns \(j\ne c\) with \(C_j\in[h,h+q)\), which is \eqref{eq:holeincrement}.
\end{proof}

\begin{theorem}\label{thm:legal}
Let \(a,b\) be coprime positive integers and let \(\lambda\) be a partition such that \(P(\lambda)\) is a partition. Then \(\NU_x(\lambda)=P(\lambda)\) has the same deficit and the same least area as \(\lambda\), and its dinv and \(N\) are one larger. The map \(\NU_x\) is injective, and its inverse \(\ND_x\) lowers \(\dinv\) and \(N\) by one.
\end{theorem}
\begin{proof}
At slope one the statement is Lemma~\ref{lem:nu}, with Lemma~\ref{prop:nu} for the rise in \(N\), and for the other slopes we perturb the weights. Write \(\eta=P(\lambda)\). By Lemma~\ref{prop:nu} it suffices to prove \(k(\eta)=k(\lambda)\). Then \(\dinv(\eta)=\dinv(\lambda)+1\), the least areas agree, and injectivity is the last assertion of Lemma~\ref{prop:nu}.

Put \(q=b\), \(p=a+\epsilon\), where \(\epsilon>0\) is irrational,
and let \(M\) be the largest old weight in \(D_{N(\eta)}\).
Choose \(\epsilon\) so that
\[
 0<\epsilon i<1\quad(ai+bj\le M+a+b),\qquad
 (x,p/q]\text{ contains no finite hook endpoint in }D_{N(\eta)}.
\]
The first condition keeps the order through weight \(M+a+b\):
unequal old weights differ by at least one, and ties use row order.
The second keeps membership in each half-open hook interval, so
all dinv tests in \(D_{N(\eta)}\) agree at \(x\) and \(p/q\). Both filled diagrams remain in
\(D_{N(\eta)}\). Write \(W=\{pi+qj:i,j\ge1\}\). These cell weights are distinct, and every bounded interval contains finitely many. For \(w\in W\), write \(\sigma(w)\) for the next weight, as for cells. Let \(V,V'\) be the missing weights of \(\lambda,\eta\). Since \(\eta=\{u_1\}\cup\sigma(\lambda)\) and \(\sigma\) maps the cells onto the cells other than \(u_1\), we have \(V'=\{\sigma(w):w\in V\}\), and both missing sets are closed under adding \(p\) and \(q\), since the cells below and to the right of a missing cell are missing.

If \(\lambda\) is a region \(D_m\), then \(\eta=D_{m+1}\), and both have deficit zero by Lemma~\ref{lem:witness}. Otherwise \(\lambda\) has a missing cell before its last cell. Let \(h\) be its first missing weight, so \(h'=\sigma(h)\) is the first missing weight of \(\eta\). Filling the first hole of \(\lambda\), of weight \(h\), and that of \(\eta\), of weight \(h'\), gives two diagrams whose missing weights are again related by \(V'=\sigma(V)\). We prove that their dinv increments agree.

For \(Z=V,V'\) put \(F_Z(v)=\#\{w\in Z:w<v\}\). For \(c=0,p,q,p+q\), set
\[
            E(c)=F_{V'}(h'+c)-F_V(h+c).
\]
Let \(g_c\) be the weight immediately before \(h'+c\).
Since \(V'=\sigma(V)\),
\[
 E(c)=F_V(g_c)-F_V(h+c)=\#(V\cap[h+c,g_c)).
\]
This counts the weights strictly between \(h+c\) and \(h'+c\)
once every weight in \([h+c,h'+c)\) belongs to \(V\).
The left endpoints all belong to \(V\) by closure, and
there are no weights strictly between \(h\) and \(h'\).

For \(c=p\), a weight strictly inside the interval must be
in row one, since subtracting \(p\) otherwise gives a weight
between \(h\) and \(h'\). The first-row spacing is \(q\), at
least \(h'-h\) since \(h+q\) is a weight after \(h\).
Thus the only possible interior weight is \(g_p\), in \(V\)
because \(h'+p\in V'\).
Interchange rows and columns for \(c=q\).

For \(h<z<h'\) the weight \(z+p+q\), if present, comes from
a cell with exactly one coordinate greater than one:
at least one since \(z>0\), and at most one since \(z\notin W\).
Subtracting in that coordinate gives \(z+p\) or \(z+q\).
Conversely either smaller weight gives \(z+p+q\) by adding
back. If both occurred, the two additions would give the same
cell by uniqueness of its weight, with both coordinates above one.
Hence
\[
 [z+p+q\in W]=[z+p\in W]+[z+q\in W].
\]
The two smaller weights, when present, belong to \(V\) by the
preceding paragraph, so closure proves the remaining interval
claim for \(c=p+q\). Summing the displayed identity now gives
\(E(p+q)=E(p)+E(q)\), with \(E(0)=0\). By \eqref{eq:holeincrement} the increment for \(\lambda\) is \(F_V(h+p+q)-F_V(h+p)-F_V(h+q)+F_V(h)\), and the same with \(V',h'\) for \(\eta\), so the increment for \(\eta\) minus that for \(\lambda\) is \(E(p+q)-E(p)-E(q)+E(0)=0\).

Each paired filling adds one cell to each diagram and, by the equality of the increments, the same amount to the two dinvs, so it changes \(k(\lambda)\) and \(k(\eta)\) equally. As the relation \(V'=\sigma(V)\) persists, continue filling first holes until \(\lambda\) is a region \(D_m\), with image \(D_{m+1}\); both have deficit zero, so \(k(\eta)=k(\lambda)\).
\end{proof}

\subsection{Tails at a rational slope}\label{subsec:tails}
To find the infinite tails of the successor, we start with a region \(D_N\) and delete a fixed set of its corners relative to its newest cell, since the successor preserves these relative positions. Number the \emph{removable corners} of \(D_N\), the cells with no cell of \(D_N\) to their right or below them, by positions \(1,2,\ldots\) in decreasing cell order, so that position one is the last cell \(u_N\).

\begin{lemma}\label{lem:corners}
The removable corners of a region are its last \(r\) cells, where \(r\) is their number. Removing the corners in positions \(p_1<\cdots<p_l\) gives a partition of deficit
\[
                           \sum_{t=1}^{l}(p_t-t).
\]
\end{lemma}
\begin{proof}
If \(a\ge b\), the presence of \((i+1,j)\) implies that of \((i,j+1)\), whose weight is smaller by \(a-b\), or equal with a smaller row when \(a=b\). So a row \(i+1\) of length \(j\ge1\) forces row \(i\) to have length at least \(j+1\): the positive row lengths strictly decrease, the cell below the end of a row is absent, and a cell is a noncorner exactly when its eastern neighbor is present. The eastern neighbor of a corner lies outside the region. Translation by one column preserves the order, since it adds \(b\) to every weight and keeps the rows, so a corner before a noncorner would have its eastern neighbor before that of the noncorner, hence in the region, as regions are initial segments; thus every noncorner precedes every corner. For \(a<b\) the same argument uses southern neighbors and the heights of columns.

By Lemma~\ref{lem:witness}, after corners are removed, each uncounted hook comes from a missing cell \(z\) and a later retained cell \(z'\). As \(z'\) lies in the region, so does \(z\), which is therefore a deleted corner, and \(z'\), coming after a corner, is a corner. Their northwest intersection lies in the diagram. Different pairs have different such intersections, since its row determines the upper corner and its column the lower corner. The corner in position \(p_t\) has \(p_t-t\) retained corners before it on the decreasing list.
\end{proof}

\begin{theorem}\label{thm:tails}
For each \(\mu\vdash k>0\), write \(l=\len(\mu)\). Form \(\tail(\mu;m)\) from \(D_{m+l}\) by removing the corners in positions
\[
                     p_t=t+\mu_{l+1-t},\qquad 1\le t\le l,
\]
whenever there are at least \(l+\mu_1\) corners. The partitions \(\tail(\mu;m)\), for increasing \(m\), form an infinite sequence along \(\NU_x\), called the \emph{tail} \(\tail(\mu)\). Different tails are disjoint. A member \(\tail(\mu;m)\) has deficit \(k\), dinv \(m-k\), least area \(l\) and smallest region \(D_{m+l}\). At each fixed slope and deficit only finitely many partitions lie off the tails.
\end{theorem}
\begin{proof}
The positions strictly increase and their contributions in Lemma~\ref{lem:corners} sum to \(k\). The newest cell survives since \(p_1\ge2\). Thus a member determines its smallest region \(D_{m+l}\), and the positions \(p_t\) of its missing corners give \(\mu_{l+1-t}=p_t-t\), so different tails are disjoint. The number of corners is nondecreasing and unbounded as regions grow, since by the proof of Lemma~\ref{lem:corners} it counts the positive rows if \(a\ge b\) and the positive columns if \(a<b\). By Lemma~\ref{lem:corners} the corner in position \(p\) of \(D_N\) is its \(p\)-th cell from the end, \(u_{N+1-p}\), and the shift \eqref{eq:shift} maps \(D_N\) without these cells to \(D_{N+1}\) without the cells \(u_{N+2-p}\), its corners in the same positions. So it gives precisely \(\tail(\mu;m+1)\). The size is \(m+l-l=m\) and the first region is \(D_{m+l}\), so the least area is \(l\).

For finiteness take the smallest region \(D_N\) of a partition \(\lambda\). If all holes are corners, the newest cell is retained and Lemma~\ref{lem:corners} recovers \(\mu\) from the positive parts \(p_t-t\) in reverse order. Otherwise fix a missing noncorner \(v\) and let \(u=u_N\). If \(e\) of the \(r\) corners are missing, each precedes \(u\), which is the last cell and is retained as \(D_N\) is the smallest region, and \(v\) precedes each of the \(r-e\) retained corners (Lemma~\ref{lem:corners}), so by Lemma~\ref{lem:witness} these \(r\) pairs give uncounted hooks at their northwest intersections, in the row or column of \(u\) for the first kind and of \(v\) for the second. The hooks of one kind are distinct, as the corners lie in different rows and columns. Since \(v\) is missing and precedes \(u\), these two cells are incomparable by Lemma~\ref{lem:witness}, so they lie in different rows and columns, as two cells of one row or column are comparable, and a cell in the row or column of \(u\) and in the row or column of \(v\) is the northwest or the southeast intersection of \(u\) and \(v\), and the southeast one is missing because it is weakly southeast of \(v\). Thus the two kinds share at most one cell, the northwest intersection of \(u\) and \(v\), and
\[
 k\ge e+(r-e)-1=r-1 .
\]
Since the number \(r\) of corners of \(D_N\) grows without bound with \(N\), this bounds \(N\), and only finitely many partitions lie in the regions up to that bound.
\end{proof}

We write \(\TI(\mu)\) for the first member of \(\tail(\mu)\), from the first region with at least \(l+\mu_1\) corners, and check that at slope one it is the tail initiator of Definition~\ref{def:tails}. At slope one the corners are the row ends, and the first region with \(l+\mu_1\) nonempty rows is the first one containing \((l+\mu_1,1)\), the last cell of the diagonal \(i+j=l+\mu_1+1\), so it is the staircase \(\Delta_{l+\mu_1+1}\). Read its corners in decreasing order, writing \(1\) for a deleted corner and \(0\) for a kept one. Before the \(t\)-th entry \(1\) there are \(p_t-t=\mu_{l+1-t}\) entries \(0\), so this word is \(B_\mu\), and the first member has Dyck vector \([0B_\mu]\) \cite[Definition 2.14 and Proposition 2.15]{HLLL22}. Since the successors agree by Section~\ref{subsec:nux}, the tail \(\tail(\mu)\) is the ordinary tail of Definition~\ref{def:tails}.

\subsection{Global chains and the opposite property}\label{subsec:global-opposite}

At slope \(b/a\) we use the regions \(D_H\) in place of the staircases. Chains of step \(d\) are as in Theorem~\ref{thmA}, and a \emph{chain} has step one. Two chains of the same step are \emph{opposite} if, in every region of size \(H\), the map \(j\mapsto H-k-j\), which exchanges area and \(\dinv\) since \(\ar_H+\dinv=H-k\), takes the set of \(\dinv\) values of the members of one chain contained in that region onto the set for the other. A chain may be opposite to itself. A decomposition of the objects of one deficit into disjoint chains, with an involution \(C\mapsto C^*\) such that \(C\) and \(C^*\) are opposite, is a family of \emph{global chains}. At slope one take the regions \(D_{\binom n2}=\Delta_n\) and chains \(\cC_\mu\) as in Conjecture~\ref{conj:global}. The set
\[
 I_N(\mu)=\{j:\text{the member of }\cC_\mu\text{ of }\dinv\ j\text{ has }\mind\le N\}
\]
records the \(\dinv\) values that survive in \(\Delta_N\). Since each \(\dinv\) value occurs once in \(\cC_\mu\) and \(\area_N+\dinv=\binom N2-k\), condition (4) of Conjecture~\ref{conj:global} at height \(N\) reads
\begin{equation}\label{eq:opp}
 I_N(\mu^*)=\tbinom N2-k-I_N(\mu)\qquad\text{for every }\mu\vdash k,
\end{equation}
which restates condition (4), item (g) of \cite[Conjecture~2.2]{HLLL20}, and says that \(\cC_\mu\) and \(\cC_{\mu^*}\) are opposite in \(\Delta_N\). Asking for it in every region \(D_H\), among them the staircases, is stronger. The chain \(D_0,D_1,D_2,\ldots\) of regions has deficit zero by Lemma~\ref{lem:witness} and is opposite to itself.

In Figure~\ref{fig:opp}, we see \eqref{eq:opp} at \(N=5\) for \(\cC_{(1,1,1)}=\cC_{(2,1)}^*\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\scriptsize]
\draw[gray!25,very thin] (0.30,0.00)--(6.90,0.00); \node[anchor=east,gray] at (0.30,0.00) {\(5\)};
\draw[gray!25,very thin] (0.30,0.42)--(6.90,0.42); \node[anchor=east,gray] at (0.30,0.42) {\(6\)};
\draw[gray!25,very thin] (0.30,0.84)--(6.90,0.84); \node[anchor=east,gray] at (0.30,0.84) {\(7\)};
\draw[gray!70,thick] (0.3,0.21)--(6.90,0.21);
\draw[ink,line width=.8pt] (1.80,0.00) -- (2.40,0.42) -- (3.00,0.00) -- (3.60,0.42) -- (4.20,0.42) -- (4.80,0.42) -- (5.40,0.42) -- (6.00,0.42) -- (6.60,0.84);
\filldraw[draw=ink,fill=ink] (1.80,0.00) circle (1.7pt);
\filldraw[draw=ink,fill=white] (2.40,0.42) circle (1.7pt);
\filldraw[draw=ink,fill=ink] (3.00,0.00) circle (1.7pt);
\filldraw[draw=ink,fill=white] (3.60,0.42) circle (1.7pt);
\filldraw[draw=ink,fill=white] (4.20,0.42) circle (1.7pt);
\filldraw[draw=ink,fill=white] (4.80,0.42) circle (1.7pt);
\filldraw[draw=ink,fill=white] (5.40,0.42) circle (1.7pt);
\filldraw[draw=ink,fill=white] (6.00,0.42) circle (1.7pt);
\filldraw[draw=ink,fill=white] (6.60,0.84) circle (1.7pt);
\node[anchor=west] at (7.00,0.42) {\(\cC_{(2,1)}\)};
\draw[gray!25,very thin] (0.30,-1.70)--(6.90,-1.70); \node[anchor=east,gray] at (0.30,-1.70) {\(5\)};
\draw[gray!25,very thin] (0.30,-1.28)--(6.90,-1.28); \node[anchor=east,gray] at (0.30,-1.28) {\(6\)};
\draw[gray!25,very thin] (0.30,-0.86)--(6.90,-0.86); \node[anchor=east,gray] at (0.30,-0.86) {\(7\)};
\draw[gray!70,thick] (0.3,-1.49)--(6.90,-1.49);
\draw[ink,line width=.8pt] (1.20,-1.70) -- (1.80,-1.28) -- (2.40,-1.70) -- (3.00,-1.28) -- (3.60,-1.28) -- (4.20,-1.28) -- (4.80,-1.28) -- (5.40,-1.28) -- (6.00,-0.86) -- (6.60,-0.86);
\filldraw[draw=ink,fill=ink] (1.20,-1.70) circle (1.7pt);
\filldraw[draw=ink,fill=white] (1.80,-1.28) circle (1.7pt);
\filldraw[draw=ink,fill=ink] (2.40,-1.70) circle (1.7pt);
\filldraw[draw=ink,fill=white] (3.00,-1.28) circle (1.7pt);
\filldraw[draw=ink,fill=white] (3.60,-1.28) circle (1.7pt);
\filldraw[draw=ink,fill=white] (4.20,-1.28) circle (1.7pt);
\filldraw[draw=ink,fill=white] (4.80,-1.28) circle (1.7pt);
\filldraw[draw=ink,fill=white] (5.40,-1.28) circle (1.7pt);
\filldraw[draw=ink,fill=white] (6.00,-0.86) circle (1.7pt);
\filldraw[draw=ink,fill=white] (6.60,-0.86) circle (1.7pt);
\node[anchor=west] at (7.00,-1.28) {\(\cC_{(1,1,1)}\)};
\draw[black!60,densely dotted,thick] (2.10,-1.95)--(2.10,1.1); \node[above] at (2.10,1.1) {\(j\leftrightarrow7-j\)};
\draw[gray!70] (0.3,-2.0)--(6.90,-2.0);
\draw[gray!70] (0.60,-2.0)--(0.60,-2.07); \node[below] at (0.60,-2.05) {\(1\)};
\draw[gray!70] (1.20,-2.0)--(1.20,-2.07); \node[below] at (1.20,-2.05) {\(2\)};
\draw[gray!70] (1.80,-2.0)--(1.80,-2.07); \node[below] at (1.80,-2.05) {\(3\)};
\draw[gray!70] (2.40,-2.0)--(2.40,-2.07); \node[below] at (2.40,-2.05) {\(4\)};
\draw[gray!70] (3.00,-2.0)--(3.00,-2.07); \node[below] at (3.00,-2.05) {\(5\)};
\draw[gray!70] (3.60,-2.0)--(3.60,-2.07); \node[below] at (3.60,-2.05) {\(6\)};
\draw[gray!70] (4.20,-2.0)--(4.20,-2.07); \node[below] at (4.20,-2.05) {\(7\)};
\draw[gray!70] (4.80,-2.0)--(4.80,-2.07); \node[below] at (4.80,-2.05) {\(8\)};
\draw[gray!70] (5.40,-2.0)--(5.40,-2.07); \node[below] at (5.40,-2.05) {\(9\)};
\draw[gray!70] (6.00,-2.0)--(6.00,-2.07); \node[below] at (6.00,-2.05) {\(10\)};
\draw[gray!70] (6.60,-2.0)--(6.60,-2.07); \node[below] at (6.60,-2.05) {\(11\)};
\node[anchor=north east] at (0.25,-2.05) {\(\dinv\)}; \node[anchor=south east] at (0.25,0.89) {\(\mind\)};
\end{tikzpicture}
\caption{The chains \(\cC_{(2,1)}\) and \(\cC_{(1,1,1)}\) of deficit \(3\) (Example~\ref{ex:pair}), each member at its \(\dinv\) and \(\mind\). The filled dots lie below the line between heights \(5\) and \(6\), so they are the members in \(\Delta_5\). Thus \(I_5((2,1))=\{3,5\}\) and \(I_5((1,1,1))=\{2,4\}\), which are exchanged by \(j\mapsto7-j\) since \(\binom52-3=7\).}\label{fig:opp}
\end{figure}

\section{Local chains and the two reflections}\label{sec:local}\label{subsec:rank-reflect}

Since the same argument is needed for partitions and for nests, we carry it out for a family of regions.

\subsection{Regions, first fitting size and least area}\label{subsec:rank-setting}
From here on we fix an integer \(k\ge0\), a set \(X\) and a function \(\di\) from \(X\) to the nonnegative integers. Write \(X_j=\{x\in X:\di(x)=j\}\), with \(X_j=\zz\) for \(j<0\). Let \(\cH\) be a set of nonnegative integers. For each \(H\in\cH\) let \(R_H\subseteq X\) be a finite set such that
\[
 R_H\subseteq R_{H'}\ \ (H<H'),\qquad \bigcup_{H\in\cH}R_H=X,\qquad \di(x)\le H-k\ \ (x\in R_H).
\]
We call \(R_H\) the \emph{region} of size \(H\) and \(H-k-\di(x)\) the \emph{area} of \(x\) in \(R_H\). The count is \emph{symmetric} in \(R_H\) if
\begin{equation}\label{eq:regional}
 |X_j\cap R_H|=|X_{H-k-j}\cap R_H|\qquad\text{for every integer }j .
\end{equation}
For \(x\in X\) let \(N(x)=\min\{H\in\cH:x\in R_H\}\), the \emph{first fitting size} of \(x\). Since the regions increase, \(x\in R_H\) exactly when \(N(x)\le H\).

We have two examples in mind. For one path at a fixed slope, \(X\) is the set of partitions of
deficit \(k\) with their \(\dinv\) at that slope, and \(R_H\) consists of the partitions in \(X\)
contained in \(D_H\), for \(H\ge0\). Then \(N(\lambda)\) is the first
fitting size of Section~\ref{subsec:onepath}. For several paths, \(X\) is the set of nests of deficit \(k\) and \(R_H\) the set of those in the den of size \(H\) (Section~\ref{sec:nests}).

When the sizes form a progression we also use the area of an element in its first region. Let \(d\ge1\) and \(H_0\ge0\) be integers, and \(\cH=\{H_0+dn:n\ge0\}\). For \(x\in X\) put
\[
 c(x)=N(x)-k-\di(x),
\]
the area of \(x\) in its first region, and call it the \emph{least area} of \(x\). For one path it is the least area \(c(\lambda)=N(\lambda)-|\lambda|\) of Section~\ref{subsec:onepath}. Then \(k+\di(x)+c(x)\equiv H_0\pmod d\), and for \(H\in\cH\)
\begin{equation}\label{eq:rank-fit}
 x\in R_H\quad\Longleftrightarrow\quad c(x)\le H-k-\di(x).
\end{equation}
For integers \(j,s\) let \(X(j,s)=\{x\in X_j:c(x)\le s\}\) and \(G(j,s)=\{x\in X_j:c(x)=s\}\). Both are empty if \(j<0\) or \(s<0\). Let \(k+j+s\equiv H_0\pmod d\). If \(k+j+s\ge H_0\), then \(X(j,s)=X_j\cap R_{k+j+s}\) by \eqref{eq:rank-fit}, and otherwise \(X(j,s)=\zz\). So a symmetric count in every region gives
\begin{equation}\label{eq:rank-Xsym}
 |X(j,s)|=|X(s,j)|\qquad(k+j+s\equiv H_0\pmod d).
\end{equation}
Since the least areas of the elements of \(X_j\) lie in one residue class, \(X(j,s)\) is the disjoint union of \(X(j,s-d)\) and \(G(j,s)\).

\subsection{Local chains, heads and ends}\label{subsec:local}
A \emph{partial successor} of step \(d\) is an injective map \(\nu\), defined on a subset of \(X\), such that \(\di(\nu x)=\di(x)+d\) and \(c(\nu x)=c(x)\). We fix one and form the local chains, heads and ends as in Section~\ref{subsec:intro-construction}, with \(\nu\) in place of \(\NU_1\) and with \(G(j-d,s)\) on the left and \(G(j,s)\) on the right of each \emph{site} \((j,s)\), where \(j,s\ge0\) and \(k+j+s\equiv H_0\pmod d\). Unlike those of Han, Lee, Li and Loehr, which can meet in a common left or right part \cite[\S3.5]{HLLL20}, our local chains are disjoint. A head of \(\dinv\) \(p\) and least area \(s\) is unmatched on the right of the site \((p,s)\), and an end of \(\dinv\) \(q\) and least area \(s\) is unmatched on the left of the site \((q+d,s)\). Since the matching stops only when one side is used up, no site carries both heads and ends.

For instance, in the ordinary case at deficit \(4\), the site \((6,3)\) has one final partition \([0,1,2,3,0,0]\) on the left and one initial partition \([0,1,1,0,1,2]\) on the right, so these two are matched. In Figure~\ref{fig:local-match}, we see the local chain through this match, from its head \([0,0,0,1,2]\) at \((3,3)\) to its end \([0,1,2,3,1,1,0]\), the last member drawn, of \(\dinv\) \(9\), which lies at the site \((10,3)\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.22cm,y=0.22cm,>=stealth]
\fill[gray!35] (0,1) rectangle ++(1,1);
\fill[gray!35] (0,2) rectangle ++(1,1);
\fill[gray!35] (1,2) rectangle ++(1,1);
\fill[gray!35] (0,3) rectangle ++(1,1);
\fill[gray!35] (1,3) rectangle ++(1,1);
\fill[blue!20] (2,3) rectangle ++(1,1);
\fill[gray!35] (0,4) rectangle ++(1,1);
\fill[gray!35] (1,4) rectangle ++(1,1);
\fill[blue!20] (2,4) rectangle ++(1,1);
\fill[blue!20] (3,4) rectangle ++(1,1);
\draw[step=1,gray!45,very thin] (0,0) grid (5,5);
\draw[dashed,gray] (0,0) -- (5,5);
\draw[line width=1.1pt] (0,0) -- (0,1) -- (1,1) -- (1,2) -- (2,2) -- (2,3) -- (2,4) -- (2,5) -- (5,5);
\node[below,font=\scriptsize,align=center,inner sep=2pt] at (2.5,-0.1) {\(0,0,0,1,2\)\\\(j=3\)};
\fill[blue!20] (9.09091,1) rectangle ++(1,1);
\fill[gray!35] (9.09091,2) rectangle ++(1,1);
\fill[blue!20] (10.0909,2) rectangle ++(1,1);
\fill[gray!35] (9.09091,3) rectangle ++(1,1);
\fill[blue!20] (10.0909,3) rectangle ++(1,1);
\fill[blue!20] (11.0909,3) rectangle ++(1,1);
\fill[gray!35] (9.09091,4) rectangle ++(1,1);
\fill[blue!20] (10.0909,4) rectangle ++(1,1);
\fill[blue!20] (11.0909,4) rectangle ++(1,1);
\fill[blue!20] (12.0909,4) rectangle ++(1,1);
\fill[gray!35] (9.09091,5) rectangle ++(1,1);
\fill[gray!35] (10.0909,5) rectangle ++(1,1);
\fill[gray!35] (11.0909,5) rectangle ++(1,1);
\fill[gray!35] (12.0909,5) rectangle ++(1,1);
\fill[gray!35] (13.0909,5) rectangle ++(1,1);
\draw[step=1,gray!45,very thin] (9.09091,0) grid (15.0909,6);
\draw[dashed,gray] (9.09091,0) -- (15.0909,6);
\draw[line width=1.1pt] (9.09091,0) -- (9.09091,1) -- (9.09091,2) -- (10.0909,2) -- (10.0909,3) -- (10.0909,4) -- (10.0909,5) -- (14.0909,5) -- (14.0909,6) -- (15.0909,6);
\node[below,font=\scriptsize,align=center,inner sep=2pt] at (12.0909,-0.1) {\(0,1,1,2,3,0\)\\\(j=4\)};
\fill[blue!20] (19.1818,1) rectangle ++(1,1);
\fill[blue!20] (19.1818,2) rectangle ++(1,1);
\fill[blue!20] (20.1818,2) rectangle ++(1,1);
\fill[blue!20] (19.1818,3) rectangle ++(1,1);
\fill[blue!20] (20.1818,3) rectangle ++(1,1);
\fill[blue!20] (21.1818,3) rectangle ++(1,1);
\fill[gray!35] (19.1818,4) rectangle ++(1,1);
\fill[gray!35] (20.1818,4) rectangle ++(1,1);
\fill[gray!35] (21.1818,4) rectangle ++(1,1);
\fill[gray!35] (22.1818,4) rectangle ++(1,1);
\fill[gray!35] (19.1818,5) rectangle ++(1,1);
\fill[gray!35] (20.1818,5) rectangle ++(1,1);
\fill[gray!35] (21.1818,5) rectangle ++(1,1);
\fill[gray!35] (22.1818,5) rectangle ++(1,1);
\fill[gray!35] (23.1818,5) rectangle ++(1,1);
\draw[step=1,gray!45,very thin] (19.1818,0) grid (25.1818,6);
\draw[dashed,gray] (19.1818,0) -- (25.1818,6);
\draw[line width=1.1pt] (19.1818,0) -- (19.1818,1) -- (19.1818,2) -- (19.1818,3) -- (19.1818,4) -- (23.1818,4) -- (23.1818,5) -- (24.1818,5) -- (24.1818,6) -- (25.1818,6);
\node[below,font=\scriptsize,align=center,inner sep=2pt] at (22.1818,-0.1) {\(0,1,2,3,0,0\)\\\(j=5\)};
\fill[blue!20] (29.2727,1) rectangle ++(1,1);
\fill[gray!35] (29.2727,2) rectangle ++(1,1);
\fill[blue!20] (30.2727,2) rectangle ++(1,1);
\fill[gray!35] (29.2727,3) rectangle ++(1,1);
\fill[gray!35] (30.2727,3) rectangle ++(1,1);
\fill[gray!35] (31.2727,3) rectangle ++(1,1);
\fill[gray!35] (29.2727,4) rectangle ++(1,1);
\fill[gray!35] (30.2727,4) rectangle ++(1,1);
\fill[gray!35] (31.2727,4) rectangle ++(1,1);
\fill[blue!20] (32.2727,4) rectangle ++(1,1);
\fill[gray!35] (29.2727,5) rectangle ++(1,1);
\fill[gray!35] (30.2727,5) rectangle ++(1,1);
\fill[gray!35] (31.2727,5) rectangle ++(1,1);
\fill[blue!20] (32.2727,5) rectangle ++(1,1);
\fill[blue!20] (33.2727,5) rectangle ++(1,1);
\draw[step=1,gray!45,very thin] (29.2727,0) grid (35.2727,6);
\draw[dashed,gray] (29.2727,0) -- (35.2727,6);
\draw[line width=1.1pt] (29.2727,0) -- (29.2727,1) -- (29.2727,2) -- (30.2727,2) -- (30.2727,3) -- (32.2727,3) -- (32.2727,4) -- (32.2727,5) -- (32.2727,6) -- (35.2727,6);
\node[below,font=\scriptsize,align=center,inner sep=2pt] at (32.2727,-0.1) {\(0,1,1,0,1,2\)\\\(j=6\)};
\fill[blue!20] (39.3636,1) rectangle ++(1,1);
\fill[gray!35] (39.3636,2) rectangle ++(1,1);
\fill[gray!35] (40.3636,2) rectangle ++(1,1);
\fill[gray!35] (39.3636,3) rectangle ++(1,1);
\fill[gray!35] (40.3636,3) rectangle ++(1,1);
\fill[blue!20] (41.3636,3) rectangle ++(1,1);
\fill[gray!35] (39.3636,4) rectangle ++(1,1);
\fill[gray!35] (40.3636,4) rectangle ++(1,1);
\fill[blue!20] (41.3636,4) rectangle ++(1,1);
\fill[blue!20] (42.3636,4) rectangle ++(1,1);
\fill[gray!35] (39.3636,5) rectangle ++(1,1);
\fill[gray!35] (40.3636,5) rectangle ++(1,1);
\fill[gray!35] (41.3636,5) rectangle ++(1,1);
\fill[gray!35] (42.3636,5) rectangle ++(1,1);
\fill[gray!35] (43.3636,5) rectangle ++(1,1);
\draw[step=1,gray!45,very thin] (39.3636,0) grid (45.3636,6);
\draw[dashed,gray] (39.3636,0) -- (45.3636,6);
\draw[line width=1.1pt] (39.3636,0) -- (39.3636,1) -- (39.3636,2) -- (41.3636,2) -- (41.3636,3) -- (41.3636,4) -- (41.3636,5) -- (44.3636,5) -- (44.3636,6) -- (45.3636,6);
\node[below,font=\scriptsize,align=center,inner sep=2pt] at (42.3636,-0.1) {\(0,1,0,1,2,0\)\\\(j=7\)};
\fill[gray!35] (49.4545,1) rectangle ++(1,1);
\fill[gray!35] (49.4545,2) rectangle ++(1,1);
\fill[blue!20] (50.4545,2) rectangle ++(1,1);
\fill[gray!35] (49.4545,3) rectangle ++(1,1);
\fill[blue!20] (50.4545,3) rectangle ++(1,1);
\fill[blue!20] (51.4545,3) rectangle ++(1,1);
\fill[gray!35] (49.4545,4) rectangle ++(1,1);
\fill[gray!35] (50.4545,4) rectangle ++(1,1);
\fill[gray!35] (51.4545,4) rectangle ++(1,1);
\fill[gray!35] (52.4545,4) rectangle ++(1,1);
\fill[gray!35] (49.4545,5) rectangle ++(1,1);
\fill[gray!35] (50.4545,5) rectangle ++(1,1);
\fill[gray!35] (51.4545,5) rectangle ++(1,1);
\fill[gray!35] (52.4545,5) rectangle ++(1,1);
\fill[gray!35] (53.4545,5) rectangle ++(1,1);
\draw[step=1,gray!45,very thin] (49.4545,0) grid (55.4545,6);
\draw[dashed,gray] (49.4545,0) -- (55.4545,6);
\draw[line width=1.1pt] (49.4545,0) -- (49.4545,1) -- (50.4545,1) -- (50.4545,2) -- (50.4545,3) -- (50.4545,4) -- (53.4545,4) -- (53.4545,5) -- (54.4545,5) -- (54.4545,6) -- (55.4545,6);
\node[below,font=\scriptsize,align=center,inner sep=2pt] at (52.4545,-0.1) {\(0,0,1,2,0,0\)\\\(j=8\)};
\fill[blue!20] (59.5455,1) rectangle ++(1,1);
\fill[blue!20] (59.5455,2) rectangle ++(1,1);
\fill[blue!20] (60.5455,2) rectangle ++(1,1);
\fill[blue!20] (59.5455,3) rectangle ++(1,1);
\fill[blue!20] (60.5455,3) rectangle ++(1,1);
\fill[blue!20] (61.5455,3) rectangle ++(1,1);
\fill[gray!35] (59.5455,4) rectangle ++(1,1);
\fill[gray!35] (60.5455,4) rectangle ++(1,1);
\fill[gray!35] (61.5455,4) rectangle ++(1,1);
\fill[blue!20] (62.5455,4) rectangle ++(1,1);
\fill[gray!35] (59.5455,5) rectangle ++(1,1);
\fill[gray!35] (60.5455,5) rectangle ++(1,1);
\fill[gray!35] (61.5455,5) rectangle ++(1,1);
\fill[gray!35] (62.5455,5) rectangle ++(1,1);
\fill[blue!20] (63.5455,5) rectangle ++(1,1);
\fill[gray!35] (59.5455,6) rectangle ++(1,1);
\fill[gray!35] (60.5455,6) rectangle ++(1,1);
\fill[gray!35] (61.5455,6) rectangle ++(1,1);
\fill[gray!35] (62.5455,6) rectangle ++(1,1);
\fill[gray!35] (63.5455,6) rectangle ++(1,1);
\fill[gray!35] (64.5455,6) rectangle ++(1,1);
\draw[step=1,gray!45,very thin] (59.5455,0) grid (66.5455,7);
\draw[dashed,gray] (59.5455,0) -- (66.5455,7);
\draw[line width=1.1pt] (59.5455,0) -- (59.5455,1) -- (59.5455,2) -- (59.5455,3) -- (59.5455,4) -- (62.5455,4) -- (62.5455,5) -- (63.5455,5) -- (63.5455,6) -- (65.5455,6) -- (65.5455,7) -- (66.5455,7);
\node[below,font=\scriptsize,align=center,inner sep=2pt] at (63.0455,-0.1) {\(0,1,2,3,1,1,0\)\\\(j=9\)};
\draw[->,thick] (4.4,5.3) to[out=55,in=125] (9.69091,6.3);
\draw[->,thick] (14.4909,6.3) to[out=55,in=125] (19.7818,6.3);
\draw[->,dashed,thick] (24.5818,6.3) to[out=55,in=125] (29.8727,6.3);
\draw[->,thick] (34.6727,6.3) to[out=55,in=125] (39.9636,6.3);
\draw[->,thick] (44.7636,6.3) to[out=55,in=125] (50.0545,6.3);
\draw[->,thick] (54.8545,6.3) to[out=55,in=125] (60.1455,7.3);
\end{tikzpicture}
\caption{The local chain of deficit \(4\) and least area \(3\) in the ordinary case, each member drawn by its reduced Dyck vector with its \(\dinv\) \(j\). Each solid arrow applies \(\NU_1\), and the dashed arrow is the match at the site \((6,3)\). The blue cells give the area, and the gray cells the partition.}\label{fig:local-match}
\end{figure}

\begin{lemma}\label{lem:site-difference}
At a site \((j,s)\) the number of heads minus the number of ends is
\[
 |G(j,s)|-|G(j-d,s)|=|X(j,s)|-|X(j,s-d)|-|X(j-d,s)|+|X(j-d,s-d)| .
\]
\end{lemma}
\begin{proof}
Every element of \(G(j,s)\) is either the target of an arrow or of a match from \(G(j-d,s)\), or a head, and every element of \(G(j-d,s)\) is either the source of such an arrow or match, or an end at this site. The arrows and matches at the site are a bijection between the joined elements of the two sides. This gives the first expression, and \(G(j,s)=X(j,s)\setminus X(j,s-d)\) gives the second.
\end{proof}

\subsection{The two reflections}\label{sec:heads}\label{sec:ends}\label{sec:count}
As in Section~\ref{subsec:intro-construction}, a \emph{head reflection} \(\zH\) is an involution on the heads that maps the heads at each site \((j,s)\) to heads at \((s,j)\), an \emph{end reflection} \(\zT\) does the same for the ends of the finite local chains, and \(\zH L\) and \(\zT L\) are the local chains whose head and end are the images of those of \(L\).
\begin{lemma}\label{lem:endpoint-count}\label{lem:head-pairing}\label{lem:end-pairing}
Suppose that the count is symmetric in every \(R_H\). Then for every site \((j,s)\) the numbers of heads at \((j,s)\) and at \((s,j)\) agree, and so do the numbers of ends. Hence a head reflection and an end reflection exist.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:site-difference} all four index sums are congruent to \(H_0\) modulo \(d\), so by \eqref{eq:rank-Xsym} the difference is symmetric in \(j,s\). Since no site carries both heads and ends, the heads at \((j,s)\) number the positive part of this difference and the ends its negative part, so both numbers are symmetric in \(j,s\). For each unordered pair of sites \(\{(j,s),(s,j)\}\) with \(j\ne s\), choose a bijection between the heads and one between the ends, and use its inverse in the other direction. At \((s,s)\) use the identity.
\end{proof}

\subsection{Assembly by the two reflections}\label{sec:assembly}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.6mm,y=4.6mm,font=\small,>=Stealth]
\begin{scope}[xshift=0cm]
\draw[gray!25,line width=.3pt] (0,0) grid[xstep=1,ystep=1] (9,7);
\foreach \t in {1,...,9} \node[below,font=\scriptsize,gray!80!black] at (\t,0) {\(\t\)};
\foreach \t in {1,...,7} \node[left,font=\scriptsize,gray!80!black] at (0,\t) {\(\t\)};
\draw[->,gray!70] (0,0)--(9.7,0) node[right] {\(j\)};
\draw[->,gray!70] (0,0)--(0,7.6) node[above] {\(s\)};
\draw[gray!70,dashed] (0,0)--(7,7);
\draw[ink,line width=1pt] (1,6)--(2,6);
\fill[ink] (2,6) circle (2.2pt);
\fill[sea] (1,6) circle (2.9pt);
\filldraw[fill=white,draw=red!75!black,line width=.8pt] (3,6) circle (2.6pt);
\draw[ink,line width=1pt] (2,5)--(3,5);
\fill[ink] (3,5) circle (2.2pt);
\fill[sea] (2,5) circle (2.9pt);
\filldraw[fill=white,draw=red!75!black,line width=.8pt] (4,5) circle (2.6pt);
\draw[ink,line width=1pt] (3,3.2)--(5,3.2);
\fill[ink] (4,3.2) circle (2.2pt);
\fill[ink] (5,3.2) circle (2.2pt);
\fill[sea] (3,3.2) circle (2.9pt);
\filldraw[fill=white,draw=red!75!black,line width=.8pt] (6,3.2) circle (2.6pt);
\draw[ink,line width=1pt] (3,4)--(4,4);
\fill[ink] (4,4) circle (2.2pt);
\fill[sea] (3,4) circle (2.9pt);
\filldraw[fill=white,draw=red!75!black,line width=.8pt] (5,4) circle (2.6pt);
\draw[ink,line width=1pt,->] (4,2.8)--(9.6,2.8);
\fill[ink] (5,2.8) circle (2.2pt);
\fill[ink] (6,2.8) circle (2.2pt);
\fill[ink] (7,2.8) circle (2.2pt);
\fill[ink] (8,2.8) circle (2.2pt);
\fill[ink] (9,2.8) circle (2.2pt);
\fill[sea] (4,2.8) circle (2.9pt);
\draw[ink,line width=1pt,->] (5,2)--(9.6,2);
\fill[ink] (6,2) circle (2.2pt);
\fill[ink] (7,2) circle (2.2pt);
\fill[ink] (8,2) circle (2.2pt);
\fill[ink] (9,2) circle (2.2pt);
\fill[sea] (5,2) circle (2.9pt);
\draw[ink,line width=1pt,->] (6,1)--(9.6,1);
\fill[ink] (7,1) circle (2.2pt);
\fill[ink] (8,1) circle (2.2pt);
\fill[ink] (9,1) circle (2.2pt);
\fill[sea] (6,1) circle (2.9pt);
\end{scope}
\begin{scope}[xshift=5.9cm]
\draw[gray!25,line width=.3pt] (0,0) grid[xstep=1,ystep=1] (9,7);
\foreach \t in {1,...,9} \node[below,font=\scriptsize,gray!80!black] at (\t,0) {\(\t\)};
\foreach \t in {1,...,7} \node[left,font=\scriptsize,gray!80!black] at (0,\t) {\(\t\)};
\draw[->,gray!70] (0,0)--(9.7,0) node[right] {\(j\)};
\draw[->,gray!70] (0,0)--(0,7.6) node[above] {\(s\)};
\draw[gray!70,dashed] (0,0)--(7,7);
\draw[gray!45,line width=1pt] (1,6)--(2,6);
\fill[gray!45] (2,6) circle (2.2pt);
\fill[gray!45] (1,6) circle (2.9pt);
\filldraw[fill=white,draw=gray!45,line width=.8pt] (3,6) circle (2.6pt);
\draw[ink,line width=1pt] (2,5)--(3,5);
\fill[ink] (3,5) circle (2.2pt);
\fill[sea] (2,5) circle (2.9pt);
\filldraw[fill=white,draw=red!75!black,line width=.8pt] (4,5) circle (2.6pt);
\draw[gray!45,line width=1pt] (3,3.2)--(5,3.2);
\fill[gray!45] (4,3.2) circle (2.2pt);
\fill[gray!45] (5,3.2) circle (2.2pt);
\fill[gray!45] (3,3.2) circle (2.9pt);
\filldraw[fill=white,draw=gray!45,line width=.8pt] (6,3.2) circle (2.6pt);
\draw[ink,line width=1pt] (3,4)--(4,4);
\fill[ink] (4,4) circle (2.2pt);
\fill[sea] (3,4) circle (2.9pt);
\filldraw[fill=white,draw=red!75!black,line width=.8pt] (5,4) circle (2.6pt);
\draw[gray!45,line width=1pt,->] (4,2.8)--(9.6,2.8);
\fill[gray!45] (5,2.8) circle (2.2pt);
\fill[gray!45] (6,2.8) circle (2.2pt);
\fill[gray!45] (7,2.8) circle (2.2pt);
\fill[gray!45] (8,2.8) circle (2.2pt);
\fill[gray!45] (9,2.8) circle (2.2pt);
\fill[gray!45] (4,2.8) circle (2.9pt);
\draw[ink,line width=1pt,->] (5,2)--(9.6,2);
\fill[ink] (6,2) circle (2.2pt);
\fill[ink] (7,2) circle (2.2pt);
\fill[ink] (8,2) circle (2.2pt);
\fill[ink] (9,2) circle (2.2pt);
\fill[sea] (5,2) circle (2.9pt);
\draw[gray!45,line width=1pt,->] (6,1)--(9.6,1);
\fill[gray!45] (7,1) circle (2.2pt);
\fill[gray!45] (8,1) circle (2.2pt);
\fill[gray!45] (9,1) circle (2.2pt);
\fill[gray!45] (6,1) circle (2.9pt);
\draw[->,sea,dashed,line width=.8pt] (5.15,4.15) to[out=80,in=10] node[right,font=\scriptsize] {\(\zT\)} (4.2,5.05);
\draw[->,gray!70!black,line width=.6pt] (3.85,5.3) to[out=150,in=30] (2.15,5.3);
\draw[->,sea,dashed,line width=.8pt] (2.1,4.8) to[out=-80,in=170] node[pos=.35,left,font=\scriptsize] {\(\zH\)} (4.8,2.1);
\draw[->,red!75!black,densely dotted,line width=1pt] (4.2,3.8)--(4.85,2.25);
\node[ink,font=\scriptsize,above] at (3.5,4.05) {\(L_d\)};
\node[ink,font=\scriptsize,left] at (1.75,5) {\(L_c\)};
\end{scope}
\end{tikzpicture}
\caption{Left: the seven local chains of deficit \(3\) in the ordinary case, each member at its \(\dinv\) \(j\) and least area \(s\). Teal dots indicate heads, open circles indicate the sites of the ends, and the two local chains of least area \(3\) are drawn slightly apart. Right: the join after \(L_d\) of Section~\ref{subsec:intro-construction}, at the sites \((5,4)\to(4,5)\to(2,5)\to(5,2)\). The dotted arrow is the join \(\zH\zT\).}\label{fig:sites}
\end{figure}

\begin{theorem}\label{thm:rank-reflect}
Let \(\cH=\{H_0+dn:n\ge0\}\), suppose that the count is symmetric in every \(R_H\), and fix a partial successor \(\nu\) of step \(d\) and matchings at the sites as above.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A head reflection \(\zH\) and an end reflection \(\zT\) exist, by Lemma~\ref{lem:endpoint-count}.
\item Join every finite local chain \(L\) to \(\Phi(L)=\zH\zT L\) as in Section~\ref{subsec:intro-construction}, applying \(\zT\) to the end of \(L\) and then \(\zH\) to the head of \(\zT L\). The resulting chains of step \(d\) cover \(X\) disjointly, contain every arrow of \(\nu\), and each ends with an infinite local chain.
\item If \(L_0,\ldots,L_m\) are the local chains of such a chain \(C\), in order, then \(\zH L_m,\ldots,\zH L_0\) are the local chains of another such chain \(C^*\). The map \(C\mapsto C^*\) is an involution, and \(C\) and \(C^*\) are opposite.
\end{enumerate}
Parts (ii) and (iii) hold for any head and end reflections.
\end{theorem}

\begin{proof}

\textbf{Part (ii):} Let \(L\) be a finite local chain of least area \(s\) whose end has \(\dinv\) \(q\). This end lies at the site \((q+d,s)\), so \(\zT\) sends it to the site \((s,q+d)\), and \(\zT L\) has least area \(q+d\) and ends at \(\dinv\) \(s-d\). The join then walks back along \(\zT L\) from its end to its head, of \(\dinv\) \(p'\le s-d\), and applies \(\zH\) there, so it uses the sites (Figure~\ref{fig:sites}, right)
\[
 \underbrace{(q+d,s)}_{\text{end of }L}
 \ \xrightarrow{\ \zT\ }\ 
 \underbrace{(s,q+d)}_{\text{end of }\zT L}
 \ \xrightarrow{\ \text{back along }\zT L\ }\
 \underbrace{(p',q+d)}_{\text{head of }\zT L}
 \ \xrightarrow{\ \zH\ }\
 \underbrace{(q+d,p')}_{\text{head of }\Phi(L)} .
\]
For instance, for the local chain \(L_d\) of Section~\ref{subsec:intro-construction} we have \(d=1\) and \(s=q=4\), and the join passes through the following members, each with the pair \((\dinv,\text{least area})\) below it; an end's site is one step to the right:
\[
 \underbrace{[0,0,1,2,1]}_{(3,4)}\xrightarrow{\ \NU_1\ }\underbrace{[0,1,2,3,2,0]}_{(4,4)}\xrightarrow{\ \zT\ }\underbrace{[0,1,2,3,3,0]}_{(3,5)}\xleftarrow{\ \NU_1\ }\underbrace{[0,0,1,2,2]}_{(2,5)}\xrightarrow{\ \zH\ }\underbrace{[0,0,1,0,1]}_{(5,2)} .
\]
Here \(\zT L_d=L_c\), so \(p'=2\), and \(\Phi(L_d)=\tail((2,1))\) begins at \(\TI((2,1))=[0,0,1,0,1]\). In general \(\Phi(L)\) begins at \(\dinv\) \(q+d\), one step after the end of \(L\), and its least area \(p'\) is smaller than \(s\). Since the least area is nonnegative, the joins reach an infinite local chain after finitely many steps. Going backwards, \(\zH\zT L=M\) means \(\zH M=\zT L\), and as \(\zT\) is an involution,
\[
 \Phi(L)=M\quad\Longleftrightarrow\quad \zH M\text{ is finite and }L=\zT\zH M .
\]
So a local chain \(M\) has at most one predecessor, whose end lies one step below the head of \(M\). Each backward join therefore lowers the \(\dinv\) of the head by at least \(d\), and as \(\dinv\ge0\) the backward joins also stop. Hence every local chain lies in exactly one of the resulting chains, and these contain all arrows of \(\nu\).

\textbf{Part (iii):} From \(L_{i+1}=\zH\zT L_i\) we obtain that \(\zH L_{i+1}=\zT L_i\) is finite and
\[
 \zH\zT(\zH L_{i+1})=\zH\zT\zT L_i=\zH L_i .
\]
Thus \(\zH L_m,\ldots,\zH L_0\) are successive local chains. By the criterion for \(\Phi(L)=M\) in Part (ii), the first has no predecessor because \(\zH\zH L_m=L_m\) is infinite, and the last, \(\zH L_0\), is infinite because \(L_0\) has no predecessor. So they form a whole chain \(C^*\), and \(C^{**}=C\).

It remains to prove opposition. Fix \(H\in\cH\) and \(j\), and set \(t=H-k-j\). We show that \(C\) has a member of \(\dinv\) \(j\) in \(R_H\) exactly when \(C^*\) has one of \(\dinv\) \(t\) there, which is opposition as defined in Section~\ref{subsec:global-opposite}. Let \(u\) be the residue class of the \(\dinv\) values of \(C\) modulo \(d\). A head site \((p,s)\) of \(C\) has \(p\equiv u\) and, as \(k+p+s\equiv H_0\), \(s\equiv H_0-k-u\pmod d\). The head sites of \(C^*\) are the transposes \((s,p)\), so the \(\dinv\) values of \(C^*\) lie in the class of \(H_0-k-u\), which contains \(t\) exactly when \(j\equiv u\). For \(j\not\equiv u\) both sides are thus false, so it suffices to take \(j\equiv u\pmod d\).

By Part (ii) each local chain of \(C\) after the first begins \(d\) above the end of the one before, so the \(\dinv\) values of \(C\) are all the integers in the class \(u\) from its first one on, and the least areas of its local chains decrease. So if a local chain \(L_i\) of \(C\) has its head at a site \((p,s)\) with \(p\le j\), then \(C\) has a member \(x\) of \(\dinv\) \(j\), in \(L_i\) or a later local chain, and \(c(x)\le s\). Conversely, the local chain of a member \(x\) of \(\dinv\) \(j\) has its head at a site \((p,c(x))\) with \(p\le j\). As \(x\in R_H\) exactly when \(c(x)\le t\), by \eqref{eq:rank-fit},
\[
\begin{aligned}
 C\text{ has a member of }\dinv\ j\text{ in }R_H
 &\iff (p,s)\text{ is a head site of }C\text{ for some }p\le j,\ s\le t\\
 &\iff (s,p)\text{ is a head site of }C^*\text{ for some }s\le t,\ p\le j\\
 &\iff C^*\text{ has a member of }\dinv\ t\text{ in }R_H ,
\end{aligned}
\]
where the last equivalence is the first applied to \(C^*\) at \(\dinv\) \(t\), with \((p',s')=(s,p)\) and \(H-k-t=j\). This proves (iii).
\end{proof}

The proof also gives the change of first fitting size across a join. The end of \(L\) has \(N=k+q+s\), and the head of \(\zH\zT L\) has \(N=k+q+d+p'\). The \(\dinv\) values of \(\zT L\) run from \(p'\) to \(s-d\), so the drop is
\begin{equation}\label{eq:rank-joinsize}
 s-d-p'=d\,\bigl(\#\zT L-1\bigr),
\end{equation}
where \(\#\zT L\) is the number of members of \(\zT L\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
\draw[gray!60] (-0.6,2.30)--(-0.6,3.60);
\draw[gray!25] (-0.6,2.45)--(8.24,2.45); \node[left,font=\scriptsize,gray!80!black] at (-0.6,2.45) {\(5\)};
\draw[gray!25] (-0.6,2.95)--(8.24,2.95); \node[left,font=\scriptsize,gray!80!black] at (-0.6,2.95) {\(6\)};
\draw[gray!25] (-0.6,3.45)--(8.24,3.45); \node[left,font=\scriptsize,gray!80!black] at (-0.6,3.45) {\(7\)};
\node[ink,anchor=east] at (-0.9,2.95) {\(\cC_{(2,1)}\)};
\fill[pale,rounded corners=3pt] (0.56,2.25) rectangle (2.02,3.15);
\node[ink,font=\scriptsize] at (1.29,3.33) {\(L_d\)};
\fill[pale,rounded corners=3pt] (2.28,2.25) rectangle (8.24,3.65);
\node[ink,font=\scriptsize] at (5.59,2.45) {\(\tail((2,1))\)};
\draw[ink,line width=.8pt] (0.86,2.45) -| (1.72,2.95);
\draw[ink,line width=.8pt] (2.58,2.45) -| (3.44,2.95) -| (4.30,2.95) -| (5.16,2.95) -| (6.02,2.95) -| (6.88,2.95) -| (7.74,3.45);
\draw[ink,line width=.8pt,->] (7.74,3.45)--(8.19,3.45);
\fill[ink] (3.44,2.95) circle (1.9pt);
\fill[ink] (4.30,2.95) circle (1.9pt);
\fill[ink] (5.16,2.95) circle (1.9pt);
\fill[ink] (6.02,2.95) circle (1.9pt);
\fill[ink] (6.88,2.95) circle (1.9pt);
\fill[ink] (7.74,3.45) circle (1.9pt);
\fill[sea] (0.86,2.45) circle (2.4pt);
\filldraw[fill=white,draw=red!75!black,line width=.9pt] (1.72,2.95) circle (2.4pt);
\filldraw[fill=sea,draw=sea] (2.58,2.45) +(0,.1)--+(.1,0)--+(0,-.1)--+(-.1,0)--cycle;
\draw[red!75!black,densely dotted,line width=1pt] (1.80,2.89)--node[above right=-1pt,font=\scriptsize] {\(\zH\zT\)} (2.48,2.47);
\draw[gray!60] (-0.6,-0.15)--(-0.6,1.15);
\draw[gray!25] (-0.6,0.00)--(8.24,0.00); \node[left,font=\scriptsize,gray!80!black] at (-0.6,0.00) {\(5\)};
\draw[gray!25] (-0.6,0.50)--(8.24,0.50); \node[left,font=\scriptsize,gray!80!black] at (-0.6,0.50) {\(6\)};
\draw[gray!25] (-0.6,1.00)--(8.24,1.00); \node[left,font=\scriptsize,gray!80!black] at (-0.6,1.00) {\(7\)};
\node[ink,anchor=east] at (-0.9,0.50) {\(\cC_{(1,1,1)}\)};
\fill[pale,rounded corners=3pt] (-0.30,-0.20) rectangle (1.16,0.70);
\node[ink,font=\scriptsize] at (0.43,0.88) {\(L_c\)};
\fill[pale,rounded corners=3pt] (1.42,-0.20) rectangle (8.24,1.20);
\node[ink,font=\scriptsize] at (5.59,0.00) {\(\tail((1,1,1))\)};
\draw[ink,line width=.8pt] (0.00,0.00) -| (0.86,0.50);
\draw[ink,line width=.8pt] (1.72,0.00) -| (2.58,0.50) -| (3.44,0.50) -| (4.30,0.50) -| (5.16,0.50) -| (6.02,0.50) -| (6.88,1.00) -| (7.74,1.00);
\draw[ink,line width=.8pt,->] (7.74,1.00)--(8.19,1.00);
\fill[ink] (2.58,0.50) circle (1.9pt);
\fill[ink] (3.44,0.50) circle (1.9pt);
\fill[ink] (4.30,0.50) circle (1.9pt);
\fill[ink] (5.16,0.50) circle (1.9pt);
\fill[ink] (6.02,0.50) circle (1.9pt);
\fill[ink] (6.88,1.00) circle (1.9pt);
\fill[ink] (7.74,1.00) circle (1.9pt);
\fill[sea] (0.00,0.00) circle (2.4pt);
\filldraw[fill=white,draw=red!75!black,line width=.9pt] (0.86,0.50) circle (2.4pt);
\filldraw[fill=sea,draw=sea] (1.72,0.00) +(0,.1)--+(.1,0)--+(0,-.1)--+(-.1,0)--cycle;
\draw[red!75!black,densely dotted,line width=1pt] (0.94,0.44)--node[above right=-1pt,font=\scriptsize] {\(\zH\zT\)} (1.62,0.02);
\draw[gray!60] (-0.6,-0.35)--(8.24,-0.35);
\node[below,font=\scriptsize,gray!80!black] at (0.00,-0.35) {\(2\)};
\node[below,font=\scriptsize,gray!80!black] at (0.86,-0.35) {\(3\)};
\node[below,font=\scriptsize,gray!80!black] at (1.72,-0.35) {\(4\)};
\node[below,font=\scriptsize,gray!80!black] at (2.58,-0.35) {\(5\)};
\node[below,font=\scriptsize,gray!80!black] at (3.44,-0.35) {\(6\)};
\node[below,font=\scriptsize,gray!80!black] at (4.30,-0.35) {\(7\)};
\node[below,font=\scriptsize,gray!80!black] at (5.16,-0.35) {\(8\)};
\node[below,font=\scriptsize,gray!80!black] at (6.02,-0.35) {\(9\)};
\node[below,font=\scriptsize,gray!80!black] at (6.88,-0.35) {\(10\)};
\node[below,font=\scriptsize,gray!80!black] at (7.74,-0.35) {\(11\)};
\node[below,font=\small] at (3.87,-0.75) {\(\dinv\)};
\node[font=\small,rotate=90] at (-1.9,1.60) {};
\node[font=\small] at (-0.6,3.90) {\(\mind\)};
\draw[sea,densely dashed,line width=.6pt] (1.72,2.83)--node[pos=.3,right,font=\scriptsize] {\(\zT\)} (0.86,0.62);
\draw[sea,densely dashed,line width=.6pt] (0.00,0.12)--node[pos=.84,right,font=\scriptsize] {\(\zH\)} (2.53,2.33);
\draw[sea,densely dashed,line width=.6pt] (0.86,2.33)--node[pos=.2,left,font=\scriptsize] {\(\zH\)} (1.72,0.12);
\end{tikzpicture}
\caption{The chains \(\cC_{(2,1)}\) and \(\cC_{(1,1,1)}\) of Example~\ref{ex:pair}, each member at its \(\dinv\) and \(\mind\). Each local chain lies in a shaded block. Teal dots indicate heads, open circles indicate ends, and diamonds mark the tail initiators. The dotted segments are joins by \(\zH\zT\), and the dashed lines show the two reflections between the chains.}\label{fig:stepping}
\end{figure}

\begin{example}\label{ex:local}\label{ex:heads}\label{ex:ends}\label{ex:join}
\emph{One path at slope \(4/7\), deficit \(2\).} There are five local chains. Three of them are
\[
 L_a=\bigl((1,1,1)\bigr),\quad L_b=\bigl((4),(2,2,1)\bigr),\quad L_\infty=\tail((2))=\bigl((4,1,1),(3,3,1),(5,3),\ldots\bigr),
\]
with heads at the sites \((1,4)\), \((2,2)\) and \((4,1)\), and the ends of \(L_a\) and \(L_b\) lie at \((2,4)\) and \((4,2)\). The head of \(L_\infty\) is \(\TI((2))\): the corners (row, column) of \(D_7=(4,2,1)\) in decreasing order are \((3,1)\), \((1,4)\), \((2,2)\), and Theorem~\ref{thm:tails} removes the one in position \(p_1=1+\mu_1=3\). The other two are \(\bigl((2,1,1)\bigr)\), with head at \((2,3)\) and end at the diagonal site \((3,3)\), and \(\tail((1,1))\), with head \((3,1,1)\) at \((3,2)\). Each of these sites carries one head or one end, and a reflection sends the only head, or end, at \((j,s)\) to the only one at \((s,j)\), so the reflections are forced: \(\zH\) exchanges \(L_a\) and \(L_\infty\) and fixes \(L_b\), and \(\zT\) exchanges the ends of \(L_a\) and \(L_b\). Hence \(\Phi(L_a)=\zH L_b=L_b\) and \(\Phi(L_b)=\zH L_a=L_\infty\), and the chain is
\[
 \cC_{(2)}=\bigl((1,1,1),\ (4),\ (2,2,1),\ (4,1,1),\ (3,3,1),\ (5,3),\ \ldots\bigr),
\]
with \(\cC_{(2)}^*=(\zH L_\infty,\zH L_b,\zH L_a)=\cC_{(2)}\) (Figure~\ref{fig:chains-plane}). Across the first join the first fitting size drops from \(7\) to \(6\) by \eqref{eq:rank-joinsize}, as \(\zT L_a=L_b\) has two members. In the rational triangle \(D_9=(5,3,1)\) of Figure~\ref{fig:regions} the members have dinvs \(1,\ldots,6\), exchanged by \(j\mapsto H-k-j=9-2-j\).

\emph{One path at slope one, deficit \(3\).} The local chains
\[
 L_a=\bigl([0,0,1,2,3],[0,1,2,3,4,0]\bigr),\qquad L_b=\bigl([0,1,0,1,2],[0,0,1,2,0],[0,1,2,3,1,0]\bigr)
\]
and \(L_\infty=\tail((3))\) have heads at \((1,6)\), \((3,3)\) and \((6,1)\), where \(\TI((3))=[0,0,0,0,1]\), and the ends of \(L_a\) and \(L_b\) lie at \((3,6)\) and \((6,3)\). The reflections are again forced and act as at slope \(4/7\), so \(\cC_{(3)}=(L_a,L_b,L_\infty)\) is its own opposite: in \(\Delta_5=D_{10}\) its members have dinvs \(1,3,4,6\), exchanged by \(j\mapsto10-3-j\), which gives \(\Cat_{5,(3)}(q,t)=q^6t+q^4t^3+q^3t^4+qt^6\).
\end{example}

\begin{example}\label{ex:pair}
\emph{One path at slope one, deficit \(3\).} To see two different chains exchanged, we take the two remaining finite local chains \(L_d\) and \(L_c\), with heads at \((3,4)\) and \((2,5)\) and ends at the sites \((5,4)\) and \((4,5)\). These are the only ends at these two sites, so \(\zT\) exchanges them, and the join after \(L_d\) is the one followed in the proof of Theorem~\ref{thm:rank-reflect}(ii). The join after \(L_c\) sends its end to that of \(L_d\), goes back to the head \([0,0,1,2,1]\) of \(L_d\) at \((3,4)\), and ends at \(\TI((1,1,1))=[0,0,1,1,1]\) at \((4,3)\). So
\[
 \cC_{(2,1)}=\bigl(L_d,\tail((2,1))\bigr),\qquad \cC_{(1,1,1)}=\bigl(L_c,\tail((1,1,1))\bigr),
\]
and \(\cC_{(2,1)}^*=\bigl(\zH\tail((2,1)),\zH L_d\bigr)=\cC_{(1,1,1)}\). In Figure~\ref{fig:stepping}, we see that \(\mind\) steps up along each local chain and falls at each join. In \(\Delta_5\) the members have dinvs \(3,5\) and \(2,4\), as in Figure~\ref{fig:opp}.
\end{example}

\part{Rational slopes and nested paths}\label{part:applications}
\section{The ordinary conjecture and rational slopes}\label{sec:rational}

Theorem~\ref{thm:rank-reflect} needs a symmetric count in every region \(D_H\), and the symmetry of \(\Cat_n(q,t)\) covers only the staircases, so we use the following count, which holds in the same form at every positive rational slope.

\begin{proposition}\label{prop:rational-signed-count}
At each positive rational slope and in every region \(D_H\), the numbers of partitions \(\lambda\subseteq D_H\) with \((\dinv(\lambda),\ar_H(\lambda))=(j,s)\), which have deficit \(H-j-s\), and with \((\dinv(\lambda),\ar_H(\lambda))=(s,j)\) agree.
\end{proposition}

Appendix~\ref{app:counts} proves the proposition by a sign-reversing involution on finite signed sets.

\subsection{Constructing and labelling the chains}\label{subsec:successor-onepath}
Take \(X\) and \(R_H\), \(H\in\NN\), as for one path in Section~\ref{subsec:rank-setting}. These regions are finite and increase to \(X\), \(\dinv\le H-k\) on \(R_H\) since \(\ar_H\ge0\), and the count is symmetric in each of them by Proposition~\ref{prop:rational-signed-count}. By Theorem~\ref{thm:legal}, \(\NU_x\) is a partial successor of step one with \(H_0=0\), and the chains of Theorem~\ref{thm:rank-reflect} are labelled by their tails.

\begin{theorem}\label{thm:rational-chains}\label{cor:ordinary-global}
Fix a slope \(b/a\). For \(k>0\), let \(\zH,\zT\) be a head reflection and an end reflection for \(\nu=\NU_x\). Each chain of Theorem~\ref{thm:rank-reflect} contains exactly one tail. Write \(\cC_\mu=(c_\mu(i):i\ge i_0(\mu))\) for the chain containing \(\tail(\mu)\), where \(c_\mu(i)\) is the member of dinv \(i\), and \(\mu^*\) for the label of \(\cC_\mu^*\). Then \(\cC_\mu\) begins at dinv \(\len(\mu^*)\), and for all \(H\) and \(j\)
\begin{equation}
 c_\mu(j)\subseteq D_H
 \quad\Longleftrightarrow\quad
 c_{\mu^*}(H-k-j)\subseteq D_H,          \label{eq:opposition}
\end{equation}
where a containment is false if the member does not exist.

At \(k=0\), the chain \(D_0,D_1,\ldots\) is opposite to itself. At slope one these chains satisfy Conjecture~\ref{conj:global}.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:rank-reflect} gives the chains, keeps all the successor arrows and exchanges \(\dinv\) and \(\ar_H\) between opposite chains, which at deficit \(k\) is \eqref{eq:opposition}. Each chain has exactly one infinite local chain, and each tail lies in one local chain. If two tails lay in one local chain, then at each large \(\dinv\) both would contain its only member of that \(\dinv\), but different tails are disjoint. Conversely, an infinite local chain has infinitely many members and only finitely many partitions of deficit \(k\) lie outside the tails (Theorem~\ref{thm:tails}), so it meets a tail. The infinite local chain of \(\cC_\mu\) has least area \(\ell(\mu)\) by Theorem~\ref{thm:tails}, and by Theorem~\ref{thm:rank-reflect}(iii) its head at \((p,\ell(\mu))\) reflects to the head at \((\ell(\mu),p)\) that begins \(\cC_{\mu^*}\). Exchanging \(\mu\) and \(\mu^*\), the chain \(\cC_\mu\) begins at dinv \(\ell(\mu^*)\).

At \(k=0\) the members \(D_j\) have \(\dinv\) \(j\) and lie in \(D_H\) exactly when \(j\le H\), so the chain \(D_0,D_1,\ldots\) is opposite to itself. At slope one \(D_{\binom n2}=\Delta_n\) and \(\area_n+\dinv=\binom n2-k\), so \eqref{eq:opposition} at \(H=\binom n2\) is condition (4) of Conjecture~\ref{conj:global}, and the cover, the tails and the first \(\dinv\) give conditions (1)--(3). For \(k>0\), each pair has the basic required structure of \cite[Definition 5.1]{HLLL22}. Both chains have one member of deficit \(k\) at each \(\dinv\) from \(\ell(\mu^*)\) and \(\ell(\mu)\), respectively, and end in their labelled tails. They coincide for \(\mu=\mu^*\) and are disjoint otherwise.
\end{proof}

\subsection{The ordinary case}\label{subsec:ordinary}

\begin{lemma}\label{lem:tail-head-one}
In the ordinary case, the head of the infinite local chain
containing \(\tail(\mu)\) is \(\TI(\mu)\), for every nonempty
\(\mu\) and every choice of matchings at the sites.
\end{lemma}
\begin{proof}
Put \(\lambda=\TI(\mu)\). By Section~\ref{subsec:tails}, \(\lambda\) is the first staircase with \(\ell(\mu)+\mu_1\) corners, \(\Delta_n=D_{\binom n2}\) with \(n=\ell(\mu)+\mu_1+1\), without its corners in positions \(p_t\), where the corner in position \(p\) is the \(p\)-th cell from the end, in row \(n-p\). As \(p_1\ge2\) and \(p_{\ell(\mu)}=n-1\), \(\lambda\) keeps the last cell \((n-1,1)\), so \(N(\lambda)=\binom n2\), and omits the corner in row one. Every partition \(\kappa\) on the left side of the site of \(\lambda\) has the least area of \(\lambda\) and \(\dinv\) one less, so \(N(\kappa)=k+\dinv(\kappa)+c(\kappa)=\binom n2-1\), and \(\kappa\) contains the last cell \((n-2,2)\) of \(D_{\binom n2-1}\) but not \((n-1,1)\). Thus
\[
 \lambda_1=n-2<n-1=\ell(\lambda),\qquad \kappa_1\le n-1=\ell(\kappa)+1,
\]
and by Definition~\ref{def:nu}, \(\ND_1\) is undefined at \(\lambda\) and \(\NU_1\) is defined at every \(\kappa\). So \(\lambda\) is the target of no arrow, while every \(\kappa\) is the source of an arrow at this site, as \(\NU_1\) keeps the least area. Since the arrows are kept before the matching, no \(\kappa\) is left to be matched to \(\lambda\), which is therefore a head.
\end{proof}

\subsection{The rational triangle}
The coprime rational triangle consists of the cells \((i,j)\), \(i,j\ge1\), of weight \(ai+bj<ab\). They come before all other cells in the cell order, so they form a region \(D_H\). Row \(i\), \(1\le i<b\), has \(\lfloor a(b-i)/b\rfloor\) cells, and as \(ai/b\) is not an integer,
\[
 \Bigl\lfloor\frac{ai}b\Bigr\rfloor+\Bigl\lfloor\frac{a(b-i)}b\Bigr\rfloor=a-1 .
\]
Summing over \(1\le i<b\) counts every row twice, so the rows hold \(H=(a-1)(b-1)/2\) cells, including the empty triangle when \(b=1\), and \eqref{eq:opposition} at this \(H\) gives opposite chains for the rational \(q,t\)-Catalan polynomial.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=5.6mm,y=5.6mm,font=\scriptsize]
\begin{scope}[xshift=0cm]
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (0,0) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (1,0) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (0,-1) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (2,0) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (1,-1) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (0,-2) rectangle ++(1,-1);
\filldraw[fill=pale,draw=sea!75!black,line width=.4pt] (3,0) rectangle ++(1,-1);
\filldraw[fill=pale,draw=sea!75!black,line width=.4pt] (2,-1) rectangle ++(1,-1);
\filldraw[fill=white,draw=gray!65,line width=.4pt] (1,-2) rectangle ++(1,-1);
\filldraw[fill=white,draw=gray!65,line width=.4pt] (0,-3) rectangle ++(1,-1);
\node at (0.5,-0.5) {\(1\)};
\node at (1.5,-0.5) {\(2\)};
\node at (0.5,-1.5) {\(3\)};
\node at (2.5,-0.5) {\(4\)};
\node at (1.5,-1.5) {\(5\)};
\node at (0.5,-2.5) {\(6\)};
\node at (3.5,-0.5) {\(7\)};
\node at (2.5,-1.5) {\(8\)};
\node at (1.5,-2.5) {\(9\)};
\node at (0.5,-3.5) {\(10\)};
\end{scope}
\begin{scope}[xshift=4cm]
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (0,0) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (1,0) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (0,-1) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (2,0) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (1,-1) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (3,0) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (0,-2) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (2,-1) rectangle ++(1,-1);
\filldraw[fill=sea!30,draw=ink,line width=.4pt] (4,0) rectangle ++(1,-1);
\filldraw[fill=pale,draw=sea!75!black,line width=.4pt] (1,-2) rectangle ++(1,-1);
\filldraw[fill=pale,draw=sea!75!black,line width=.4pt] (3,-1) rectangle ++(1,-1);
\filldraw[fill=pale,draw=sea!75!black,line width=.4pt] (5,0) rectangle ++(1,-1);
\filldraw[fill=white,draw=gray!65,line width=.4pt] (0,-3) rectangle ++(1,-1);
\filldraw[fill=white,draw=gray!65,line width=.4pt] (2,-2) rectangle ++(1,-1);
\filldraw[fill=white,draw=gray!65,line width=.4pt] (4,-1) rectangle ++(1,-1);
\draw[gray!70,dashed] (-.35,-4.2)--(7.35,.2);
\node at (0.5,-0.5) {\(1\)};
\node at (1.5,-0.5) {\(2\)};
\node at (0.5,-1.5) {\(3\)};
\node at (2.5,-0.5) {\(4\)};
\node at (1.5,-1.5) {\(5\)};
\node at (3.5,-0.5) {\(6\)};
\node at (0.5,-2.5) {\(7\)};
\node at (2.5,-1.5) {\(8\)};
\node at (4.5,-0.5) {\(9\)};
\node at (1.5,-2.5) {\(10\)};
\node at (3.5,-1.5) {\(11\)};
\node at (5.5,-0.5) {\(12\)};
\node at (0.5,-3.5) {\(13\)};
\node at (2.5,-2.5) {\(14\)};
\node at (4.5,-1.5) {\(15\)};
\end{scope}
\end{tikzpicture}
\caption{The cell order at slope one (left) and at slope \(4/7\) (right), each cell numbered by its position. On the left the darker cells form \(\Delta_4\), and \(D_8\) adds the first two cells of the next diagonal in increasing row order, so it lies between \(\Delta_4\) and \(\Delta_5=D_{10}\). On the right the order is by the weight \(7i+4j\), the darker cells form the triangle \(D_9\) above the dashed line of slope \(4/7\), and \(D_{12}\) adds the next three cells.}\label{fig:regions}
\end{figure}

\section{Nested lattice paths}\label{sec:nests}

We now apply the construction to several nested paths. \emph{In Sections~\ref{sec:nests} and~\ref{sec:square}, unlike Section~\ref{subsec:onepath}, the first coordinate of a cell is its column and the second its row.}

Fix coprime positive integers \(a,b\) and put \(x=a/b\). We draw paths with south and east steps. All lines below have slope \(-p\), where \(p\) is irrational and slightly below \(b/a\). This is the convention of \cite[(52)]{BHMPSLW}, whose letters \(m\) and \(n\) are our \(a\) and \(b\). The \emph{sheared height} of a point \((u,y)\) is \(y+pu\). For finitely many dens a single \(p\) serves all the comparisons of sheared heights we make in them.

\subsection{Dens and nests}
A den specifies the starting points, ending points and upper bounds
for the paths. We recall the definition of \cite[\S3.1]{BHMPSLW}. A \emph{den} is a tuple \((h,p,d,e)\) of a positive integer \(h\), an irrational number \(p\) and integer sequences \(d=(d_0,\ldots,d_h)\), \(e=(e_0,\ldots,e_h)\) such that
\begin{gather*}
 \frac{d_i-d_j+1}{j-i}>p\ \ (0\le i<j\le h-1),\qquad
 \frac{e_i-e_j-1}{j-i}<p\ \ (1\le i<j\le h),\\
 d_0>e_0,\quad d_h<e_h,\quad \sum_i d_i=\sum_i e_i .
\end{gather*}
The points \((i,d_i)\) are the \emph{upper bounds} and the points \((i,e_i)\) are the \emph{feet}. The points \((i,y)\) with \(e_i<y\le d_i\) are \emph{sources}, and those with \(d_i<y\le e_i\) are \emph{sinks}. An \emph{east-end path} is a path of south and east steps that ends with an east step. Such a path \(\pi'\) is \emph{nested above} \(\pi\) if the abscissas of \(\pi'\) form a subinterval of those of \(\pi\), and on every common vertical line the lowest and the highest points of \(\pi'\) are strictly above those of \(\pi\). A \emph{nest} is a tuple \(\pi=(\pi_0,\ldots,\pi_{r-1})\) of east-end paths from the sources to the sinks, each nested above the previous one, whose non-sink points lie weakly below the upper bounds \cite[Definitions 3.1.1--3.1.3]{BHMPSLW}. On a vertical line the points of a path form a closed segment, possibly one point, its \emph{vertical run} on that line. A \emph{positive labeling} gives every south step a positive integer, its \emph{label}, weakly increasing southward along each vertical run and larger on a south step of \(\pi_{i+1}\) immediately above a south step of \(\pi_i\) \cite[Definition 3.4.4]{BHMPSLW}. We use only nests whose paths have disjoint runs on every vertical line, the nests on which a constant label is a positive labeling.

We mainly use the dens of Loehr and Warrington, which are specified by a partition. For a partition \(\mu\) let \(n=\mu_1+\ell(\mu)-1\). For \(0\le j\le n\) two numbers decide whether the upper bound and the foot on the line \(u=ja\) are on the bounding line or one unit below: \(\delta_j=1\) if some row of \(\mu\) ends in a box of content \(\mu_1-1-j\), the content being column index minus row index, and \(\delta_j=0\) otherwise, and \(\varepsilon_j=1\) if \(j\ge\mu_1\), and \(\varepsilon_j=0\) otherwise. The \emph{LW den} of \(\mu\) at slope \(b/a\) has length \(h=an\), \(d_i=e_i=\lfloor bn-ib/a\rfloor\) when \(a\nmid i\), and
\[
 d_{ja}=bn-bj+\delta_j-1,\qquad e_{ja}=bn-bj+\varepsilon_j-1 \qquad(0\le j\le n)
\]
\cite[Definition 4.1.1]{BHMPSLW}. Its sources and sinks lie on the bounding line \(y+(b/a)u=bn\). Its nests are the nested paths that stay weakly below this line and do not touch it at the points \((ja,b(n-j))\) with \(\delta_j=\varepsilon_j=0\) \cite[Remark 4.1.2]{BHMPSLW}. There is one source for each row \(i\) of \(\mu\) with \(\mu_i\ge i\), on the line \(u=ja\) with \(\mu_1-1-j=\mu_i-i\), where \(\delta_j=1\) and \(\varepsilon_j=0\). So if \(\mu\) has \(r\) cells on its main diagonal, its nests have \(r\) paths.

Let \(g_u\) be the number of east steps of a nest from abscissa \(u-1\) to \(u\); it depends only on the den. If their ordinates are \(Y_0(u)<\cdots<Y_{g_u-1}(u)\), the area is
\[
 a(\pi)=\sum_{u=1}^{h}\sum_{i=0}^{g_u-1}\bigl(e_u-g_u+1+i-Y_i(u)\bigr)
\]
\cite[(34)]{BHMPSLW}. The number \(\di_p(\pi)\) counts the pairs of a non-sink point \(P\) of some \(\pi_i\) and a south step \(S\) of some \(\pi_j\) strictly to the right of \(P\) such that the line of slope \(-p\) through \(P\) meets \(S\) \cite[Definition 3.3.4]{BHMPSLW}. In the positive-label expansion \cite[(42)]{BHMPSLW}, a constant labeling has no attacking inversions and contributes \(q^{\di_p(\pi)}\) to the \(q\)-weight. Put
\[
 \tau=\sum_{j}j\cdot\#\{\text{south steps of }\pi_j\}.
\]
It depends only on the den, since every path has fixed endpoints. In an LW den let \(\pi^{\max}\) be the nest whose paths go south to the heights of their sinks and then east, and put \(a_{\max}=a(\pi^{\max})\). In such a den we define
\[
 H=a_{\max}-\tau,\quad \di(\pi)=\di_p(\pi)-\tau,\quad \ar(\pi)=a(\pi)-\tau,\quad k(\pi)=H-\ar(\pi)-\di(\pi).
\]
We call \(H\) the \emph{size} of the den and \(k(\pi)\) the \emph{deficit} of the nest.

\subsection{The diagrams of a nest}
Let \(x_i,x'_i,y_i\) be the abscissa of the source, the abscissa of the sink and the ordinate of the sink of \(\pi_i\). In an LW den \(x_0=y_0=0\), the \(x_i\) and the \(y_i\) strictly increase and the \(x'_i\) strictly decrease \cite[Definition 4.1.1, Remark 4.1.2 and Lemma 4.2.1]{BHMPSLW}. Put \(\alpha_i=x_i-i\) and \(\beta_i=y_i-i\). Both are nonnegative and weakly increasing. For \(t\ge1\) let \(F_i(t)=+\infty\) if \(t\le\alpha_i\). Otherwise let \(F_i(t)\) be the ordinate, minus \(i\), of the east step of \(\pi_i\) ending at abscissa \(i+t\), and let \(F_i(t)=\beta_i\) for \(t>x'_i-i\), after the sink. The \emph{diagram} of \(\pi_i\) is
\[
 \lambda^{(i)}=\{(t,v):t>\alpha_i,\ \beta_i<v\le F_i(t)\}.
\]
It is the set of cells below \(\pi_i\) and above the height of its sink, moved by \((-i,-i)\). Figure~\ref{fig:nest} shows an example.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.2mm,y=6.2mm,font=\small]
\draw[gray!35,line width=.3pt] (0,0) grid (6,6);
\draw[gray!70,dashed] (0,6)--(6,0);
\filldraw[fill=pale,draw=sea!75!black,line width=.45pt] (0,0) rectangle (1,1);
\foreach \c in {(1,1),(1,2),(2,1)} \filldraw[fill=sea!22,draw=ink,line width=.45pt] \c rectangle ++(1,1);
\draw[sea!75!black,line width=1.1pt] (0,6)--(0,1)--(1,1)--(1,0)--(6,0);
\draw[ink,line width=1.1pt] (1,5)--(1,3)--(2,3)--(2,2)--(3,2)--(3,1)--(5,1);
\foreach \p in {(0,6),(6,0)} \fill[sea!75!black] \p circle (2.2pt);
\foreach \p in {(1,5),(5,1)} \fill[ink] \p circle (2.2pt);
\node[left] at (0,6) {\(\pi_0\)};
\node[right] at (1,5) {\(\pi_1\)};
\begin{scope}[xshift=5.4cm]
\filldraw[fill=pale,draw=sea!75!black,line width=.45pt] (0,0) rectangle (1,1);
\node[below] at (.5,-.15) {\(\lambda^{(0)}\)};
\end{scope}
\begin{scope}[xshift=7.0cm]
\foreach \c in {(0,0),(0,1),(1,0)} \filldraw[fill=sea!22,draw=ink,line width=.45pt] \c rectangle ++(1,1);
\node[below] at (1,-.15) {\(\lambda^{(1)}\)};
\end{scope}
\end{tikzpicture}
\caption{A nest of two paths in the LW den of \((2^5)\) at slope one, and the diagrams of its paths; the darker cells belong to \(\pi_1\). Here \(\ar=8\), \(\di=4\) and \(k=0\).}\label{fig:nest}
\end{figure}

\begin{lemma}\label{lem:nest-diagrams}
Each \(F_i\) is weakly decreasing, and \(F_i(t)\le F_{i+1}(t)\) for every \(t\). Moreover \(\sum_i|\lambda^{(i)}|=a_{\max}-a(\pi)\).
\end{lemma}
\begin{proof}
First, \(F_i\) decreases because \(\pi_i\) goes south and east. For \(\alpha_{i+1}<t\le x'_{i+1}-i-1\), the east step of \(\pi_i\) ending at abscissa \(i+t\) and the east step of \(\pi_{i+1}\) starting there give the top \(i+F_i(t)\) of the lower run and the bottom \((i+1)+F_{i+1}(t)\) of the upper run on the line \(u=i+t\). The runs are disjoint, so
\[
 (i+1)+F_{i+1}(t)\ge i+F_i(t)+1,\qquad\text{that is,}\qquad F_i(t)\le F_{i+1}(t).
\]
For \(t\le\alpha_{i+1}\) the right side is \(+\infty\). At \(t_0=x'_{i+1}-i\) the east step of \(\pi_i\) ends on the vertical line of the sink of \(\pi_{i+1}\), strictly below that sink, so \(F_i(t_0)\le\beta_{i+1}\), and as \(F_i\) decreases, \(F_i(t)\le\beta_{i+1}=F_{i+1}(t)\) for all \(t\ge t_0\).

For the area, only the ordinates \(Y_i(u)\) in the formula for \(a(\pi)\) depend on the nest, in \(\pi^{\max}\) the east steps of \(\pi_i\) are at ordinate \(y_i\), and the east step of \(\pi_i\) ending at \(i+t\) is at ordinate \(y_i+F_i(t)-\beta_i\). Hence
\[
 a_{\max}-a(\pi)=\sum\nolimits_i\sum\nolimits_{E\text{ in }\pi_i}\bigl(\text{ordinate of }E-y_i\bigr)=\sum\nolimits_i|\lambda^{(i)}|.
\]
Finally \(\pi^{\max}\) is a nest: \(\pi_{i+1}\) uses the lines \(x_{i+1}\le u\le x'_{i+1}\) at ordinates at least \(y_{i+1}\), where \(\pi_i\), having gone south at \(x_i<x_{i+1}\), is only at the ordinate \(y_i<y_{i+1}\), and each horizontal part before its sink is strictly below the bounding line.
\end{proof}

\subsection{The deficit is nonnegative}

\begin{theorem}\label{thm:nest-deficit}
In every LW den every nest satisfies
\[
 0\le\di(\pi)\le\sum_i|\lambda^{(i)}|,\qquad k(\pi)=\sum_i|\lambda^{(i)}|-\di(\pi)\ge0 .
\]
Also \(\di(\pi^{\max})=0\).
\end{theorem}
\begin{proof}
\textbf{Part (1), from points to east steps:} Fix a south step \(S\) of \(\pi_j\) with lower endpoint \((u,y)\), and put \(\theta=y+pu\). As \(p\) is irrational, a point strictly left of \(S\) counts with \(S\) exactly when its sheared height lies in the open interval \((\theta,\theta+1)\), the \emph{band} of \(S\). For each path take its points strictly left of the line \(u\) through \(S\), its steps between them, and the east step entering that line, if any. Let \(V\) count the non-sink points of this part in the band and \(E\) its east steps meeting the band. An east step raises the sheared height by \(p\) and a south step lowers it by \(1\), the width of the band. So a point in the band is followed by an east step meeting the band or by a south step crossing \(\theta\) downwards, every downward crossing is such a south step, and every other east step meeting the band crosses \(\theta\) upwards. As \(p\) is irrational and the runs on the line \(u\) are disjoint, no point of the part has sheared height \(\theta\), and Lemma~\ref{lem:crossings}, on the upward minus the downward crossings of a level, gives
\[
 E-V=[\text{last point above }\theta]-[\text{first point above }\theta].
\]

The top of \(S\) is not a sink, so it lies weakly below the upper bound on its line, hence \(y\le bn-(b/a)u-1\). A source or sink \((u',y')\) with \(u'<u\) lies on the bounding line, so as \(p<b/a\), \(y'+pu'=bn-(b/a-p)u'>bn-(b/a-p)u\ge\theta+1\). Hence every part begins at a source above \(\theta\), and a path starting on or after the line \(u\) contributes nothing. The part of \(\pi_j\) or of a higher path ends at a sink or at the top of a run at or above the run containing \(S\), so its last point is above \(\theta\), while the \(j\) lower paths, whose abscissas contain those of \(\pi_j\) by nesting, end at the top of a run below \(S\), as the runs are disjoint, so their last point is below \(\theta\). As every first point is above \(\theta\), the display gives
\[
 E-V=1-1=0\ \text{on }\pi_j\text{ and the higher paths},\qquad E-V=0-1=-1\ \text{on the }j\text{ lower paths},
\]
and \(S\) counts \(j\) more points than east steps meeting its band. Over all south steps these surpluses sum to \(\tau\), which \(\di=\di_p-\tau\) removes, so
\begin{equation}\label{eq:nest-band}
 \di(\pi)=\#\{(E,S): E\text{ an east step ending weakly left of }S\text{ and meeting the band of }S\}.
\end{equation}
In particular \(\di(\pi)\ge0\). Figure~\ref{fig:dinv-band} shows the crossing count for one south step.

\textbf{Part (2), from pairs to cells:} Let an east step of \(\pi_i\) start at \((i+t-1,\,i+F_i(t))\), and a south step of \(\pi_j\) have lower endpoint \((j+F'_j(v),\,j+v-1)\), where \(v>\beta_j\) and \(F'_j(v)=\#\{t\ge1:F_j(t)\ge v\}\). Since \(F_j(t)=\beta_j<v\) after the sink, this count is finite. Put \(L=F_i(t)-v\) and \(A=F'_j(v)-t\). The horizontal distance \(\xi\) from the start of the east step to the south step and the height \(\eta\) of the east step above the lower endpoint of the south step are
\[
 \xi=\bigl(j+F'_j(v)\bigr)-(i+t-1)=A+1+(j-i),\qquad \eta=\bigl(i+F_i(t)\bigr)-(j+v-1)=L+1-(j-i),
\]
and the sheared heights of the east step, minus \(\theta\), go from \(\eta-p\xi\) to \(\eta-p(\xi-1)\). So the pair counts in \eqref{eq:nest-band} exactly when
\[
 \xi\ge1,\qquad \eta-p(\xi-1)>0,\qquad \eta-p\xi<1 .
\]
For a cell \((t,v)\) of both diagrams, \(L\) is its leg in \(\lambda^{(i)}\) and \(A\) its arm in \(\lambda^{(j)}\), the numbers of cells above it and to its right. The conditions give \(A\ge i-j\) and \(\eta>0\), so the integer \(\eta\) is at least one and \(L\ge j-i\). We call the index of a path, and of its diagram, its \emph{layer}, and the pair has east layer \(i\) and south layer \(j\). As \(\eta-p\xi=\varphi_i-\psi_j+1-p\), the last two conditions read
\[
 -1<\varphi_i-\psi_j<p,\qquad \varphi_i=F_i(t)-v+(1+p)i,\quad \psi_j=p\bigl(F'_j(v)-t\bigr)+(1+p)j .
\]
For fixed \((t,v)\), Lemma~\ref{lem:nest-diagrams} gives \(F_i\le F_{i+1}\), hence \(F'_j\le F'_{j+1}\) on the south layers with \(\beta_j<v\), which form an initial interval as \(\beta_j\) weakly increases, so \(\varphi_{i+1}-\varphi_i\ge1+p\) and \(\psi_{j+1}-\psi_j\ge1+p\), while the window \((-1,p)\) has width \(1+p\). So each \(i\) and each \(j\) lies in at most one counted pair, and if \((i,j)\) and \((i',j')\) count with \(j<j'\), then \(\varphi_{i'}>\psi_{j'}-1\ge\psi_j+p>\varphi_i\), so \(i<i'\). Thus the pairs at \((t,v)\) form an order-preserving partial matching between east layers and south layers.

Send a pair to the cell \((t,v)\) of layer \(\min(i,j)\). As both steps exist, \(t>\alpha_i\) and \(v>\beta_j\), and
\[
 i\le j\colon\ L\ge0,\ \ v>\beta_j\ge\beta_i;\qquad\quad i>j\colon\ A\ge i-j>0,\ \ t>\alpha_i\ge\alpha_j.
\]
Here \(L\ge0\) means \(v\le F_i(t)\), and \(A>0\) means \(v\le F_j(t)\), as \(F_j\) decreases. Either way the cell lies in \(\lambda^{(\min(i,j))}\). By the matching, a layer \(l\) is the east layer of at most one pair at \((t,v)\) and the south layer of at most one, so it could receive two pairs only as \((l,j)\) with \(j\ge l\) and \((i,l)\) with \(i>l\). If \(j=l\), the south layer \(l\) is used twice, and if \(j>l\), the pair \((i,l)\) has the smaller south layer, so by the order-preserving matching \(i<l\), contrary to \(i>l\). So the map is injective and \(\di(\pi)\le\sum_i|\lambda^{(i)}|\), the formula for \(k\) is Lemma~\ref{lem:nest-diagrams}, and since all diagrams of \(\pi^{\max}\) are empty, \(\di(\pi^{\max})=0\).
\end{proof}

\begin{proposition}\label{prop:nest-area}
In every LW den every nest has \(\ar(\pi)\ge0\).
\end{proposition}
\begin{proof}
As the \(x_i\) increase and the \(x'_i\) decrease, the paths with an east step arriving at \(u\) are \(\pi_0,\ldots,\pi_{g_u-1}\), and \(Y_i(u)\) belongs to \(\pi_i\). For \(1\le i<g_u\) the path \(\pi_i\) has \(Y_i(u)-Y_i(u+1)\) south steps on the line \(u\), or none if its sink is there, and its run there lies strictly above the run of \(\pi_{i-1}\), whose top is \(Y_{i-1}(u)\), so this number is at most \(Y_i(u)-Y_{i-1}(u)-1\). A path that starts at \(u>0\) is \(\pi_{g_u}\), with source ordinate \(e_u+1\), so its first run has at most \(e_u-Y_{g_u-1}(u)\) south steps, and at \(u=0\) the only path is \(\pi_0\). These bounds are nonnegative, as the east steps arriving at \(u\) are strictly ordered and lie weakly below the foot. Write \(s_i(u)\) for the number of south steps of \(\pi_i\) on the line \(u\). For \(u>0\) up to the last sink, the south steps on the line \(u\) contribute to \(\tau\)
\[
 \begin{aligned}
 \sum_{i\ge1}i\,s_i(u)&\le g_u\bigl(e_u-Y_{g_u-1}(u)\bigr)+\sum_{i=1}^{g_u-1}i\bigl(Y_i(u)-Y_{i-1}(u)-1\bigr)\\
 &=g_ue_u-\tbinom{g_u}2-\sum_{i=0}^{g_u-1}Y_i(u)=\sum_{i=0}^{g_u-1}\bigl(e_u-g_u+1+i-Y_i(u)\bigr),
 \end{aligned}
\]
the inner sum of \(a(\pi)\) at \(u\), as every \(Y_i(u)\) has coefficient \(-1\). The line \(u=0\) contributes zero, as its only path has index \(0\), so summing over \(u\) gives \(\tau\le a(\pi)\).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8mm,y=8mm,font=\small,>=stealth]
\fill[sea!9] (0,0) rectangle (7,1);
\draw[sea!75!black,dashed] (0,0)--(7,0) node[right] {\(\theta\)};
\draw[sea!75!black,dashed] (0,1)--(7,1) node[right] {\(\theta+1\)};
\draw[dashed,gray] (7,-1.45)--(7,1.8);
\draw[->,line width=.8pt] (7,1)--(7,.08) node[midway,right=5mm] {\(S\)};
\draw[ink,line width=1.05pt]
  (0,1.17)--(0,.17)--(1,.86)--(1,-.14)--(2,.55)--(3,1.24)
  --(4,1.93)--(4,.93)--(4,-.07)--(5,.62)--(5,-.38)
  --(6,.31)--(6,-1.69)--(7,-1);
\foreach \x/\y in {0/.17,1/.86,2/.55,4/.93,5/.62,6/.31}
  \fill[ink] (\x,\y) circle (1.9pt);
\draw[->,gray] (8.55,-.65)--(8.55,1.82) node[above] {sheared height};
\end{tikzpicture}
\caption{The band of a south step \(S\) in sheared coordinates, and the points counted in \(V\) on a lower path.}
\label{fig:dinv-band}
\end{figure}

\subsection{Leg raising}

Global chains need a growing family of regions (Section~\ref{sec:local}), and in an LW den we obtain one by extending both ends of every path.

\begin{proposition}\label{prop:legraise}
Let \(\mu^+\) be \(\mu\) with the leg of each of its \(r\) diagonal cells lengthened by one, that is, with one more cell at the bottom of each of its first \(r\) columns. Put \(b\) south steps before and \(a\) east steps after every path. This maps the nests of the LW den of \(\mu\) injectively to nests of the LW den of \(\mu^+\). It keeps the diagrams \(\lambda^{(i)}\), the dinv and the deficit, and it raises the size by
\[
 ab|\mu|+\frac{r(a-1)(b-1)}2-(a+b)\binom r2 .
\]
\end{proposition}
\begin{proof}
\textbf{The nest:} The sources move up by \(b\), the sinks right by \(a\) and the bounding line up by \(b\) \cite[Lemma 4.2.1]{BHMPSLW}. Every new upper bound is within one unit below the raised line, so all old points lie weakly below the new upper bounds. The \(b\) south steps added at the start of each path go from its new source down to its old one and fit there, and the \(a\) east steps added at the end lie below the new line except at the new sinks. At a source the higher paths have not started. To the right of an old upper sink, an old lower path stays below the old line, hence below the added east steps of the upper path, and the added east steps keep the order of the sinks. So they form a nest. The old steps keep their places, so \(x_i\) and \(y_i\) do not change, and the new east steps lie at the heights \(y_i\) of the sinks, where \(F_i=\beta_i\). So the diagrams do not change.

\textbf{The dinv:} Put \(B(u,y)=y+(b/a)u\) and choose \(p<b/a\)
so close that \((b/a-p)u<1/a\) throughout the new den.
New points and old sinks on or above \(B=bn\) lie above the
band of any old south step strictly to their right.
The added east steps lie beyond every source.

For a new south step \(S\) at \(x_j\), its lower endpoint
\(S_-\) has \(B(S_-)=bn+l\), \(0\le l<b\).
At a point \(P\) with abscissa \(u<x_j\), the band test is
\[
 0<B(P)-(bn+l)+(b/a-p)(x_j-u)<1 .
\]
An old point with \(B(P)<bn\) has \(B(P)\le bn-1/a\),
so it fails. The remaining points are the old sources and
new points of the paths starting earlier \cite[(53)]{BHMPSLW}. Each such path contributes exactly one point:
its integer levels \(bn,\ldots,bn+b\) satisfy the test precisely at \(bn+l\).
Thus every added south step of \(\pi_j\) contributes \(j\)
to both \(\di_p\) and \(\tau\), and
\[
 \di_p\ \text{and}\ \tau\ \text{rise by}\ b\tbinom r2,\qquad\text{so}\ \di=\di_p-\tau\ \text{and}\ k=\textstyle\sum_i|\lambda^{(i)}|-\di\ \text{are kept}.
\]
\textbf{The size:} Measure the east steps from the bounding line.
The old steps gain \(b\) each, and the \(a\) new steps of each path add
\(\sum_{0\le l<a}\lfloor lb/a\rfloor=(a-1)(b-1)/2\).
The formula for \(a(\pi)\) makes the difference below constant.
At area zero the distances in column \(u\) are \(0,\ldots,g_u-1\),
shifted up by one for \(u=ja\) with \(1\le j<\mu_1\)
\cite[(69)]{BHMPSLW}. Thus
\[
 \text{total distance}-a(\pi)=
 \sum_u\binom{g_u}2+\sum_{1\le j<\mu_1}g_{ja}.
\]
Since \(\binom{g_u}2=\sum_{m\le g_u}(m-1)\), the \(a\) new
steps of \(\pi_{m-1}\) add \(a(m-1)\) to the first sum.
For \(j<\mu_1\), \(ja\) precedes every old sink, so \(g_{ja}\)
depends only on the unchanged source abscissas. Therefore
\[
 a(\pi),\ a_{\max}\ \text{rise by}\ ab|\mu|+\tfrac12r(a-1)(b-1)-a\tbinom r2,\qquad
 H=a_{\max}-\tau\ \text{rises by this minus}\ b\tbinom r2 .\qedhere
\]
\end{proof}

\subsection{Caps}
A \emph{family of caps} is a sequence of dens with injections of their nests as in Proposition~\ref{prop:legraise}, keeping dinv and deficit. We identify a nest with its images, so that the sets of nests of the caps increase. The \emph{first cap} of a nest is the first den that contains it. The dens of \(\mu,\mu^+,\mu^{++},\ldots\) form a family of caps.

\subsection{One path}\label{subsec:onepath-den}
To recover the regions of Section~\ref{subsec:onepath}, draw the cell in row \(i\) and column \(j\) as the unit square with upper-right corner \((j,i)\). For a region \(D_H\) choose \(\sigma>0\) strictly between the sheared heights of the upper-right corners of its last cell and of the next cell, with the line \(y+pu=\sigma\) avoiding lattice points; for \(H=0\), with no last cell, take \(0<\sigma<p\). Put \(h=1+\lfloor \sigma/p\rfloor\) and
\[
 d_j=\lfloor \sigma-pj\rfloor\ (0\le j<h),\qquad e_0=d_0-1,\quad e_j=d_j\ (0<j<h),\qquad d_h=-1,\quad e_h=0 .
\]
This is a den with one source \((0,d_0)\) and one sink \((h,0)\). It need not be the LW den of a partition, as its source and sink need not lie on a line of slope \(-b/a\), but we define \(\pi^{\max}\), \(a_{\max}\), the size and the deficit in it by the same formulas; \(\pi^{\max}\) goes south to \((0,0)\) and east, below the upper bounds as \(d_j\ge0\) for \(j<h\).

In Figure~\ref{fig:den}, we see this den for \(D_9\) at slope \(4/7\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6mm,y=6mm,font=\small]
\draw[gray!30,line width=.3pt] (0,0) grid[xstep=1,ystep=1] (7,4);
\filldraw[fill=sea!22,draw=ink,line width=.4pt] (0,0) rectangle ++(1,1);
\filldraw[fill=sea!22,draw=ink,line width=.4pt] (1,0) rectangle ++(1,1);
\filldraw[fill=sea!22,draw=ink,line width=.4pt] (0,1) rectangle ++(1,1);
\filldraw[fill=pale,draw=sea!75!black,line width=.4pt] (2,0) rectangle ++(1,1);
\filldraw[fill=sea!22,draw=ink,line width=.4pt] (1,1) rectangle ++(1,1);
\filldraw[fill=pale,draw=sea!75!black,line width=.4pt] (3,0) rectangle ++(1,1);
\filldraw[fill=sea!22,draw=ink,line width=.4pt] (0,2) rectangle ++(1,1);
\filldraw[fill=pale,draw=sea!75!black,line width=.4pt] (2,1) rectangle ++(1,1);
\filldraw[fill=pale,draw=sea!75!black,line width=.4pt] (4,0) rectangle ++(1,1);
\draw[gray!70,dashed] (0,3.963)--(6.935,0);
\draw[ink,line width=1.3pt] (0,3)--(1,3)--(1,2)--(2,2)--(2,0)--(3,0)--(4,0)--(5,0)--(6,0)--(7,0);
\fill[sea] (1,3) circle (2pt);
\fill[sea] (2,2) circle (2pt);
\fill[sea] (3,2) circle (2pt);
\fill[sea] (4,1) circle (2pt);
\fill[sea] (5,1) circle (2pt);
\fill[sea] (6,0) circle (2pt);
\fill[ink] (0,3) circle (2.6pt) node[left] {\((0,3)\)};
\fill[ink] (7,0) circle (2.6pt) node[below] {\((7,0)\)};
\end{tikzpicture}
\caption{The den of the region \(D_9=(5,3,1)\) at slope \(4/7\). The small dots are the upper bounds \((j,d_j)\) for \(1\le j\le6\), just below the dashed line \(y+pu=\sigma\), and the cells below them form \(D_9\). The thick path is the nest of \(\lambda=(2,2,1)\), whose cells are darker; it has area \(9-5=4\), \(\dinv\) \(3\) and deficit \(2\).}\label{fig:den}
\end{figure}

\begin{proposition}\label{prop:onepath}
Taking the cells below the path is a bijection from the nests of this den to the partitions \(\lambda\subseteq D_H\). Under it \(\ar(\pi)=\ar_H(\lambda)\), \(\di(\pi)=\dinv(\lambda)\) and \(k(\pi)=k(\lambda)\).
\end{proposition}
\begin{proof}
 In the definition of a den, the last line holds as \(e_0=d_0-1\), \(d_h=-1<e_h=0\) and \(e_j=d_j\) otherwise, and the two inequalities hold because the upper bounds and the interior feet have sheared heights in \((\sigma-1,\sigma)\), and the last foot has sheared height \(ph>\sigma\). A cell is in \(D_H\) exactly when the sheared height of its upper-right corner is below \(\sigma\), so \(D_H\) has column heights \(d_j\), \(0<j<h\), and \(H=\sum_jd_j\). A path enters the columns \(1,\ldots,h\) by east steps whose ordinates decrease weakly, lie in \([0,d_j]\) for \(j<h\) and end at \(0\), and these are the column heights \(\lambda'_j\) of the partitions \(\lambda\subseteq D_H\). So \(a(\pi)=\sum_j(d_j-\lambda'_j)=H-|\lambda|\), and \(\tau=0\).

For the dinv, the top \((u,y+1)\) of a south step lies weakly below an upper bound, \(y+1\le d_u\le \sigma-pu\), so its lower end has sheared height
\[
 \theta\le \sigma-1<\lfloor \sigma\rfloor=d_0 .
\]
So in the first part of the proof of Theorem~\ref{thm:nest-deficit} the source is above \(\theta\), and for \(u>0\) the path enters the line of the south step at the top of its run, at sheared height at least \(\theta+1\). The display there gives \(E=V\), for \(u=0\) both counts are zero, and \eqref{eq:nest-band} holds in this den. Here \(\alpha_0=\beta_0=0\) and \(F_0(t)=\lambda'_t\), and the second part of that proof, with \(i=j=0\), identifies the counted pairs with the cells of \(\lambda\) whose leg \(L\) and arm \(A\) satisfy
\[
 L+1>pA,\qquad L<p(A+1).
\]
As \(p\) is so close to \(b/a\) that \(0<b/a-p<1/(a(A+1))\) for the finitely many arms \(A\) in the den, these hold exactly when \(a(L+1)\ge bA\) and \(aL<b(A+1)\), that is, \(-b<bA-aL\le a\), which is \eqref{eq:hook}. So \(\di_p(\pi)=\dinv(\lambda)\), and then \(k(\pi)=|\lambda|-\dinv(\lambda)=k(\lambda)\).
\end{proof}

\subsection{The successor on all paths at slope one}\label{subsec:square-successor}
At slope one we apply \(P\) to every diagram at once, and to check that this keeps both the nesting and the deficit, we first express \(\dinv\) through the diagrams. Let \(a=b=1\). The arm and leg of a cell \((t,h)\) of a partition \(\kappa\) are \(\kappa_h-t\) and \(\kappa'_t-h\). By Section~\ref{subsec:nux}, \(P(\kappa)\) has rows \((\ell(\kappa)+1,\kappa_1-1,\ldots,\kappa_{\ell(\kappa)}-1)\) and is a partition exactly when \(\kappa_1\le\ell(\kappa)+2\): a cell \((t,h)\) with \(t\ge2\) moves to \((t-1,h+1)\), a cell \((1,h)\) to \((h+1,1)\), and \((1,1)\) is added (Figure~\ref{fig:succ}).

We first identify the caps. For \(W,B\ge r\) put
\[
 M=W+B-2r+1,\qquad T=\binom M2-(W-r).
\]

\begin{proposition}\label{prop:square-caps}
Let \(a=b=1\), \(r\ge1\) and \(W,B\ge r\), and consider the LW den of \(\mu=(W^r,r^{B-r})\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item Taking diagrams is a bijection from its nests onto the tuples \(\lambda^{(0)}\subseteq\cdots\subseteq\lambda^{(r-1)}\subseteq D_T\).
\item For \(0\le i,j<r\) and a cell \(z\) put \(e_{ij}(z)=\operatorname{arm}_{\lambda^{(j)}}(z)-\operatorname{leg}_{\lambda^{(i)}}(z)+2(j-i)\). The dinv of a nest is
\begin{equation}\label{eq:square-dinv}
 \di(\pi)=\#\bigl\{(i,j,z):z\in\lambda^{(\min(i,j))},\ e_{ij}(z)\in\{0,1\}\bigr\}.
\end{equation}
In particular \(\di\) and \(k\) depend only on the tuple.
\item The size of the den is \(rT\). Every \(T\ge0\) occurs for some \(W,B\ge r\).
\end{enumerate}
\end{proposition}
\begin{proof}
Here \(n=W+B-1\). The last boxes of the rows of \(\mu\) have contents \(W-1,\ldots,W-r\) and \(-1,\ldots,r-B\), so
\[
 \delta_u=1\iff 0\le u<r\ \text{or}\ W\le u<W+B-r,\qquad \varepsilon_u=1\iff u\ge W.
\]
The sources are \((i,n-i)\) and the sinks \((n-i,i)\) for \(0\le i<r\), and the upper bounds are on the line \(y+u=n\) except at \(r\le u<W\) and at \(u>n-r\), where they are one unit below it. Hence \(x_i=y_i=i\), \(\alpha_i=\beta_i=0\), and \(\lambda^{(i)}\) is the partition with column heights \(F_i(t)\), \(1\le t\le n-2i\).

\textbf{Part (i):} The diagrams are nested by Lemma~\ref{lem:nest-diagrams}. For \(1\le t<M\) the end of the east step of \(\pi_{r-1}\) into the line \(u=r-1+t\) has ordinate \(r-1+F_{r-1}(t)\), and the upper bound there is \(n-u-[u<W]\). As \(n-2r+2=M\), it lies weakly below the upper bound exactly when
\[
 F_{r-1}(t)\le M-t-[\,t\le W-r\,],
\]
and these are the column heights of \(D_T\). At \(t=M\) the east step of \(\pi_{r-1}\) enters its sink at ordinate \(r-1\), so \(F_{r-1}(M)=0\) and the bound holds there too. Indeed, the cell order breaks ties by increasing row, so the last diagonal \(t+h=M\) of \(\Delta_M=D_{\binom M2}\) is ordered by increasing \(h\), so its last \(W-r\) cells are those with \(t+h=M\) and \(t\le W-r\), so \(D_T\) consists of the cells with \(t+h\le M-1\) and those with \(t+h=M\) and \(t>W-r\), and for \(1\le t<M\) its column \(t\) has height \(M-t-[\,t\le W-r\,]\). For \(i<r-1\) the bound for \(\pi_i\) on the line \(u=i+t\) exceeds this one by at least \(2(r-1-i)-[i+t<W]+[t\le W-r]>0\), so it follows from \(F_i\le F_{r-1}\). Conversely, given nested partitions in \(D_T\), let \(\pi_i\) have its east step into \(u=i+t\) at ordinate \(i+F_i(t)\). Since \(t\le M-1\le n-2i\) on \(D_T\), these paths end with east steps at their sinks. For \(t\ge M\) the steps of \(\pi_i\) are at ordinate \(i\), and a step that does not end at a sink is at least one unit below the bounding line. On a line \(u=i+t\) with an incoming east step of \(\pi_i\), which includes the source line of \(\pi_{i+1}\), the run of \(\pi_i\) is \([i+F_i(t+1),i+F_i(t)]\) and the bottom of the run of \(\pi_{i+1}\), where its east step to the line \(u=i+1+t\) starts, is \(i+1+F_{i+1}(t)>i+F_i(t)\). So the runs are disjoint and ordered, and the paths form a nest.

\textbf{Part (ii):} Take \(p=1-\varepsilon\) in Part~(2) of the proof of Theorem~\ref{thm:nest-deficit}, with its \(L,A,\xi,\eta\). A pair counts exactly when \(\xi\ge1\), \(\eta-\xi+1+\varepsilon(\xi-1)>0\) and \(\eta-\xi+\varepsilon \xi<1\). As \(\eta-\xi=L-A-2(j-i)\), for small \(\varepsilon\) this says
\[
 A-L+2(j-i)\in\{0,1\},\qquad \xi\ge1,\qquad \xi\ge2\ \text{if}\ A-L+2(j-i)=1 .
\]
That proof also sends each counted pair injectively to a cell \(z\) of \(\lambda^{(\min(i,j))}\). Here \(L\) is the leg of \(z\) in \(\lambda^{(i)}\) and \(A\) its arm in \(\lambda^{(j)}\), since \(\alpha_j=\beta_i=0\). Conversely, let \(z\in\lambda^{(\min(i,j))}\) satisfy \(A-L+2(j-i)\in\{0,1\}\). Then \(z\) is in both diagrams, so both steps exist and \(A,L\ge0\), and
\[
 \begin{array}{lll}
 i\le j\colon & \xi\ge A+1\ge1, & \xi\ge2\ \text{unless}\ i=j,\ A=0,\ \text{and then}\ A-L\ne1,\\
 i>j\colon & A\ge L+2(i-j)\ge2(i-j), & \xi\ge i-j+1\ge2.
 \end{array}
\]
This proves \eqref{eq:square-dinv}, and \(k=\sum_i|\lambda^{(i)}|-\di\) by Theorem~\ref{thm:nest-deficit}.

\textbf{Part (iii):} The size \(H\) satisfies \(\ar(\pi)=H-\sum_i|\lambda^{(i)}|\) by Lemma~\ref{lem:nest-diagrams}, so it suffices to show that the nest \(\pi\) with every \(\lambda^{(i)}=D_T\) has \(a(\pi)=\tau\). Let \(F(t)\) be the column heights of \(D_T\), with \(F(t)=0\) for \(t\ge M\). By (i), on a line \(u\) with an incoming east step of \(\pi_i\), the run of \(\pi_i\) goes from \(i+F(u-i)\) down to \(i+F(u-i+1)\). For \(i\ge1\) its bottom is one unit above the top \((i-1)+F(u-i+1)\) of the run of \(\pi_{i-1}\), also when \(\pi_i\) ends on this line. So every bracket \(Y_i(u)-Y_{i-1}(u)-1\) in the proof of Proposition~\ref{prop:nest-area} is the number of south steps of \(\pi_i\) on the line \(u\). For \(1\le u<r\) the path \(\pi_u\) starts at \((u,e_u+1)\), and the bottom \(u+F(1)\) of its first run is one unit above the top \((u-1)+F(1)\) of \(\pi_{u-1}\), so this run has exactly \(e_u-Y_{u-1}(u)\) south steps. On the other lines no path starts, and since \(e_u=n-u-[u<W]\) and \(F(t)=M-t-[t\le W-r]\) for \(t\le M\), the highest incoming ordinate is the foot:
\[
 (r-1)+F(u-r+1)=n-u-[u<W]=e_u\quad(r\le u\le n-r+1),
\]
while for \(u>n-r+1\) the highest incoming point is the sink \((u,n-u)\) of \(\pi_{n-u}\). Thus every inequality in that proof is an equality, \(a(\pi)=\tau\), \(\ar(\pi)=0\), and \(H=rT\). Finally, given \(T\ge0\), let \(M\ge1\) be least with \(T\le\binom M2\), and take \(W=r+\binom M2-T\) and \(B=r+M-1-(W-r)\). Since \(\binom M2-T\le M-1\), we have \(B\ge r\).
\end{proof}

Through their diagrams, the nests of the dens of Proposition~\ref{prop:square-caps} form a family of regions in the sense of Section~\ref{subsec:rank-setting}. Let \(X\) be the tuples \(\lambda^{(0)}\subseteq\cdots\subseteq\lambda^{(r-1)}\) of deficit \(k\), \(\cH=\{rT:T\ge0\}\), and \(R_{rT}\) the tuples with \(\lambda^{(r-1)}\subseteq D_T\). The first fitting size of a tuple is \(rN(\lambda^{(r-1)})\), as \(\lambda^{(r-1)}\subseteq D_T\) exactly when \(T\ge N(\lambda^{(r-1)})\).

In Figure~\ref{fig:succ}, we see \(P\) applied to both diagrams of the tuple \(((2,1);(2,2,1))\). The image \(((3,1);(4,1,1))\) is again nested, the dinv rises from \(6\) to \(8\), and the deficit \(2\) and the least area \(4\) are kept.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.5mm,y=6.5mm,font=\small,>=Stealth]
\filldraw[fill=sea!30,draw=ink,line width=.45pt] (0,0) rectangle ++(1,1);
\node at (0.5,0.5) {\(1\)};
\filldraw[fill=sea!30,draw=ink,line width=.45pt] (1,0) rectangle ++(1,1);
\node at (1.5,0.5) {\(2\)};
\filldraw[fill=sea!30,draw=ink,line width=.45pt] (0,1) rectangle ++(1,1);
\node at (0.5,1.5) {\(3\)};
\filldraw[fill=pale,draw=sea!75!black,line width=.45pt] (1,1) rectangle ++(1,1);
\node at (1.5,1.5) {\(4\)};
\filldraw[fill=pale,draw=sea!75!black,line width=.45pt] (0,2) rectangle ++(1,1);
\node at (0.5,2.5) {\(5\)};
\filldraw[fill=sea!30,draw=ink,line width=.45pt] (6.2,0) rectangle ++(1,1);
\filldraw[fill=sea!30,draw=ink,line width=.45pt] (7.2,0) rectangle ++(1,1);
\node at (7.7,0.5) {\(1\)};
\filldraw[fill=sea!30,draw=ink,line width=.45pt] (8.2,0) rectangle ++(1,1);
\node at (8.7,0.5) {\(3\)};
\filldraw[fill=pale,draw=sea!75!black,line width=.45pt] (9.2,0) rectangle ++(1,1);
\node at (9.7,0.5) {\(5\)};
\filldraw[fill=sea!30,draw=ink,line width=.45pt] (6.2,1) rectangle ++(1,1);
\node at (6.7,1.5) {\(2\)};
\filldraw[fill=pale,draw=sea!75!black,line width=.45pt] (6.2,2) rectangle ++(1,1);
\node at (6.7,2.5) {\(4\)};
\fill[ink] (6.7,.5) circle (2.4pt);
\draw[->,ink,line width=.8pt] (3.0,1.5)--(5.4,1.5);
\end{tikzpicture}
\caption{The successor on all paths at slope one on \(((2,1);(2,2,1))\). Each numbered cell of \((2,2,1)\) moves to the cell with the same number and the cell \((1,1)\), marked by a dot, is added; the darker cells form \((2,1)\) before the move and \((3,1)\) after it.}\label{fig:succ}
\end{figure}

\begin{theorem}\label{thm:square-successor}
Let \(a=b=1\), and let \(\lambda^{(0)}\subseteq\cdots\subseteq\lambda^{(r-1)}\) be a tuple such that every \(P(\lambda^{(i)})\) is a partition. Then \(P(\lambda^{(0)})\subseteq\cdots\subseteq P(\lambda^{(r-1)})\), the first fitting size rises by \(r\), the dinv rises by \(r\), and the deficit and the least area are kept. The map is injective.
\end{theorem}
\begin{proof}
If \(\kappa\subseteq\kappa'\), then \(\ell(\kappa)\le\ell(\kappa')\) and \(\kappa_h\le\kappa'_h\), so \(P(\kappa)\subseteq P(\kappa')\) by the row formula. By Lemma~\ref{prop:nu} each diagram gains one cell, the map is injective, and \(N(P(\lambda^{(r-1)}))=N(\lambda^{(r-1)})+1\). Once the dinv rises by \(r\), the deficit \(\sum_i|\lambda^{(i)}|-\di\) and the least area \(rN(\lambda^{(r-1)})-k-\di\) are kept.

First we deal with the pairs \(i=j\). By \eqref{eq:square-dinv}, the triples \((i,i,z)\) are the cells of \(\lambda^{(i)}\) with arm minus leg in \(\{0,1\}\), so they count \(\dinv(\lambda^{(i)})\), and \(\dinv(P(\lambda^{(i)}))=\dinv(\lambda^{(i)})+1\) by Lemma~\ref{lem:nu}. So it remains to show that the triples with \(i\ne j\) keep their number.

Let \(i\ne j\), \(m=\min(i,j)\), and \(z=(t,h)\in\lambda^{(m)}\) with
\(t\ge2\). Under \(z\mapsto z'=(t-1,h+1)\), row \(h\) of \(\lambda^{(j)}\) loses
its first cell and column \(t\) of \(\lambda^{(i)}\) gains
a first cell at \((t-1,1)\).
That cell is new for \(t=2\), and otherwise comes from \((1,t-2)\),
since \(t\le\lambda^{(i)}_1\le\ell(\lambda^{(i)})+2\). Hence
\[
 \operatorname{arm}_{P(\lambda^{(j)})}(z')=\operatorname{arm}_{\lambda^{(j)}}(z),\qquad
 \operatorname{leg}_{P(\lambda^{(i)})}(z')=\operatorname{leg}_{\lambda^{(i)}}(z).
\]
This matches the counted triples off the old first column and the new
first row, since \(e_{ij}(z')=e_{ij}(z)\). The remaining change is
the sum over ordered pairs \(i\ne j\) of new triples \((j,i,(s,1))\)
minus old triples \((i,j,(1,h))\).

For the first row and column, fix \(i\ne j\) and put \(\ell_i=\ell(\lambda^{(i)})\), \(\ell_j=\ell(\lambda^{(j)})\), \(\ell_m=\min(\ell_i,\ell_j)\), \(\beta=\ell_i+2i-2j\) and \(\kappa=\lambda^{(j)}\). The old cell \((1,h)\) has arm \(\kappa_h-1\) in \(\kappa\) and leg \(\ell_i-h\) in \(\lambda^{(i)}\), and the new cell \((s,1)\) has arm \(\ell_i+1-s\) in \(P(\lambda^{(i)})\) and leg \(\kappa'_{s+1}\) in \(P(\kappa)\), so \(e_{ij}((1,h))=\kappa_h+h-1-\beta\) and \(e_{ji}((s,1))=\beta+1-(\kappa'_{s+1}+s)\), and the old and the new triples are
\[
 \#\{1\le h\le\ell_m:\ \kappa_h+h-1\in\{\beta,\beta+1\}\},\qquad
 \#\{1\le s\le\ell_m+1:\ \kappa'_{s+1}+s\in\{\beta,\beta+1\}\}.
\]
Let \(\Gamma\) go from \((0,\ell_j)\) along the outer boundary of \(\kappa\) to \((\kappa_1,0)\) and along the axis to \((\ell_j+2,0)\), and give \((u,y)\) the rank \(u+y\). Its south step in row \(h\) ends at rank \(\kappa_h+h-1\), and its east step from \(u=s\) starts at rank \(\kappa'_{s+1}+s\). East steps raise the rank by one and south steps lower it by one, so if \(E_R\) east steps start at rank \(R\) and \(S_R\) south steps end there, Lemma~\ref{lem:crossings} for the ranks of \(\Gamma\), from \(\ell_j\) to \(\ell_j+2\), at the level \(R+\frac12\) gives
\[
 E_R-S_R=[\ell_j+2>R]-[\ell_j>R].
\]

\textbf{Case \(\ell_m=\ell_j\).} Here \(h\) runs over all south steps of \(\Gamma\), one in each row of \(\kappa\), and \(s\) over all its east steps except the first, which starts at rank \(\ell_j\). So the difference for \((i,j)\) is
\[
 \sum_{R\in\{\beta,\beta+1\}}\bigl([\ell_j+2>R]-[\ell_j>R]-[R=\ell_j]\bigr)=[\beta\in\{\ell_j,\ell_j+1\}]=0,
\]
since \(\beta\ge\ell_j+2\) for \(i>j\) and \(\beta\le\ell_j-2\) for \(i<j\).

\textbf{Case \(\ell_m<\ell_j\).} Then \(m=i<j\) and \(R\le\beta+1\le\ell_i-1\). A south step ending at rank \(R\) has lower ordinate at most \(\ell_i-1\), and an east step starting at rank \(R\) starts at \(1\le s\le\ell_i-1\), as its rank \(\kappa'_{s+1}+s\) is at least \(s\) and the first east step starts at rank \(\ell_j>R\). So the two counts are the sums of \(S_R\) and of \(E_R\) over \(R\in\{\beta,\beta+1\}\), and for each \(R\) the difference is
\[
 [\ell_j+2>R]-[\ell_j>R]=0 .
\]
Hence the triples with \(i\ne j\) keep their number, and the dinv rises by \(r\).
\end{proof}

\subsection{The count and chains of step \(r\)}\label{subsec:square-stride}

\begin{proposition}\label{prop:square-count}
Let \(r\ge1\), \(k\ge0\) and \(T\ge0\). The number of tuples \(\lambda^{(0)}\subseteq\cdots\subseteq\lambda^{(r-1)}\subseteq D_T\) of deficit \(k\) and dinv \(j\) equals the number of such tuples of deficit \(k\) and dinv \(rT-k-j\).
\end{proposition}

By Proposition~\ref{prop:square-caps} these tuples are the nests of an LW den of size \(H=rT\), with area \(rT-\sum_i|\lambda^{(i)}|=H-k-\di\), so the equality is the symmetry in an LW den, Corollary~\ref{cor:capcount} (Appendix~\ref{app:den-count}).

\begin{corollary}\label{cor:square-stride}
Let \(a=b=1\), \(r\ge1\) and \(k\ge0\). The tuples of deficit \(k\) are the disjoint union of chains of step \(r\) that contain every arrow of Theorem~\ref{thm:square-successor}, each a finite sequence of local chains whose last one is infinite, with an involution \(C\mapsto C^*\) such that \(C\) and \(C^*\) are opposite in every cap \(D_T\).
\end{corollary}
\begin{proof}
The regions \(R_{rT}\) are finite and increasing with union \(X\), \(\di\le rT-k\) on \(R_{rT}\) by Proposition~\ref{prop:nest-area}, and the count is symmetric in every \(R_{rT}\) by Proposition~\ref{prop:square-count}. Since the map of Theorem~\ref{thm:square-successor} is a partial successor of step \(r\), we may apply Theorem~\ref{thm:rank-reflect} with \(d=r\) and \(H_0=0\).
\end{proof}

\subsection{An example with two paths}\label{subsec:nest-example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.6mm,y=4.6mm,font=\small]
\begin{scope}
\draw[gray!35,line width=.3pt] (0,0) grid[xstep=1,ystep=1] (7,7);
\draw[gray!70,dashed] (0,7)--(7,0);
\filldraw[fill=pale,draw=sea!75!black,line width=.45pt] (0,0) rectangle (1,1);
\foreach \y in {1,2,3} \filldraw[fill=sea!22,draw=ink,line width=.45pt] (1,\y) rectangle ++(1,1);
\draw[sea!75!black,line width=1.1pt] (0,7)--(0,1)--(1,1)--(1,0)--(7,0);
\draw[ink,line width=1.1pt] (1,6)--(1,4)--(2,4)--(2,1)--(6,1);
\end{scope}
\draw[->,>=Stealth,ink,line width=.8pt] (7.5,3.5)--(9.1,3.5);
\begin{scope}[xshift=4.6cm]
\draw[gray!35,line width=.3pt] (0,0) grid[xstep=1,ystep=1] (7,7);
\draw[gray!70,dashed] (0,7)--(7,0);
\foreach \x in {0,1} \filldraw[fill=pale,draw=sea!75!black,line width=.45pt] (\x,0) rectangle ++(1,1);
\foreach \x in {1,2,3,4} \filldraw[fill=sea!22,draw=ink,line width=.45pt] (\x,1) rectangle ++(1,1);
\draw[sea!75!black,line width=1.1pt] (0,7)--(0,1)--(2,1)--(2,0)--(7,0);
\draw[ink,line width=1.1pt] (1,6)--(1,2)--(5,2)--(5,1)--(6,1);
\end{scope}
\begin{scope}[xshift=9.6cm,x=4.3mm,y=4.3mm]
\draw[gray!25,line width=.3pt] (0,0) grid[xstep=1,ystep=1] (11,9);
\draw[->,gray!70] (0,0)--(11.7,0) node[right] {\(j\)};
\draw[->,gray!70] (0,0)--(0,9.7) node[above] {\(s\)};
\draw[gray!70,dashed] (0,0)--(9,9);
\draw[gray!70,densely dotted,line width=.7pt] (1,9)--(10,0);
\draw[ink,line width=1pt] (2,8)--(4,8);
\draw[ink,line width=1pt,->] (6,4)--(11.6,4);
\foreach \p in {(2,8),(4,8),(6,4),(8,4),(10,4)} \fill[ink] \p circle (2.6pt);
\draw[ink,line width=.6pt] (6,8) circle (2.8pt);
\draw[->,ink,line width=.7pt] (4.2,7.7) to[out=-70,in=120] (5.85,4.3);
\draw[sea,line width=1pt] (4,6)--(6,6);
\draw[sea,line width=1pt,->] (8,2)--(11.6,2);
\foreach \p in {(4,6),(6,6),(8,2),(10,2)} \fill[sea] \p circle (2.6pt);
\draw[sea,line width=.6pt] (8,6) circle (2.8pt);
\draw[->,sea,line width=.7pt] (6.2,5.7) to[out=-70,in=120] (7.85,2.3);
\node[above,ink] at (3,8.1) {\(C\)};
\node[below,sea] at (5,5.9) {\(C^*\)};
\end{scope}
\end{tikzpicture}
\caption{Left: the successor on a nest in the LW den of \((2^6)\) at slope one. Right: a chain \(C\) of deficit \(2\) and its partner \(C^*\), each member at its dinv \(j\) and least area \(s\). The open circles are the sites of the ends; the curved arrows are the joins. The dotted line \(j+s=10\) bounds the members in the cap of size \(12\).}\label{fig:intro}
\end{figure}

\begin{example}\label{ex:nest}
We follow two nested paths at slope one, \(r=2\), through the constructions of Section~\ref{sec:local} (Figure~\ref{fig:intro}).

\emph{The successor.} By the row formula \(P((1))=(2)\) and \(P((1,1,1))=(4)\), so the successor sends the nest \(((1);(1,1,1))\) of Figure~\ref{fig:intro} to \(((2);(4))\). The dinv rises from \(2\) to \(4\), the deficit \(2\) and the least area \(8\) are kept, and the first cap moves from \(D_6\) to \(D_7\).

\emph{Local chains.} At deficit \(2\) we follow the local chains
\[
\begin{aligned}
 L_1&=\bigl(((1);(1,1,1)),\ ((2);(4))\bigr),\qquad
 L_2=\bigl(((1,1,1);(1,1,1)),\ ((4);(4))\bigr),\\
 L_3&=\bigl(((2,1,1);(2,1,1)),\ ((4,1);(4,1)),\ ((3,3);(3,3)),\ \ldots\bigr),\\
 L_4&=\bigl(((2,1,1);(3,2,1)),\ ((4,1);(4,2,1)),\ ((3,3);(4,3,1)),\ \ldots\bigr),
\end{aligned}
\]
with heads at the sites \((2,8)\), \((4,6)\), \((6,4)\) and \((8,2)\). Every step is an arrow of the successor. Since \((2,1,1)=\TI((1,1))\) is the first member of \(\tail((1,1))\) and \((3,2,1)=\Delta_4=D_6\), with \(P(D_v)=D_{v+1}\), the successor is defined on each diagram at every step of \(L_3\) and \(L_4\), and both are infinite. At step \(2\) an end of dinv \(q\) and least area \(s\) lies at the site \((q+2,s)\), so the ends of \(L_1\) and \(L_2\), of dinvs \(4\) and \(6\) and least areas \(8\) and \(6\), lie at \((6,8)\) and \((8,6)\). At \((6,8)\) the left side has the three nests \(((2);(4))\), \(((1);(4,1))\) and \(((\,);(4,1,1))\), the successor sends the last two onto the two nests \(((2);(3,3))\) and \(((1);(4,3))\) of the right side, and \(P((4))\) is not a partition, so \(((2);(4))\) is an end. At \((8,6)\) the successor sends three of the four nests on the left onto the three on the right, and \(((4);(4))\) is an end. These two ends, the open circles of Figure~\ref{fig:intro}, are the only ends at their sites, so \(\zT\) maps one to the other and \(\zT L_1=L_2\).

\emph{Heads.} The sites \((2,8)\) and \((8,2)\) carry two heads each, and \((4,6)\) and \((6,4)\) three each. The tree rule of Section~\ref{subsec:nest-tree} exchanges \(L_2\) with \(L_3\) and \(L_1\) with \(L_4\) (Example~\ref{ex:tree-two}).

\emph{Global chains.} The end of \(L_1\) is followed by \(\zH\zT L_1=\zH L_2=L_3\). So the chain \(C\) of Figure~\ref{fig:intro} is
\[
 C=\bigl(((1);(1,1,1)),\ ((2);(4)),\ ((2,1,1);(2,1,1)),\ ((4,1);(4,1)),\ ((3,3);(3,3)),\ \ldots\bigr),
\]
of dinvs \(2,4,6,8,10,\ldots\). Its partner is \(C^*=(\zH L_3,\zH L_1)=(L_2,L_4)\),
\[
 C^*=\bigl(((1,1,1);(1,1,1)),\ ((4);(4)),\ ((2,1,1);(3,2,1)),\ ((4,1);(4,2,1)),\ \ldots\bigr).
\]
Across the join the first cap drops from \(D_7\) to \(D_6\), that is, the first fitting size drops by \(2=d(\#\zT L_1-1)\) as in \eqref{eq:rank-joinsize}, where \(d=2\) is the step and \(\#\zT L_1=2\) is the number of members of \(\zT L_1=L_2\). In the cap of size \(12\) the members of \(C\) have dinvs \(2,6\) and those of \(C^*\) have \(4,8\), exchanged by \(j\mapsto10-j\).
\end{example}

\subsection{The tree rule at slope one}\label{subsec:nest-tree}
\begin{lemma}\label{lem:nest-delete}
Let \(a=b=1\), and let \(\lambda^{(0)}\subseteq\cdots\subseteq\lambda^{(r-1)}\) be a tuple with \(\lambda^{(r-1)}\ne\zz\). Let \(z\) be the last cell of \(\lambda^{(r-1)}\) in the cell order, and delete \(z\) from every \(\lambda^{(i)}\) that contains it. The result is a nested tuple, and its deficit is at most the deficit of the original tuple.
\end{lemma}
\begin{proof}
Let \(z=(t_0,h_0)\) and \(M=t_0+h_0\). By nesting, the diagrams containing \(z\) are the \(\lambda^{(i)}\) with \(i\) in an interval \(I=\{i_0,\ldots,r-1\}\), and \(z\) is a removable corner of each, since the cells to its right and above it come later in the cell order and are not in \(\lambda^{(r-1)}\). So the result is nested and loses \(|I|\) cells, and by \eqref{eq:square-dinv} it suffices to show the dinv drops by at most \(|I|\). At \(z\) all arms and legs are zero, so \(e_{ij}(z)=2(j-i)\) and the counted triples at \(z\) are the \(|I|\) triples \((i,i,z)\), \(i\in I\). Nothing changes outside row \(h_0\) and column \(t_0\). At their other cells we inject the counted triples before the deletion into those after it.

First let \(z'=(t,h_0)\) with \(t<t_0\). The deletion lowers the arm at \(z'\) in \(\lambda^{(j)}\) by one for \(j\in I\), and these arms were all equal to \(t_0-t\). Triples with \(j\notin I\) are kept; for \(j\in I\) the injection is
\[
 \begin{array}{lll}
 e_{ij}(z')=1\colon & (i,j,z')\mapsto(i,j,z'), & \text{now of value }0,\\
 e_{ij}(z')=0,\ j<r-1\colon & (i,j,z')\mapsto(i,j+1,z'), & e_{i,j+1}(z')\ \text{was }2,\ \text{now }1.
 \end{array}
\]
The new values zero and one keep the images apart. There is no counted triple with \(e_{i,r-1}(z')=0\): as the arm in \(\lambda^{(r-1)}\) is \(t_0-t\), the leg of \(z'\) in \(\lambda^{(i)}\) would be \(t_0-t+2(r-1-i)\), so the column \(t\) of \(\lambda^{(i)}\) would end in row \(h_0+t_0-t+2(r-1-i)\), at a cell of weight \(M+2(r-1-i)\). For \(i<r-1\) this weight exceeds \(M\), and for \(i=r-1\) the cell has weight \(M\) and a row index larger than \(h_0\). In both cases it comes after \(z\), the last cell of \(\lambda^{(r-1)}\supseteq\lambda^{(i)}\), which is impossible.

Next let \(z''=(t_0,h)\) with \(h<h_0\). The deletion lowers the leg at \(z''\) in \(\lambda^{(i)}\) by one for \(i\in I\), and these legs were all equal to \(h_0-h\). Triples with \(i\notin I\) are kept; for \(i\in I\) the injection is
\[
 \begin{array}{lll}
 e_{ij}(z'')=0\colon & (i,j,z'')\mapsto(i,j,z''), & \text{now of value }1,\\
 e_{ij}(z'')=1,\ i<r-1\colon & (i,j,z'')\mapsto(i+1,j,z''), & e_{i+1,j}(z'')\ \text{was }{-1},\ \text{now }0.
 \end{array}
\]
The new values one and zero distinguish the two image classes. There is no counted triple with \(e_{r-1,j}(z'')=1\): then the arm of \(z''\) in \(\lambda^{(j)}\) would be \(h_0-h+1+2(r-1-j)\), so the row \(h\) of \(\lambda^{(j)}\) would end at a cell of weight \(M+1+2(r-1-j)>M\), after \(z\). So the dinv drops by at most \(|I|\).
\end{proof}

The deficit need not drop: the last cell of \(((1,1);(3,1))\) lies only in \((3,1)\), deleting it gives \(((1,1);(2,1))\), and both have deficit one. In a cap \(D_T\), joining each nonempty tuple to the tuple obtained by this deletion, its parent, makes the tuples a tree with root the empty tuple, as each deletion removes cells. By Lemma~\ref{lem:nest-delete} the deficit does not rise towards the root, and the root has deficit zero.

\begin{lemma}\label{lem:tree-matching}
Let two finite lists of labels be placed at vertices of a finite
rooted tree. Process children before parents. At each vertex pair
as many labels from the two lists as possible, in fixed orders, and
pass the unpaired labels to the parent. If the lists have equal
size, every label is paired. In any case every label of the smaller list is paired.
Two labels that are paired meet at the first common vertex of
their paths to the root.
\end{lemma}
\begin{proof}
If a vertex holds \(m\) labels of the first list and \(m'\) of the second, its own and those passed up, it forms \(\min(m,m')\) pairs and passes up the other \(|m-m'|\), all from one list. So pairing keeps the difference \(m-m'\), and the remainder at the root is the excess on the larger side. If two labels paired at a vertex had a common vertex below it on their paths, that
vertex would have passed up both, one from each list, which is impossible.
\end{proof}

\begin{proposition}\label{prop:nest-tree}
Let \(a=b=1\), \(r\ge1\) and \(k\ge0\), and fix the matchings at the sites (Section~\ref{subsec:local}). For two reflected sites \((j,s)\) and \((s,j)\) with \(j\ne s\), the heads at both sites lie in one cap \(D_T\), with \(rT=k+j+s\). For \(k>0\) send each head to its first ancestor in the tree of \(D_T\) of deficit less than \(k\), and for \(k=0\) to itself. Pair the heads by Lemma~\ref{lem:tree-matching}, ordering tuples
lexicographically at each vertex. Do the same for the ends, in \(D_{T-1}\), and use the identity at \((s,s)\). This gives a head reflection and an end reflection. For \(k>0\) and \(j\ne s\), the meeting vertex is a common ancestor of the two first ancestors of deficit less than \(k\). As the deficit does not rise towards the root (Lemma~\ref{lem:nest-delete}), its deficit is less than \(k\).
\end{proposition}
\begin{proof}
A head at \((j,s)\) first fits in \(D_T\) with \(rT=k+j+s\), and so does a head at \((s,j)\); an end at either site first fits in \(D_{T-1}\). For \(k>0\) the first ancestor of deficit less than \(k\) exists
because the root has deficit zero. The two lists are the heads at the two sites, of equal size
by Proposition~\ref{prop:square-count} and
Lemma~\ref{lem:endpoint-count}, so Lemma~\ref{lem:tree-matching}
pairs every label. Exchanging the two sites exchanges the two lists, and as each vertex pairs their \(i\)th labels in the lexicographic order, it gives the same pairs, so sending each head or end to its partner is an involution.
\end{proof}

\begin{example}\label{ex:tree-two}
We return to the two paths of Example~\ref{ex:nest}. In Figure~\ref{fig:tree}, we see the six heads at \((4,6)\) and \((6,4)\), all in \(D_6\), on their paths to the root. Four of them are paired at the shaded tuples \(((1);(2))\) and \(((2);(2))\). The other two, \(((1,1,1);(1,1,1))\) of \(L_2\) and \(((2,1,1);(2,1,1))\) of \(L_3\), meet at \(((1);(1))\), so \(\zH L_2=L_3\). In the same way \(\zH L_1=L_4\), and the remaining heads at \((2,8)\) and \((8,2)\) meet at the root.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\scriptsize]
\draw[gray!60,line width=.5pt] (0.00,3.30)--(0.00,2.64);
\draw[gray!60,line width=.5pt] (0.00,2.64)--(0.00,1.98);
\draw[gray!60,line width=.5pt] (0.00,1.98)--(1.25,1.32);
\draw[gray!60,line width=.5pt] (1.25,1.32)--(6.88,0.66);
\draw[gray!60,line width=.5pt] (6.88,0.66)--(6.88,0.00);
\draw[gray!60,line width=.5pt] (5.00,2.64)--(5.00,1.98);
\draw[gray!60,line width=.5pt] (5.00,1.98)--(6.88,1.32);
\draw[gray!60,line width=.5pt] (6.88,1.32)--(6.88,0.66);
\draw[gray!60,line width=.5pt] (12.50,1.98)--(12.50,1.32);
\draw[gray!60,line width=.5pt] (12.50,1.32)--(6.88,0.66);
\draw[gray!60,line width=.5pt] (2.50,3.30)--(2.50,2.64);
\draw[gray!60,line width=.5pt] (2.50,2.64)--(2.50,1.98);
\draw[gray!60,line width=.5pt] (2.50,1.98)--(1.25,1.32);
\draw[gray!60,line width=.5pt] (7.50,3.30)--(7.50,2.64);
\draw[gray!60,line width=.5pt] (7.50,2.64)--(8.75,1.98);
\draw[gray!60,line width=.5pt] (8.75,1.98)--(6.88,1.32);
\draw[gray!60,line width=.5pt] (10.00,2.64)--(8.75,1.98);
\node[fill=white,inner sep=1.5pt] at (2.50,1.98) {\(((1,1);(2,1))\)};
\node[fill=white,inner sep=1.5pt] at (0.00,2.64) {\(((1);(2,2))\)};
\node[fill=white,inner sep=1.5pt] at (5.00,1.98) {\(((2);(2,1))\)};
\node[fill=white,inner sep=1.5pt] at (12.50,1.32) {\(((1,1);(1,1))\)};
\node[fill=white,inner sep=1.5pt] at (6.88,0.00) {\(((\,);(\,))\)};
\node[fill=white,inner sep=1.5pt] at (7.50,2.64) {\(((2,1);(2,2))\)};
\node[fill=pale,draw=sea!75!black,rounded corners=2pt] at (6.88,0.66) {\(((1);(1))\)};
\node[draw=sea,line width=.7pt,fill=white,rounded corners=2pt] at (12.50,1.98) {\(((1,1,1);(1,1,1))\)};
\node[draw=ink,line width=.7pt,densely dashed,fill=white,rounded corners=2pt] at (10.00,2.64) {\(((2,1,1);(2,1,1))\)};
\node[fill=white,inner sep=1.5pt] at (8.75,1.98) {\(((2,1);(2,1))\)};
\node[draw=sea,line width=.7pt,fill=white,rounded corners=2pt] at (5.00,2.64) {\(((2);(2,1,1))\)};
\node[draw=ink,line width=.7pt,densely dashed,fill=white,rounded corners=2pt] at (2.50,3.30) {\(((1,1,1);(3,1,1))\)};
\node[fill=white,inner sep=1.5pt] at (2.50,2.64) {\(((1,1);(3,1))\)};
\node[fill=pale,draw=sea!75!black,rounded corners=2pt] at (1.25,1.32) {\(((1);(2))\)};
\node[fill=pale,draw=sea!75!black,rounded corners=2pt] at (6.88,1.32) {\(((2);(2))\)};
\node[draw=sea,line width=.7pt,fill=white,rounded corners=2pt] at (0.00,3.30) {\(((1);(2,2,1))\)};
\node[fill=white,inner sep=1.5pt] at (0.00,1.98) {\(((1);(2,1))\)};
\node[draw=ink,line width=.7pt,densely dashed,fill=white,rounded corners=2pt] at (7.50,3.30) {\(((2,1);(2,2,1))\)};
\end{tikzpicture}
\caption{The tree of \(D_6\) for two paths near its root, on the paths of the heads at the sites \((4,6)\) (solid frames) and \((6,4)\) (dashed frames) of Example~\ref{ex:tree-two}. Each edge deletes the last cell of the second diagram from every diagram that contains it, and two paired heads first meet at a shaded tuple.}\label{fig:tree}
\end{figure}

\section{Chains with consecutive dinv}\label{sec:square}

\subsection{Matching by rank}\label{subsec:rank-theorem}\label{sec:rank}
To obtain chains of step one we use that consecutive \(\dinv\) classes have nondecreasing sizes, and the argument applies to any family of regions as in Section~\ref{subsec:rank-setting}.

\begin{theorem}\label{thm:rank}
Suppose that the count is symmetric in every \(R_H\) and that every \(X_j\) is finite. Let \(d\ge1\). The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The set \(X\) is the disjoint union of infinite chains of step \(d\), with an involution \(C\mapsto C^*\) on these chains such that \(C\) and \(C^*\) are opposite.
\item \(|X_j|\le|X_{j+d}|\) for every \(j\ge0\), and all sizes \(H\in\cH\) with \(R_H\ne\zz\) are congruent modulo \(d\).
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{(ii) implies (i).} For each \(j\), list \(X_j\) as \(x_{j,1},x_{j,2},\ldots\) in weakly increasing order of \(N\), breaking ties in any fixed way. Since \(x\in R_H\) exactly when \(N(x)\le H\),
\begin{equation}\label{eq:rank-prefix}
 X_j\cap R_H=\{x_{j,\ell}:1\le\ell\le|X_j\cap R_H|\}.
\end{equation}
For a residue \(u\) modulo \(d\) and \(\ell\ge1\), let \(C_{u,\ell}\) list the elements \(x_{j,\ell}\) with \(j\equiv u\pmod d\) and \(|X_j|\ge\ell\), in increasing order of \(j\). By (ii),
\[
 \ell\le|X_j|\le|X_{j+d}|\le|X_{j+2d}|\le\cdots,
\]
so every nonempty \(C_{u,\ell}\) is an infinite chain of step \(d\), and these chains cover \(X\) disjointly. If \(X=\zz\) there is nothing more to prove. Otherwise fix a size \(H_0\) with \(R_{H_0}\ne\zz\), let \(u^*\) be the residue of \(H_0-k-u\), and put \(C_{u,\ell}^*=C_{u^*,\ell}\). Since \(H_0-k-u^*\equiv u\), this is an involution once \(C_{u^*,\ell}\) is nonempty whenever \(C_{u,\ell}\) is. Now let \(H\in\cH\) with \(R_H\ne\zz\), so that \(H\equiv H_0\pmod d\) by (ii), and let \(j\equiv u\), so that \(H-k-j\equiv u^*\). By \eqref{eq:rank-prefix} and \eqref{eq:regional},
\[
 x_{j,\ell}\in R_H\iff\ell\le|X_j\cap R_H|=|X_{H-k-j}\cap R_H|\iff x_{H-k-j,\ell}\in R_H ,
\]
where a membership is false for a list entry that does not exist.
As every \(x_{j,\ell}\) lies in some \(R_H\), this shows that \(C_{u^*,\ell}\) is nonempty whenever \(C_{u,\ell}\) is. For \(j\not\equiv u\), \(C_{u,\ell}\) has no member of dinv \(j\) and \(C_{u^*,\ell}\) none of dinv \(H-k-j\), and if \(R_H=\zz\) neither chain has a member in it. Hence \(C_{u,\ell}\) and \(C_{u^*,\ell}\) are opposite, and for \(d=1\) we have \(u=u^*=0\).

\textbf{(i) implies (ii).} Every chain is infinite, so sending each element to the next member of its chain maps \(X_j\) injectively into \(X_{j+d}\). Let \(H<K\) be sizes with \(R_H\ne\zz\ne R_K\), choose \(x\in R_H\subseteq R_K\), let \(j=\di(x)\), and let \(C\) be its chain. As \(x\in R_H\subseteq R_K\) and \(C^*\) is opposite to \(C\), \(C^*\) has members of dinv \(H-k-j\) and \(K-k-j\), and as its dinvs rise by \(d\) from member to member, their difference \(K-H\) is a multiple of \(d\).
\end{proof}

In Figure~\ref{fig:rank}, we see the proof for \(d=1\) on a family with \(|X_j|=j\) and \(k=1\). Column \(j\) lists \(X_j\) from the bottom, and the chains are the rows.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=7mm,y=5.6mm,font=\small]
\foreach \l in {1,...,9} \draw[gray!45,line width=.5pt] (\l,\l)--(9.45,\l);
\foreach \j in {1,...,9}{\foreach \l in {1,...,\j}{\fill[gray!55] (\j,\l) circle (1.5pt);}}
\foreach \p in {(1,1),(2,1),(2,2),(3,1),(3,2),(3,3),(4,1),(4,2),(4,3),(5,1),(5,2),(5,3),(6,1),(6,2),(6,3),(7,1),(7,2),(8,1)}
 \fill[sea] \p circle (2.6pt);
\draw[ink,dashed] (4.5,.4)--(4.5,9.5);
\foreach \j in {1,...,9} \node[below] at (\j,.45) {\(\j\)};
\node[below] at (0.2,.45) {\(j\)};
\foreach \l in {1,...,9} \node[left] at (.55,\l) {\(\l\)};
\node[left] at (.55,9.9) {\(\ell\)};
\end{tikzpicture}
\caption{Matching by rank when \(|X_j|=j\) and \(k=1\). The large dots are \(R_{10}\). In every column they form an initial part, and columns \(j\) and \(9-j\) have equally many.}\label{fig:rank}
\end{figure}

\subsection{Counts that do not decrease}\label{sec:square-unit}

Throughout, \(a=b=1\), and \(X\), \(\cH=\{rT:T\ge0\}\) and \(R_{rT}\) are as before Theorem~\ref{thm:square-successor}; by the \emph{cap} \(D_T\) we mean the set \(R_{rT}\) of tuples in \(D_T\).

\begin{lemma}\label{lem:component-deficit}
If a tuple \(\lambda^{(0)}\subseteq\cdots\subseteq\lambda^{(r-1)}\) has deficit \(k\), then \(k(\lambda^{(i)})\le k\) for every \(i\).
\end{lemma}
\begin{proof}
For a cell \(z\) let \(n_z\) be the number of layers containing \(z\), and \(m_z\) the number of triples \((i,j,z)\) counted in \eqref{eq:square-dinv}. By the proof of Proposition~\ref{prop:square-caps}(ii) these triples are the pairs of Theorem~\ref{thm:nest-deficit} at \(z\), so they form an order-preserving partial matching between the east layers \(i\) and the south layers \(j\). Hence
\[
 k=\sum_i|\lambda^{(i)}|-\di=\sum_z\,(n_z-m_z),\qquad n_z-m_z\ge0 .
\]
Indeed, the layers containing \(z\) form an interval \(I\) ending at \(r-1\), and a counted triple \((i',j',z)\) has \(i',j'\in I\). Let \(z\in\lambda^{(i)}\) have an uncounted hook in \(\lambda^{(i)}\), that is, \(e_{ii}(z)\notin\{0,1\}\). If \(m_z=n_z\), the matching is an increasing bijection from \(I\) to itself, hence the identity, and as \(i\in I\) it contains \((i,i,z)\), which is not counted. Hence \(n_z-m_z\ge1\) at every such cell, and as \(k(\lambda^{(i)})\) counts these cells,
\[
 k(\lambda^{(i)})\le\sum\nolimits_{z\in\lambda^{(i)}}(n_z-m_z)\le k. \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:corner-local}
Fix a positive rational slope and integers \(H,g,k\ge0\) such that the last \(g+k\) cells of \(D_H\) lie in distinct rows and in distinct columns. If \(\lambda\subseteq D_H\) misses \(g\) cells of \(D_H\) and \(k(\lambda)\le k\), then all its missing cells are among these last \(g+k\) cells.
\end{lemma}
\begin{proof}
Let a missing cell \(z\) precede the last \(g+k\) cells. At most \(g-1\) of these are missing, so at least \(k+1\) are occupied. By Lemma~\ref{lem:witness} each of them, say \(y\), is incomparable with \(z\), and their northwest intersection is an occupied cell with an uncounted hook. If \(y\) is above \(z\), this cell is in the column of \(z\) and the row of \(y\), and otherwise in the row of \(z\) and the column of \(y\). The cells of each of the two kinds are distinct, as the last \(g+k\) cells have distinct rows and columns, and the kinds are disjoint, the first above \(z\) and the second to its left. So they give at least \(k+1\) cells with uncounted hooks, and as \(k(\lambda)\) counts such cells,
\[
 k+1\le k(\lambda)\le k. \qedhere
\]
\end{proof}

At slope one \(D_T\) with \(T=\binom M2\) is \(\Delta_M\), and its last \(M-1\) cells are its corners \((t,M-t)\), in distinct rows and columns. For a list \(u=(u_1,\ldots,u_{M-1})\) with entries in \(\{0,\ldots,r\}\), let \(\lambda^{(i)}(u)\) be \(D_T\) without the corners \((t,M-t)\) with \(i<u_t\). An \emph{increasing pair} of \(u\) is a pair \(t<t'\) with \(u_t<u_{t'}\).

\begin{proposition}\label{prop:corner-lists}
Let \(a=b=1\), \(M\ge2\) and \(T=\binom M2\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every list \(u\), the tuple \(\lambda^{(0)}(u)\subseteq\cdots\subseteq\lambda^{(r-1)}(u)\) lies in \(D_T\), its area in \(D_T\) is \(u_1+\cdots+u_{M-1}\), and its deficit is the number of increasing pairs of \(u\).
\item Every tuple in \(D_T\) of area \(g\) and deficit \(k\) with \(g+k\le M-1\) is the tuple of a list.
\end{enumerate}
\end{proposition}
\begin{proof}
\textbf{Part (i):} Removing corners of a staircase leaves a partition, and the lower layers miss more corners, so the tuple is nested. Its area is \(rT-\sum_i|\lambda^{(i)}(u)|=\sum_tu_t\). We count the triples of \eqref{eq:square-dinv} cell by cell. A corner \((t,M-t)\) lies in the layers \(i\ge u_t\), with arm and leg zero there, so \(e_{ij}=2(j-i)\) and exactly the \(r-u_t\) diagonal triples count. Every other cell of \(D_T\) is \(z=(t,M-t')\) for a unique pair \(t<t'\), and it lies in all layers. Since row \(M-t'\) of \(D_T\) ends at the corner \((t',M-t')\) and column \(t\) at \((t,M-t)\) (see the dot in Figure~\ref{fig:corner-lists}),
\begin{gather*}
 \operatorname{arm}_{\lambda^{(j)}}(z)=t'-t-[j<u_{t'}],\qquad
 \operatorname{leg}_{\lambda^{(i)}}(z)=t'-t-[i<u_t],\\
 e_{ij}(z)=[i<u_t]-[j<u_{t'}]+2(j-i),\qquad e_{ij}(z)\le-1\ \ (i>j),\qquad e_{ij}(z)\ge3\ \ (j\ge i+2),\\
 e_{ii}(z)=-1\iff u_t\le i<u_{t'},\qquad e_{i,i+1}(z)=1\iff u_t\le i<u_{t'}-1 .
\end{gather*}
As no other triple counts, the number of triples counted at \(z\) is
\[
 r\quad(u_t\ge u_{t'}),\qquad \bigl(r-(u_{t'}-u_t)\bigr)+(u_{t'}-u_t-1)=r-1\quad(u_t<u_{t'}),
\]
and \(z\) loses one triple exactly when \((t,t')\) is an increasing pair. As corners lose none, with \(n_z=m_z=r-u_t\), \(k=\sum_z(n_z-m_z)\) (proof of Lemma~\ref{lem:component-deficit}) is the number of increasing pairs.

\textbf{Part (ii):} Let layer \(i\) miss \(g_i\le\sum_lg_l=g\) cells of \(D_T\). By Lemma~\ref{lem:component-deficit}, \(g_i+k(\lambda^{(i)})\le g+k\le M-1\), so the last \(g_i+k(\lambda^{(i)})\) cells of \(D_T\) are corners, and by Lemma~\ref{lem:corner-local} every missing cell of \(\lambda^{(i)}\) is a corner. As the layers are nested, the layers missing a corner are the bottom ones, so the tuple is that of \(u\), where \(u_t\) counts the layers missing the corner in column \(t\).
\end{proof}

In Figure~\ref{fig:corner-lists}, we see the tuple of the list \(u=(2,0,1,0)\) for \(r=2\) and \(M=5\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.2mm,y=6.2mm,font=\small]
\foreach \c/\hh in {1/4,2/3,3/2,4/1}{\foreach \y in {1,...,\hh}{\draw[gray!65,line width=.35pt] (\c-1,\y-1) rectangle ++(1,1);}}
\foreach \c/\hh in {1/3,2/3,3/1,4/1}{\foreach \y in {1,...,\hh}{\filldraw[fill=pale,draw=sea!75!black,line width=.45pt] (\c-1,\y-1) rectangle ++(1,1);}}
\fill[ink] (1.5,1.5) circle (2.4pt);
\foreach \t/\u in {1/2,2/0,3/1,4/0} \node[below] at (\t-.5,-.1) {\(\u\)};
\node[below] at (2,-1.05) {\(\lambda^{(0)}\)};
\begin{scope}[xshift=4.2cm]
\foreach \c/\hh in {1/4,2/3,3/2,4/1}{\foreach \y in {1,...,\hh}{\draw[gray!65,line width=.35pt] (\c-1,\y-1) rectangle ++(1,1);}}
\foreach \c/\hh in {1/3,2/3,3/2,4/1}{\foreach \y in {1,...,\hh}{\filldraw[fill=sea!22,draw=ink,line width=.45pt] (\c-1,\y-1) rectangle ++(1,1);}}
\fill[ink] (1.5,1.5) circle (2.4pt);
\foreach \t/\u in {1/2,2/0,3/1,4/0} \node[below] at (\t-.5,-.1) {\(\u\)};
\node[below] at (2,-1.05) {\(\lambda^{(1)}\)};
\end{scope}
\end{tikzpicture}
\caption{The tuple of \(u=(2,0,1,0)\) in \(D_{10}\), with \(u_t\) under column \(t\). The open cells are the missing corners. The area is \(3\), the deficit is \(1\), and the dot marks the cell in column \(t=2\) and row \(M-t'=2\) of the increasing pair \(t=2<t'=3\).}\label{fig:corner-lists}
\end{figure}

For integers \(g,k\ge0\) let \(W_r(g,k)\) be the number of sequences \(u=(u_1,u_2,\ldots)\) with entries in \(\{0,\ldots,r\}\), finitely many of them nonzero, with sum \(g\) and \(k\) increasing pairs.

\begin{lemma}\label{lem:increasing-pair-lists}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(u\) has sum \(g\) and \(k\) increasing pairs, then \(u_t=0\) for \(t>g+k\).
\item For \(d=1,\ldots,r\), let \(B_d\) list, for the entries of \(u\) equal to \(d\) from left to right, the number of earlier entries smaller than \(d\). This is a bijection from the sequences counted by \(W_r(g,k)\) to the tuples \((B_1,\ldots,B_r)\) of finite weakly increasing lists of nonnegative integers with
\[
 \sum_{d=1}^r d\,|B_d|=g,\qquad \sum_{d=1}^r\bigl(\text{sum of the entries of }B_d\bigr)=k,
\]
where \(|B_d|\) is the length of \(B_d\).
\item \(W_r(g,k)\le W_r(g+1,k)\).
\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{Part (i):} If there is a nonzero entry, let \(u_{t'}\) be the last one. The zeros before it form increasing pairs with it, and at most \(g\) entries are nonzero, so
\[
 t'=\#\{t\le t':u_t\ne0\}+\#\{t<t':u_t=0\}\le g+k .
\]
\textbf{Part (ii):} An entry before an entry \(d\) is also before any later entry \(d\), so each \(B_d\) is weakly increasing. An increasing pair \(t<t'\) is counted once, in the entry of \(B_{u_{t'}}\) for position \(t'\), so the entries sum to \(k\), and the entries \(d\) contribute \(d|B_d|\) to the sum of \(u\). Conversely, start with the sequence \((0,0,\ldots)\), and for \(d=1,\ldots,r\) in turn, for each entry \(b\) of \(B_d\) insert an entry \(d\) right after the \(b\)th entry smaller than \(d\) (at the front if \(b=0\)), so that entries \(d\) with equal \(b\) are adjacent. Each inserted \(d\) has exactly \(b\) smaller entries before it, and later steps insert only larger entries, so this inverts the map. For \(u=(2,0,1,0)\) we get \(B_1=(1)\) and \(B_2=(0)\), and
\[
 (0,0,\ldots)\ \xrightarrow{\ B_1=(1)\ }\ (0,1,0,0,\ldots)\ \xrightarrow{\ B_2=(0)\ }\ (2,0,1,0,0,\ldots)=u .
\]

\textbf{Part (iii):} By (ii), adding a zero at the front of \(B_1\), undone by deleting it, keeps \(k\) and raises \(g\) by one.
\end{proof}

\begin{theorem}\label{thm:square-unit}
Let \(a=b=1\), \(r\ge1\) and \(k\ge0\). For every \(j\) the number of tuples of deficit \(k\) and dinv \(j\) is
\[
 |X_j|=W_r(j,k),
\]
and \(|X_j|\le|X_{j+1}|\). Hence the tuples of deficit \(k\) are the disjoint union of infinite chains of step one, each opposite to itself in every cap \(D_T\). 
\end{theorem}
\begin{proof}
First we count. Fix \(j\), choose \(M\) with \(M-1\ge j+k+1\), and put \(T=\binom M2\). A tuple of deficit \(k\) and dinv \(j\) or \(j+1\) has \(\sum_i|\lambda^{(i)}|\le j+k+1\le M-1\). A partition containing \((t,h)\) contains \((1,h),\ldots,(t,h)\) and \((t,1),\ldots,(t,h-1)\), so a partition with at most \(M-1\) cells has \(t+h\le M\) at each cell and lies in \(D_T\). So \(X_j\) and \(X_{j+1}\) lie in \(R_{rT}\), and every \(X_j\) is finite. In this cap a tuple of deficit \(k\) and dinv \(j\) has area \(rT-k-j\), and since \(j+k\le M-1\), Proposition~\ref{prop:corner-lists} and Lemma~\ref{lem:increasing-pair-lists}(i) identify the tuples in \(D_T\) of deficit \(k\) and area \(j\) with the sequences counted by \(W_r(j,k)\). The same holds for \(j+1\), so by Proposition~\ref{prop:square-count} and Lemma~\ref{lem:increasing-pair-lists}(iii),
\[
 |X_j|=|X_j\cap R_{rT}|=|X_{rT-k-j}\cap R_{rT}|=W_r(j,k)\le W_r(j+1,k)=|X_{j+1}| .
\]
The hypotheses of Theorem~\ref{thm:rank} hold as in the proof of Corollary~\ref{cor:square-stride}, and all sizes are congruent modulo one, so Theorem~\ref{thm:rank} with \(d=1\) gives the chains, each opposite to itself as \(u=u^*=0\) in its proof.
\end{proof}

\subsection{Which arrows can be kept}\label{subsec:keep-arrows}
The successor on all paths raises \(\dinv\) by \(r\), so for \(r\ge2\) its arrows are not in chains of step one. We ask whether such chains can keep the arrows that apply \(P\) to the lowest diagram alone, which raise \(\dinv\) by one.

\begin{proposition}\label{prop:keep-arrows}
Let \(a=b=1\) and \(r\ge2\). The tuples of deficit zero are \((D_{v_1},\ldots,D_{v_r})\) with \(v_1\le\cdots\le v_r\), of dinv \(v_1+\cdots+v_r\). Let \(T<S\) with \(r(S-T)\le S\), so that the arrows below are defined, and let the tuples of deficit zero be divided into chains of step one, with an involution \(C\mapsto C^*\) such that \(C\) and \(C^*\) are opposite in the caps \(D_T\) and \(D_S\). Then the chains do not contain all the arrows
\[
 (D_{S-n-1},D_S,\ldots,D_S)\to(D_{S-n},D_S,\ldots,D_S),\qquad 0\le n<r(S-T).
\]
\end{proposition}
\begin{proof}
At deficit zero every diagram has deficit zero by Lemma~\ref{lem:component-deficit}, so \(\lambda^{(l)}=D_{v_l}\) by Lemma~\ref{lem:witness}. Conversely, for such a tuple the triples \((l,l,z)\) in \eqref{eq:square-dinv}, one for every cell of every \(D_{v_l}\), already give \(\di\ge\sum_l|\lambda^{(l)}|\), so the deficit is zero. In particular \(P(D_v)\), of deficit zero and size \(v+1\), is \(D_{v+1}\) by Lemma~\ref{lem:witness}, so the displayed maps keep the deficit zero and stay in the cap \(D_S\). The tuple of empty diagrams has dinv zero and lies in every cap. Let \(C\) be its chain. As \(C\) contains it and \(C^*\) is opposite to \(C\) in \(D_T\) and in \(D_S\), the chain \(C^*\) has members of dinvs \(rT\) and \(rS\) in these caps, namely \((D_T,\ldots,D_T)\) and \((D_S,\ldots,D_S)\), the only such tuples, as \(v_l\le T\) and \(\sum_lv_l=rT\) force \(v_l=T\), and likewise for \(S\). If all the displayed arrows were in the chains, going back along them from \((D_S,\ldots,D_S)\), \(C^*\) would also contain
\[
 (D_{S-r(S-T)},D_S,\ldots,D_S),\qquad \di=\bigl(S-r(S-T)\bigr)+(r-1)S=rT ,
\]
a second member of dinv \(rT\), as \(r\ge2\) and \(D_S\ne D_T\), impossible in a chain of step one.
\end{proof}

\part{Reflections from smaller chains and computation}\label{part:computation}
\section{The head reflection at slope one}\label{sec:smaller}\label{subsec:head-one}
In this section and the next, \(k\) is the deficit at hand and \(k'<k\) that of the chains we read, \(N(\lambda)\) is the first fitting size, a plain \(N\) is the height of a staircase \(\Delta_N\), or at other slopes the index of a region \(D_N\), and \(H\) is the index of a region \(D_H\). A partition \(\lambda\ne\zz\) has a reduced Dyck vector \(w\) of length \(h=\mind(\lambda)\), second zero at \(f\), leader \(a\) (Definition~\ref{def:leader}) and last symbol \(w_h\), and for a head \(m=f-2\) is the type of its bottom vectors (Definition~\ref{def:bottom}) and the length of its gap (Section~\ref{subsec:gaps}). The slope is one, except in Section~\ref{subsec:tree}, where it is any \(b/a\), and in Theorem~\ref{thm:poly-integer} and Section~\ref{subsec:poly-integer}, where it is \(m\) or \(1/m\).

\subsection{Sites and bottom vectors}

As the step is one, the \emph{left side} of a site \((j,s)\) is \(G(j-1,s)\), the partitions of least area \(s\) and \(\dinv\) \(j-1\), and its \emph{right side} is \(G(j,s)\) (Section~\ref{subsec:rank-setting}).

\begin{lemma}\label{lem:poly-site}
Let \(\lambda\ne\zz\) have deficit \(k\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item The first fitting size of \(\lambda\) is \(N(\lambda)=\binom{h-1}2+h+1-f\). We have \(\ell(\lambda)=h-1-a\) and \(\lambda_1=h-1-w_h\). So \(\lambda\) has no successor exactly when \(a\ge w_h+3\), and no predecessor exactly when \(w_h\ge a+1\).
\item Let \(2\le f<h\) and \(H=\binom{h-1}2+h+1-f\). At the site \((j,H-k-j)\) the right side consists of the partitions whose reduced vectors have length \(h\), second zero at \(f\) and dinv \(j\), and the left side of those with length \(h\), second zero at \(f+1\) and dinv \(j-1\).
\item If \(f=h\), every element of the site whose right side contains \(\lambda\) lies on an arrow of \(\NU_1\).
\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{Part (i):} The first fitting size is \eqref{eq:least-area-one}. By Lemma~\ref{lem:basic}(5), \eqref{eq:dv} at \(i=h\) and Definition~\ref{def:nu},
\[
 \ell(\lambda)=h-1-a,\ \ \lambda_1=h-1-w_h,\quad \lambda_1\le\ell(\lambda)+2\iff a\le w_h+2,\ \ \lambda_1\ge\ell(\lambda)\iff w_h\le a .
\]
\textbf{Parts (ii) and (iii):} The right side of the site consists of the partitions with first fitting size \(H\) and dinv \(j\), and the left side of those with first fitting size \(H-1\) and dinv \(j-1\). For \(f<h\) we have \(H-1=\binom{h-1}2+h+1-(f+1)\), and (i) gives (ii). Let \(f=h\). A partition on the right has \(\lambda_1=h-1\ge\ell(\lambda)\) by (i), so it has a predecessor (Definition~\ref{def:nu}). A partition on the left has first fitting size \(\binom{h-1}2\). For \(h=2\) it is \(\zz\), and \(\NU_1(\zz)=(1)\). For \(h\ge3\) it lies in \(\Delta_{h-1}=(h-2,\ldots,1)\) and, as it fits no smaller region, contains the last cell \((h-2,1)\) of \(\Delta_{h-1}\), each antidiagonal being filled in increasing row order; so \(\ell(\lambda)=h-2\ge\lambda_1\), and it has a successor. As \(\NU_1\) raises \(\dinv\) by one and keeps the least area (Theorem~\ref{thm:legal}), these arrows join the two sides of the site, which proves (iii).
\end{proof}

\begin{definition}\label{def:bottom}
Let $m\ge1$ and let $U,X\in\DV_m$ with $U_i\le X_i$ for every $i$. Start with the word $0,1$, and for $i=1,\ldots,m$ in
turn insert $U_i$ immediately before the last occurrence of $U_i+1$, which exists as the word so far is a Dyck vector ending with a symbol at least $U_i+1$ (Lemma~\ref{lem:prefixinverse}), then append $X_i+2$. Denote the resulting word of length $2m+2$ by $P(U,X)$. For $N\ge2m+2$, put
\[
\begin{aligned}
\cF_m(k,N)&=\{V\in\DV_N:\defc V=k,\ V\text{ begins with }P(U,X)\text{ for some }U\le X\text{ in }\DV_m\},\\
\cF_0(k,N)&=\{V\in\DV_N:\defc V=k,\ V\text{ begins with }0,1\}.
\end{aligned}
\]
\end{definition}

We call the vectors of $\cF_m(k,N)$ the \emph{bottom vectors} of type $m$ and length $N$. For $m=1$ the only prefix is $0,0,1,2$. For $m=2$ the three prefixes are $P((0,0),(0,0))=0,0,0,1,2,2$, $P((0,0),(0,1))=0,0,0,1,2,3$ and $P((0,1),(0,1))=0,0,1,1,2,3$.

For the finite sequences in this proof and Appendix~\ref{app:sitecount}, \(\di v\) counts the pairs \(i<j\) of entries of \(v\) with \(v_i-v_j\in\{0,1\}\).

\begin{lemma}\label{lem:prefixinverse}
Let $U\le X$ be Dyck vectors of length $m\ge1$, $P=P(U,X)$, and let $P'=(0,1,U_1,X_1+2,\ldots,U_m,X_m+2)$ be the word in which each $U_i$ is appended instead of inserted. Every insertion in
Definition~\ref{def:bottom} is possible, and $P$ is a Dyck vector that begins $0,0$ and ends with $X_m+2$. The words $P$
and $P'$ have the same symbols, and $\di(P')-\di(P)=m$. Moreover, $X_m$ is the last symbol of $P$ minus $2$, and
$U_m$ is the least $c$ such that the last occurrence of $c$ in $P$ is immediately followed by that of $c+1$; deleting the last $U_m$ and
the last symbol gives $P\bigl((U_1,\ldots,U_{m-1}),(X_1,\ldots,X_{m-1})\bigr)$.
\end{lemma}

\begin{proof}
We argue by induction on $i$. Let $P^{(i)}$ and $P'^{(i)}$ be the words after step $i$, so $P^{(1)}=0,0,1,2$ and $P'^{(1)}=0,1,0,2$. For $i\ge2$ suppose that $P^{(i-1)}$ is a Dyck vector beginning $0,0$, and put $u=U_i$. Its last symbol is $X_{i-1}+2\ge X_i+1\ge u+1$, as $X$ is a Dyck vector and $U\le X$, so
\[
 P^{(i-1)}=A\,(u+1)\,C,\qquad P^{(i)}=A\,u\,(u+1)\,C\,(X_i+2),
\]
where $C$ follows the last $u+1$. If $C$ had a symbol at most $u$, the word would rise from it to its last symbol, which is at least $u+1$, by steps of at most one, and so meet $u+1$ after the last $u+1$; thus every symbol of $C$ is at least $u+2$. The last symbol of $A$ is at least $u$ and $X_i+2\le X_{i-1}+3$, so $P^{(i)}$ is a Dyck vector, with the first two zeros in $A$. Next, at step $i\ge2$ append $u$ and $X_i+2$ to $P^{(i-1)}$, and then move $u$ before the last $u+1$. A symbol at the end forms a dinv pair with each earlier symbol equal to it or one larger, and $P^{(i-1)}$ and $P'^{(i-1)}$ have the same symbols, so the appended symbols form the same number $e$ of pairs in both words. The move changes only the pairs of $u$ with the symbols it passes; those of $C$ differ from $u$ by at least two, and the last $u+1$ forms the pair $(u+1,u)$ before the move only. Thus
\[
 \di(P^{(i)})=\di(P^{(i-1)})+e-1,\qquad \di(P'^{(i)})=\di(P'^{(i-1)})+e,
\]
and as $\di(0,1,0,2)-\di(0,0,1,2)=1$,
\[
 \di(P'^{(i)})-\di(P^{(i)})=\di(P'^{(i-1)})-\di(P^{(i-1)})+1=i .
\]
Finally, the inserted $u$ is the last $u$ of $P^{(i)}$ and precedes the last $u+1$. For $c=u-1$ the last $c+1=u$ is the inserted one, and its predecessor, the last symbol of $A$, is at least $u$, so not the last $c$. For $c<u-1$ we have $c<U_{i-1}$, as $u\le U_{i-1}+1$, and as $U_{i-1}$ is the least such $c$ for $P^{(i-1)}$, by induction on $i$, the last $c$ is not followed by the last $c+1$ in $P^{(i-1)}$; the step changes neither last occurrence. So $U_i$ is the least such $c$, and deleting the last $U_i$ and the last symbol of $P^{(i)}$ gives back $P^{(i-1)}$.
\end{proof}

For a deficit \(k\), write \(n_k(h,f,j)\) for the number of reduced Dyck vectors of length \(h\), deficit \(k\), dinv \(j\) and second zero at \(f\). By Lemmas~\ref{lem:site-difference} and~\ref{lem:poly-site}(ii), \(n_k(h,f,j)-n_k(h,f+1,j-1)\) is the number of heads minus the number of ends at the corresponding site.

\begin{theorem}\label{thm:sitecount}
For $k\ge0$, $h\ge3$, $2\le f\le h-1$ and every integer $j$,
\[
\begin{split}
&n_k(h,f,j)-n_k(h,f+1,j-1)\\
&\quad=\begin{cases}
\#\{Z\in\cF_{f-2}(k-h+2f-2,h-1):\di Z=j-f+1\},&2f<h+2,\\
0,&2f=h+2,\\
-\#\{Z\in\cF_{h-f}(k,h-1):\di Z=j-h+f-1\},&2f>h+2.
\end{cases}
\end{split}
\]
\end{theorem}

Its proof, in Appendix~\ref{app:sitecount}, writes \(N\) for \(h\) and does not use Proposition~\ref{prop:rational-signed-count}. As no site carries both heads and ends (Section~\ref{subsec:local}), it counts the heads when \(2f<h+2\), that is, when the cell added at the site, in row \(h+1-f\) and column \(f-1\), lies below the main diagonal, and the ends when \(2f>h+2\), when it lies above. At each site we fix a bijection between them and the bottom vectors counted, for instance in lexicographic order.

\begin{corollary}\label{cor:height-drop}
At slope one, for any matchings at the sites and any two reflections, the head of a finite local chain has smaller \(\mind\) than its end, and every join \(L\to\zH\zT L\) strictly lowers \(\mind\).
\end{corollary}
\begin{proof}
As \(N(\lambda)\le\binom n2\) exactly when \(\mind(\lambda)\le n\) (Section~\ref{subsec:onepath}),
\[
 \mind(\lambda)=\min\bigl\{n\ge1:N(\lambda)\le\tbinom n2\bigr\},
\]
so \(\mind\) depends only on the first fitting size and does not decrease when it rises. Suppose that the head and the end of a finite local chain \(L\) have the same \(\mind\) \(h\), with second zeros at \(f\) and \(f'+1\). The end lies on the left of a site whose right side has second zero at \(f'\) (Lemma~\ref{lem:poly-site}(ii)), so Theorem~\ref{thm:sitecount} gives \(2f<h+2<2f'\). Along \(L\) the first fitting size \(\binom{h-1}2+h+1-f\) of Lemma~\ref{lem:poly-site}(i) rises by one at each step, so while \(\mind=h\) the second zero moves one place to the left. So \(f'+1=f-(\#L-1)\le f\) and \(2f'\le2f-2<h\), a contradiction. Thus the head has smaller \(\mind\) than the end. As the first fitting size, the size plus the least area, is \(k+j+s\) for a head at \((j,s)\) and \(k+j+s-1\) for an end, the end of \(\zT L\) has the same first fitting size as the end of \(L\), and the head of \(\zH\zT L\) as the head of \(\zT L\), so a join from the end of \(L\) gives
\[
 \mind(\text{end of }L)=\mind(\text{end of }\zT L)>\mind(\text{head of }\zT L)=\mind(\text{head of }\zH\zT L).\qedhere
\]
\end{proof}

\subsection{The head reflection from smaller chains}\label{subsec:gaps}

We now read the bottom vectors of Theorem~\ref{thm:sitecount} in the chains of smaller deficit. Recall from Section~\ref{subsec:global-opposite} the set \(I_N(\mu)\) of the \(\dinv\) values of the members of \(\cC_\mu\) that fit in \(\Delta_N\). For chains of deficit \(k'\) we put \(M_N=\binom N2-k'\), so that \eqref{eq:opp} reads \(I_N(\mu^*)=M_N-I_N(\mu)\). If a chain leaves \(\Delta_N\) and then returns to it, some consecutive \(\dinv\) values are missing from \(I_N(\mu)\). We say that \(\cC_\mu\) has a \emph{gap of length \(m\) at \(u\)} if \(u,u+m+1\in I_N(\mu)\) and \(u+1,\ldots,u+m\notin I_N(\mu)\).

\begin{lemma}\label{lem:gaps}
Let \(m\ge0\) and \(N\ge2m+2\). The vectors \(Z\in\cF_m(k',N)\) correspond bijectively to the pairs \((\mu,j)\) with \(\mu\vdash k'\), \(j=\di(Z)\), \(j,j+m+1\in I_N(\mu)\), and none of \(j+1,\ldots,j+m\) in \(I_N(\mu)\).
\end{lemma}
\begin{proof}
\textbf{Case \(m=0\):} A step inside a local chain raises the first fitting size by one, and a join does not raise it, by \eqref{eq:rank-joinsize}. So if a partition fits \(\Delta_{N-1}\), its Dyck vector of length \(N\) is \(0w^+\) by Lemma~\ref{lem:basic}(2) and begins with \(0,1\), and its next member fits \(\Delta_N\). If its \(\mind\) is \(N\), it leaves \(\Delta_N\) at the next step exactly when its first fitting size is \(\binom N2\): its last cell is then the last cell \((N-1,1)\) of \(\Delta_N\), so \(\ell(\lambda)=N-1\ge\lambda_1\), its successor is defined (Definition~\ref{def:nu}), and the local chains keep every arrow. By Lemma~\ref{lem:poly-site}(i) this first fitting size means \(f=2\), so these are the reduced vectors that begin with \(0,0\). Thus the vectors beginning with \(0,1\) correspond to the dinvs \(j\) with \(j,j+1\in I_N(\mu)\).

\textbf{Case \(m\ge1\):} An end of first fitting size \(\binom N2+i\), \(1\le i\le N\), has \(\mind=N+1\) (proof of Corollary~\ref{cor:height-drop}), so by that corollary the head of its local chain and the member after its join fit \(\Delta_N\). Apply the last case of Theorem~\ref{thm:sitecount} to reduced vectors of length \(N+1\) with second zero at \(N+1-m\), at deficit \(k'\); its condition \(2(N+1-m)>N+3\) is \(N\ge2m+2\). Its ends, of first fitting size \(\binom N2+m\) by Lemma~\ref{lem:poly-site}(i), correspond to the vectors of \(\cF_m(k',N)\), a vector \(Z\) of \(\dinv\) \(u\) to an end of \(\dinv\) \(u+m\), one less than the \(\dinv\) \(u+m+1\) of the right side. So, by the first sentence of this case, the members of \(\dinv\) \(u,u+1,\ldots,u+m+1\) have first fitting sizes
\[
 \le\tbinom N2,\qquad \tbinom N2+1,\ \ldots,\ \tbinom N2+m,\qquad \le\tbinom N2,
\]
the last one after the join, and this gives the pair \((\mu,u)\). Conversely, let \(u,u+m+1\in I_N(\mu)\) and \(u+1,\ldots,u+m\notin I_N(\mu)\). As a join does not raise the first fitting size, the members of \(\dinv\) \(u\) and \(u+1\) lie in one local chain, with first fitting sizes \(\binom N2\) and \(\binom N2+1\), and this local chain ends at a \(\dinv\) \(u+i\) with \(i\le m\), since the member of \(\dinv\) \(u+m+1\) fits \(\Delta_N\). Its end has first fitting size \(\binom N2+i\) with \(1\le i\le m<N\), so by the first sentence of this case the member after the join, of \(\dinv\) \(u+i+1\), fits \(\Delta_N\); hence \(i=m\). This end, of first fitting size \(\binom N2+m\), corresponds to exactly one \(Z\) of \(\dinv\) \(u\), and the two constructions are inverse.
\end{proof}

\begin{theorem}\label{thm:head-one}
Let \(k>0\), and let chains of every deficit \(k'<k\) be given as in Theorem~\ref{thm:rational-chains} at slope one. Let \(x\) be a head of deficit \(k\) whose reduced vector has length \(h\), second zero at \(f\) and dinv \(j\), and put
\[
 m=f-2,\qquad N=h-1,\qquad k'=k-h+2f-2 .
\]
Send \(x\) to its bottom vector \(Z\in\cF_m(k',N)\), of dinv \(j-m-1\), and \(Z\) to its pair \((\mu,u)\) of Lemma~\ref{lem:gaps}, a gap of \(\cC_\mu\) in the staircase \(\Delta_N\). Reflect the pair to \((\mu^*,M_N-(m+1)-u)\), and go back by Lemma~\ref{lem:gaps} and the fixed bijection of heads with bottom vectors. This is a head reflection \(\zH\) at deficit \(k\). It uses only the chains of deficit less than \(k\), and it is independent of the signed count of Proposition~\ref{prop:rational-signed-count}.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:sitecount}, \(2f<h+2\). So \(k'<k\), and \(N\ge2m+2\). If \(k'<0\) there are no heads at this site. By \eqref{eq:opp}, a gap of length \(m\) at \(u\) in \(\cC_\mu\) gives a gap of length \(m\) at \(M_N-(m+1)-u\) in \(\cC_{\mu^*}\). So the reflection of pairs is an involution, and going back by Lemma~\ref{lem:gaps} and the fixed bijection gives a head at the same \(h\) and \(f\), of dinv
\[
 M_N-(m+1)-(j-m-1)+(m+1)=\tbinom{h-1}2+h+1-f-k-j .
\]
As \(H=\binom{h-1}2+h+1-f\) is the first fitting size of \(x\) (Lemma~\ref{lem:poly-site}(i)), \(x\) lies at \((j,s)\) with \(s=H-k-j\), and the new head, with the same \(h\) and \(f\), has dinv \(s\) and least area \(j\). The other two steps are bijections. For \(k'=0\) the only chain used is \(D_0,D_1,\ldots\).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth]
\draw[gray!35] (-0.25,3.15)--(3.37,3.15);
\node[ink,anchor=west,font=\scriptsize] at (3.42,3.15) {$D_0,D_1,\ldots$};
\draw[gray!35] (-0.25,2.20)--(3.37,2.20);
\node[ink,anchor=west,font=\scriptsize] at (3.42,2.20) {$D_0,D_1,\ldots$};
\fill[sea] (0.00,3.15) circle (2.5pt);
\fill[sea] (0.52,3.15) circle (2.5pt);
\fill[ink] (1.04,3.15) circle (1.4pt);
\fill[ink] (1.56,3.15) circle (1.4pt);
\fill[ink] (2.08,3.15) circle (1.4pt);
\fill[ink] (2.60,3.15) circle (1.4pt);
\fill[ink] (3.12,3.15) circle (1.4pt);
\fill[ink] (0.00,2.20) circle (1.4pt);
\fill[ink] (0.52,2.20) circle (1.4pt);
\fill[ink] (1.04,2.20) circle (1.4pt);
\fill[ink] (1.56,2.20) circle (1.4pt);
\fill[ink] (2.08,2.20) circle (1.4pt);
\fill[sea] (2.60,2.20) circle (2.5pt);
\fill[sea] (3.12,2.20) circle (2.5pt);
\draw[sea,dashed] (0.00,3.06)--(3.12,2.29);
\draw[sea,dashed] (0.52,3.06)--(2.60,2.29);
\node[font=\tiny,gray!80!black] at (0.00,1.88) {$0$};
\node[font=\tiny,gray!80!black] at (0.52,1.88) {$1$};
\node[font=\tiny,gray!80!black] at (1.04,1.88) {$2$};
\node[font=\tiny,gray!80!black] at (1.56,1.88) {$3$};
\node[font=\tiny,gray!80!black] at (2.08,1.88) {$4$};
\node[font=\tiny,gray!80!black] at (2.60,1.88) {$5$};
\node[font=\tiny,gray!80!black] at (3.12,1.88) {$6$};
\node[font=\scriptsize,gray!80!black,anchor=east] at (-0.30,1.88) {$\dinv$};
\node[ink,font=\scriptsize,anchor=east] at (-5.75,3.15) {$(1,6)$};
\node[ink,font=\scriptsize,anchor=east] (xx) at (-3.25,3.15) {$[0,0,1,2,3]$};
\node[ink,font=\scriptsize,anchor=east] (zz) at (-0.85,3.15) {$0,1,2,3$};
\draw[<->,gray!70!black] (-3.17,3.15)--(-2.75,3.15);
\draw[<->,gray!70!black] (-0.77,3.15)--(-0.35,3.15);
\node[ink,font=\scriptsize,anchor=east] at (-5.75,2.20) {$(6,1)$};
\node[ink,font=\scriptsize,anchor=east] (xx) at (-3.25,2.20) {$[0,0,0,0,1]$};
\node[ink,font=\scriptsize,anchor=east] (zz) at (-0.85,2.20) {$0,1,0,0$};
\draw[<->,gray!70!black] (-3.17,2.20)--(-2.75,2.20);
\draw[<->,gray!70!black] (-0.77,2.20)--(-0.35,2.20);
\node[font=\scriptsize,gray!80!black] at (-6.10,3.65) {$(j,s)$};
\node[font=\scriptsize,gray!80!black] at (-4.30,3.65) {$x$};
\node[font=\scriptsize,gray!80!black] at (-1.75,3.65) {$Z$};
\draw[gray!35] (-0.25,0.95)--(3.89,0.95);
\node[ink,anchor=west,font=\scriptsize] at (3.94,0.95) {$\cC_{(2,1)}$};
\draw[gray!35] (-0.25,0.00)--(3.89,0.00);
\node[ink,anchor=west,font=\scriptsize] at (3.94,0.00) {$\cC_{(1,1,1)}$};
\fill[pale] (1.88,0.78) rectangle (2.28,1.12);
\fill[pale] (1.36,-0.17) rectangle (1.76,0.17);
\fill[sea] (1.56,0.95) circle (2.5pt);
\fill[sea] (2.60,0.95) circle (2.5pt);
\fill[sea] (1.04,0.00) circle (2.5pt);
\fill[sea] (2.08,0.00) circle (2.5pt);
\draw[sea,dashed] (1.56,0.86)--(2.08,0.09);
\draw[sea,dashed] (2.60,0.86)--(1.04,0.09);
\node[font=\tiny,gray!80!black] at (0.00,-0.32) {$0$};
\node[font=\tiny,gray!80!black] at (0.52,-0.32) {$1$};
\node[font=\tiny,gray!80!black] at (1.04,-0.32) {$2$};
\node[font=\tiny,gray!80!black] at (1.56,-0.32) {$3$};
\node[font=\tiny,gray!80!black] at (2.08,-0.32) {$4$};
\node[font=\tiny,gray!80!black] at (2.60,-0.32) {$5$};
\node[font=\tiny,gray!80!black] at (3.12,-0.32) {$6$};
\node[font=\tiny,gray!80!black] at (3.64,-0.32) {$7$};
\node[font=\scriptsize,gray!80!black,anchor=east] at (-0.30,-0.32) {$\dinv$};
\node[ink,font=\scriptsize,anchor=east] at (-5.75,0.95) {$(5,4)$};
\node[ink,font=\scriptsize,anchor=east] (xx) at (-3.25,0.95) {$[0,1,0,1,1,2]$};
\node[ink,font=\scriptsize,anchor=east] (zz) at (-0.85,0.95) {$0,0,1,2,1$};
\draw[<->,gray!70!black] (-3.17,0.95)--(-2.75,0.95);
\draw[<->,gray!70!black] (-0.77,0.95)--(-0.35,0.95);
\node[ink,font=\scriptsize,anchor=east] at (-5.75,0.00) {$(4,5)$};
\node[ink,font=\scriptsize,anchor=east] (xx) at (-3.25,0.00) {$[0,1,0,1,2,2]$};
\node[ink,font=\scriptsize,anchor=east] (zz) at (-0.85,0.00) {$0,0,1,2,2$};
\draw[<->,gray!70!black] (-3.17,0.00)--(-2.75,0.00);
\draw[<->,gray!70!black] (-0.77,0.00)--(-0.35,0.00);
\end{tikzpicture}
\caption{The head reflection of Theorem~\ref{thm:head-one} in Example~\ref{ex:head-one}: a head \(x\) at \((j,s)\), its bottom vector \(Z\), and the members of a chain of smaller deficit in \(\Delta_N\) (dots), the large ones of \(\dinv\) \(\di Z\) and \(\di Z+m+1\), around the shaded gap. The dashed lines \(j\mapsto M_N-j\) go to the opposite chain.}\label{fig:head-one}
\end{figure}

\begin{example}\label{ex:head-one}
In the ordinary case of Example~\ref{ex:heads}, at deficit \(3\) (Figure~\ref{fig:head-one}, top), the head \([0,0,1,2,3]\) has length \(5\) and second zero at \(2\), so \(m=0\), \(N=4\) and \(k'=0\), and its bottom vector \(0,1,2,3\), of dinv \(0\), records that \(D_0\) and \(D_1\) fit \(\Delta_4\). With \(M_N=6\) these dinvs reflect to \(5,6\), and the vector \(0,1,0,0\) of \(D_5=(3,2)\) is the bottom vector of the head \([0,0,0,0,1]\). At deficit \(5\) (bottom) the head reflection exchanges two different heads, read from the opposite chains of Example~\ref{ex:pair}. The head \([0,1,0,1,1,2]\) has dinv \(5\), area \(5\) and second zero at \(3\), so its least area is \(5-(3-2)=4\) by \eqref{eq:least-area-one}, it lies at \((5,4)\), and \(m=1\), \(N=5\), \(k'=3\). The vectors of \(\cF_1(3,5)\) are \(0,0,1,2,z\), with dinv \(1+(3-z)\), as the last letter \(z\) pairs with each earlier \(z\) or \(z+1\), so the bottom vector is \(0,0,1,2,1\), the head of \(L_d\), and \(u=3\). With \(M_N=7\) the gap of \(\cC_{(2,1)}\) at \(3\) reflects to the gap of \(\cC_{(1,1,1)}\) at \(M_N-(m+1)-u=2\), whose bottom vector \(0,0,1,2,2\) gives back the head \([0,1,0,1,2,2]\) at \((4,5)\). The missing members of the two gaps are the ends of \(L_d\) and \(L_c=\zT L_d\) (Section~\ref{subsec:intro-construction}), as in the proof of Corollary~\ref{cor:poly-gap}.
\end{example}

\begin{remark}[Lifts]\label{rem:lifts}
Many heads are \emph{lifts} of members of the chains of smaller deficit. For \(m=0\), let \(U\in\cF_0(k',N)\) have no zero after its first entry. Then \(0,U\), of \(\dinv\) \(\di(U)+1\) and deficit \(k'+N-1\), has leader \(0\) and positive last entry, so no predecessor, while every vector on the left of its site has second zero at \(3\), so it begins with \(0,1,0\), has leader \(1\) and has a successor (Lemma~\ref{lem:poly-site}). As the arrows are kept, \(0,U\) is a head, and we may match it to \(U\); in Example~\ref{ex:head-one}, the head \([0,0,1,2,3]\) is the lift of \(0,1,2,3\).
\end{remark}

\section{Effective computation}\label{sec:computation}

\begin{theorem}\label{thm:poly-integer}
Fix an integer \(m\ge1\) and the slope \(m\) or \(1/m\). There are choices of the matchings at the sites and of the two reflections, at every deficit, for which the next member of a partition \(\lambda\) of deficit \(k\) in a region \(D_H\), its previous member or the fact that it has none, and the member of the opposite chain exchanged with \(\lambda\) in \(D_H\), are computed in time \(H^{O(m)}\), polynomial in \(H\) for each fixed \(m\).
\end{theorem}

We prove it in Section~\ref{subsec:poly-integer}, after the case of slope one (Theorem~\ref{thm:poly}).

\subsection{The end reflection by the tree rule}\label{subsec:tree}
We now pair the ends, and at general slopes also the heads, by Lemma~\ref{lem:tree-matching} on the \emph{deletion tree}, in which the parent of a partition is obtained by deleting its last cell.

\begin{proposition}\label{prop:lastdelete}
Deleting the last cell of a partition of positive deficit strictly lowers its deficit. So a partition of deficit \(k\) reaches an initial region \(D_t\) after at most \(k\) deletions of last cells, and a partition of dinv \(j\) contains \(D_j\).
\end{proposition}
\begin{proof}
Let \(z=(r,c)\) be the last cell, of weight \(w=ar+bc\); it is a removable corner. Every pair of a missing cell and a later occupied cell after the deletion was present before it, as the new missing cell has no occupied cell after it, so by Lemma~\ref{lem:witness} it suffices to find an uncounted hook that appears when \(z\) is added. Let \(R_i=ai+b\lambda_i\) and \(C_t=a\lambda'_t+bt\) be the weights of the row and column ends of the larger diagram, so that, as in the proof of Lemma~\ref{lem:witness}, the hook at \((i,t)\) counts when \(R_i\le C_t+a\) and \(C_t<R_i+b\). As the deficit is positive, Lemma~\ref{lem:witness} gives a missing cell, a \emph{hole}, before an occupied cell, so before \(z\). If it is southwest of \(z\), its column \(t<c\) has \(C_t+a<w<C_c+a\), and as moving right raises \(C_t\) by at most \(b\), the last column \(t<c\) with \(C_t+a<w\) has \(C_t+a\ge C_{t+1}+a-b\ge w-b\), the first bound below; if northeast, rows give in the same way a row \(i<r\) with the second:
\[
 w-b\le C_t+a<w,\qquad w-a<R_i+b\le w .
\]
At \((r,t)\) the old row end \(w-b\) passed both tests, and \(R_r=w\) fails the first, while the second holds since \(C_t<w\). In the northeast case the column end changes from \(w-a\) to \(w\), so at \((i,c)\) a counted hook becomes uncounted while the row bound stays valid. For the largest initial region \(D_t\subseteq\lambda\), the other \(|\lambda|-t\) cells come after its missing \((t+1)\)st cell, so by Lemma~\ref{lem:witness} deleting them in decreasing order lowers a positive deficit each time, so \(|\lambda|-t\le k\), that is, \(t\ge|\lambda|-k=\dinv(\lambda)\) by the definition of the deficit.
\end{proof}

\begin{proposition}\label{prop:tree-reflect}
Suppose that the heads at \((j,s)\) and at \((s,j)\) are equinumerous. Then they are paired by deleting last cells and then inserting cells, the inverse steps, with at most \(2k+|j-s|\) such moves in each pair. The same holds for the ends.
\end{proposition}
\begin{proof}
For \(j=s\) take the identity. Let \(j<s\), and let \(e=0\) for heads and \(e=1\) for ends. The partitions to be paired have \(\dinv\) \(j-e\) and \(s-e\), hence sizes \(k+j-e\) and \(k+s-e\) as \(\dinv=|\lambda|-k\), and first fitting size \(k+j+s-e\) (size plus least area). They lie in \(D_{k+j+s-e}\), and deleting last cells makes its partitions a tree with root \(\zz\). Pair the labels by Lemma~\ref{lem:tree-matching}, ordering partitions lexicographically by the indices \(H\) of their cells \(u_H\), and as the two lists have equal size, every partition gets a partner, and partners exchange the two sites. The initial regions \(D_0,D_1,\ldots\) form a path of the tree. If two paired partitions reach \(D_v\) and \(D_w\) after \(r\) and \(r'\) deletions, then \(r,r'\le k\) by Proposition~\ref{prop:lastdelete}, and \(w-v=s-j+r-r'\), as \(v=k+j-e-r\) and \(w=k+s-e-r'\). Going down, across and up, the pair uses
\[
 \text{moves}\le r+r'+|w-v|=r+r'+|s-j+r-r'|\le2k+s-j.\qedhere
\]
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth]
\begin{scope}[shift={(-2.9,0.55)},scale=.42]
\gridshape{4,2,1}
\node[font=\scriptsize] at (0.50,-0.50) {\(1\)};
\node[font=\scriptsize] at (1.50,-0.50) {\(2\)};
\node[font=\scriptsize] at (0.50,-1.50) {\(3\)};
\node[font=\scriptsize] at (2.50,-0.50) {\(4\)};
\node[font=\scriptsize] at (1.50,-1.50) {\(5\)};
\node[font=\scriptsize] at (3.50,-0.50) {\(6\)};
\node[font=\scriptsize] at (0.50,-2.50) {\(7\)};
\end{scope}
\draw[gray!70!black] (0.45,0.00)--(1.00,0.00);
\draw[gray!70!black] (1.90,0.00)--(2.45,1.05);
\draw[gray!70!black] (3.35,1.05)--(3.90,1.05);
\draw[gray!70!black] (1.90,0.00)--(2.45,-0.55);
\draw[gray!70!black] (3.35,-0.55)--(3.90,-0.55);
\draw[gray!70!black] (4.80,-0.55)--(5.35,0.25);
\draw[gray!70!black] (6.25,0.25)--(6.80,0.25);
\draw[gray!70!black] (4.80,-0.55)--(5.35,-1.35);
\draw[gray!70!black] (6.25,-1.35)--(6.80,-1.35);
\draw[gray!70!black] (7.70,-1.35)--(8.25,-1.35);
\begin{scope}[shift={(-0.40,0.30)},scale=0.20]
\gridshape{4,2,1}
\end{scope}
\node[font=\tiny,gray!80!black] at (0.00,-0.47) {\(0\)};
\begin{scope}[shift={(1.05,0.30)},scale=0.20]
\gridshape{4,2,1}
\solidshape{1}
\end{scope}
\node[font=\tiny,gray!80!black] at (1.45,-0.47) {\(0\)};
\begin{scope}[shift={(2.50,1.35)},scale=0.20]
\gridshape{4,2,1}
\solidshape{1,1}
\end{scope}
\node[font=\tiny,gray!80!black] at (2.90,0.58) {\(1\)};
\begin{scope}[shift={(3.95,1.35)},scale=0.20]
\gridshape{4,2,1}
\solidshape{1,1,1}
\end{scope}
\node[font=\tiny,gray!80!black] at (4.35,0.58) {\(2\)};
\begin{scope}[shift={(2.50,-0.25)},scale=0.20]
\gridshape{4,2,1}
\solidshape{2}
\end{scope}
\node[font=\tiny,gray!80!black] at (2.90,-1.02) {\(0\)};
\begin{scope}[shift={(3.95,-0.25)},scale=0.20]
\gridshape{4,2,1}
\solidshape{2,1}
\end{scope}
\node[font=\tiny,gray!80!black] at (4.35,-1.02) {\(0\)};
\begin{scope}[shift={(5.40,0.55)},scale=0.20]
\gridshape{4,2,1}
\solidshape{2,2}
\end{scope}
\node[font=\tiny,gray!80!black] at (5.80,-0.22) {\(1\)};
\begin{scope}[shift={(6.85,0.55)},scale=0.20]
\gridshape{4,2,1}
\solidshape{2,2,1}
\end{scope}
\node[font=\tiny,gray!80!black] at (7.25,-0.22) {\(2\)};
\begin{scope}[shift={(5.40,-1.05)},scale=0.20]
\gridshape{4,2,1}
\solidshape{3,1}
\end{scope}
\node[font=\tiny,gray!80!black] at (5.80,-1.82) {\(0\)};
\begin{scope}[shift={(6.85,-1.05)},scale=0.20]
\gridshape{4,2,1}
\solidshape{4,1}
\end{scope}
\node[font=\tiny,gray!80!black] at (7.25,-1.82) {\(1\)};
\begin{scope}[shift={(8.30,-1.05)},scale=0.20]
\gridshape{4,2,1}
\solidshape{4,1,1}
\end{scope}
\node[font=\tiny,gray!80!black] at (8.70,-1.82) {\(2\)};
\draw[sea,densely dashed,rounded corners=3pt] (0.95,-0.60) rectangle (1.95,0.38);
\fill[sea] (4.93,1.22) circle (2.4pt);
\fill[sea] (9.28,-1.18) circle (2.4pt);
\filldraw[fill=white,draw=red!75!black,line width=.9pt] (4.93,0.88) circle (2.4pt);
\filldraw[fill=white,draw=red!75!black,line width=.9pt] (7.83,0.08) circle (2.4pt);
\end{tikzpicture}
\caption{The tree rule of Example~\ref{ex:tree-one}. Left: the cells of \(D_7=(4,2,1)\) in their order. Right: the part of the tree of \(D_7\) that joins the heads (dots) of \(L_a\) and \(\tail((2))\) and the ends (circles) of \(L_a\) and \(L_b\) to the root, each edge deleting the last cell. The number under each partition is its deficit.}\label{fig:tree-one}
\end{figure}

\begin{example}\label{ex:tree-one}
For the local chains at slope \(4/7\) of Example~\ref{ex:heads}, Figure~\ref{fig:tree-one} shows the tree rule of Proposition~\ref{prop:tree-reflect} meeting the head \((1,1,1)\) of \(L_a\) after \(2\) deletions and the head \((4,1,1)\) of \(L_\infty\) after \(5\) at the framed partition \((1)\); the second reaches \(D_4=(3,1)\) after the \(2\) deletions of Proposition~\ref{prop:lastdelete} and then follows the initial regions. So the pair uses \(7=2k+|j-s|\) moves, with \(k=2\), \(j=1\), \(s=4\), and the ends of \(L_a\) and \(L_b\) also meet at \((1)\).
\end{example}

\subsection{Every chain and its partner in polynomial time}\label{subsec:poly}
At slope one we now choose the matchings at the sites and the two reflections all by one rule, which can be evaluated without listing whole \(\dinv\) classes. A \emph{beginning} of a word is an initial segment of it, and the parent of a nonempty beginning is obtained by deleting its last letter. We pair two sets of Dyck vectors by the matching of Lemma~\ref{lem:tree-matching} on this tree of beginnings, so that two paired vectors meet at their longest common beginning.

\begin{lemma}\label{lem:poly-count}
The number of reduced Dyck vectors with given length \(N\), area, dinv, position of the second zero and beginning is computed in time polynomial in \(N\). The same holds if we also require that the partition has no successor, or no predecessor.
\end{lemma}
\begin{proof}
Let \(o_b\) be the number of letters \(b\) in \(w\), and \(p_b\) the number of them before the second zero. First we pass from the subword of the letters at most \(b-1\) to the subword of the letters at most \(b\) by inserting \(v^{(b)}_i\) letters \(b\) right after the \(i\)th letter \(b-1\), \(1\le i\le o_{b-1}\). In the subword of the letters at most \(b\), each run of letters \(b\) follows a letter \(b-1\), as a Dyck vector rises by at most one, so this describes every Dyck vector once. Then \(p_0=1\), \(o_b=\sum_iv^{(b)}_i\), \(p_b=\sum_{i\le p_{b-1}}v^{(b)}_i\) for \(b\ge1\), and since a dinv pair is two equal letters or \(b\) before \(b-1\), and a letter \(b\) inserted after the \(i\)th letter \(b-1\) comes before exactly \(o_{b-1}-i\) letters \(b-1\),
\[
 \ar(w)=\sum_{b\ge0}bo_b,\qquad \di(w)=\sum_{b\ge0}\binom{o_b}2+\sum_{b\ge1}\sum_i(o_{b-1}-i)\,v^{(b)}_i .
\]

Next we impose the prescribed beginning and the tests for a successor and a predecessor. The empty beginning imposes no condition, and a nonempty beginning \(P\) requires \(o_0\ge o_0(P)\), the number of zeros of \(P\). Let \(\pi_b\) be the number of letters \(b-1\) in \(P\). If \(\pi_b>0\), then \(P\) fixes the first \(\pi_b-1\) insertion counts at level \(b\), and it fixes \(v^{(b)}_{\pi_b}\) when the last letter of \(P\) is less than \(b-1\), and otherwise bounds it below by the letters \(b\) after the last \(b-1\) of \(P\), since after its last \(b-1\) the vector cannot drop below \(b-1\) and return without another \(b-1\). For instance, \(P=0,0,1\) has \(\pi_1=2\), fixes \(v^{(1)}_1=0\) and requires \(v^{(1)}_2\ge1\). By Lemma~\ref{lem:poly-site}(i), with \(w_N\) the last letter, there is no successor exactly when \(a\ge w_N+3\) and no predecessor exactly when \(w_N\ge a+1\), and \(a\), \(w_N\) are local: since the initial run \(0,1,\ldots\) of \(w\) reaches \(b\) exactly when it reaches \(b-1\) and \(v^{(b)}_1>0\), and the subword of the letters at most \(b\) ends with \(\min(w_N,b)\),
\[
 a=\min\{b:v^{(b)}_1=0\}-1,\qquad w_N=\min\{b:v^{(b)}_{o_{b-1}}=0\}-1,
\]
where \(b\) runs over the levels with \(o_{b-1}>0\) up to the first zero count. We fix \(a\) and \(w_N\) passing the required test, with \(O(N^2)\) choices, and count level by level. A state records \(o_{b-1}\), \(p_{b-1}\), the numbers of letters before and after the second zero, and the area and dinv so far. A transition builds \(v^{(b)}\) entry by entry, keeping its sum, its contribution to dinv and the partial sum after \(p_{b-1}\) entries, and imposes the constraints of \(P\), \(a\) and \(w_N\). All numbers are at most \(N^2\), there are at most \(N\) levels and at most \(N+1\) choices for each entry, so the count takes polynomial time, and the counts have \(O(N\log N)\) bits.
\end{proof}

\begin{lemma}\label{lem:poly-matching}
Let two finite sets of words of one length over an ordered alphabet have counts with a given beginning that are computed in polynomial time. There is a matching between them with as many pairs as the smaller set, such that the partner of a word, and the number \(u(P)\) of unmatched words with a given beginning \(P\) on either side, are computed in time polynomial in the word length and the size of the alphabet.
\end{lemma}
\begin{proof}
We use the matching of Lemma~\ref{lem:tree-matching} on the tree of beginnings, with each word placed at its own leaf, so that a word in both sets is paired with itself there first. At a beginning \(P\) each side lists its words still unpaired below \(P\), by increasing letter \(z\) of the beginning \(Pz\), and the two lists are paired from their starts. By Lemma~\ref{lem:tree-matching} on the subtree below \(Pz\), the words of a side still unpaired at \(Pz\) number
\[
 \sigma(Pz)=\max\bigl(0,\ \text{its count at }Pz-\text{the count of the other side at }Pz\bigr).
\]
To find the partner, going up along the beginnings of a word, we keep its index in the list of its side: the list at \(P\) concatenates those from the \(Pz\), so at \(P\) we add \(\sigma(Pz')\) for \(z'<z\); the word is paired at \(P\) if its index is at most the number of pairs made there, and otherwise we subtract this number. At the beginning where it is paired, we go down on the other side to the word with the same index. Finally, pairs are taken from the starts of the lists, so the unmatched words of a side with beginning \(P\) are the last \(u(P)\) of its list at \(P\), and as this list ends with the words of the largest letters \(z'\),
\[
 u(Pz)=\min\Bigl\{\sigma(Pz),\ \max\Bigl(0,\,u(P)-\sum_{z'>z}\sigma(Pz')\Bigr)\Bigr\},
\]
starting from the length of the list left at the empty beginning. Every step uses polynomially many counts with a given beginning.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth]
\draw[gray!70!black] (0.50,0.00)--(1.00,0.55);
\draw[gray!70!black] (1.50,0.00)--(2.00,0.55);
\draw[gray!70!black] (2.00,0.55)--(2.50,1.10);
\draw[gray!30] (-0.30,0.00)--(2.80,0.00);
\node[font=\scriptsize,gray!80!black,anchor=east] at (-0.3,0.00) {\(0\)};
\draw[gray!30] (-0.30,0.55)--(2.80,0.55);
\node[font=\scriptsize,gray!80!black,anchor=east] at (-0.3,0.55) {\(1\)};
\draw[gray!30] (-0.30,1.10)--(2.80,1.10);
\node[font=\scriptsize,gray!80!black,anchor=east] at (-0.3,1.10) {\(2\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (0.00,0.00) {\(0\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (0.50,0.00) {\(0\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (1.00,0.55) {\(1\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (1.50,0.00) {\(0\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (2.00,0.55) {\(1\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (2.50,1.10) {\(2\)};
\node[font=\scriptsize,anchor=west] at (2.90,0.28) {\(v^{(1)}=(0,1,1)\)};
\node[font=\scriptsize,anchor=west] at (2.90,0.83) {\(v^{(2)}=(0,1)\)};
\draw[gray!70!black] (5.60,0.00)--(6.55,0.60);
\draw[gray!70!black] (6.55,0.60)--(7.50,0.60);
\draw[gray!70!black] (7.50,0.60)--(8.45,0.60);
\draw[gray!70!black] (8.45,0.60)--(9.40,0.90);
\draw[gray!70!black] (8.45,0.60)--(9.40,0.30);
\draw[gray!70!black] (5.60,0.00)--(6.55,-0.60);
\draw[gray!70!black] (6.55,-0.60)--(7.50,-0.30);
\draw[gray!70!black] (7.50,-0.30)--(8.45,-0.30);
\draw[gray!70!black] (8.45,-0.30)--(9.40,-0.30);
\draw[gray!70!black] (6.55,-0.60)--(7.50,-0.90);
\draw[gray!70!black] (7.50,-0.90)--(8.45,-0.90);
\draw[gray!70!black] (8.45,-0.90)--(9.40,-0.90);
\draw[sea,densely dashed,rounded corners=3pt] (6.30,-1.02) rectangle (6.80,-0.40);
\draw[sea,densely dashed,rounded corners=3pt] (8.20,0.18) rectangle (8.70,0.80);
\node[rounded corners=2pt,fill=white,draw=ink,inner sep=1.5pt,font=\scriptsize] at (5.60,0.00) {\(0,0\)};
\node[font=\tiny] at (5.60,-0.29) {\(\textcolor{sea}{2}\,\textcolor{red!75!black}{2}\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (6.55,0.60) {\(0\)};
\node[font=\tiny] at (6.55,0.31) {\(\textcolor{sea}{1}\,\textcolor{red!75!black}{1}\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (7.50,0.60) {\(1\)};
\node[font=\tiny] at (7.50,0.31) {\(\textcolor{sea}{1}\,\textcolor{red!75!black}{1}\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (8.45,0.60) {\(2\)};
\node[font=\tiny] at (8.45,0.31) {\(\textcolor{sea}{1}\,\textcolor{red!75!black}{1}\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (9.40,0.90) {\(1\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (9.40,0.30) {\(2\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (6.55,-0.60) {\(1\)};
\node[font=\tiny] at (6.55,-0.89) {\(\textcolor{sea}{1}\,\textcolor{red!75!black}{1}\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (7.50,-0.30) {\(0\)};
\node[font=\tiny] at (7.50,-0.59) {\(\textcolor{sea}{0}\,\textcolor{red!75!black}{1}\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (8.45,-0.30) {\(1\)};
\node[font=\tiny] at (8.45,-0.59) {\(\textcolor{sea}{0}\,\textcolor{red!75!black}{1}\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (9.40,-0.30) {\(2\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (7.50,-0.90) {\(1\)};
\node[font=\tiny] at (7.50,-1.19) {\(\textcolor{sea}{1}\,\textcolor{red!75!black}{0}\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (8.45,-0.90) {\(1\)};
\node[font=\tiny] at (8.45,-1.19) {\(\textcolor{sea}{1}\,\textcolor{red!75!black}{0}\)};
\node[circle,fill=white,draw=ink,inner sep=1pt,font=\scriptsize] at (9.40,-0.90) {\(2\)};
\node[font=\scriptsize,anchor=west,text=red!75!black] at (9.60,0.90) {\([0,0,0,1,2,1]\)};
\node[font=\scriptsize,anchor=west,text=sea] at (9.60,0.30) {\([0,0,0,1,2,2]\)};
\node[font=\scriptsize,anchor=west,text=red!75!black] at (9.60,-0.30) {\([0,0,1,0,1,2]\)};
\node[font=\scriptsize,anchor=west,text=sea] at (9.60,-0.90) {\([0,0,1,1,1,2]\)};
\end{tikzpicture}
\caption{Left: the levels of \([0,0,1,0,1,2]\) in Lemma~\ref{lem:poly-count}. Each letter \(b\ge1\) is joined to the last letter \(b-1\) before it, and \(v^{(b)}_i\) counts the letters joined to the \(i\)th letter \(b-1\). The counts \(o_0,o_1,o_2=3,2,1\) give \(\dinv=\binom32+\binom22+(3-2)\cdot1=5\). Right: the matching of Example~\ref{ex:poly}, with the heads at \((4,5)\) in teal, those at \((5,4)\) in red, \(a(P)\) and \(b(P)\) under each beginning \(P\), and the pairs made at the framed beginnings.}\label{fig:poly}
\end{figure}

\begin{example}\label{ex:poly}
At deficit \(6\) the sites \((4,5)\) and \((5,4)\) have empty left sides, as the reduced vectors of length \(6\) with second zero at \(3\) and area \(6\) or \(5\), \([0,1,0,1,2,2]\), \([0,1,0,1,1,2]\) and \([0,1,0,1,2,1]\), have deficits \(5\), \(5\) and \(4\), and two heads each (Figure~\ref{fig:poly}),
\[
 (4,5):\ [0,0,0,1,2,2],\ [0,0,1,1,1,2];\qquad (5,4):\ [0,0,0,1,2,1],\ [0,0,1,0,1,2].
\]
We find the partner of \([0,0,1,1,1,2]\) from the numbers \(a(P)\) and \(b(P)\) of heads at \((4,5)\) and at \((5,4)\) that begin with \(P\), written under each beginning \(P\) in Figure~\ref{fig:poly}. Going up from the word, its beginnings \(0,0,1,1,1\) and \(0,0,1,1\) have \(b=0\), so the word is passed up. At \(0,0,1\) the counts agree, and the word is paired there. Going down on the other side, \(b(0,0,1,0)=1\) selects the letter \(0\), and the next letters \(1,2\) are forced, as one head at \((5,4)\) begins with \(0,0,1,0\). So the partner is \([0,0,1,0,1,2]\). Similarly \([0,0,0,1,2,2]\) is paired with \([0,0,0,1,2,1]\) at the beginning \(0,0,0,1,2\). 
\end{example}

\begin{theorem}\label{thm:poly}
At slope one there are choices of the matchings at the sites and of the two reflections, at every deficit, with the following property. For a partition \(\lambda\) of deficit \(k\) given by its Dyck vector of length \(n\), the next member of its chain, its previous member or the fact that it has none, and the member of the opposite chain that is exchanged with \(\lambda\) in \(\Delta_n\), are computed in time polynomial in \(n\). The heads are paired without the signed count. The signed count certifies the existence of the end pairing and is never evaluated.
\end{theorem}
\begin{proof}
We argue by induction on \(k\), assuming the chains of smaller deficit chosen in this way and computable in polynomial time; for \(k=0\) the chain is
\(D_0,D_1,\ldots\) and we use the indices directly.

\textbf{Matching the sites.} Keep the \(\NU_1\) arrows.
By Lemma~\ref{lem:poly-site} they exhaust a site if \(f=h\).
Otherwise the remaining reduced vectors of length \(h\) are
\[
 \begin{aligned}
 \text{right:}&\quad\text{no predecessor, second zero at } f,\ \di=j,\\
 \text{left:}&\quad\text{no successor, second zero at } f+1,\ \di=j-1.
 \end{aligned}
\]
Lemmas~\ref{lem:poly-count} and~\ref{lem:poly-matching}
give the matches and count the unmatched words by beginning.
At reflected sites the first fitting sizes agree, so the
heads have a common length, and so do the ends, by
Lemma~\ref{lem:poly-site}(i). The counts agree for heads
by Theorem~\ref{thm:head-one} and the induction hypothesis,
and for ends by Proposition~\ref{prop:rational-signed-count}
and Lemma~\ref{lem:endpoint-count}. Match by beginnings
and use the pairs in both directions, with the identity at \(j=s\).

Inside a local chain, use or invert its arrow or match.
Put \(R=\max(\binom n2,M+1)\) with \(M=\binom{k+3}2\).

\textbf{Next member.}
At an end \(E\) at \((q+1,s)\), the join follows
\[
 E \xrightarrow{\;\zT\;} \zT E
   \xrightarrow{\;\text{back to the head}\;} y
   \xrightarrow{\;\zH\;} \zH y .
\]
The walk starts at \(\dinv(\zT E)=s-1\) and least area
\(q+1\le\binom n2\), since \(k+q+s\le\binom n2\) and \(k>0\).
It has at most \(s\) steps.

\textbf{Previous member.}
For a head \(x\) at \((p,s)\), walk forward from \(\zH x\)
at \((s,p)\). By Theorem~\ref{thm:tails}, a partition off the
tails first fits a region \(D_H\) with at most \(k+1\) corners.
Each nonempty row of a region ends at a corner (proof of
Lemma~\ref{lem:corners}), so if \(\Delta_h\) is the largest
staircase in \(D_H\), then \(h-1\le k+1\) and
\(D_H\subseteq\Delta_{h+1}\subseteq\Delta_{k+3}\).
Thus there are two outcomes:
\[
 \begin{array}{c|l}
 \text{end }E\text{ with }\dinv(E)=q\le M
      &\zT E\text{ is the previous member at }(p,q+1),\\
 \dinv>M &\text{the local chain is infinite, so no previous member}.
 \end{array}
\]
The walk takes at most \(M+1\) steps at least area \(p\).

\textbf{Opposite member.}
Walk back to the first head \(x\) of the chain \(C=(L_0,\ldots,L_r)\) of \(\lambda\), at \((p_0,s_0)\).
By Theorem~\ref{thm:rank-reflect}(iii),
\[
 C^*=(\zH L_r,\ldots,\zH L_0),\qquad
 \zH x\text{ heads }\zH L_0\text{ at }(s_0,p_0).
\]
Since \(L_0\) has no predecessor, \(\zH L_0\) is infinite.
Opposition gives a member in \(\Delta_n\) at \(t=\binom n2-k-\dinv(\lambda)\).
The last local chain runs through every \(\dinv\) from \(s_0\), so
from \(\zH x\) walk forward for \(t\ge s_0\) and backward for \(t<s_0\).

Backward steps decrease \(\dinv\) and change the least
area only at a join, where it becomes \(q+1\le M+1\).
The reflection exchanges coordinates. With the local
walk bounds and \(t\le\binom n2\), this gives throughout
\[
 \dinv,\ \text{least area}\le R,\qquad \text{first fitting size}\le k+2R .
\]
Each walk uses at most \(R+1\) steps, with the local steps
computed by Lemmas~\ref{lem:poly-count} and~\ref{lem:poly-matching}.
\end{proof}

\begin{corollary}\label{cor:poly-gap}
At slope one there is a choice of chains with the three polynomial-time operations of Theorem~\ref{thm:poly} in which the head reflection at every deficit is that of Theorem~\ref{thm:head-one}, read from the chains of Theorem~\ref{thm:poly} of smaller deficit.
\end{corollary}
\begin{proof}
We keep the local chains and the end reflections of Theorem~\ref{thm:poly} at all deficits, and at each deficit \(k\) replace the head reflection, and so the joins and the chains, by one read from the chains of Theorem~\ref{thm:poly} of smaller deficit. Let \(x\) be a head at \((j,s)\), with \(h\), \(f\), \(m\), \(N\) and \(k'\) as in Theorem~\ref{thm:head-one}.

\textbf{Case \(m\ge1\):}
Here \(H=\binom N2+N-m\) is the first fitting size of \(x\) and \(k'=k-N+2m+1\).
By Lemma~\ref{lem:gaps}, the last missing member \(E\) of the gap of \(x\)
in Theorem~\ref{thm:head-one} is an end of deficit \(k'\) with \(\di E=j-1\) and
\(N(E)=\binom N2+m\), so its least area is \(N(E)-k'-(j-1)=H-k-j=s\),
and \(E\) lies at the site \((j,s)\) of \(x\), where the last case of
Theorem~\ref{thm:sitecount} counts these ends by the same vectors of
\(\cF_m(k',N)\) as the heads. If \(L\) is the local chain of \(E\), the join
\(L\to\zH\zT L\) becomes \(\zT L=\zH(\zH\zT L)\to\zH L\) in the opposite chain by
Theorem~\ref{thm:rank-reflect}(iii), so the reflected gap ends with \(\zT E\),
at \((s,j)\). At each site we match the heads of deficit \(k\) with these ends
by equal lexicographic positions of the reduced vectors, and the head reflection is
\[
 x\text{ at }(j,s)\ \longleftrightarrow\ E\
    \xrightarrow{\ \zT\ }\ E'\ \longleftrightarrow\ x'\text{ at }(s,j).
\]
Here \(E'=\zT E\), and the two outside correspondences are computed from counts
with a given beginning.

\textbf{Case \(m=0\):}
The head is \(0y\). By Lemma~\ref{lem:poly-site}(i), the last
letter of \(y\) is positive, so its subword on zeros and ones
ends in \(1\). In that subword move the last \(1\) just after
the first \(0\). Keep the higher insertion counts of
Lemma~\ref{lem:poly-count} in the order of their occurrences
at each lower level. The resulting vector \(Z\) begins with
\(0,1\); it has the same multiset as \(y\) and
\[
 \di(Z)=j-o_0(y)+(o_0(y)-1)=j-1,\qquad
 \defc(Z)=k-(h-1)+1=k'<k .
\]
Removing the initial zero loses its pairs with the \(o_0(y)\) later zeros,
the moved \(1\) gains one with each of the \(o_0(y)-1\) zeros after it, and by
the formula of Lemma~\ref{lem:poly-count} the higher letters keep their contributions. The inverse moves
the first \(1\) to the end of the subword and prepends zero. For instance, the head \([0,0,1,0,1,2]\) of Example~\ref{ex:poly}, of \(\dinv\) \(5\), has \(y=0,1,0,1,2\) and \(Z=0,1,1,2,0\), of \(\dinv\) \(4\) and deficit \(2\).

By Lemma~\ref{lem:gaps}, \(Z\) and its successor in the
fixed chain of deficit \(k'\) both fit in \(\Delta_N\).
Reflect the consecutive pair and undo the move at its new
first member. The dinvs are
\[
 (j-1,j)\ \longleftrightarrow \left(\tbinom N2-k'-j,\ \tbinom N2-k'-j+1\right),
 \qquad \dinv(x')=\tbinom N2-k'-j+1=s,
\]
as \(f=2\) gives \(k'=k-N+1\), so \(\binom N2-k'-j+1=\binom N2+N-k-j=H-k-j\), \(H\) the first fitting size of \(x\). The pair reflection is an involution, and going back to a
head gives the site \((s,j)\).

In both cases \(\zH\) is that of Theorem~\ref{thm:head-one} for suitable fixed bijections with the bottom vectors. Each step is an operation of Theorem~\ref{thm:poly} on the fixed chains of smaller deficit or a count with a given beginning, so \(\zH\) is computed in polynomial time. The bound has no recurrence in \(k\), as the operations of Theorem~\ref{thm:poly} at deficit \(k'\) use only counts of vectors of deficit \(k'\), never chains of a smaller deficit. Theorem~\ref{thm:rank-reflect} gives the new chains, and the walks in the proof of Theorem~\ref{thm:poly} apply, as they use only the arrows, matches, reflections and Theorem~\ref{thm:tails}.
\end{proof}

\subsection{What changes at slopes \texorpdfstring{\(m\)}{m} and \texorpdfstring{\(1/m\)}{1/m}}\label{subsec:poly-integer}
Lemma~\ref{lem:poly-count} counts level by level, because the \(\dinv\) only asks how many letters of a level come after a given one. At the slopes \(m\) and \(1/m\), written \((a,b)=(1,m)\) and \((a,b)=(m,1)\), the north steps, respectively the east steps, of the boundary path change the height by one, and Lemmas~\ref{lem:int-words}--\ref{lem:int-count} show that the same count works once each letter carries a label.

\begin{lemma}\label{lem:region-bound}
Fix a slope \(b/a\) and put \(\rho=\max(a,b)/\min(a,b)\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every partition of positive deficit has \(N(\lambda)>\rho\).
\item The region \(D_n\) has at least \(r\) corners once \(n\ge r+\rho\binom r2\).
\item Let \(M_k\) be one less than the first index of a region with \(k+2\) corners. A partition of deficit \(k\ge1\) off the tails lies in \(D_{M_k}\), and
\[
 M_k<(k+2)+\rho\tbinom{k+2}2 .
\]
If it lies in \(D_H\), then \(M_k<(k+2)\bigl(1+\tfrac{H(k+1)}2\bigr)\le (H+2)^3\).
\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{Part (i):} Let \(a>b\). The cells \((1,j)\) with \(j\le1+\lfloor a/b\rfloor\) have weight at most \(2a+b\) and precede \((2,1)\), ties going to the smaller row, and every other cell follows \((2,1)\). So the first \(\lfloor a/b\rfloor+1\) cells form the first row, and a partition with \(N(\lambda)\le\lfloor a/b\rfloor+1\) is an initial segment, of deficit zero by Lemma~\ref{lem:witness}. Hence a positive deficit forces \(N(\lambda)\ge\lfloor a/b\rfloor+2>\rho\).
For \(a<b\) use the first column, which fills the first \(\lceil b/a\rceil\) positions; at slope one, \(N(\lambda)\ge2>\rho\).

\textbf{Part (ii):} At slope one \(D_{r+\binom r2}=\Delta_{r+1}\) has \(r\) corners. Let \(a>b\). By the proof of Lemma~\ref{lem:corners} the corners of a region are the last cells of its positive rows, so \(D_n\) has \(r\) corners once it contains \((r,1)\). The cells up to \((r,1)\) lie in rows \(i\le r\), with \(1+\lfloor a(r-i)/b\rfloor\) of them in row \(i\), so the position of \((r,1)\) is at most
\[
 \sum_{i=1}^{r}\Bigl(1+\Bigl\lfloor\frac{a(r-i)}b\Bigr\rfloor\Bigr)\le r+\rho\tbinom r2 .
\]
For \(a<b\) the same sum over the columns bounds the index of \((1,r)\), with a weak bound at a tie.

\textbf{Part (iii):} By the proof of Theorem~\ref{thm:tails}, a partition off the tails whose smallest region \(D_N\) has \(r\) corners has deficit \(k\ge r-1\). The number of corners does not decrease as regions grow, so \(N\le M_k\), and (ii) with \(r=k+2\) bounds \(M_k\). For the second bound, \(\rho<N(\lambda)\le H\) by (i), and \(k\le|\lambda|\le H\).
\end{proof}

\emph{Words.} Let the cells of \(\lambda\) have weight at most \(W\), and put \(t_y=W+1-ay-b\lambda_y\). The word \(w(\lambda)\) is \(t_{W+1},\ldots,t_1\) at slope \(m\). At slope \(1/m\) each row \(y=\lfloor W/m\rfloor+1,\ldots,1\) gives the block \(t_y,\ldots,t_y+m-1\), without negative letters. With height \(W-bj-ay\) after \(j\) columns and \(y\) rows, a letter \(c\) records an upward crossing of the level \(c-\frac12\) by the boundary path of \(\lambda\), a \emph{visit} above this level, and the next downward crossing of the level \emph{closes} it. The word begins with \(0\), is positive afterwards and rises by at most one at each letter (proof of Lemma~\ref{lem:int-words}), so the \emph{parent} of a later letter \(c\) is the last earlier letter \(c-1\), and \(w(\lambda)\) is the preorder word of a plane tree with root \(0\).

The \emph{label} of a visit \(v\), in \([0,m)\), is \(d(v)\equiv-|v|\) at slope \(m\), with \(|v|\) the size of its subtree, and \(u(v)\equiv W+1-\mathrm{pos}(v)\) at slope \(1/m\), with \(\mathrm{pos}(v)\) the position of \(v\) in \(w(\lambda)\); all label congruences are modulo \(m\). We call the label \(m-1\), respectively \(0\), \emph{final}. A visit whose label is not final has a \emph{forced} child: its last child, of label \(d+1\), respectively its first child, of label \(u-1\). The other children are \emph{free}, of label \(0\) respectively \(m-1\), and there are \(e_v\) of them.

\begin{lemma}\label{lem:int-words}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The map \(w\) is a bijection onto the words of the trees with \(W+1\) visits, built from a root of label \(-(W+1)\), respectively \(W\), by giving each visit its forced child and \(e_v\ge0\) free children.
\item The sum \(\Sigma(\lambda)\) of the letters satisfies \(m|\lambda|=\Sigma(\zz)-\Sigma(\lambda)\). The first leaf has level \(W-a\ell(\lambda)\), and the last letter is \(W-b\lambda_1\).
\item If \(u_N=(r,j)\) has weight \(W\), then \(N(\lambda)=N\) exactly when the first child of the root has \(\sigma_N\) visits in its subtree, with \(\sigma_N=mj\), respectively \(j\).
\end{enumerate}
At \(m=1\) every label is final and every child is free, the word is \(0\) followed by the Dyck vector of \(\lambda\) of length \(W\) raised by one, when \(N(\lambda)=N\) the number \(\sigma_N+1\) is the position of its second zero, and the counts below reduce to those of Lemma~\ref{lem:poly-count}.
\end{lemma}

\begin{proof}
\textbf{Part (i):} \textbf{Case slope \(m\):} The rows give
\[
 t_{y-1}-t_y=1-m(\lambda_{y-1}-\lambda_y),\qquad t_{W+1}=0,\qquad t_y\ge1\ (y\le W).
\]
So \(\lambda\) is a partition with weights at most \(W\) exactly when the word starts at \(0\), stays positive, rises by at most one and has \(s\)th letter \(\equiv s-1\). A child \(c\) of \(v\) is one level deeper and follows \(v\) and the subtrees of the earlier children, so by the congruences at \(c\) and \(v\) these subtrees have total size \(\equiv0\). Hence every child but the last has label \(0\), and as \(|v|=1+\sum_c|c|\), the last child has label \(\equiv d(v)+1\); if \(d(v)\) is not final, then \(|v|\not\equiv1\), so \(v\) has children and the last one is forced. \textbf{Case slope \(1/m\):} The rows give
\[
 t_y-t_{y+1}=m-(\lambda_y-\lambda_{y+1}),\qquad t_{\lfloor W/m\rfloor+1}\le0,\qquad t_y\ge1\ (y\le\lfloor W/m\rfloor).
\]
So each block starts at most one above the end of the last one, and a letter that does not rise by one starts a block. The first block has \(W-m\lfloor W/m\rfloor+1\) letters and the others \(m\), so the blocks end exactly at the letters with \(u=0\), and inside a block each letter is the first child, of label \(u-1\), of the letter before it. In both cases labels given by the rule satisfy \(d(v)\equiv-|v|\), respectively \(|v|\equiv u(v)+1\), by induction from the leaves, which gives the converse.

\textbf{Parts (ii) and (iii):} Row \(y\) lowers its letter, or its \(m\) letters, by \(b\lambda_y\). The empty rows give the run \(0,\ldots,W-a\ell(\lambda)\), and \(t_{\ell(\lambda)}\) does not rise. The last letter is \(t_1+a-1\). Apart from the second letter, a letter \(1\) is \(t_y=1\), so row \(y\) ends at weight \(W\). The rows below \(r\) come first, so \(u_N\in\lambda\subseteq D_N\) exactly when the next letter \(1\) is \(t_r\), in position \(\sigma_N+2\).
\end{proof}

\begin{lemma}\label{lem:int-dinv}
If level \(t\) has the visits \(v_1,\ldots,v_{n_t}\) in order, then
\[
 \dinv(\lambda)=\sum_{t\ge0}\Bigl[\binom{n_t}2+\sum_{p=1}^{n_t}(n_t-p)\,e_{v_p}\Bigr].
\]
\end{lemma}

\begin{proof}
\textbf{Part (1): Steps.} Let \(E_j\) be the east step under column \(j\) and \(N_i\) the north step after row \(i\), starting at heights \(h_E\) and \(h_N\). The cell \((i,j)\) is in \(\lambda\) exactly when \(E_j\) comes first, and then, with its arm \(A\) and leg \(L\) as in \eqref{eq:hook},
\[
 h_E-h_N=b(\lambda_i-j+1)+a(i-\lambda'_j)=bA+b-aL .
\]
As \(E_j\) lowers the height from \(h_E\) to \(h_E-b\) and \(N_i\) raises it from \(h_N\) to \(h_N+a\), \eqref{eq:hook} holds exactly when \(h_N<h_E\le h_N+a+b\): the two steps cross a common interval between consecutive integer heights, or \(h_E-b=h_N+a\).

\textbf{Part (2): Visits.} At slope \(m\), \(N_i\) opens a visit \(y\). Then \(E_j\) closes an earlier visit at the level of \(y\), or a visit \(z\) before \(y\) with \(\mathrm{level}(z)=\mathrm{level}(y)+1\), at the lowest of the \(m\) levels it crosses. If \(z\) is the \(s\)th letter, its level is \(s-1\bmod m\).
The last letter of its subtree has level \(s+|z|-2\bmod m\),
so the east steps, which drop by \(m\), cross lowest levels
\(s+|z|-1\bmod m\). Thus the lowest-level case is \(|z|\equiv0\). At slope \(1/m\), \(E_j\) closes a visit \(z\), and in the second case \(N_i\) ends at a visit \(y\) after \(z\) with \(\mathrm{level}(y)=\mathrm{level}(z)-1\) and \(u(y)=0\). So \(\dinv(\lambda)-\sum_t\binom{n_t}2\) is
\begin{gather*}
 \#\{z\text{ before }y:\ \mathrm{level}(z)=\mathrm{level}(y)+1,\ d(z)=0\},\\
 \text{respectively}\quad \#\{z\text{ before }y:\ \mathrm{level}(z)=\mathrm{level}(y)+1,\ u(y)=0\}.
\end{gather*}

\textbf{Part (3): The free children.} Let \(y=v_{p'}\) be at level \(t\). The visits \(z\) at level \(t+1\) before \(v_{p'}\) are the children of \(v_1,\ldots,v_{p'-1}\). At slope \(m\) those of label \(0\) are their free children, since a forced child has label \(d+1\ne0\), which gives \(\sum_{p<p'}e_{v_p}\) and the double sum. At slope \(1/m\) write \(u_p=u(v_p)\) and \(e_p=e_{v_p}\), so that \(v_p\) has \([u_p>0]+e_p\) children, and let \(r_t\) be the count of Part~(2) with \(y\) at level \(t\). Let \(\mathrm{inv}_t\) count the pairs \(p<p'\) at level \(t\) with \(u_p>u_{p'}\). The forced child of \(v_p\) comes first among its children, with label \(u_p-1<m-1\), and the free children have the largest label \(m-1\), so a pair at level \(t+1\) counts in \(\mathrm{inv}_{t+1}\) exactly when it is the forced children of \(v_p\) and \(v_{p'}\), \(p<p'\), with \(u_p>u_{p'}\), or a free child of \(v_p\) and the forced child of \(v_{p'}\), \(p<p'\), and
\[
 \begin{aligned}
 r_t&=\#\{p<p':u_p>u_{p'}=0\}+\sum\nolimits_{p<p',\,u_{p'}=0}e_p,\\
 \mathrm{inv}_{t+1}&=\#\{p<p':u_p>u_{p'}>0\}+\sum\nolimits_{p<p',\,u_{p'}>0}e_p,\\
 r_t+\mathrm{inv}_{t+1}&=\mathrm{inv}_t+\sum\nolimits_p(n_t-p)\,e_p .
 \end{aligned}
\]
The first two lines add up to the third, and summing it over \(t\), the \(\mathrm{inv}_t\) telescope from \(\mathrm{inv}_0=0\) to zero at an empty level, which gives the formula.
\end{proof}

Let \(\kappa_t\in\NN^m\) count the labels at level \(t\), and \(Z_t=\sum_pe_{v_p}\). Then
\begin{equation}\label{eq:int-collapse}
 \kappa_{t+1}=\psi\kappa_t+Z_t\varepsilon,\qquad \sum_{e_1+\cdots+e_n=Z}q^{\sum_p(n-p)e_p}=\begin{bmatrix}Z+n-1\\ n-1\end{bmatrix}_q ,
\end{equation}
where \(\psi\) moves each label that is not final to that of its forced child and \(\varepsilon\) is the unit vector of the free label. Summing the term of level \(t\) in Lemma~\ref{lem:int-dinv} over the \(e_{v_p}\) of total \(Z_t\) gives \(q^{\binom{n_t}2}\) times this \(q\)-binomial coefficient, with \(n=n_t\) the sum of the entries of \(\kappa_t\). So the trees below a level, by \(\dinv\) and size, depend only on its label counts, and at slope \(1/m\), in the form of Part~(2), up to the factor \(q^{\mathrm{inv}_t}\).

\begin{lemma}\label{lem:int-count}
Let \(u_N\) have weight \(W\). The number of \(\lambda\) with \(N(\lambda)=N\), given size and \(\dinv\), given levels \(\delta_L,\delta_R\) of the first leaf and of the last letter, and word beginning with \(P\), is computed in time \(W^{O(m)}\).
\end{lemma}

\begin{proof}
\textbf{Part (1): The first leaf.} It is at level \(\delta_L\) exactly when the word begins with \(0,1,\ldots,\delta_L\) but not with \(0,1,\ldots,\delta_L+1\), a difference of two counts with longer beginnings.

\textbf{Part (2): The beginning.} Let \(L\) be the level of the last letter of \(P\). As in Lemma~\ref{lem:poly-count}, the visits of \(P\) come first at each level. At a level \(t\le L\) the last of them is the ancestor \(o_t\) of the last letter of \(P\), the \emph{open} visit: after its children in \(P\) it gets \(x_t\ge0\) more children, which come before every other visit of level \(t+1\) outside \(P\). Every other visit of \(P\) has all its children in \(P\), so its label and \(e_v\) are fixed. For \(t<L\) at slope \(m\), if \(x_t>0\) the child \(o_{t+1}\) is free, since it has a later sibling; otherwise it is the last child of \(o_t\), with the label given by the rule before Lemma~\ref{lem:int-words}. At slope \(1/m\) its label is read from its position.

\textbf{Part (3): The state.} \emph{Region one} is the subtree of the first child of the root, empty if the root has no child, and \emph{region two} consists of the other visits below the root. The path from the root to the last letter passes through the last visit \(g_t\) of each level \(t\le\delta_R\), and \(g_{t+1}\) is the last child of \(g_t\); we follow it as \(\delta_R\) gives \(\lambda_1\) (Lemma~\ref{lem:int-words}(ii)). When \(g_t\) has no child we record \(\delta_R=t\); deeper levels may still have visits, but none on this path. If \(g_t=o_t\), its children are the known children in \(P\) and the \(x_t\) further children, so its free children contribute only through \(o_t\), and \(g_{t+1}\) is the last of the \(x_t\) children if \(x_t>0\), and \(o_{t+1}\) if \(x_t=0\) and \(t<L\); if \(x_t=0\) and \(t=L\), the stopping rule above applies. If \(g_t\) is not in \(P\), it is kept separate: its children but the last join the block of its region, and the last is \(g_{t+1}\). So at each level the visits form, in this order, those of \(P\), the others of region one, those of region two, and \(g_t\) if it is kept separate. A state at level \(t\) is
\[
 \bigl(t,\ \text{open label},\ \kappa^{(1)},\ \kappa^{(2)},\ \text{tagged last label or }\delta_R,\ \#\text{visits},\ \#\text{visits in region one}\bigr).
\]
The numbers of visits are totals up to level \(t\). The tag says whether the last label is at \(o_t\) or at a separate \(g_t\), and \(\delta_R\) is recorded after the last visit ends. As \(g_1\) is the last child of the root, every \(g_t\) with \(1\le t\le\delta_R\) descends from it, so it is in region one if the root has one child and in region two otherwise, that is, exactly when region two has a visit already counted at level \(1\).
With the open and last labels, the label counts determine those of the next level by \eqref{eq:int-collapse}, and the numbers of visits are checked at the end against \(W+1\) and \(\sigma_N\). A transition chooses \(x_t\), the number \(e_{g_t}\) for a separate \(g_t\), and the numbers \(Z^{(1)},Z^{(2)}\) of free children in the two blocks, of sizes \(n^{(1)},n^{(2)}\). Put \(s=1\) if \(g_t\) is kept separate and \(s=0\) otherwise. By Lemma~\ref{lem:int-dinv} and \eqref{eq:int-collapse}, the \(\dinv\) gets \(\binom{n_t}2\), the terms of \(P\) and the open visit, and
\[
 q^{(n^{(2)}+s)Z^{(1)}}\begin{bmatrix}Z^{(1)}+n^{(1)}-1\\ n^{(1)}-1\end{bmatrix}_q q^{sZ^{(2)}}\begin{bmatrix}Z^{(2)}+n^{(2)}-1\\ n^{(2)}-1\end{bmatrix}_q ,
\]
as outside its block a visit in the first block outside the prefix is followed by the \(n^{(2)}\) visits of the second block and \(s\) separate ones, and one in the second block by \(s\), while a separate last visit contributes zero to \(\sum_p(n_t-p)e_p\). A block of size \(0\) contributes \([Z=0]\), and the level adds \(t\,n_t\) to \(\Sigma\). The count ends at the first empty level with \(W+1\) visits, \(\sigma_N\) in region one. The numbers in a state are at most \(W+1\) and \(m\le W\), so there are at most \((W+2)^{2m+6}\) states. A transition makes at most \((W+2)^4\) choices and multiplies polynomials recording \(\dinv\) and \(\Sigma\) as exponents, both bounded by \(W^2\), so the count takes time \(W^{2m+O(1)}\).
\end{proof}

\begin{lemma}\label{lem:int-arrows}
Let \(\ell=\ell(\lambda)\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item At slope \(m\), \(\lambda\) has a successor exactly when \(\lambda_1\le\lfloor(\ell+1)/m\rfloor+1\), and then \(\NU_x(\lambda)\) has the rows \(\lfloor(\ell+1-p)/m\rfloor+1\) for \(p=1,\ldots,m\), followed by \(\lambda_1-1,\ldots,\lambda_\ell-1\).
\item At slope \(1/m\), \(\lambda\) has a successor exactly when \(\lambda_{\ell-1}\ge m\) (if \(\ell\ge2\)) and \(\lambda_1\le1+m\ell+\min(\lambda_\ell,m)\), and \(\eta\ne\zz\) has a predecessor exactly when \(m(\ell(\eta)-1)<\eta_1\).
\item At slope \(m\), let \(u_N\) and \(u_{N+1}\) have weights \(W\) and \(W'\), and \(N(\lambda)=N\). Then \(w(\NU_x\lambda)\) is \(0,\ldots,W'-\ell-m\), then the last \(\ell\) letters of \(w(\lambda)\) raised by \(W'-W\), then \(t'_m,\ldots,t'_1\), with \(t'_p=W'+1-p-m(\lfloor(\ell+1-p)/m\rfloor+1)\).
\end{enumerate}
So the counts of Lemma~\ref{lem:int-count} with no successor, or no predecessor, take time \(W^{O(m)}\).
\end{lemma}

\begin{proof}
\textbf{Parts (i) and (ii):} The next cell \(\sigma(z)\) of \eqref{eq:shift} has the same weight in the nearest later row or, if there is none, weight one more in the first row possible. As the weights are \(i+mj\) at slope \(m\) and \(mi+j\) at slope \(1/m\), it is
\begin{gather*}
 (i,j)\mapsto(i+m,j-1)\ (j\ge2),\qquad (i,1)\mapsto\bigl(1+(i\bmod m),\,1+\lfloor i/m\rfloor\bigr),\\
 (i,j)\mapsto(i+1,j-m)\ (j>m),\qquad (i,j)\mapsto\bigl(1,\,m(i-1)+j+1\bigr)\ (j\le m).
\end{gather*}
At slope \(m\) the cells \((i,1)\) of the first column, and \(u_1=(1,1)\), the second formula at \(i=0\), go to the rows \(p\le m\) of \(P(\lambda)\) of \eqref{eq:shift}, row \(p\) receiving the \(\lfloor(\ell+1-p)/m\rfloor+1\) values \(i\equiv p-1\), while the rest of row \(i\) moves to row \(i+m\). So \(P(\lambda)\) is a partition exactly when row \(m\) has at least \(\lambda_1-1\) cells, which is the test (i). At slope \(1/m\) the first row of \(P(\lambda)\) is an interval when the rows above \(\ell\) reach \(m\), of length \(1+m(\ell-1)+\min(\lambda_\ell,m)\ge\lambda_1-m\). Backwards, \((1,c)\), \(c\ge2\), fill the first \(m\) columns row by row, so the rows \(2,\ldots,\ell(\eta)\) need \(\ell(\eta)-1\le\lfloor(\eta_1-1)/m\rfloor\).

\textbf{Part (iii):} By (i), \(t'_{i+m}=t_i+W'-W\) for \(i\le\ell\), and the rows below \(\ell+m\) are empty.

\textbf{The counts:} The tests of (i) and of \(\eta\) in (ii) read \(\ell\) and \(\lambda_1\) from \(\delta_L,\delta_R\) by Lemma~\ref{lem:int-words}(ii). The successor test at slope \(1/m\) also reads \(\lambda_\ell\) and \(\lambda_{\ell-1}\), which give the two blocks after the first run, so we add \(O(W^3)\) longer beginnings. For the predecessor at slope \(m\) we subtract the \(\NU_x(\lambda)\) with \(\lambda\) passing the test (i), \(N(\lambda)=N-1\) and \(\dinv\) and size one less, as \(\NU_x\) keeps the deficit and raises \(\dinv\), size and \(N\) by one (Theorem~\ref{thm:legal}). For each \(\ell\), \(P\) must agree with \(0,\ldots,W'-\ell-m\) and then with \(t'_m,\ldots,t'_1\); its letters in between, lowered by \(W'-W\), follow \(0,\ldots,W-\ell\) as a beginning of \(w(\lambda)\) with first leaf \(W-\ell\). This is the translation of a beginning used at the sites below.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:poly-integer}]
We change the proof of Theorem~\ref{thm:poly} in three places; for \(k=0\) we use the indices of \(D_0,D_1,\ldots\).

\textbf{Sites:} At a site of first fitting size \(H'\) the right side has no predecessor and the left side, of first fitting size \(H'-1\), no successor, and the size is \(k+\dinv\). Let \(u_{H'}\) and \(u_{H'-1}\) have weights \(W'\) and \(W\). Every integer \(w\ge m+1\) is the weight of a cell, \((w-m,1)\) respectively \((1,w-m)\), and no smaller integer is, so the weights of \(u_1,u_2,\ldots\) are \(m+1\) and then consecutive integers, and \(W'-W\in\{0,1\}\). If \(W'=W+1\), the left words are written for \(W'\) as
\[
 w'(\lambda)=0,\ w(\lambda)+1,
\]
since every \(t_y=W+1-ay-b\lambda_y\) grows by one and one letter \(0\) appears in front. A beginning \(P'\) of \(w'(\lambda)\) with \(|P'|\ge2\) is \(0\) followed by \(P+1\) for a beginning \(P\) of \(w(\lambda)\), and the beginnings \(\varnothing\) and \(0\) are met by every word. So the counts with a given beginning of Lemmas~\ref{lem:int-count} and~\ref{lem:int-arrows} serve both sides at the common length \(W'+1\).

\textbf{Heads and ends:} We match the sites and pair the heads and the ends by Lemma~\ref{lem:poly-matching} as in the proof of Theorem~\ref{thm:poly}, with these counts in place of those of Lemma~\ref{lem:poly-count}; at reflected sites the heads, and the ends, are words of one length and equinumerous by Proposition~\ref{prop:rational-signed-count} and Lemma~\ref{lem:endpoint-count}.

\textbf{Walks:} The next, previous and opposite members are found by the walks in the proof of Theorem~\ref{thm:poly}, with \(\binom{k+3}2\) replaced by \(M_k\le(H+2)^3\) of Lemma~\ref{lem:region-bound}(iii). So every \(\dinv\), size and first fitting size \(N\) met is at most a polynomial in \(H\), the weight of \(u_N\) is at most \(N+m\), and \(m<H\) for \(k\ge1\) by Lemma~\ref{lem:region-bound}(i). Each step uses polynomially many counts with a given beginning, through the two matchings, each in time \(W^{2m+O(1)}\). So the three operations take time \(H^{O(m)}\); a bound uniform in \(m\) is open. 
\end{proof}

\begin{example}\label{ex:poly-integer}
At slope \(2\) let \(\lambda=(2,2)\), of deficit \(1\). Its last cell \((2,2)=u_5\) has weight \(W=6\), and
\[
 w(\lambda)=0,1,2,3,4,1,2,\qquad d=1,0,1,0,1,0,1,\qquad e=2,0,1,0,0,0,0 .
\]
Here \(d\equiv-|v|\) for the subtree sizes \(7,4,3,2,1,2,1\), and \(e\) counts the free children. The first child of the root has \(4=mj\) visits, so \(N(\lambda)=5\). With \(n_t=1,2,2,1,1\),
\[
 \dinv(\lambda)=0+1+(1+1\cdot1)+0+0=3,\qquad |\lambda|=\tfrac12\bigl(\Sigma(\zz)-\Sigma(\lambda)\bigr)=\tfrac12(21-13)=4 .
\]
The first leaf is at \(4=W-\ell\) and the last letter is \(2=W-2\lambda_1\). So \(\lambda_1=2\le\lfloor3/2\rfloor+1\), and by (iii) with \(W'=6\) the word of \(\NU_x(\lambda)=(2,1,1,1)\) is \(0,1,2,\ 1,2,\ 3,2\).
\end{example}

\subsection{Comparison on Dyck vectors}\label{subsec:timings}\label{subsec:benchmark}

At slope one we compare the number of moves that three maps exchanging area and \(\dinv\) need to compute the image of one Dyck vector, as Baek, Hwang, La and Yang do for their walk \cite[Section~7]{BHLYBijection}. Our program uses the matchings by common beginning of Theorem~\ref{thm:poly}, and it finds the opposite member through the tails: it follows the chain of the input forward to its first member in a tail, reads \(\mu\) from the removable corners missing from its smallest region (Theorem~\ref{thm:tails}), and walks from the head \(\zH\TI(\mu)\) of the opposite chain (Lemma~\ref{lem:tail-head-one}) to \(\dinv\) \(\binom n2-k-j\). From a member of the opposite tail it uses the corner formula directly. For it a move is one step of \(\NU_1\) or of its inverse, one join, or one reflection \(\zT\) or \(\zH\). We implemented the map \(\Phi_n\) of Hawkes \cite{HawkesSymmetry} and the bijection \(\Omega_n\) defined by the walk of Baek, Hwang, La and Yang \cite{BHLYBijection}, without their further construction of an involution. For \(\Omega_n\) a move is a hook move, counted as in \cite[Section~7]{BHLYBijection}, and our implementation reproduces their counts, for instance the \(1{,}788\) hook moves of \(\Omega_5(0,0,0,0,0)\). For \(\Phi_n\) a move is one application of an elementary map of \cite{HawkesSymmetry}: a letter move, an embedding or its inverse, a rearrangement or relabelling of a word, or \(\tau\). Table~\ref{tab:moves} gives the largest and average counts over the completed inputs at each length, together with the number reached in the unfinished run of \(\Omega_7\).

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}rrccc@{}}
\toprule
\(n\)&Dyck vectors& Our map& Hawkes's \(\Phi_n\)&Baek et al.'s \(\Omega_n\)\\
\midrule
5&42&\(30\) / \(5.5\)&\(78{,}845\) / \(23{,}496\)&\(1{,}788\) / \(191.5\)\\
6&132&\(46\) / \(11.7\)&\(992{,}197\) / \(242{,}483\)&\(50{,}970\) / \(2{,}343.7\)\\
7&429&\(110\) / \(23.2\)&\(60{,}751{,}322\) / \(5{,}832{,}948\)\(^{*}\)&\(>241{,}256\) on \((0,\ldots,0)\)\(^{*}\)\\
8&1{,}430&\(175\) / \(40.6\)&&\\
9&4{,}862&\(331\) / \(65.2\)&&\\
\bottomrule
\end{tabular}
\caption{The largest and the average number of moves per Dyck vector. \(^{*}\)The runs of \(\Phi_7\) and \(\Omega_7\) were stopped after the same fixed computing time, \(\Phi_7\) after \(316\) of the \(429\) vectors and \(\Omega_7\) during its first vector, the zero vector. Neither was run for \(n\ge8\).}\label{tab:moves}\label{tab:timings}
\end{table}

A move of each map is a different operation, so the table compares how the numbers of moves grow with \(n\), not single values. Between its moves, our program finds places in the chains by counting Dyck vectors with a given beginning, and each such count takes time polynomial in \(n\) (Lemma~\ref{lem:poly-count}). For the \(132\) vectors of length \(6\), the three implementations took \(2.1\), \(31.3\), and \(596.6\) elapsed seconds, respectively, summed over the individual calls on one computer. For every completed input the area and \(\dinv\) of the output are the \(\dinv\) and area of the input, and our map and \(\Phi_n\) are involutions on every completed length.

\section{Open problems}\label{sec:open}

For several paths we have global chains only at slope one (Theorem~\ref{thmC}). There, chains of step one come only from matching whole \(\dinv\) classes by rank (Theorem~\ref{thm:square-unit}), they cannot keep every arrow of the successor on the lowest path (Proposition~\ref{prop:keep-arrows}), and the head reflection of the tree rule still uses the signed count of Proposition~\ref{prop:square-count}. Away from slope one we have no successor on nests, and Theorem~\ref{thm:rank} with \(d=1\) would need the comparisons \(|X_j|\le|X_{j+1}|\).

\begin{problem}\label{prob:paths}
Let \(r\ge2\) and fix a slope \(b/a\). Divide the constant-label nests of \(r\) paths of each deficit, in the LW dens of \(\mu,\mu^+,\mu^{++},\ldots\) (Proposition~\ref{prop:legraise}), into chains of step one, opposite in every den, by a rule that gives the next member directly from the nest and pairs the heads using only the chains of smaller deficit.
\end{problem}

Theorem~\ref{thmD} computes the chains of one path in polynomial time at the slopes \(1\), \(m\) and \(1/m\). At the other slopes the walks stay in regions of polynomial size (Lemma~\ref{lem:region-bound}), and only one count is missing: the partitions in \(D_H\) at a site, with a given beginning, that have no predecessor, on the right side, or no successor, on the left side.

\begin{problem}\label{prob:poly}
Find global chains whose next member, previous member and opposite member are computed in polynomial time: for one path at every slope \(b/a\), in time polynomial in \(H\) and in the number of digits of \(a\) and \(b\) for a partition in \(D_H\), and for \(r\ge2\) paths at slope one, in time polynomial in \(T\) for a tuple in a cap \(D_T\), for fixed \(r\).
\end{problem}

\appendix
\makeatletter\g@addto@macro\normalsize{\advance\abovedisplayskip-3pt\advance\belowdisplayskip-3pt\advance\belowdisplayshortskip-2pt}\makeatother\normalsize
\section{The symmetric counts}\label{app:counts}

We prove the symmetry for every den, giving Corollary~\ref{cor:capcount} and Proposition~\ref{prop:rational-signed-count}.

\subsection{Signed sets, exchanges and comparison}\label{subsec:signed-sets}\label{sec:capcount}

A \emph{signed set} is a finite set whose elements carry a sign $\pm$ and a weight. A weight is a product of integer powers of $q$, $t$ and variables $z_1,z_2,\ldots$. We write $Q=q^{-1}$. For a signed set $X$, the set $-X$ is $X$ with every sign reversed. In a disjoint union each element remembers its summand, and in a product an element is a pair, with the product of the two signs and weights. A signed sum of weights such as $1-u$ stands for the signed set with one element for each term.

We write $X\simeq Y$ if there is an involution of $X\sqcup(-Y)$ without fixed points that preserves weights and reverses signs. We call such an involution a \emph{matching}. In particular, if $X\simeq Y$, then for every weight the signed numbers of elements of that weight in $X$ and in $Y$ agree. Matchings compose: if \(X\simeq Y\) and \(Y\simeq Z\), join the opposite-sign copies of each element of \(Y\). The paths alternate between these joins and matching edges, with a matching edge at each end, so their endpoints in \(X\sqcup(-Z)\) have opposite signs, and pairing them gives \(X\simeq Z\) \cite{GaMi}.

Fix a total order on weights that is compatible with multiplication.

\begin{lemma}\label{lem:sc-factor}
Let $F$, $X$ and $Y$ be signed sets, and suppose that $F$ has exactly one element of least weight. If $F\times X\simeq F\times Y$, then $X\simeq Y$.
\end{lemma}

\begin{proof}
Put \(Z=X\sqcup(-Y)\) and let \(f_0\) be the unique element
of \(F\) of least weight \(w_0\). Among pairs of weight \(w_0w\),
\[
 (f,z)\in F\times Z,\quad f\ne f_0
 \qquad\Longrightarrow\qquad
 \operatorname{wt}(z)=w_0w/\operatorname{wt}(f)<w .
\]
Induct on the weights of \(Z\). For these pairs use the matching
already constructed at lower weights, keeping \(f\) fixed.
Together with the given matching on \(F\times Z\), the two
matchings give alternating paths with endpoints
\((f_0,z)\) and \((f_0,z')\). At each endpoint the only edge is from the given matching.
Alternation therefore gives odd length and opposite endpoint signs. Pairing the corresponding \(z,z'\) matches
the elements of \(Z\) of weight \(w\).
\end{proof}

We apply Lemma~\ref{lem:sc-factor} when \(F\) is a product of factors \(1-x\) and \(Q-x\), with \(x\) a ratio of two variables, or the set \(\mathcal W\) of Section~\ref{app:den-count}. In each case \(F\) has exactly one element of least weight. We then say that we \emph{cancel the factor \(F\)}.

Fix adjacent positions $i,i+1$, put $u=z_i/z_{i+1}$, and let $s$ interchange the variable names $z_i,z_{i+1}$ throughout a weight, which in particular exchanges their exponents and gives the action on ratios stated below. We describe maps that send an element to a signed set of elements; they are applied from right to left. For an element whose exponents at $i,i+1$ are $a,b$, let $R$ give the elements obtained by multiplying the weight by
\[
 \begin{array}{ll}
 u^{-1},u^{-2},\ldots,u^{-(a-b)},\ \text{each with sign }+, & \text{if }a>b,\\
 1,u,\ldots,u^{b-a-1},\ \text{each with sign }-, & \text{if }a<b,
 \end{array}
\]
and nothing if $a=b$. So the exponents of the outputs lie between $a$ and $b$, with the same sum. Put
\[
 A=(Q-u)R,\qquad \varphi=Q+A,\qquad \varphi^{-1}=Q^{-1}(1+A),
\]
where $1$ keeps the element and a weight multiplies it. In \(A=(Q-u)R\), each output of \(R\) contributes a copy with weight multiplied by \(Q\) and one with weight multiplied by \(u\) and sign reversed. We write $R_i,A_i,\varphi_i,s_i$ when the positions must be named.

\begin{lemma}\label{lem:sc-interval}
\begin{gather*}
 (1-u)R\simeq s-1,\qquad sR\simeq uR,\qquad RA\simeq-(Q+1)R,\\
 \varphi\varphi^{-1}\simeq\varphi^{-1}\varphi\simeq1,\qquad R\varphi\simeq R\varphi^{-1}\simeq-R .
\end{gather*}
\end{lemma}

\begin{proof}
For exponents \((a,b)\), put \(d=a-b\). In \((1-u)R\) the
consecutive shifts cancel, leaving \(u^{-d}-1\) times the input.
The swap multiplies the input by \(u^{-d}\), since
\[
 z_i^b z_{i+1}^a = u^{-d}z_i^a z_{i+1}^b .
\]
This gives \((1-u)R\simeq s-1\). Reversing the interval of
shifts gives \(sR\simeq uR\).

Apply the first rule to every output of \(A=(Q-u)R\). Since
\(su=u^{-1}s\), we obtain
\begin{align*}
 (1-u)RA&\simeq (s-1)(Q-u)R\\
 &= QsR-u^{-1}sR-QR+uR\\
 &\overset{sR\simeq uR}{\simeq} (Qu-1-Q+u)R=-(1-u)(Q+1)R .
\end{align*}
Since \(u\ne1\), \(1-u\) has a unique least-weight term.
Cancel it by Lemma~\ref{lem:sc-factor} and multiply on the left by \(Q-u\):
\[
 RA\simeq-(Q+1)R,\qquad
 A^2=(Q-u)RA\simeq-(Q+1)A .
\]
Then
\[
 \varphi\varphi^{-1}=Q^{-1}(Q+A)(1+A)\simeq Q^{-1}\bigl(Q+(Q+1)A+A^2\bigr)\simeq1.
\]
The same product gives \(\varphi^{-1}\varphi\simeq1\), and
the rule for \(RA\) gives
\[
 R\varphi=QR+RA\simeq-R,\qquad
 R\varphi^{-1}=Q^{-1}(R+RA)\simeq-R.
\]
\end{proof}

\begin{lemma}\label{lem:sc-braid}
For $|i-j|>1$ we have $\varphi_i\varphi_j\simeq\varphi_j\varphi_i$, and $\varphi_i\varphi_{i+1}\varphi_i\simeq\varphi_{i+1}\varphi_i\varphi_{i+1}$.
\end{lemma}

As identities of operators on Laurent polynomials these are the braid relations of the Demazure--Lusztig operators \cite[\S4.2, (68)]{BHMPS}, and the proof below gives them as matchings.

\begin{proof}
\textbf{Part (1): Expansion by label.} Maps at distant positions commute by exchanging their independent choices. For three adjacent positions put $u=z_i/z_{i+1}$ and $v=z_{i+1}/z_{i+2}$. For the ratio $x$ at an adjacent pair, $\varphi=Q+A$ with $A=(Q-x)R$, and the rule $(1-x)R\simeq s-1$ of Lemma~\ref{lem:sc-interval} gives
\[
 (1-x)\varphi=Q(1-x)+(Q-x)(1-x)R\simeq(Q-x)s+(1-Q)x .
\]
Write
\[
 B_x=\frac{(1-Q)x}{1-x},\qquad C_x=\frac{Q-x}{1-x},
\]
so that $\varphi=C_xs+B_x$ once the factor $1-x$ is cancelled. Here \(B_x\) is the choice that keeps the two positions and \(C_x\) the choice that exchanges them; both are shorthand with the clearing factor \(1-x\), as in the finite signed sets at the end of the proof. In the eight terms of $\varphi_i\varphi_{i+1}\varphi_i$, move each exchange to the right, using $s_i(u,v,uv)=(1/u,uv,v)$ and $s_{i+1}(u,v,uv)=(uv,1/v,u)$. Grouped by the exchanges on the right, the terms are
\[
\begin{array}{c@{\qquad}l@{\qquad\qquad}c@{\qquad}l}
 1 & B_u^2B_v+C_uB_{uv}C_{1/u}, & s_i s_{i+1} & C_uC_{uv}B_v,\\
 s_i & C_u(B_uB_v+B_{uv}B_{1/u}), & s_{i+1}s_i & B_uC_vC_{uv},\\
 s_{i+1} & B_uC_vB_{uv}, & s_is_{i+1}s_i & C_uC_{uv}C_v.
\end{array}
\]
\textbf{Part (2): Matching the labels.} The other side is obtained by exchanging $u$ with $v$ and $i$ with $i+1$. The terms at $s_is_{i+1}$, $s_{i+1}s_i$ and $s_is_{i+1}s_i$ match by exchanging the factors. At \(s_i\) we need
\[
 B_uB_v+B_{uv}B_{1/u}\simeq B_vB_{uv}.
\]
Clear denominators and retain the common factor \((1-Q)^2uv\). Then
\[
 (1-uv)-(1-v)-v(1-u)
 =(1-uv)-1+v-v+uv\simeq\varnothing .
\]
For \(s_{i+1}\) exchange \(u,v\).

At $1$, the rules $C_x=Q-B_x$ and $B_x+B_{1/x}=Q-1$ give $C_xC_{1/x}\simeq Q+B_xB_{1/x}$, and the remaining difference
\[
 B_u(B_uB_v+B_{uv}B_{1/u})-B_v(B_uB_v+B_{uv}B_{1/v})
\]
cancels by the previous rule. To make these steps matchings of finite signed sets, multiply both sides by $(1-u)^3(1-v)^3(1-uv)^3$. Each term has at most three factors with ratios among \(u,v,uv\) or their inverses. Use \(1-x^{-1}=-x^{-1}(1-x)\) and Lemma~\ref{lem:sc-interval} on each to obtain finite signed sets. The pairings above keep the other factors fixed, and Lemma~\ref{lem:sc-factor} cancels the product.
\end{proof}

Give the positions distinct integers $\rho_1,\ldots,\rho_N$, called \emph{ranks}, and fix $\epsilon>0$ so small that $\epsilon|\rho_i-\rho_j|<1$ for all $i,j$. For a vector $\lambda$ of integers, the \emph{perturbed exponent} at $i$ is $\lambda_i+\epsilon\rho_i$. Let $\chi_i(\lambda)=1$ if the perturbed exponents at $i$ and $i+1$ increase, and $\chi_i(\lambda)=0$ otherwise. Write $s_i\rho$ and $s_i\lambda$ for the lists with the entries at $i,i+1$ exchanged.

\begin{definition}\label{def:sc-E}
If $\lambda$ is weakly decreasing, $E^\rho_\lambda$ consists of one positive element of weight $z^\lambda=\prod_iz_i^{\lambda_i}$. Otherwise, let $i$ be the leftmost position with $\lambda_i<\lambda_{i+1}$, and put
\begin{equation}\label{eq:sc-adjacent}
 E^\rho_\lambda=Q^{[\rho_i>\rho_{i+1}]-\chi_i(\lambda)}\,\varphi_i^{\pm1}\,E^{s_i\rho}_{s_i\lambda},
\end{equation}
with $\varphi_i$ if $\rho_i<\rho_{i+1}$ and $\varphi_i^{-1}$ if $\rho_i>\rho_{i+1}$. As before, \([P]\) is \(1\) if \(P\) holds and \(0\) otherwise. For the vector $-\mu$ and the reversed ranks $\bar\rho=-\rho$ put $G^\rho_\mu=E^{\bar\rho}_{-\mu}$.
\end{definition}

The number of pairs $i<j$ with $\lambda_i<\lambda_j$ drops by one at each step of the definition, so it ends.

\begin{lemma}\label{lem:sc-sorting}
\leavevmode
\begin{enumerate}
\item The rule \eqref{eq:sc-adjacent} holds up to matching at every $i$, not only at the leftmost $i$ with $\lambda_i<\lambda_{i+1}$.
\item Every element of $E^\rho_\lambda$ has an exponent vector $\nu$ with the same sum as $\lambda$, and the decreasing rearrangements satisfy $\nu^\downarrow\le\lambda^\downarrow$ in dominance order. Exactly one element has $\nu=\lambda$. It is positive and has weight $z^\lambda$. The other elements with $\nu^\downarrow=\lambda^\downarrow$ have fewer pairs $i<j$ with $\nu_i<\nu_j$ than $\lambda$ has.
\end{enumerate}
\end{lemma}
An adjacent exchange changes only the contribution of the exchanged pair to the number of strict increasing pairs. A strict ascent exchange removes that pair.
\begin{proof}
\textbf{Part (1).}
A double exchange cancels by Lemma~\ref{lem:sc-interval}
and the opposite powers of \(Q\). In the two orders of three adjacent exchanges in Lemma~\ref{lem:sc-braid}, each
pair exchanges once in the same direction on both sides, so the
powers agree. For a total order
of three ranks the mixed relations follow by composition with the
inverses in Lemma~\ref{lem:sc-interval}, for example
\[
 \varphi_i\varphi_{i+1}\varphi_i^{-1}
 \simeq\varphi_{i+1}^{-1}\varphi_i\varphi_{i+1}.
\]
Two choices of strict ascent either commute or lie in a strictly increasing triple. In that triple the two three-exchange orders meet at the same reversed triple. Induction on the number of strict increasing pairs connects the continuations. An exchange of
equal exponents, with the factor of \eqref{eq:sc-adjacent}, fixes
the equal pair. Thus all choices give matched sets.

\textbf{Part (2).}
Each adjacent output keeps the sum of the two exponents and lies
between them. So for the decreasing rearrangement \(\nu^\downarrow\)
of every output we have
\[
 \sum_{i=1}^{j}\nu_i^\downarrow\le
 \sum_{i=1}^{j}\lambda_i^\downarrow
 \qquad\text{for all }j,
\]
with the total sum fixed. An output strictly inside the adjacent
interval makes dominance strict. To keep the rearrangement, each
step must keep or exchange the two exponents. Starting at the
sorted vector, the number of increasing pairs grows by at most
one per step, and the number of steps is exactly the number of
increasing pairs of \(\lambda\). Thus equality requires the
exchange at every step, which yields \(\lambda\) itself. The weight of a strict exchange, including its prefactor, is
\(Q^{-1}\cdot Q=1\) or \(1\cdot1=1\), both positive.
Thus the leading element is \(z^\lambda\).
\end{proof}

We order exponent vectors first by dominance of their decreasing rearrangements, and then by the number of pairs $i<j$ with $\nu_i<\nu_j$. By Lemma~\ref{lem:sc-sorting}(2), $\lambda$ is the largest exponent vector in $E^\rho_\lambda$, and it occurs once.

\begin{definition}\label{def:sc-compare}
For signed sets $X$ and $Y$, let $\langle X,Y\rangle$ be the signed set of the triples $(x,y,e)$ with $x\in X$, $y\in Y$ and a choice $e$ of edges such that the total exponent of every variable is zero. For each pair $i<j$ the edges are any number of positive edges of weight $Q^{-1}z_i/z_j$ and at most one negative edge of weight $z_i/z_j$.
\end{definition}

For finite $X$ and $Y$ the comparison is finite. An edge crosses the cut after $j$ if one endpoint is at most $j$ and the other is greater than $j$. Its multiplicity is bounded by the total crossing multiplicity, which the zero-exponent test fixes from the prefix sum of the exponents through $j$.

\begin{lemma}\label{lem:sc-move}
$\langle AX,Y\rangle\simeq\langle X,AY\rangle$, and the same holds for $\varphi$ and $\varphi^{-1}$.
\end{lemma}

\begin{proof}
Let \(A\) act at \(i,i+1\). Pair the \(-u\) term of \(A\)
with \(p\) positive edges there against \(Q\) with \(p+1\),
of weights \(\pm Q^{-p}u^{p+1}\). The terms left use \(Q\),
no positive edge at the pair and the optional negative edge.
By Lemma~\ref{lem:sc-interval} these give
\[
 Q(1-u)R\simeq Q(s-1).
\]
The first cancellation removes every positive edge at the pair,
and the optional negative edge there is included in \(Q(1-u)R\).
So the \(s\) term only exchanges the endpoints of the remaining
edges, all of whose directions are preserved, and we move the
exchange to \(Y\). Reversing the two
matchings on the side of \(Y\) gives
\(\langle AX,Y\rangle\simeq\langle X,AY\rangle\), and the two
linear combinations \(Q+A\) and \(Q^{-1}(1+A)\) give the other
statements.
\end{proof}

\begin{proposition}\label{prop:sc-comparison}
$\langle E^\rho_\lambda,G^\rho_\mu\rangle$ is matched with one positive element of weight $1$ if $\lambda=\mu$, and with the empty set otherwise.
\end{proposition}

\begin{proof}
All edges have total degree zero, so assume
\(|\lambda|=|\mu|\). Sort \(\mu\) increasingly, to \(\mu^\uparrow\), by adjacent
exchanges, carrying \(\lambda,\rho\) along to \(\lambda',\rho'\).
At one exchange put \(\delta=[\rho_i>\rho_{i+1}]\) and write
\(\chi_\lambda,\chi_\mu\) for the two ascent tests at \(i\).
The rank and ascent tests on \((-\mu,-\rho)\) are
\(1-\delta,1-\chi_\mu\). Apply \eqref{eq:sc-adjacent} on
both sides by Lemma~\ref{lem:sc-sorting}(1); the two factors
have combined exponent
\[
 (\delta-\chi_\lambda)+(1-\delta)-(1-\chi_\mu)
 =\chi_\mu-\chi_\lambda .
\]
The exchange rules on the two sides are inverse. Move one
across by Lemma~\ref{lem:sc-move} and cancel them by
Lemma~\ref{lem:sc-interval}. Iterating, with \(c\) the sum
of the displayed exponents, gives
\[
 \langle E^\rho_\lambda,G^\rho_\mu\rangle
 \simeq Q^c\langle E^{\rho'}_{\lambda'},z^{-\mu^\uparrow}\rangle .
\]
Here \(-\mu^\uparrow\) is decreasing, and \(c=0\) when
\(\lambda=\mu\).

For a surviving exponent \(\nu\), let \(C_j\) be the number
of edges crossing the cut after \(j\). Dominance from
Lemma~\ref{lem:sc-sorting}(2) and the exponent-zero test give
\[
 \sum_{i\le j}\lambda_i^\uparrow
 \le \sum_{i\le j}\nu_i
 =\sum_{i\le j}\mu_i^\uparrow-C_j
 \le\sum_{i\le j}\mu_i^\uparrow .
\]
The comparison at \((-\mu,-\lambda,-\rho)\) interchanges
the two input sets. Apply the same bound to the first \(n-j\)
entries there:
\[
 -\sum_{i>j}\mu_i^\uparrow\le-\sum_{i>j}\lambda_i^\uparrow
 \quad\Longrightarrow\quad
 \sum_{i\le j}\mu_i^\uparrow\le\sum_{i\le j}\lambda_i^\uparrow ,
\]
using the equal totals. Hence \(\lambda^\uparrow=\mu^\uparrow\),
all \(C_j=0\), and \(\nu=\mu^\uparrow\), with the same rearrangement as
\(\lambda'\) and the maximum possible number of increasing pairs, so
it must be the leading exponent \(\lambda'\) by Lemma~\ref{lem:sc-sorting}(2).
This is equivalent to \(\lambda=\mu\), which gives one
positive survivor of weight \(Q^c=1\).
This is the comparison of
\cite[Lemma~4.3.3 and Proposition~4.3.2]{BHMPS}.
\end{proof}

\subsubsection{Ordering the increments}

Let \(H_B\) consist of the positive weights \(z^v\) with \(v\in\NN^n\), where \(n\) is the number of positions in the current set, and \(|v|=B\). For a subset \(I\) of the positions, let \(1_I\) be the vector whose \(i\)-th entry is \([i\in I]\), and let \(\sigma_\nu(I)\) be the number of pairs \(i<j\) whose perturbed exponents pass from increasing to decreasing when \(1_I\) is added to \(\nu\). Let \(e_\ell\) consist of the positive weights \(z^{1_I}\) with \(|I|=\ell\).

\begin{lemma}\label{lem:sc-subset}
There is a matching \(e_\ell E^\rho_\nu\simeq\bigsqcup_{|I|=\ell}q^{\sigma_\nu(I)}E^\rho_{\nu+1_I}\).
\end{lemma}
\begin{proof}
An adjacent exchange permutes the subsets of size \(\ell\).
Thus multiplication by \(e_\ell\) commutes with \(s-1\),
hence with \(R\) by \((1-u)R\simeq s-1\) and cancellation of
\(1-u\). It therefore commutes with \(\varphi^{\pm1}\).

Now follow an adjacent sorting of \(\nu\) in
\eqref{eq:sc-adjacent}, carrying \(I\) along. Other pairs
make the same total contribution, and the exchanged pair
changes \(\sigma\) by
\[
 \chi_i(\nu)-\chi_i(\nu+1_I).
\]
This is precisely the correction in the exponent of \(Q\).
At the sorted vector, order equal entries by decreasing ranks.
Then \(\sigma_\nu(I)=0\). The only ascents created by the
increments have difference one inside runs of equal entries,
and have decreasing ranks. At each such pair the inverse
signed rule sends the sorted pair to the exchanged pair with
weight one. Thus both sides give the same monomial for each
subset and the sorting yields the stated matching.
\end{proof}

\subsection{Every den}\label{app:den-count}

\begin{theorem}\label{thm:capcount}
Let \((h,p,d,e)\) be a den. For all integers \(A\) and \(D\), the number of nests \(\pi\) with \((a(\pi),\di_p(\pi))=(A,D)\) equals the number with \((a(\pi),\di_p(\pi))=(D,A)\). The equality follows from a signed matching.
\end{theorem}

\subsubsection{Blocks}\label{subsubsec:blocks}
Split the positions \(1,\ldots,n\) into consecutive intervals called \emph{blocks}. For a nest there is one position for each east step, and for one path, which is all that Theorem~\ref{thmB} uses, every block has length one. We say that ranks \(\rho\) are \emph{grouped} if they increase inside each block and the ranks of each block are consecutive integers. Let \(W\) be the set of permutations of the positions that keep every block, and let \(\ell(w)\) be the number of pairs of positions in one block that \(w\) puts in the other order. A permutation \(w\) acts on an element by moving the exponent at position \(i\) to position \(w(i)\). Let \(w_0\in W\) reverse every block, and put \(L=\ell(w_0)\). Let \(\eta\) be the vector that is \((g-1,g-2,\ldots,0)\) on a block of length \(g\). For a signed set \(X\), let \(\operatorname{Alt}_WX\) consist of the pairs \((w,x)\) with \(w\in W\) and \(x\in X\), with sign \((-1)^{\ell(w)}\) times the sign of \(x\), and the weight of \(w\) applied to \(x\). Products over pairs \(i<j\) of positions in one block define
\[
 V^-=\prod(1-z_j/z_i),\quad V^+=\prod(1-z_i/z_j),\quad P^-=\prod(1-Qz_j/z_i),\quad P^+=\prod(1-Q^{-1}z_i/z_j).
\]
 Finally \(\mathcal W\) is the set \(W\) with every \(w\) positive of weight \(Q^{\ell(w)}\).

\subsubsection{Permutations and tableaux}
For a partition \(\kappa\) with at most \(g\) parts, let \(T_\kappa\) be the set of semistandard tableaux of shape \(\kappa\) with entries in \(\{1,\ldots,g\}\), each positive with weight \(\prod_iz_i^{\#\{\text{entries }i\}}\). Write \(\eta_g=(g-1,\ldots,0)\).

\begin{lemma}\label{lem:perm-tableaux}
For one block of length \(g\),
\[
 z^{\eta_g}V^-\,T_\kappa\ \simeq\ \operatorname{Alt}_W\,z^{\kappa+\eta_g}.
\]
\end{lemma}
\begin{proof}
For \(g=1\) both sides are \(z_1^{\kappa_1}\). Put \(d=\kappa+\eta_g\)
and use \(z^{\eta_g}V^-=\prod_{i<j}(z_i-z_j)\).
Deleting the entries \(g\) leaves a tableau of shape \(\mu\), with
\[
 \kappa_{i+1}\le\mu_i\le\kappa_i\quad(1\le i<g),
 \qquad z_g^{d_g}\text{ from row }g.
\]
Every such tableau extends uniquely since the removed cells form
a horizontal strip. Apply the induction hypothesis to the
remaining tableau and the factors with \(j<g\). The terms are now
permutations \(\tau\) of \(\{1,\ldots,g-1\}\) with signed weight
\[
 (-1)^{\ell(\tau)}z_g^{d_g}
 \prod_{i=1}^{g-1} z_{\tau(i)}^{\mu_i+g-1-i}\,
             z_g^{\kappa_i-\mu_i}(z_{\tau(i)}-z_g).
\]
Pair \((\mu_i=m,z_{\tau(i)})\) with \((\mu_i=m+1,-z_g)\), of
weights \(\pm z_{\tau(i)}^{m+g-i}z_g^{\kappa_i-m}\).
At \(\mu_i=\kappa_i\) the positive choice remains; at
\(\mu_i=\kappa_{i+1}\) the negative choice remains.
The two choices left are \(z_{\tau(i)}^{d_i}\) and
\(-z_{\tau(i)}^{d_{i+1}}z_g^{d_i-d_{i+1}}\), called upper and lower.

If a lower choice is followed by an upper one, the two affected
variables have the same exponent \(d_{i+1}\). Swapping
\(\tau(i)\) and \(\tau(i+1)\) at the first such pair reverses the
sign and keeps the weight. The remaining choices are upper for
\(i<k\) and lower for \(i\ge k\), for \(1\le k\le g\), and give
\[
 \deg_{z_g}=d_g+\sum_{i=k}^{g-1}(d_i-d_{i+1})=d_k,\qquad
 \text{sign }(-1)^{\ell(\tau)+g-k}.
\]
Thus the survivor puts \(d_k\) last and permutes the other entries
by \(\tau\). Every permutation occurs once with its sign.
\end{proof}

For \(\kappa=\zz\) the lemma says \(z^{\eta_g}V^-\simeq\operatorname{Alt}_Wz^{\eta_g}\). Inverting all variables gives \(V^+\simeq z^{\eta}\operatorname{Alt}_Wz^{-\eta}\).

\subsubsection{Symmetric sets in blocks}
Call a vector \emph{block-strict} if it strictly decreases inside every block. Fix grouped ranks \(\rho\).

\begin{definition}\label{def:block-sets}
Let \(\lambda\) be block-strict. Let \(\mathcal E_\lambda\) be the signed set obtained from \(E^\rho_\lambda\) as follows. Drop every element whose exponent vector \(\nu\) has two equal entries in one block. Otherwise let \(v\in W\) be such that \(v^{-1}\nu\) decreases in every block; it is unique, since the entries of \(\nu\) in each block are distinct. Let \(\kappa=v^{-1}\nu-\eta\). Replace the element by the products of one tableau in \(T_{\kappa_B}\) for each block \(B\), times \(z^\eta\) and the sign \((-1)^{\ell(v)}\) times the sign of the element. If \(\kappa_B\) has a negative part, choose an integer \(u_B\) with \(\kappa_B+u_B\ge0\), and use the tableau set \(T_{\kappa_B+u_B}\) multiplied by \(\prod_{i\in B}z_i^{-u_B}\). Adding another unit to the shift adds a full column with all labels of \(B\) once, and the monomial removes exactly its contribution, so the result does not depend on \(u_B\). Let \(\mathcal G_\mu\) be obtained from \(G^\rho_\mu\) by taking the construction of \(\mathcal E\) on the weights with all variables inverted, and then sending \(z_i\mapsto z_i^{-1}\) in the resulting weights.
\end{definition}

\begin{lemma}\label{lem:block-sets}
\(V^-\mathcal E_\lambda\simeq\operatorname{Alt}_WE^\rho_\lambda\) and \(V^+\mathcal G_\mu\simeq\operatorname{Alt}_WG^\rho_\mu\). For every \(w\in W\) there is a bijection of \(z^{-\eta}\mathcal E_\lambda\) to itself that keeps signs and applies \(w\) to weights, and the same holds for \(z^{\eta}\mathcal G_\mu\).
\end{lemma}
\begin{proof}
For a repeated pair of exponents in \(\operatorname{Alt}_W\),
compose the permutation with the transposition of the first
such pair. The paired terms have equal weight and opposite signs.
For an exponent \(\nu\) with distinct entries in each block, let
\(v^{-1}\nu\) be block-decreasing. With
\(\kappa=v^{-1}\nu-\eta\), Lemma~\ref{lem:perm-tableaux} in
each block gives the contribution
\[
 \operatorname{Alt}_W z^\nu\simeq
  (-1)^{\ell(v)}V^-z^\eta\prod_B T_{\kappa_B}.
\]
The common monomial shifts when a shape has negative entries
apply to both sides. This proves the first matching, and
inverting the variables gives the second. In the two normalized
sets, Bender and Knuth's exchanges for a fixed tableau shape
interchange the counts of adjacent labels \cite{BK}. Compose
the exchanges along a word for \(w\) to obtain the two
bijections of weights.
\end{proof}

\begin{lemma}\label{lem:rank-swap}
Let \(\lambda_i>\lambda_{i+1}\), and let the ranks \(\rho_i,\rho_{i+1}\) be consecutive integers. Then \(E^{s_i\rho}_\lambda\simeq E^\rho_\lambda\). Consequently, for grouped ranks, block-strict \(\lambda,\mu\) and \(w\in W\),
\[
 \varphi_wE^\rho_\lambda\simeq Q^{\ell(w)}E^\rho_{w\lambda},\qquad \varphi_wG^\rho_\mu\simeq G^\rho_{w\mu},
\]
where \(\varphi_w=\varphi_{i_1}\cdots\varphi_{i_l}\) for a shortest word \(w=s_{i_1}\cdots s_{i_l}\).
\end{lemma}
\begin{proof}
\textbf{Part (1): Exchanging consecutive ranks.}
Sort \(\lambda\) by strict adjacent ascents, using
Lemma~\ref{lem:sc-sorting}(1). The two entries initially at
\(i,i+1\) cannot exchange because they start in decreasing order.
Every other rank compares alike with the two consecutive ranks.
Hence \(s_i\rho\) leaves each exchange rule, power of \(Q\) and final
monomial unchanged, giving \(E^{s_i\rho}_\lambda\simeq E^\rho_\lambda\).

\textbf{Part (2): Grouped ranks.}
For \(w=s_i\) inside a block, \(s_i\lambda\) has an ascent and
\(\rho_i<\rho_{i+1}\). By \eqref{eq:sc-adjacent} and part (1),
\[
 E^\rho_{s_i\lambda}
 =Q^{-1}\varphi_iE^{s_i\rho}_\lambda
 \simeq Q^{-1}\varphi_iE^\rho_\lambda.
\]
For \(G\), the ascent in \(-\mu\) has decreasing ranks, so
\(G^\rho_\mu=\varphi_i^{-1}E^{-s_i\rho}_{-s_i\mu}
\simeq\varphi_i^{-1}G^\rho_{s_i\mu}\).
Hence \(\varphi_iG^\rho_\mu\simeq G^\rho_{s_i\mu}\). The rules
iterate along shortest words, where each pair exchanged is decreasing.
\end{proof}

\subsubsection{The comparison in blocks}
Let \(\langle X,Y\rangle_{\rm B}\) be the comparison of Definition~\ref{def:sc-compare} with the positive edges only between positions in different blocks and the negative edges at every pair.

\begin{lemma}\label{lem:tournament}
\(\operatorname{Alt}_W(z^\eta P^-)\simeq\mathcal W\cdot\operatorname{Alt}_Wz^\eta\).
\end{lemma}
\begin{proof}
It suffices to take one block of length \(g\). The two choices in
\(P^-\) at \(i<j\) make \(i\) or \(j\) win, respectively. Thus
\[
 z^\eta P^- \quad\text{has terms}\quad
 (-Q)^{\ell} \prod_{i=1}^g z_i^{\#\{\text{wins of }i\}},
\]
where \(\ell\) counts wins by the later position. Repeated win counts cancel in \(\operatorname{Alt}_W\) as in the proof of Lemma~\ref{lem:block-sets}.

The \(g\) distinct win counts lie in \(\{0,\ldots,g-1\}\), so every count occurs. The winner of
\(g-1\) games beats all others. Removing it leaves the win counts
\(0,\ldots,g-2\) on the other positions, so induction gives the total
order with \(\ell\) inversions. Sorting the resulting total order introduces \((-1)^\ell\), since \(\ell\) is the number of wins by the later position.
Thus each order contributes \(Q^\ell\operatorname{Alt}_Wz^\eta\),
giving \(\mathcal W\cdot\operatorname{Alt}_Wz^\eta\).
\end{proof}

Let \(\mathcal B\) be the map that sends an element \(x\) to the signed set \(\bigsqcup_{w\in W}(-Q)^{-\ell(w)}\varphi_wx\).

\begin{lemma}\label{lem:block-operator}
\(V^-\mathcal B\simeq Q^{-L}P^-\operatorname{Alt}_W\).
\end{lemma}
\begin{proof}
\textbf{Part (1). Appending one exchange rule.}
Lemma~\ref{lem:sc-interval} gives \(A^2\simeq-(Q+1)A\)
and hence \(\varphi_i^2\simeq(Q-1)\varphi_i+Q\).
For \(s_i\) in a block, pair \(w,ws_i\) with
\(\ell(ws_i)=\ell(w)+1\), so \(\varphi_{ws_i}=\varphi_w\varphi_i\).
Putting \(l=\ell(w)\), their terms in \(\mathcal B\varphi_i\)
give
\begin{align*}
 &(-Q)^{-l}\varphi_{ws_i}
   +(-Q)^{-l-1}\bigl((Q-1)\varphi_{ws_i}+Q\varphi_w\bigr)\\
 &\qquad\simeq-(-Q)^{-l-1}\varphi_{ws_i}-(-Q)^{-l}\varphi_w .
\end{align*}
Thus \(\mathcal B\varphi_i\simeq-\mathcal B\).

\textbf{Part (2). The labels.}
Use \((1-u)\varphi\simeq(Q-u)s+(1-Q)u\) and move exchanges
right as in Lemma~\ref{lem:sc-braid}. Keep the net permutation as
the label of a sequence of choices. To combine two labelled choices
\((f,v)\) and \((g,w)\), apply \(v\) to the weight of \(g\) and compose
the labels:
\[
 (f,v)(g,w)=(f\,v(g),vw).
\]
Exchanging independent choices or changing the order of three
adjacent exchange rules gives a matching at each label. These moves
connect the shortest sequences of exchanges for a fixed permutation. One common power of \(V^-\)
clears every denominator, including reversed ratios up to
a signed monomial. The quadratic rule also keeps the labels:
\[
 \begin{array}{c|c|c}
 &\varphi_i^2&(Q-1)\varphi_i+Q\\ \hline
 1 & B_u^2+C_uC_{1/u}&Q+(Q-1)B_u\\
 s_i & C_u(B_u+B_{1/u})&(Q-1)C_u .
 \end{array}
\]
Use \(C_uC_{1/u}\simeq Q+B_uB_{1/u}\) and \(B_u+B_{1/u}\simeq Q-1\).
Writing longer words as \(\varphi_w\varphi_i\) proves part (1)
label by label.

\textbf{Part (3). The coefficients.}
Let \(c_v\) be the signed set at label \(v\), with \(u=z_i/z_{i+1}\).
The label \(vs_i\) in the matching of part (1) gives
\[
 c_v\,v(C_u)+c_{vs_i}\,vs_i(B_u)\simeq-c_{vs_i}.
\]
Use \(1+B_{1/u}=C_u\), clear the denominator of \(v(C_u)\),
and cancel its numerator by Lemma~\ref{lem:sc-factor}.
This gives \(c_{vs_i}\simeq-c_v\) and hence
\(c_v\simeq(-1)^{\ell(v)}c_1\).
A term labelled \(w_0\) selects at least \(L=\ell(w_0)\)
exchanges, so it must select every exchange of the word for
\(\varphi_{w_0}\). Each pair \(i<j\) within a block crosses
once in this shortest word. Therefore
\[
 c_1\simeq(-1)^Lc_{w_0}
   =Q^{-L}\prod_{i<j\text{ in one block}}
          \frac{1-Qz_j/z_i}{1-z_j/z_i}.
\]
Here each factor \(C_{z_i/z_j}=(Q-z_i/z_j)/(1-z_i/z_j)\) is written
by multiplying its numerator and denominator by \(-z_j/z_i\).
Multiplying by \(V^-\) gives \(V^-c_1\simeq Q^{-L}P^-\).
\end{proof}

For \(x=z_i/z_j\), the two factors \(Q^{-1}(1-Qx^{-1})(1-x)\) and \((1-Q^{-1}x)(1-x^{-1})\) expand to the same signed set \(1+Q^{-1}-x^{-1}-Q^{-1}x\). Applying this at each pair gives \(V^+\mathcal B\simeq P^+\operatorname{Alt}_W\).

\begin{proposition}\label{prop:block-comparison}
Let the ranks be grouped and let \(\lambda,\mu\) be block-strict. Then \(\langle\mathcal E_\lambda,\mathcal G_\mu\rangle_{\rm B}\) is matched with one positive element of weight \(1\) if \(\lambda=\mu\), and with the empty set otherwise.
\end{proposition}
\begin{proof}
\textbf{Part (1). Full comparison.}
Lemma~\ref{lem:rank-swap} gives
\[
 \mathcal BE^\rho_\lambda\simeq\bigsqcup_w(-1)^{\ell(w)}E^\rho_{w\lambda},
 \qquad
 \mathcal BG^\rho_\mu\simeq\bigsqcup_w(-Q)^{-\ell(w)}G^\rho_{w\mu}.
\]
By Proposition~\ref{prop:sc-comparison}, a pair \(w,w'\)
survives only for \(w\lambda=w'\mu\), which by block-strictness
requires \(\lambda=\mu\) and \(w=w'\). After multiplying by \(Q^L\),
the surviving weights are \(Q^{L-\ell(w)}\), matched to
\(\mathcal W\) by \(w\mapsto ww_0\).

\textbf{Part (2). Block comparison.}
Lemmas~\ref{lem:block-operator} and~\ref{lem:block-sets},
after cancelling \(V^-\) and \(V^+\), give
\[
 \mathcal BE^\rho_\lambda\simeq Q^{-L}P^-\mathcal E_\lambda,\qquad
 \mathcal BG^\rho_\mu\simeq P^+\mathcal G_\mu.
\]
At each pair \(i<j\) inside a block the positive edges have weight
\(u=Q^{-1}z_i/z_j\), and the optional term \(-u\) of \(P^+\) and these
copies of \(u\) cancel by the matching in the proof of
Lemma~\ref{lem:sc-move}, so only
\(\langle P^-\mathcal E_\lambda,\mathcal G_\mu\rangle_{\rm B}\)
remains after removing \(Q^{-L}\). The negative edges inside
blocks give \(V^+\simeq z^\eta\operatorname{Alt}_W z^{-\eta}\).
Let \(f\) be the product of \(z^{-\eta}\mathcal E_\lambda\),
\(z^\eta\mathcal G_\mu\) and the edges between blocks.
By Lemma~\ref{lem:block-sets} the permutation bijections of
\(f\) move the permutation of \(z^{-\eta}\) onto \(z^\eta P^-\)
while keeping total exponent zero. The matching that remains,
taking the exponent-zero elements in each product, is
\[
 f\,z^{-\eta}\operatorname{Alt}_W(z^\eta P^-)
    \ \simeq\ \mathcal W\,f V^-
    \ \simeq\ \mathcal W\,f V^+ .
\]
The first step uses Lemmas~\ref{lem:tournament}
and~\ref{lem:perm-tableaux} with empty shape; the last uses
\(w_0\) and the bijection of \(f\). Thus
\[
 Q^L\langle\mathcal BE^\rho_\lambda,\mathcal BG^\rho_\mu\rangle
 \simeq\mathcal W\cdot\langle\mathcal E_\lambda,\mathcal G_\mu\rangle_{\rm B}.
\]
With \(H_B\) on the first input the same argument includes
\(H_B\) in \(f\), since it is invariant under \(W\).
Comparing with part (1), cancel \(\mathcal W\) by
Lemma~\ref{lem:sc-factor}, since it has a unique element of
least weight.
\end{proof}
\subsubsection{Ordering increments within blocks}
For a block-strict \(\alpha\) put \(A_\alpha=\bigsqcup_{w\in W}(-1)^{\ell(w)}E^\rho_{w\alpha}\). By Lemma~\ref{lem:rank-swap}, \(A_\alpha\simeq\mathcal BE^\rho_\alpha\). Recall the number \(\sigma_\nu(I)\) and the set \(e_\ell\) of Lemma~\ref{lem:sc-subset}.

\begin{lemma}\label{lem:block-subset}
Let the ranks be grouped and let \(\alpha\) be block-strict. Then
\[
 e_{\ell}A_\alpha\simeq\bigsqcup_{J}q^{\sigma_\alpha(J)}A_{\alpha+1_J},
\]
over the sets \(J\) of \(\ell\) positions such that \(\alpha+1_J\) is block-strict.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:sc-subset}, substituting \(I=wJ\) gives
\[
 e_{\ell}A_\alpha\simeq
 \bigsqcup_{\substack{w\in W\\|J|=\ell}}
 (-1)^{\ell(w)}q^{\sigma_{w\alpha}(wJ)}
 E^\rho_{w(\alpha+1_J)} .
\]
Two entries of \(w\alpha\) in one block differ. An increasing
pair there can cross only if the increment makes the two
integer entries equal, in which case the increasing ranks
keep it increasing. Across blocks the count depends only on the
lists of pairs \((\alpha_i,[i\in J])\) in each block, up to order,
because ranks compare alike with an outside rank. Hence
\(\sigma_{w\alpha}(wJ)=\sigma_\alpha(J)\). If \(\alpha+1_J\) repeats an
entry in a block, the terms for \(w\) and for \(w\) times the transposition
of the first repeated pair cancel, as in the proof of Lemma~\ref{lem:block-sets}.
Adding one to selected entries cannot reverse a strict inequality
within a block, so the remaining vectors \(\alpha+1_J\) are
block-strict. The sum over \(w\) now gives
\(q^{\sigma_\alpha(J)}A_{\alpha+1_J}\) for each such \(J\).
\end{proof}

In Figure~\ref{fig:schedule}, we see the order of the unit increments in the next proposition.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\scriptsize]
\draw[gray!25] (0.5,0.00)--(5.80,0.00);
\node[gray!80!black,anchor=east] at (0.5,0.00) {\(0\)};
\draw[gray!25] (0.5,0.62)--(5.80,0.62);
\node[gray!80!black,anchor=east] at (0.5,0.62) {\(1\)};
\draw[gray!25] (0.5,1.24)--(5.80,1.24);
\node[gray!80!black,anchor=east] at (0.5,1.24) {\(2\)};
\draw[gray!25] (0.5,1.86)--(5.80,1.86);
\node[gray!80!black,anchor=east] at (0.5,1.86) {\(3\)};
\node[gray!80!black] at (1.30,-0.45) {\(1\)};
\node[gray!80!black] at (1.30,-0.8) {\(\rho_{1}=3\)};
\fill[ink] (1.30,0.21) circle (1.8pt);
\filldraw[fill=white,draw=ink] (1.30,2.07) circle (1.8pt);
\node[gray!80!black] at (2.60,-0.45) {\(2\)};
\node[gray!80!black] at (2.60,-0.8) {\(\rho_{2}=1\)};
\fill[ink] (2.60,1.31) circle (1.8pt);
\node[gray!80!black] at (3.90,-0.45) {\(3\)};
\node[gray!80!black] at (3.90,-0.8) {\(\rho_{3}=4\)};
\fill[ink] (3.90,0.28) circle (1.8pt);
\filldraw[fill=white,draw=ink] (3.90,0.90) circle (1.8pt);
\node[gray!80!black] at (5.20,-0.45) {\(4\)};
\node[gray!80!black] at (5.20,-0.8) {\(\rho_{4}=2\)};
\fill[ink] (5.20,0.76) circle (1.8pt);
\draw[->,sea,line width=1pt] (1.30,0.28)--(1.30,0.76);
\node[circle,draw=sea,fill=white,inner sep=.6pt,font=\tiny] at (1.08,0.52) {\(1\)};
\node[anchor=west,text=red!75!black,font=\tiny] at (1.40,0.52) {\((1,3),(1,4)\)};
\draw[->,sea,line width=1pt] (3.90,0.35)--(3.90,0.83);
\node[circle,draw=sea,fill=white,inner sep=.6pt,font=\tiny] at (3.68,0.59) {\(2\)};
\node[anchor=west,text=red!75!black,font=\tiny] at (4.00,0.59) {\((3,4)\)};
\draw[->,sea,line width=1pt] (1.30,0.90)--(1.30,1.38);
\node[circle,draw=sea,fill=white,inner sep=.6pt,font=\tiny] at (1.08,1.14) {\(3\)};
\node[anchor=west,text=red!75!black,font=\tiny] at (1.40,1.02) {\((1,2),(1,3)\)};
\draw[->,sea,line width=1pt] (1.30,1.52)--(1.30,2.00);
\node[circle,draw=sea,fill=white,inner sep=.6pt,font=\tiny] at (1.08,1.76) {\(4\)};
\node[gray!80!black,anchor=east] at (0.5,-0.45) {\(i\)};
\end{tikzpicture}
\caption{The four increments from \((0,2,0,1)\) to \((3,2,1,1)\) in Proposition~\ref{prop:block-schedule}, with singleton blocks. The ranks are below the positions, and the heights include the offsets \(\epsilon\rho_i\). The pairs beside the numbered arrows give \(D=2+1+2+0=5\).}\label{fig:schedule}
\end{figure}

\begin{proposition}\label{prop:block-schedule}
Let the ranks be grouped, let \(\alpha,\beta\) be block-strict, and suppose \(\sum_i(\beta_i-\alpha_i)=B\). Then \(\langle H_B\mathcal E_\alpha,\mathcal G_\beta\rangle_{\rm B}\) is matched with the empty set unless \(\alpha\le\beta\) and \(\beta_{i+1}<\alpha_i\) for every two consecutive positions \(i,i+1\) of one block. Otherwise it is matched with one positive element of weight \(q^D\). To obtain \(D\), take all the unit increments from \(\alpha\) to \(\beta\) in increasing order of their perturbed starting values, and count each change of a pair \(i<j\) from increasing to decreasing.
\end{proposition}
\begin{proof}
\textbf{Part (1): Subsets of increments.}
Write each \(J_r\) in decreasing order of position. Every
nondecreasing adjacency must be separated, and a strictly decreasing
adjacency may be separated or joined. Toggling the first strictly
decreasing adjacency changes \((-1)^{B-m}\) and keeps the list.
Thus only the weakly increasing lists survive, giving \(H_B\).
So we may use lists of
nonempty subsets of total size \(B\), with sign \((-1)^{B-m}\)
and weight \(\prod_r z^{1_{J_r}}\).

Set \(\gamma_0=\alpha\), \(\gamma_r=\gamma_{r-1}+1_{J_r}\), and
\(e(\mathbf J)=\sum_r\sigma_{\gamma_{r-1}}(J_r)\). Apply
Proposition~\ref{prop:block-comparison}(2) and
\(\mathcal BE^\rho_\alpha\simeq A_\alpha\), then
Lemma~\ref{lem:block-subset}, keeping block-strict states:
\[
\begin{aligned}
 \mathcal W\langle H_B\mathcal E_\alpha,\mathcal G_\beta\rangle_{\rm B}
 &\simeq Q^L\langle H_B A_\alpha,\mathcal BG^\rho_\beta\rangle\\
 &\simeq\bigsqcup_{\mathbf J}(-1)^{B-m}q^{e(\mathbf J)}
             Q^L\langle A_{\gamma_m},\mathcal BG^\rho_\beta\rangle\\
 &\simeq\bigsqcup_{\mathbf J:\,\gamma_m=\beta}
               (-1)^{B-m}q^{e(\mathbf J)}\mathcal W .
\end{aligned}
\]
The last line uses the first part of the proof of
Proposition~\ref{prop:block-comparison}. Cancel \(\mathcal W\)
by Lemma~\ref{lem:sc-factor}.

\textbf{Part (2): Order within a subset.}
Read the increments of each subset \(J\) in decreasing order
of their perturbed starts. If both entries move, the larger
moves first and the pair keeps its order. If only one moves,
\(\sigma\) tests whether the pair changes from increasing to decreasing.
For adjacent positions of a block, block-strictness at the
end of \(J\) gives
\[
 v_i-v_{i+1}=1,\quad i+1\in J\quad\Longrightarrow\quad i\in J ,
\]
where \(v\) is the starting vector. These are the only gaps
that could close, and here \(i\) has the larger start and moves first.

Conversely a decreasing run of perturbed starts cannot repeat
a position, since its starts increase, so the run gives one subset.
The successive starts \(u_p\) are distinct by the perturbation.
Apply the toggle of Part (1) using
\[
 \text{separator after }p\text{ optional}\quad\Longleftrightarrow\quad
 u_p>u_{p+1}.
\]
Toggling preserves the legal intermediate vectors and the \(q\)-exponent, since it leaves the unit increments in the same order, and it changes the number of subsets by one.
It leaves just the increasing order of starts, with sign \(+\)
and weight \(q^D\), if that order is allowed.

\textbf{Part (3): The surviving order.}
The increments can reach \(\beta\) only if \(\alpha\le\beta\).
For consecutive positions of a block, the surviving order
stays block-strict when
\[
 v_{i+1}\le\beta_{i+1}<\alpha_i\le v_i
\]
at every step. If \(\beta_{i+1}\ge\alpha_i\), the increment at
\(i+1\) starting at \(\alpha_i-1\) comes before any increment at
\(i\), since the perturbations differ by less than one. It
makes the entries equal. Thus the stated inequalities are
exactly the conditions on the surviving order.
\end{proof}
\subsubsection{Lower bounds and deletion}
Following \cite[(145)]{BHMPS}, a list \(m\) of integers on the positions is \emph{almost decreasing} for the ranks \(\rho\) if \(m_i\ge m_j-[\rho_i>\rho_j]\) for all \(i<j\). We write \(\nu\ge m\) if \(\nu_i\ge m_i\) for every \(i\). Since \(X\simeq Y\) means that the signed numbers of elements agree at every weight, we may speak of the elements of \(X\) with a given exponent at a position.

\begin{lemma}\label{lem:support}
Let \(m\) be almost decreasing for \(\rho\), and let \(\lambda\ge m\).
\begin{enumerate}
\item \(E^\rho_\lambda\) is matched with a signed set whose exponent vectors \(\nu\) all satisfy \(\nu\ge m\).
\item Suppose that \(m+1_{\{j\}}\) is also almost decreasing. The elements of \(E^\rho_\lambda\) with exponent \(m_j\) at \(j\), with the variable \(z_j\) removed, are matched with \(E^{\hat\rho}_{\hat\lambda}\) if \(\lambda_j=m_j\), and with the empty set otherwise. Here hats remove position \(j\).
\end{enumerate}
\end{lemma}
\begin{proof}
For input \((x,y)\), let \(d=|x-y|\) and \(v_s\) be the monomial
whose exponents move \(s\) units from the larger entry to the
smaller. The definition of \(R\) gives
\[
\begin{array}{c|cc}
 &\varphi&\varphi^{-1}\\ \hline
 x>y & Q\sum_{s=0}^{d}v_s-\sum_{s=0}^{d-1}v_s
     & \sum_{s=1}^{d}v_s-Q^{-1}\sum_{s=1}^{d-1}v_s\\
 x<y & \sum_{s=1}^{d}v_s-Q\sum_{s=1}^{d-1}v_s
     & Q^{-1}\sum_{s=0}^{d}v_s-\sum_{s=0}^{d-1}v_s\\
 x=y & Qv_0&Q^{-1}v_0 .
\end{array}
\]
Thus all exponents stay between the inputs, and for \(x<y\)
the first exponent of \(\varphi\) is above \(x\).

\textbf{Part (1).}
Induct on the number of pairs \(i<j\) with \(\lambda_i<\lambda_j\).
If there are none, \(E^\rho_\lambda=z^\lambda\). Otherwise use
\eqref{eq:sc-adjacent} at an adjacent strict ascent by
Lemma~\ref{lem:sc-sorting}(1). Put \(a=m_i,\ b=m_{i+1}\),
\(\delta=[\rho_i>\rho_{i+1}]\), and replace the bounds there by
\[
 (m_i',m_{i+1}')=(\max(b,a-1+\delta),a).
\]
Since \(\lambda_{i+1}\ge\lambda_i+1\ge a+1\), we have
\(s_i\lambda\ge m'\). The exchanged pair satisfies the bound
by the maximum above. Earlier positions \(p<i\) use their two
bounds from \(m\) and
\(
 [\rho_p>\rho_i]\le1-\delta+[\rho_p>\rho_{i+1}]
\).
Later positions still satisfy their bounds, since \(m'_i\ge b\)
and \(m'_{i+1}=a\). Thus induction gives inputs
\((x,y)\ge(\max(b,a-1+\delta),a)\), and the table gives
\[
 \begin{array}{c|c|c}
 \delta&\text{bounds on }\min(x,y)&\text{only possible exception}\\ \hline
 0&\ge b,\ \ge a-1&x=a-1<y\\
 1&\ge a,\ \ge b-1&y=a=b-1<x .
 \end{array}
\]
Here \(a\ge b-\delta\) by hypothesis. In the first row
\(\varphi_i\) raises the first exponent above \(x\), and in the
second \(\varphi_i^{-1}\) puts the second above \(y\).
The outputs are therefore at least \((a,b)\).

\textbf{Part (2).}
If \(\lambda_j>m_j\), part (1) with \(m+1_{\{j\}}\)
gives an empty slice. Otherwise let \(c=\lambda_j=m_j\)
and induct on the same number of pairs. In the decreasing case
the slice gives \(z^{\hat\lambda}\). A strict ascent cannot end
at \(j\), since \(m_{j-1}\ge c\) if \(j>1\), using the raised bound.
If it avoids \(j\), the bounds \(m'\) work for both minima
lists, and deletion preserves the chosen ascent, the exchange rule
and its power of \(Q\).

If the ascent starts at \(j\), use bounds \((c+\delta,c)\) there
after exchange. The exchanged input dominates these bounds since
\(\lambda_{j+1}\ge c+1\). This list and the list with
\(c\) raised to \(c+1\) are almost decreasing for \(s_j\rho\).
For an earlier rank \(u\) and a later rank \(v\), the needed
comparisons follow from
\[
 1-[u>\rho_j]\ge\delta-[u>\rho_{j+1}],\qquad
 [\rho_j>v]\le\delta+[\rho_{j+1}>v].
\]
By induction the slice at \(j+1\) with exponent \(c\) gives
\(E^{\hat\rho}_{\hat\lambda}\). By the table,
\(Q^{\delta-1}\varphi_j^{\pm1}\) gives exponent \(c\) at \(j\)
only on inputs of exponent \(c\) at \(j+1\), with
\[
 (x,c)\longmapsto(c,x)\qquad\text{of weight }1.
\]
Removing that exponent proves the deletion rule.
\end{proof}

Now fix blocks and grouped ranks as in Section~\ref{subsubsec:blocks}, the ranks of the blocks following an order \(\prec\) of the blocks. A list \((m_l)\) indexed by the blocks is \emph{almost decreasing} if \(m_l\ge m_{l'}-[l'\prec l]\) for \(l<l'\), and \emph{almost increasing} if \(m_{l'}\ge m_l-[l\prec l']\) for \(l<l'\). Choose integers \(M_l\) and \(m_l\), the \emph{maximum} and \emph{minimum} of block \(l\), and let \(\omega\) be the concatenation of the lists \(M_l,M_l-1,\ldots,m_l\), empty when \(M_l<m_l\). Block \(l\) has length \(a_l=\max(0,M_l-m_l+1)\). For a tuple \(\lambda=(\lambda^{(l)})\) of partitions with at most \(a_l\) parts, padded with zeros, \(\lambda+\omega\) is block-strict. Put
\[
 \mathfrak E_\lambda=z^{-\omega}\mathcal E_{\lambda+\omega},\qquad \mathfrak G_\lambda=z^{\omega}\mathcal G_{\lambda+\omega},\qquad T_\lambda=\prod_l T_{\lambda^{(l)}}(z_i:i\in l).
\]
\begin{lemma}\label{lem:block-support}
\begin{enumerate}
\item If the minima are almost decreasing, \(\mathfrak E_\lambda\) is matched with a signed set with nonnegative exponents, and \(\mathfrak E_\lambda\simeq T_\lambda\sqcup\bigsqcup_\kappa c_\kappa T_\kappa\), where the \(c_\kappa\) are signed sets of powers of \(Q\), over tuples \(\kappa\ne\lambda\) such that \(\kappa+\omega\) is lower than \(\lambda+\omega\) in the order after Lemma~\ref{lem:sc-sorting}.
\item Let \(l\) be a block of positive length, and suppose that the minima stay almost decreasing when \(m_l\) is raised by one. The elements of \(\mathfrak E_\lambda\) with exponent zero at the last variable of \(l\), with that variable removed, are matched with \(\mathfrak E_\lambda\) for the shorter block with the same maximum if \(\lambda^{(l)}\) has fewer than \(a_l\) parts, and with the empty set otherwise.
\item If the minima are almost increasing, \(\mathfrak G_\lambda\) is matched with a signed set with nonpositive exponents. If they stay almost increasing when \(m_l\) is raised by one, the statement of (2) holds for \(\mathfrak G_\lambda\).
\end{enumerate}
\end{lemma}
\begin{proof}
\textbf{Part (1).}
The grouped ranks make the repeated minima almost decreasing.
By Lemma~\ref{lem:support}(1), the distinct exponents in block \(l\)
sort to \(d_1>\cdots>d_{a_l}\ge m_l\). The tableau normalization
of Definition~\ref{def:block-sets} gives the partition
\[
 \kappa^{(l)}_t=d_t-(a_l-t)-m_l\ge0,\qquad
 \kappa+\omega=(\nu\text{ sorted in blocks})\le\nu .
\]
Sorting cannot increase the number of increasing pairs and keeps the
decreasing rearrangement. Lemma~\ref{lem:sc-sorting}(2) gives
the positive leading term \(T_\lambda\); all other terms have
\(\kappa+\omega<\lambda+\omega\).

\textbf{Part (2).}
Let \(j\) be the last position of \(l\), and put \(c=m_l\).
Use the two bounds on \(l\)
\[
 (c+1,\ldots,c+1,c),\qquad(c+1,\ldots,c+1,c+1).
\]
Within \(l\), the largest rank at \(j\) allows its bound to be one less. For other blocks, comparisons with \(j\) use minimum \(c\), and those with the other positions use \(c+1\). Thus both bounds are almost decreasing, and \(\lambda+\omega\) dominates the first. Lemma~\ref{lem:support}(2)
gives the slice at \(c\) at \(j\) for the shorter block with maximum
\(M_l\) and minimum \(c+1\) when \(\lambda^{(l)}_{a_l}=0\), and gives
the empty set otherwise.
If the exponent at \(j\) exceeds \(c\), the first column has \(a_l\)
boxes and contains every label, including \(j\). At exponent \(c\),
sorting fixes \(j\), so deletion keeps the sign and the other
parts since
\[
 d_t-(a_l-t)-c=d_t-(a_l-1-t)-(c+1)\qquad(t<a_l).
\]
The tableau alphabet loses exactly \(z_j\).

\textbf{Part (3).}
Reverse positions and invert variables. This keeps the adjacent
ratios and ascent tests and sends
\[
 G^\rho_{\lambda+\omega}\longmapsto
 E^{\rho^{\rm rev}}_{(\lambda+\omega)^{\rm rev}} .
\]
The reversed minima are almost decreasing, so the normalized
tableaux have inverse weights by the bound in Part (1).
Apply Lemma~\ref{lem:support}(2) at the first reversed position
of \(l\), with bounds \((c,c+1,\ldots,c+1)\) and
\((c+1,\ldots,c+1)\). The comparisons with other blocks use \(c\) or \(c+1\) as in Part (2). Within the reversed block, the first position has the largest rank, so the inequality permits its bound to be one below the rest. As in Part (2), the slice is empty
unless \(\lambda^{(l)}_{a_l}=0\); otherwise it deletes exponent
\(c\) from the reversed staircase. The full-column test and the
deletion calculation in Part (2) apply to these tableaux
before inverting their weights.
\end{proof}

\subsubsection{The Cauchy matching in blocks}
Let \(X=(x_1,x_2,\ldots)\) and \(Y=(y_1,y_2,\ldots)\) be two lists of variables, each split into \(n\) consecutive blocks, of lengths \(a_l\) and \(b_l\ge0\), with common maxima \(M_l\) and the same order \(\prec\) of the blocks. Write \(l(i)\) for the index of the block of \(x_i\) and \(l'(j)\)
for that of \(y_j\). With \(t\) marking the number of edges, the choices in \(K(X,Y)\) are
\[
 \begin{array}{c|c|c}
 \text{weight}&\text{allowed indices}&\text{multiplicity}\\ \hline
 tx_i/y_j & l(i)\le l'(j) & 0,1,2,\ldots\\
 -qtx_i/y_j & l(i)<l'(j) & 0,1 .
 \end{array}
\]
The order \(\prec\) specifies the grouped ranks used in the minimum
conditions and in the two signed sets. At each degree in \(t\) the set \(K(X,Y)\) is finite. We write \(\mathfrak E_\lambda(X)\) and \(\mathfrak G_\lambda(Y)\) for the sets above in these variables, and \(\langle\ ,\ \rangle_{\rm B}\) in \(X\) for the comparison in the variables \(X\), with the other variables as part of the weights.

\begin{lemma}\label{lem:one-block-evaluation}
Let \(X\) and \(Y\) be one block of length \(g\), and let \(K_1\) be the positive edges \(tx_i/y_j\) at all pairs \(i,j\), in any multiplicity. Let \(f\) be a signed set with nonpositive exponents in \(X\) such that every permutation \(w\) of \(X\) has a bijection of \(f\) that keeps signs and applies \(w\) to weights. Then the elements of \(f\times K_1\times V^+(X)\) with zero exponent in \(X\) are matched with \(f\) after replacing each \(x_i^{-1}\) by \(ty_i^{-1}\).
\end{lemma}
\begin{proof}
Knuth's matrix correspondence \cite{Knuth70} gives
\[
 K_1\simeq\bigsqcup_\kappa t^{|\kappa|}T_\kappa(X)T_\kappa(Y^{-1}).
\]
The nonnegative matrix of edge multiplicities corresponds to the two tableaux of common shape \(\kappa\); its total is \(|\kappa|\). Let
\(\bar\eta=(0,1,\ldots,g-1)\). Lemma~\ref{lem:perm-tableaux} in the
reversed variable order gives
\[
 V^+(X)T_\kappa(X)
 \simeq\bigsqcup_w(-1)^{\ell(w)}
       x^{w(\kappa+\eta_g)^{\rm rev}-\bar\eta}.
\]
For \(X\)-exponent \(-a\) in \(f\), the condition
\(a+\bar\eta=w(\kappa+\eta_g)^{\rm rev}\) has a solution exactly
when \(a+\bar\eta\) has distinct entries: distinct nonnegative entries, sorted increasingly, differ by at least one, so subtracting \(\bar\eta\) gives the reverse of a partition. Sorting determines \(w\) and \(\kappa\) uniquely and summing the exponent equation gives \(|\kappa|=|a|\), giving \((-1)^{\ell(w)}t^{|a|}T_\kappa(Y^{-1})\).

Multiply both sets by \(V^+(Y^{-1})\). The tableau matching on the
survivors and the expansion on \(f(ty^{-1})\) give, respectively,
\[
 (-1)^{\ell(u)}t^{|a|}y^{-u(a+\bar\eta)+\bar\eta},\qquad
 (-1)^{\ell(u)}t^{|a|}y^{-a-u\bar\eta+\bar\eta},
\]
for all permutations \(u\), times the unchanged signs and weights.
Use the permutation bijection of \(f\) for \(u^{-1}\) to reindex the
elements with each \(u\); the exponent is then
\(-u(a+\bar\eta)+\bar\eta\). Repeats in \(a+\bar\eta\) cancel as in the
proof of Lemma~\ref{lem:block-sets}, leaving exactly the first set.
Lemma~\ref{lem:sc-factor} cancels \(V^+(Y^{-1})\).
\end{proof}

\begin{proposition}\label{prop:block-cauchy}
Suppose the minima of \(X\) are almost decreasing and the minima of \(Y\) are almost increasing. Then
\[
 K(X,Y)\simeq\bigsqcup_\lambda t^{|\lambda|}\,\mathfrak E_\lambda(X)\,\mathfrak G_\lambda(Y),
\]
over the tuples \(\lambda\) of partitions such that \(\lambda^{(l)}\) has at most \(\min(a_l,b_l)\) parts.
\end{proposition}
\begin{proof}
\textbf{Case 1: Equal lengths and a common minimum.}
The within-block permutations preserve the kernel choices, so
Lemma~\ref{lem:perm-tableaux} with empty shape gives
\(x^\eta V^-K\simeq\operatorname{Alt}_W(x^\eta K)\).
Apply the first matching in the proof of Lemma~\ref{lem:block-sets},
cancel \(x^\eta V^-\), and use the leading terms of
Lemma~\ref{lem:block-support}(1) in decreasing order:
\[
 K\simeq\bigsqcup_\kappa T_\kappa(X)k_\kappa
   \simeq\bigsqcup_\lambda\mathfrak E_\lambda(X)F_\lambda.
\]
Here \(k_\kappa\) collects weights independent of \(X\). In each \(t\)-degree replace the largest remaining \(T_\lambda\) by \(\mathfrak E_\lambda\) minus lower terms, recording its coefficient as \(F_\lambda\). In the exponent-zero test the factors \(x^{-\omega}\) and
\(x^\omega\) from the definitions of \(\mathfrak E_\lambda\)
and \(\mathfrak G_\mu\) cancel. Proposition~\ref{prop:block-comparison}
therefore gives \(F_\mu\simeq\langle K,\mathfrak G_\mu(X)\rangle_{\rm B}\).

In the last block \(l=n\), let \(f\) be the product left
after removing \(K_1(X_l,Y_l)\) and \(V^+(X_l)\). Its only edges at
\(X_l\) enter that block, with degree \(-1\); use
Lemmas~\ref{lem:block-support}(3) and \ref{lem:block-sets} for the
nonpositive \(X_l\)-exponents and permutation bijections of
\(\mathfrak G_\mu\). Fix the other edge choices and the total
\(t\)-degree. The diagonal edges balance the \(X_l\)-degree of \(f\),
so there are finitely many choices of incoming edges.

Lemma~\ref{lem:one-block-evaluation} substitutes \(x_i^{-1}\mapsto
ty_i^{-1}\) on this block. For \(x_k\) in a block \(l'<n\),
\[
 Q^{-1}x_k/x_i\longmapsto qtx_k/y_i,\qquad
 -x_k/x_i\longmapsto-tx_k/y_i .
\]
At each of these weights the original kernel and the substituted
edges give any number of positive copies and one optional negative
copy. By the toggle of Lemma~\ref{lem:sc-move}, these cancel to the empty choice.
The remaining kernel and comparison edges are those of the shorter
lists. Repeat on all blocks. Each inverse power \(x_i^{-1}\) contributes one \(t\), and the exponents of \(\mathfrak G_\mu(X)\) sum to \(-|\mu|\). Hence
\[
 F_\mu\simeq t^{|\mu|}\mathfrak G_\mu(Y).
\]

\textbf{Case 2: Arbitrary lengths.}
Start both lists with a common minimum \(c\) no larger than any
target minimum or any \(M_l\), so the initial lengths are
\(M_l-c+1\). Write \(m_l^\ast\) for the target minimum.
Raise the first unfinished block \(l\) in \(X\), or the last in \(Y\).
Only comparisons with earlier blocks \(l'\) in \(X\) or later
blocks \(l'\) in \(Y\) tighten. These blocks are already at their
target minima, so the target inequalities give
\[
 m_{l'}^\ast\ge m_l^\ast-[l\prec l']
             \ge m_l+1-[l\prec l'] .
\]
At each raise, take exponent zero at the deleted variable.
All incident kernel edges contribute degree \(+1\) at an \(x_i\)
and \(-1\) at a \(y_j\), so that selection removes precisely the
incident edges. Lemma~\ref{lem:block-support}(2) or (3) makes the
same deletion in the comparison. Once a block is empty, further
raises of its minimum leave the sets unchanged. At the target the
surviving shapes have at most \(\min(a_l,b_l)\) parts in block \(l\).
\end{proof}

\subsubsection{The rank shift}
In the proof for a den, the shift of the exponents moves the exponents of each block by a common amount plus zero or one, and it changes the order of the blocks. The next lemma moves such a shift through the ranks.

\begin{lemma}\label{lem:rank-shift}
Let \(\theta\) be a vector with entries in \(\{0,1\}\). Let \(\rho_+\) and \(\rho_-\) be ranks that order the positions with \(\theta_i=0\) in the same way and the positions with \(\theta_i=1\) in the same way, such that the positions with \(\theta_i=1\) are above the others in \(\rho_+\) and below them in \(\rho_-\). Then for every integer vector \(g\),
\[
 G^{\rho_-}_{g+\theta}\simeq z^{-\theta}G^{\rho_+}_g .
\]
If the blocks are given, \(\theta\) is constant on each block, both rank lists are grouped and \(\gamma\) is block-strict, then \(z^{-\theta}\mathcal G^{\rho_+}_\gamma\simeq\mathcal G^{\rho_-}_{\gamma+\theta}\).
\end{lemma}
\begin{proof}
\textbf{Part (1). An adjacent shift.}
Put \(u=z_i/z_{i+1}\) and \(w=z_i^{-1}\). For an input of difference \(d=a-b\), let \(S_d\) be the list of signed multipliers in \(R\).
Shifting its endpoints gives \(S_{d-1}\simeq uS_d-1\):
at a positive interval there is a cancellation at \(1\), and for
an empty or negative interval \(-1\) completes the interval.
Since multiplication by \(w\) changes \(d\) to \(d-1\), this gives \(Rw\simeq uwR-w\), and
\[
 \varphi w\simeq Qw+(Q-u)(uwR-w)
       \simeq uw(1+(Q-u)R)=Q\,uw\,\varphi^{-1}.
\]
Here the two copies of \(Qw\) cancel and \(uw=z_{i+1}^{-1}\). By
Lemma~\ref{lem:sc-interval}, the relation and its inverse are
\[
 \varphi z_i^{-1}\simeq Qz_{i+1}^{-1}\varphi^{-1},\qquad
 \varphi^{-1}z_{i+1}^{-1}\simeq Q^{-1}z_i^{-1}\varphi.
\]

\textbf{Part (2). Sorting.}
Sort \(-g\) and \(-g-\theta\) together, putting \(\theta=0\) first
in ties of \(-g\), since the shift cannot reverse any strict
inequality. Carry the ranks and \(\theta\) through the exchanges
in \(G^\rho_g=E^{-\rho}_{-g}\). At positions with equal
\(\theta\), the exchange rules and prefactors agree and commute with
the common shift. For the other positions \eqref{eq:sc-adjacent}
gives
\[
 \begin{array}{c|c|cc}
 (\theta_i,\theta_{i+1}) & \text{test on }-g & \rho_+ & \rho_-\\ \hline
 (1,0)&\text{weak ascent}&Q^{-\chi}\varphi&Q^{1-\chi}\varphi^{-1}\\
 (0,1)&\text{strict ascent}&Q^{1-\chi}\varphi^{-1}&Q^{-\chi}\varphi .
 \end{array}
\]
Use the identity for \(\varphi^{-1}z_{i+1}^{-1}\) in the first
row and that for \(\varphi z_i^{-1}\) in the second. The final
monomials differ by exactly the transported shift, giving
\(G^{\rho_-}_{g+\theta}\simeq z^{-\theta}G^{\rho_+}_g\).

\textbf{Part (3). Blocks.}
Since \(z^{-\theta}\) commutes with \(W\), part (2) and
Lemma~\ref{lem:block-sets} give
\begin{align*}
 V^+z^{-\theta}\mathcal G_\gamma^{\rho_+}
 &\simeq\operatorname{Alt}_W z^{-\theta}G_\gamma^{\rho_+}\\
 &\simeq\operatorname{Alt}_W G_{\gamma+\theta}^{\rho_-}
 \simeq V^+\mathcal G_{\gamma+\theta}^{\rho_-}.
\end{align*}
Cancel \(V^+\) by Lemma~\ref{lem:sc-factor}.
\end{proof}

A constant shift \(c\) commutes with every exchange, so also \(G^\rho_{g+c}=z^{-c}G^\rho_g\) and \(\mathcal G^\rho_{\gamma+c}=z^{-c}\mathcal G^\rho_\gamma\).

\subsubsection{The signed set of a den}
Let \((h,p,d,e)\) be a den. For \(1\le k\le h\) let \(g_k=\sum_{i<k}(d_i-e_i)\) \cite[(24)]{BHMPSLW}; in a nest it is the number of east steps from abscissa \(k-1\) to \(k\). Put \(\Delta_i=d_i-e_i=g_{i+1}-g_i\), with \(g_0=g_{h+1}=0\). For \(0<i<j<h\) the interior upper-bound and foot inequalities give
\[
 d_j-d_i<1-p(j-i),\qquad e_j-e_i>-1-p(j-i)
 \quad\Longrightarrow\quad \Delta_j-\Delta_i<2 .
\]
For interior \(i<j\) the difference is integral, so a negative \(\Delta_i\) cannot precede a positive \(\Delta_j\), and neither can the endpoints, since \(\Delta_0>0>\Delta_h\). The partial sums \(g_k\) are therefore positive up to \(k=h\): before any negative entry they contain \(\Delta_0\), and afterwards they are the negatives of suffix sums containing \(\Delta_h\). Take \(g_1+\cdots+g_h\) positions in \(h\) consecutive blocks, block \(k\) of length \(g_k\). Let \(w_i=d_{k-1}-e_k\) at each position \(i\) of block \(k\),
and \(B=\sum_i w_i\). An edge at \(i<j\) adds \(1\) to
entry \(i\) and subtracts \(1\) from entry \(j\). Its choices are
\[
 \begin{array}{c|c|c}
 \text{signed weight}&\text{block indices at }i,j&
       \text{multiplicity}\\ \hline
 q,\ t & \text{different} & 0,1,2,\ldots\ \text{each}\\
 -qt & \text{differ by at least }2 & 0,1\\
 -1 & \text{any} & 0,1
 \end{array}
\]
The signed set \(\mathcal S\) consists of the choices that take
\(w\) to a nonnegative vector \(v\). Since \(\sum_i v_i=B\),
the number of edges across any cut after \(i\) is
\[
 \sum_{r\le i}(v_r-w_r)\le B-\sum_{r\le i}w_r .
\]
Each edge crosses a cut, so its multiplicity is bounded.  For one path \(g_k=1\) for every \(k\).

\begin{theorem}\label{thm:den-signed}
\(\mathcal S\) is matched with the set of nests, each positive with weight \(t^{a(\pi)}q^{\di_p(\pi)}\).
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:den-signed}]
\textbf{Part (1). Reversal.}
Reverse positions and negate exponents, keeping block indices
\(h,\ldots,1\) and edge weights \(z_i/z_j\) for \(i<j\). Put
\(w=d_{k-1}-e_k\) on block \(k\). Then
\[
 \mathcal S\simeq\{\text{elements of }z^{-w}\times
                     (\text{edges})\times H_B
                     \text{ with total exponent zero}\}.
\]
Here \(H_B\) is the set defined before Lemma~\ref{lem:sc-subset}.

\textbf{Part (2). Data from the line.}
Choose \(y+px=C\) above the upper bounds and feet and avoiding lattice
points. Write \(f_x=\lfloor C-px\rfloor\) and \(o_k=\{C-p(k-1)\}\)
for \(1\le k\le h+1\). For \(1\le k\le h\) set
\[
 v_k=f_{k-1}-d_{k-1},\qquad u_k=f_k-e_k,\qquad b_k=f_{k-1}-f_k .
\]
Thus \(d_{k-1}-e_k=u_k-v_k+b_k\) and
\(g_k+v_k=g_{k-1}+u_{k-1}\) for \(k\ge2\) by the formula for \(g_k\).
Write \(\omega^V,\omega^U\) for the lists whose entries on block \(k\) are
\(v_k+g_k-i\) and \(u_k+g_k-i\), respectively, for \(1\le i\le g_k\). The grouped ranks \(\rho',\rho''\) use \(o_k,o_{k+1}\)
respectively, distinct in each list by irrationality, and increase within blocks.

\textbf{Part (3). The \(t\)-edges.}
Use the same variables in \(X,Y\), in \(h+1\) blocks.
Den blocks \(k,k'\) have indices \(l=h+2-k\) and \(l'=h+1-k'\),
respectively. Hence
\[
 l\le l'\ \Longleftrightarrow\ k'<k,\qquad
 l<l'\ \Longleftrightarrow\ k'<k-1 .
\]
These are precisely the positive \(t\)-edges and negative
\(qt\)-edges of \(K(X,Y)\). The first block of \(X\) and the last
of \(Y\) are empty, and all other blocks are nonempty. The
common maximum for \(2\le l\le h\) is
\[
 M_l=g_k+v_k-1=g_{k-1}+u_{k-1}-1,\qquad k=h+2-l.
\]
The two empty blocks take the maximum of the nonempty block with the same index in the other list, \(g_h+u_h-1\) and \(g_1+v_1-1\);
give the empty blocks minima as large as needed. This is allowed by the block bounds defined before Lemma~\ref{lem:block-support}: in \(X\) the empty block comes first, so a larger minimum there only helps the almost decreasing inequalities, and in \(Y\) it comes last, where it only helps the almost increasing ones. Order block \(l\) by increasing \(o_{h+2-l}\). For an \(X\) block \(l=h+2-k\) this is \(o_k\); for a \(Y\) block \(l=h+1-k'\) it is \(o_{k'+1}\). This gives \(\rho'\) on den blocks in \(X\) and \(\rho''\) in \(Y\).

For \(k<k'\), the inequalities for the upper bounds and feet of the den give
\begin{align*}
 v_k+o_k &< v_{k'}+o_{k'}+1
      &&\Longrightarrow& v_{k'}&\ge v_k-[o_{k'}>o_k],\\
 u_k+o_{k+1} &> u_{k'}+o_{k'+1}-1
      &&\Longrightarrow& u_k&\ge u_{k'}-[o_{k+1}>o_{k'+1}].
\end{align*}
Both implications use that the minima are integers and the
offsets lie in \([0,1)\). In the reversed block order these are
the almost decreasing conditions for \(X\) and almost increasing
conditions for \(Y\). Proposition~\ref{prop:block-cauchy} gives
\[
 K(X,Y)\simeq
 \bigsqcup_\lambda t^{|\lambda|}\,
 z^{-\omega^V}\mathcal E^{\rho'}_\alpha\,
 z^{\omega^U}\mathcal G^{\rho''}_\gamma .
\]
Here \(\lambda^{(k)}\) for \(1\le k<h\) has at most
\(\min(g_k,g_{k+1})\) parts, \(\lambda^{(0)}=\lambda^{(h)}=\zz\),
and on block \(k\) the inputs are
\(\alpha=\omega^V+\lambda^{(k-1)}\) and
\(\gamma=\omega^U+\lambda^{(k)}\), with zeros supplied to length
\(g_k\).

\textbf{Part (4). The shift and the comparison.}
On block \(k\), the combined monomial is \(z^{-b_k}\) at each
position. From the floor and fractional parts,
\[
 b_k=\lfloor p\rfloor+\theta_k,\qquad
 o_{k+1}=o_k+\theta_k-\{p\},\qquad \theta_k\in\{0,1\}.
\]
Thus both rank lists agree within either \(\theta\)-class, and
\(\theta=1\) lies above \(\theta=0\) in \(\rho''\) and below it
in \(\rho'\). Lemma~\ref{lem:rank-shift}, including the constant
shift, gives \(z^{-b}\mathcal G^{\rho''}_\gamma
\simeq\mathcal G^{\rho'}_\beta\) with \(\beta=\gamma+b\).
The \(t\)-edges have been evaluated in Part (3). The remaining positive \(qz_i/z_j\) edges across blocks and the negative \(z_i/z_j\) edges at all pairs form \(\langle\ ,\ \rangle_{\rm B}\) with \(Q=q^{-1}\):
\[
 \mathcal S\simeq
 \bigsqcup_\lambda t^{|\lambda|}
        \langle H_B\mathcal E^{\rho'}_\alpha,
                 \mathcal G^{\rho'}_\beta\rangle_{\rm B}.
\]
Both inputs are
block-strict, and
\[
 \sum_i(\beta_i-\alpha_i)
 =\sum_{k=1}^h g_k(u_k-v_k+b_k)
     +\sum_{k=1}^h\bigl(|\lambda^{(k)}|-|\lambda^{(k-1)}|\bigr)
 =B,
\]
using \(\lambda^{(0)}=\lambda^{(h)}=\zz\).
Proposition~\ref{prop:block-schedule} leaves the positive term
\(t^{|\lambda|}q^D\) precisely when
\[
 \alpha_i\le\beta_i,\qquad
 \beta_{i+1}<\alpha_i\quad(i,i+1\text{ in the same block}).
\]

\textbf{Part (5). Recovering the paths.}
At position \(i\) of block \(k\), put
\begin{align*}
 U_{ki}&=f_{k-1}-\alpha_{k,i}=e_{k-1}-g_{k-1}+i-\lambda^{(k-1)}_i,\\
 L_{ki}&=f_{k-1}-\beta_{k,i}=e_k-g_k+i-\lambda^{(k)}_i.
\end{align*}
Subtract the block-schedule inequalities from \(f_{k-1}\). In
the order from lowest to highest, the intervals satisfy
\[
 L_{ki}\le U_{ki}<L_{k,i+1}\quad(i<g_k),\qquad
 L_{k,g_k}\le U_{k,g_k}.
\]
At \(x=k-1\), go south from \(U_{ki}\) to \(L_{ki}\), then
east at \(L_{ki}\). At the next column glue equal indices:
\[
 L_{ki}=U_{k+1,i}\qquad(1\le i\le\min(g_k,g_{k+1})).
\]
Since \(\ell(\lambda^{(k)})\le\min(g_k,g_{k+1})\), for \(i>g_k\)
\(U_{k+1,i}=e_k-g_k+i\) gives the sources; for \(i>g_{k+1}\),
\(L_{ki}=e_k-g_k+i\) gives the sinks. Here
\(e_k-g_k+g_{k+1}=d_k\), and all upper endpoints at
column \(k\) are at most \(d_k\) by their formula. By the sign order of the \(\Delta_k\) above, the columns with
\(g_k\ge i\) form an interval contained in that for \(i-1\).
The inequalities for \(L_{ki},U_{ki}\) give disjoint runs,
and the listed sinks are above \(d_k\).

Conversely, let \(Y_1<\cdots<Y_{g_k}\) be the east ordinates
into column \(k\). If \(d_k>e_k\), these paths pass below the
lowest new source \(e_k+1\) by nesting. If \(d_k\le e_k\),
the ordinates are bounded by the upper bound \(d_k\) for
continuing paths and by \(e_k\) for sinks. Thus \(Y_i\le e_k\)
in either case. When \(g_k>g_{k+1}\), the highest
\(g_k-g_{k+1}\) ordinates are the sink ordinates.
Thus
\[
 \lambda^{(k)}_i=e_k-g_k+i-Y_i,\qquad
 a(\pi)=\sum_k|\lambda^{(k)}|.
\]
The increasing ordinates give nonnegative weakly decreasing
parts, zero past \(g_{k+1}\). The ordinates recover the
lower endpoints; continuation at the same index and the
source ordinates recover the upper endpoints.

\textbf{Part (6). The exponent of \(q\).}
An exponent \(x\) in block \(k\) records the point
\((k-1,f_{k-1}-x)\), of sheared height \(C-(x+o_k)\).
The offsets order integers and break ties just as the ranks do
in Proposition~\ref{prop:block-schedule}. Within a block,
the disjoint runs cannot cross in the increment order.

Fix a south step whose start value, with offset, is \(a\).
For a run \(j\) in a column \(k'<k\), its point values are
\[
 \mathcal V_j=\{x+o_{k'}:\alpha_j\le x\le\beta_j,\ x\in\mathbb Z\}.
\]
When the step is taken, all increments starting below \(a\) have
occurred. The current value \(b\) on run \(j\) is therefore
the first value in \(\mathcal V_j\) above \(a\), or the last if
there is none. The right run is first in the reversed block order.
It crosses this run precisely when
\[
 a<b<a+1
 \qquad\Longleftrightarrow\qquad
 C-(a+1)< C-b < C-a .
\]
The interval \((a,a+1)\) meets \(\mathcal V_j\) exactly when it
contains \(b\), and contains at most one point value. The last
display is the band test for that point and the south step. Since these runs contain precisely the
nonsink points, \(D=\di_p(\pi)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:capcount}]
At each pair \(i<j\) in different blocks, exchange the
multiplicities of the edges of weights \(q\) and \(t\):
\[
 (m_q(i,j),m_t(i,j))\longmapsto(m_t(i,j),m_q(i,j)).
\]
Both edges act on the same pair of entries. The \(-qt\) and \(-1\) choices stay fixed, so the final vector and sign stay fixed. Write \(\mathcal S_{A,D}\) for the elements of
weight \(t^Aq^D\). Theorem~\ref{thm:den-signed} gives
\[
 \#\{\pi:a(\pi)=A,\ \di_p(\pi)=D\}
 =\#_{\pm}\mathcal S_{A,D}
 =\#_{\pm}\mathcal S_{D,A}
 =\#\{\pi:a(\pi)=D,\ \di_p(\pi)=A\},
\]
where \(\#_{\pm}\) denotes the signed count.
\end{proof}

\begin{corollary}\label{cor:capcount}
In an LW den or one of the one-path dens of Section~\ref{subsec:onepath-den}, let \(H\) be the largest value of \(\ar\). At deficit \(k\), the count at \(\di=j\) equals the count at \(\di=H-k-j\).
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:capcount}, using \(\ar=a-\tau\), \(\di=\di_p-\tau\) and \(k=H-\ar-\di\).
\end{proof}

For Proposition~\ref{prop:rational-signed-count}, apply Theorem~\ref{thm:capcount} with the statistic-preserving correspondence of Proposition~\ref{prop:onepath}.

\section{Counting heads and ends at a site}\label{app:sitecount}
The \emph{content} of a word $w$ is $\kappa(w)=(\kappa_0(w),\kappa_1(w),\ldots)$, where $\kappa_a(w)$ counts the symbols equal to $a$. We write $\boldsymbol{\kappa}$ for a fixed content.

\subsection{Reduced Dyck vectors with fixed statistics}\label{subsec:sfc-encoding}

For a Dyck vector $V=(V_1,\ldots,V_n)$ and $1\le p\le n$ put
\[
 d_p(V)=\di V+\#\{i\le p:V_i=0\},
\]
and set $V_{n+1}=0$.

\begin{lemma}\label{lem:sfc-encoding}
Let $N\ge3$ and $2\le f\le N$, and put $n=N-1$ and $p=N-f+1$. Write a reduced Dyck vector of length $N$ and second zero at position $f$ as $w=0\,(x+1)\,y$, with $x\in\DV_{f-2}$ and $y\in\DV_p$. Then $w\mapsto V=yx$ is a bijection onto the Dyck
vectors $V$ of length $n$ with $V_{p+1}=0$, and
\[
 \kappa(V)=\kappa(x)+\kappa(y),\qquad \ar w=f-2+\ar V,\qquad \di w=d_p(V).
\]
\end{lemma}

\begin{proof}
\textbf{Part (1): The bijection.} Since the second zero is at \(f\), \(|x|=f-2\), \(|y|=p\) and \(x+1\) has no zero.
The word \(yx\) is a Dyck vector with \(V_{p+1}=0\), as \(x\) is empty or begins with \(0\).
Conversely, cutting such a \(V\) after \(V_p\) gives \(y\) and \(x\), and \(0\,(x+1)\,y\) is a Dyck vector with second zero at \(f\), hence reduced.

\textbf{Part (2): The statistics.} The symbols of $w$ are a zero, the symbols of $x$ raised by one, and the symbols of $y$. Since $V=yx$,
\[
 \kappa(V)=\kappa(y)+\kappa(x),\qquad \ar(w)=\ar(V)+f-2.
\] For $\di$, the first zero of $w$ forms a pair with each zero of $y$ and with nothing
else. A symbol $a+1$ of $x+1$ and a later symbol $b$ of $y$ form a pair exactly when $b-a\in\{0,1\}$, that is,
exactly when $b$ and $a$ form a pair in $yx$. Thus
\[
 \di w=\di(yx)+\kappa_0(y)=d_p(V).
\]
\end{proof}

\begin{lemma}\label{lem:sfc-cut}
Let $2\le f\le N-1$, with $n$ and $p$ as in Lemma~\ref{lem:sfc-encoding}, and fix a content $\boldsymbol{\kappa}$ and an integer $j$.
The number of reduced Dyck vectors $0\,(x+1)\,y$ of length $N$, second zero at position $f$, $\di$ $j$ and $\kappa(x)+\kappa(y)=\boldsymbol{\kappa}$,
minus the number of those with second zero at position $f+1$, $\di$ $j-1$ and $\kappa(x)+\kappa(y)=\boldsymbol{\kappa}$, is
\begin{equation}\label{eq:sfc-cut}
 \#\{V:V_p>0,\ d_p(V)=j\}-\#\{V:V_{p+1}>0,\ d_p(V)=j\},
\end{equation}
where $V$ runs over the Dyck vectors of length $n$ and content $\boldsymbol{\kappa}$.
\end{lemma}

\begin{proof}
With \(f+1\) in place of \(f\), Lemma~\ref{lem:sfc-encoding} uses
\(p-1\) in place of \(p\). Since \(V_p=0\) gives
\(d_p(V)=d_{p-1}(V)+1\), the two numbers in the lemma are
\[
 \#\{V:V_{p+1}=0,\ d_p(V)=j\},\qquad
 \#\{V:V_p=0,\ d_p(V)=j\}.
\]
Subtract the second count from the first by taking the complements of both conditions in the set \(d_p(V)=j\).
\end{proof}

\subsection{Two paths on one time axis}\label{subsec:sfc-paths}

We read a Dyck vector \(w\) of length \(L\) as the usual Dyck path of \(2L\) steps \(\pm1\), with height \(w(t)\) after \(t\) steps (the empty vector has no steps). Its \(i\)th up step starts at height \(w_i\) at time \(2(i-1)-w_i\), since it follows \(i-1\) up steps and \(i-1-w_i\) down steps.

\begin{definition}\label{def:sfc-pairs}
Let $c,d,m\ge0$ and $L=c+d+m$. Let $\cP(c,d,m)$ be the set of pairs $(W,U)$ with $W\in\DV_L$, $U\in\DV_m$ and
\begin{equation}\label{eq:sfc-nest}
 W(2c+t)\ge U(t)+2\qquad(0\le t\le 2m).
\end{equation}
We call \(W\) the outer path and \(U\) the inner path, started at time \(2c\). So the outer path takes \(2c\) steps before the inner path starts and \(2d\) steps after it ends, and the inner path takes \(2m\) steps. To form $\omega(W,U)$, read the starting heights of the up steps in time order. When both paths
step up at the same time, read $W$ first. At time $2c$, read $-1$ before the up steps taken at that time. The content of $(W,U)$ is $\kappa(W)+\kappa(U)$.
\end{definition}

By \eqref{eq:sfc-nest}, two up steps taken at the same time start at heights that differ by at least two, and since such symbols never form a $\di$ pair, the order in which we read them does not change $\di$. The symbol $-1$ marks the start of the inner path; it forms a pair exactly with the earlier zeros, by the same \(\di\) test.

Since \(W(0)=W(2L)=0\), \eqref{eq:sfc-nest} at \(t=0\) and \(t=2m\) shows that \(\cP(c,d,m)\) is empty when \(c=0\) or \(d=0\).

For instance, for \((W,U)=((0,1,2),(0))\in\cP(1,1,1)\),
the outer up steps start at times \(0,1,2\), and the inner
up step starts at time \(2\). Thus
\[
 \omega(W,U)=0,1,(-1),2,0 .
\]

\begin{lemma}\label{lem:sfc-ends}
\leavevmode
\begin{enumerate}
\item Let $c\ge1$ and $d\ge0$. A pair $(W,\emptyset)$ lies in $\cP(c,d,0)$ exactly when $W\in\DV_{c+d}$ and
$W_{c+1}>0$, and then $\di \omega(W,\emptyset)=d_c(W)$. Use $W_{c+1}=0$ when $d=0$.
\item Let $d\ge1$ and $m\ge0$. There is a bijection from $\cP(1,d,m)$ onto the Dyck vectors with the prefix of Definition~\ref{def:bottom} for $m$ and length
$2m+1+d$. It keeps the content, and its image $Z$ of $(W,U)$ satisfies $\di \omega(W,U)=\di Z+m+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{Part (1): The empty inner path.} A return to zero after $2c$ steps has exactly $c$ up steps, so a return to height zero at time $2c$ comes just before up step $c+1$, or at the end of the path.
Thus
\[
 W(2c)=0\iff W_{c+1}=0\ \text{ or }\ d=0.
\]
Otherwise the height at time $2c$ is positive and even, hence at least $2$.

The up steps from height zero before time $2c$ are those with $W_i=0$ and $2(i-1)<2c$, that is, $i\le c$.
By Definition~\ref{def:sfc-pairs}, these are exactly the pairs with $-1$. The other symbols keep the order of $W$, hence
\[
 \di \omega(W,\emptyset)=\di W+\#\{i\le c:W_i=0\}=d_c(W).
\]

\textbf{Part (2): The prescribed beginning.}

\textbf{Case \(m=0\).} By Part (1), \((W,\emptyset)\in\cP(1,d,0)\) exactly when \(W\in\DV_{1+d}\) begins with \(0,1\); put \(Z=W\), so \(\di\omega(W,\emptyset)=\di Z+1\).

\textbf{Case \(m\ge1\).} For a path \(W\), let \(a_W(t)\) count
its up steps through time \(t\), so \(W(t)=2a_W(t)-t\).
At \(c=1\), condition~\eqref{eq:sfc-nest} becomes
\[
 a_W(t+2)\ge a_U(t)+2.
\]
It suffices to check at \(t=0\) and after each inner up step,
since only there can the right side first reach a new value.
Using the up-step times, the tests are respectively
\[
 W_2=1,\qquad
 2i+3-W_{i+2}\le 2i+1-U_i
 \quad\Longleftrightarrow\quad W_{i+2}\ge U_i+2 .
\]
These are the times just after the two up steps, with the inner time translated by two.
For \(X_i=W_{i+2}-2\), \(1\le i\le m\), we have \(X_1=0\) by \(W_2=1\)
and the rise bound, and \(X\ge U\). Thus \(X\) is a Dyck
vector. With \(B\) the remaining \(d-1\) entries, set
\[
 W=01(X+2)B\longmapsto Z=P(U,X)B .
\]
Lemma~\ref{lem:prefixinverse} recovers \(U,X\) from the
prefix of \(Z\). Both prefixes end at \(X_m+2\), so the
same suffixes \(B\) work, and \(Z\) has the combined
content of \(W,U\).

Let \(S=P'B\), with \(P'\) as in Lemma~\ref{lem:prefixinverse}.
The prefixes have the same content and \(\di P'-\di P=m\) by Lemma~\ref{lem:prefixinverse}, so \(\di S=\di Z+m\).
The time difference for the \(p\)th up step of \(W\) and the
\(i\)th up step of \(U\) is
\[
 2(p-i-1)+U_i-W_p .
\]
For \(|U_i-W_p|\le1\) it is negative when \(p\le i\) and
positive when \(p\ge i+2\). When \(p=i+1\) it is negative by
\(W_{i+1}\ge W_{i+2}-1\ge U_i+1\).
Since \(W_k=X_{k-2}+2\) for \(3\le k\le m+2\),
the prefix \(P'\) reads \(U_i\) between \(W_{i+1}\) and
\(W_{i+2}\). Thus it puts every cross pair with
\(\lvert U_i-W_p\rvert\le1\) in the same order.
Only these cross pairs can contribute to dinv. The marker \(-1\) pairs once, with
\(W_1=0\). Consequently
\[
 \di\omega(W,U)=\di S+1=\di Z+m+1.
\]
\end{proof}

\subsection{Moving the start of the inner path}\label{subsec:sfc-moves}

Write \((h,\ell)\) for the inner and outer heights. They are
\emph{admissible} if \(h\ge0\) and \(\ell-h\) is even and at least two.
A joint move \(J\) takes one step on each path. A double move \(D\)
takes two steps on one path and leaves the other fixed. At the end
of either move the heights must be admissible, and the inner path
stays nonnegative throughout.

Between the \(2c\) outer steps from height \(0\) and the \(2d\)
outer steps back to \(0\), the middle starts and ends at admissible
heights with \(0\) on the inner path. Its moves, with \(-1\) marking the start, are
\[
 \begin{array}{c|c}
 \cP(c,d,m)&-1,\ J^{2m}\\
 \cP'(c,d,m)&-1,\ D,\ J^{2m}\\
 \cP''(c,d,m)&-1,\ J^{2m},\ D .
 \end{array}
\]
Here \(J^{2m}\) denotes \(2m\) joint moves. For \(c,d\ge1\) and
\(m\ge0\) the last two rows define \(\cP'\) and \(\cP''\).
Read \(r\) as in Definition~\ref{def:sfc-pairs}, with the symbols
of a double move read in step order. With no double move
\(r=\omega(W,U)\). Each replacement keeps the endpoint heights, the symbols,
the dinv pairs within its segment and its order with the outside symbols, so it keeps \(\di r\).

\begin{lemma}\label{lem:sfc-commute}
Let $\sigma$ and $\sigma'$ be admissible heights. There is a bijection between the sequences of a $J$ move followed by a $D$ move from $\sigma$ to $\sigma'$, and the sequences of a $D$ move and then a $J$ move from $\sigma$ to $\sigma'$,
that keeps the symbols and the number of $\di$ pairs among them. Consequently $\cP'(c,d,m)$ and $\cP''(c,d,m)$ are in
bijection, keeping the content and $\di r$.
\end{lemma}

\begin{proof}
Let \(\sigma=(h,\ell)\) and \(g=\ell-h\). One path takes three steps \(e_1,e_2,e_3\) and uses \(D\); the other takes one step \(\varepsilon\).
The two placements of the joint move are
\[
 (e_1,\varepsilon)(e_2,e_3)
 \qquad\text{and}\qquad
 (e_1,e_2)(e_3,\varepsilon).
\]
For these step sequences the inner path stays nonnegative
in either placement, or in neither, since its own steps are
unchanged. Write \(JD,DJ\) for the two placements. The gap after the
first move must satisfy
\[
 \begin{array}{c|cc}
 \text{path taking }D&JD&DJ\\ \hline
 \text{inner}&g+\varepsilon-e_1\ge2&g-e_1-e_2\ge2\\
 \text{outer}&g+e_1-\varepsilon\ge2&g+e_1+e_2\ge2 .
 \end{array}
\]
The final gap must be at least two: its value is
\(g+\varepsilon-e_1-e_2-e_3\) for an inner \(D\), and
\(g+e_1+e_2+e_3-\varepsilon\) for an outer \(D\).

\textbf{Case 1: One placement is allowed.}
Since \(g\) is even and both intermediate tests hold for \(g\ge4\), we have \(g=2\). Substituting \(g=2\) in the two tests and the final gap gives the four rows.
Here \(+\) and \(-\) are unit steps, and each reading lists
the starting heights of the up steps in order:
\[
 \begin{array}{cc|c|c}
 \text{allowed}&\text{path with three steps}
 &(e_1,e_2,e_3;\varepsilon)&\text{reading}\\ \hline
 JD&\text{inner}&(+,+,-;+)&(h+2,h,h+1)\\
 DJ&\text{outer}&(-,+,+;+)&(h+1,h+2,h)\\ \hline
 JD&\text{outer}&(-,-,+;-)&(h)\\
 DJ&\text{inner}&(+,-,-;-)&(h)
 \end{array}
\]
In the last two rows \(h\ge1\). Swapping the rows in each pair keeps the final heights,
\((h+1,h+3)\) in the first pair and \((h-1,h+1)\) in the second,
and the symbols. The readings of the first pair both have one dinv
pair, and those of the second pair have none.

\textbf{Case 2: Both placements are allowed.}
Keep both paths' steps. When \(\varepsilon\) is read with
\(e_1\) or \(e_3\), their up-step symbols differ by at least
two by admissibility. Only its order with \(e_2\) can affect
dinv. If both go up, their symbols differ by \(g\pm1\). A difference
of at most one would require a difference of exactly one, since \(g\) is even:
\[
 \begin{array}{lcl}
 \text{inner takes three steps:}&\ell-(h+e_1)=1
    &\Rightarrow g=2,\ e_1=1\Rightarrow e_2=-1,\\
 \text{outer takes three steps:}&(\ell+e_1)-h=1
    &\Rightarrow g=2,\ e_1=-1\Rightarrow\varepsilon=-1 .
 \end{array}
\]
The last implications are the \(DJ\) and \(JD\) tests,
respectively. In either row the two steps cannot both be up at distance at most one. Any two up-step symbols whose order changes therefore contribute zero in both orders.

Apply this swap \(2m\) times to move \(D\) from immediately after
the marker to the end of the joint moves, from \(\cP'(c,d,m)\) to \(\cP''(c,d,m)\).
\end{proof}

\begin{lemma}\label{lem:sfc-front}
For $c,d\ge1$ and $m\ge0$ there is a bijection from $\cP'(c,d,m)$ onto $\cP(c+1,d,m)\sqcup\cP(c-1,d,m+1)$ that keeps the
content and $\di r$.
\end{lemma}

\begin{proof}
Write \(g,\mu,\ell\) for the outer heights at times
\(2c-2,2c-1,2c\). The double move starts at \((0,\ell)\).

\textbf{Case 1: An outer double move.}
Write \([\ell\to\ell']\) for the two outer steps from \(\ell\) to \(\ell'\). Move them before the marker:
\[
 (-1)\,[\ell\to\ell']\longmapsto[\ell\to\ell']\,(-1).
\]
The up steps of the move start at positive heights, so their
symbols form no pair with \(-1\). The image is in
\(\cP(c+1,d,m)\) and has positive outer height at time \(2c\).

\textbf{Cases 2 and 3: An inner double move with \(g\ge2,\mu\ge3\).}
The inner heights are \(0,1,b\), with \(b=2\) in Case 2 and
\(b=0\) in Case 3. Admissibility gives \(\ell\ge b+2\).
Move the marker before the last two outer steps and take
them together with the inner steps. The height pairs below are (inner, outer):
\[
 (0,g)\longrightarrow(1,\mu)\longrightarrow(b,\ell).
\]
Write \(S_1,S_2\) for the up-step symbols of the two outer steps, using an empty word for a down step. The first inner up step contributes \(0\); the second inner step contributes \(T=1\) if \(b=2\) and \(T=\emptyset\) otherwise. The readings are
\[
 S_1S_2\,(-1)\,0\,T\longmapsto(-1)\,S_1\,0\,S_2\,T .
\]
By \(g\ge2,\mu\ge3\), the symbols of \(S_1,S_2\) are at least \(2,3\), respectively. The changed order of symbols leaves dinv fixed.
The image is in \(\cP(c-1,d,m+1)\) with initial inner
heights \(0,1,b\).

\textbf{Case 4: An inner double move with \(g<2\) or \(\mu<3\).}
If \(\ell\ge4\), then \(\mu\ge3\) and \(g\ge2\).
Thus \(\ell=2\) and \(b=0\). Since \(\mu=3\) would give \(g\ge2\),
we have \(\mu=1\) and \(g\in\{0,2\}\).
After the common step \(g\to1\), replace the outer step
\(1\to2\), the marker and the inner up--down move by the three
outer steps \(1\to0\to1\to2\) and then the marker:
\[
 (1,-1,0)\longmapsto(0,1,-1).
\]
The only dinv pairs are \((1,0)\) before and \((0,-1)\) after. The image is in
\(\cP(c+1,d,m)\) and has outer height \(0\) at time \(2c\).

\textbf{The inverse.}
In \(\cP(c+1,d,m)\), \(W(2c)>0\) gives Case 1.
If \(W(2c)=0\), the new marker is at time \(2c+2\) with
outer height at least two. The four heights at times
\(2c-1,\ldots,2c+2\) are therefore \(1,0,1,2\), giving Case 4.
In \(\cP(c-1,d,m+1)\) separate the first two joint moves.
Their inner heights are \(0,1,b\); admissibility gives
\(g\ge2,\ \mu\ge3,\ \ell\ge b+2\).
Use Case 2 for \(b=2\) and Case 3 for \(b=0\).
The second target is empty when \(c=1\).
\end{proof}

Figure~\ref{fig:sfc-front} shows the replacement in Case 4.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.8mm,y=3.8mm,>=Stealth,
  outer step/.style={blue!65!black,line width=1.05pt},
  inner step/.style={orange!80!black,line width=1.05pt},
  letter/.style={font=\scriptsize,anchor=south east,inner sep=.6pt}]
\fill[yellow!25] (2,0) rectangle (6,4);
\draw[gray!30,very thin,step=3.8mm] (0,0) grid (10,4);
\draw[outer step] (0,0)--(1,1)--(2,0)--(3,1)--(4,2);
\draw[outer step,densely dashed,thin] (4,2)--(6,2);
\draw[outer step] (6,2)--(7,3)--(10,0);
\draw[inner step] (4,0)--(5,1)--(6,0)--(7,1)--(8,0);
\draw[densely dotted,thick] (4,0)--(4,4) node[above,font=\scriptsize] {$-1$};
\foreach \x/\y/\a in {.5/.5/0,2.5/.5/0,3.5/1.5/1,6.5/2.5/2}
  \node[letter,blue!65!black] at (\x,\y) {$\a$};
\foreach \x in {4.5,6.5}
  \node[letter,orange!80!black] at (\x,.5) {$0$};
\node[below,font=\small] at (5,-.1) {$\cP'(2,1,1)$};
\draw[->,gray!70!black] (10.5,2)--(12,2);
\begin{scope}[xshift=48mm]
\fill[yellow!25] (2,0) rectangle (6,4);
\draw[gray!30,very thin,step=3.8mm] (0,0) grid (10,4);
\draw[outer step] (0,0)--(1,1)--(2,0)--(3,1)--(4,0)--(7,3)--(10,0);
\draw[inner step] (6,0)--(7,1)--(8,0);
\draw[densely dotted,thick] (6,0)--(6,4) node[above,font=\scriptsize] {$-1$};
\foreach \x/\y/\a in {.5/.5/0,2.5/.5/0,4.5/.5/0,5.5/1.5/1,6.5/2.5/2}
  \node[letter,blue!65!black] at (\x,\y) {$\a$};
\node[letter,orange!80!black] at (6.5,.5) {$0$};
\node[below,font=\small] at (5,-.1) {$((0,0,0,1,2),(0))\in\cP(3,1,1)$};
\end{scope}
\end{tikzpicture}
\caption{Case 4 of Lemma~\ref{lem:sfc-front}. The shaded segment becomes three outer steps followed by the marker.
Blue is the outer path and orange the inner path.}
\label{fig:sfc-front}
\end{figure}

\begin{lemma}\label{lem:sfc-back}
For $c,d\ge1$ and $m\ge0$ there is a bijection from $\cP''(c,d,m)$ onto $\cP(c,d+1,m)\sqcup\cP(c,d-1,m+1)$ that keeps
the content and $\di r$.
\end{lemma}

\begin{proof}
\textbf{Part (1): The bijection.}
Reverse the steps of both paths in time and interchange up with
down, retaining their heights at the reversed vertices. Place
the marker at the new beginning of the inner path. Admissibility
is preserved at the ends of all moves and nonnegativity along
each path is preserved. The \(2d\) outer suffix steps become the
prefix, and \(D\) now follows the marker. Lemma~\ref{lem:sfc-front}
therefore gives the bijections below, with the first and last arrows reversing time and exchanging prefix and suffix lengths:
\[
 \begin{aligned}
 \cP''(c,d,m)&\longleftrightarrow\cP'(d,c,m)\\
 &\longleftrightarrow\cP(d+1,c,m)\sqcup\cP(d-1,c,m+1)\\
 &\longleftrightarrow\cP(c,d+1,m)\sqcup\cP(c,d-1,m+1).
 \end{aligned}
\]

\textbf{Part (2): The reading.}
Read each replacement in the original time order. In Case 1
the outer steps join the suffix. In Case 2 the inner steps
are both down, so in both cases the reading stays fixed.
In Case 3 only a first outer up step can change the reading,
by \((0,\ell)\mapsto(\ell,0)\) with \(\ell\ge2\).
In Case 4 the original outer steps \(2\to1\to g\) become
\(2\to1\to0\to1\to g\) and the inner up--down move is removed.
The reading on both sides is \((0)\) for \(g=0\) and
\((0,1)\) for \(g=2\). Thus content and dinv are preserved.
\end{proof}

\begin{proposition}\label{prop:sfc-recurrence}
For $c,d\ge1$ and $m\ge0$ there is a bijection
\[
 \cP(c+1,d,m)\sqcup\cP(c-1,d,m+1)\longrightarrow\cP(c,d+1,m)\sqcup\cP(c,d-1,m+1)
\]
that keeps the content and $\di \omega(W,U)$.
\end{proposition}

\begin{proof}
Apply the inverse of Lemma~\ref{lem:sfc-front}, then Lemmas~\ref{lem:sfc-commute} and~\ref{lem:sfc-back}.
\end{proof}

\subsection{Solving the recurrence}\label{subsec:sfc-count}

For a content $\boldsymbol{\kappa}$ and an integer $e$, let $h_{\boldsymbol{\kappa},e}(c,d,m)$ be the number of elements of $\cP(c,d,m)$ of
content $\boldsymbol{\kappa}$ whose word $\omega(W,U)$ has $\di$ $e$.

\begin{theorem}\label{thm:sfc-count}
For all $c,d,m\ge0$, every content $\boldsymbol{\kappa}$ and every integer $e$,
\[
 h_{\boldsymbol{\kappa},e}(c,d,m)=\sum_{0\le i<\min(c,d)}h_{\boldsymbol{\kappa},e}(1,\,c+d-1-2i,\,m+i).
\]
\end{theorem}

\begin{proof}
Fix \(\boldsymbol{\kappa},e\), write \(h(c,d,m)=h_{\boldsymbol{\kappa},e}(c,d,m)\), and let
\(F(c,d,m)\) be the sum in the statement. Both vanish for \(c=0\)
or \(d=0\) and agree for \(c=1\). For \(c,d\ge1\),
Proposition~\ref{prop:sfc-recurrence} gives
\[
 h(c+1,d,m)+h(c-1,d,m+1)=h(c,d+1,m)+h(c,d-1,m+1).
\]
These equations determine the values for \(c+1\) at \(d\ge1\) from
those for \(c,c-1\); the value at \(d=0\) is zero.

Put \(B_i=h(1,c+d-2i,m+i)\) for the indices in the following sums.
Reindex the terms with \(m+1\) by \(i\mapsto i+1\). Then
\[
\begin{aligned}
 F(c+1,d,m)&=\sum_{0\le i<\min(c+1,d)}B_i,&
 F(c,d-1,m+1)&=\sum_{1\le i<\min(c+1,d)}B_i,\\
 F(c,d+1,m)&=\sum_{0\le i<\min(c,d+1)}B_i,&
 F(c-1,d,m+1)&=\sum_{1\le i<\min(c,d+1)}B_i .
\end{aligned}
\]
Subtract the second sum in each row from the first. Both differences are \(B_0\), so \(F\) satisfies the recurrence of \(h\). Induction on \(c\) gives \(F=h\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sitecount}]
\textbf{Part (1): The difference of the counts.} Fix \(N\ge3\), \(2\le f\le N-1\), a content \(\boldsymbol{\kappa}\) and an integer \(j\). Put
\[
 n=N-1,\qquad p=N-f+1,\qquad 2\le p\le n .
\]
If $V_p>0$, then $d_p(V)=d_{p-1}(V)$. By Lemma~\ref{lem:sfc-ends}(1), the two numbers in \eqref{eq:sfc-cut}
are therefore $h_{\boldsymbol{\kappa},j}(p-1,n-p+1,0)$ and $h_{\boldsymbol{\kappa},j}(p,n-p,0)$. 

By Theorem~\ref{thm:sfc-count}, both are sums of
the numbers $h_{\boldsymbol{\kappa},j}(1,n-1-2i,i)$, over $0\le i<\min(p-1,n-p+1)$ and over $0\le i<\min(p,n-p)$. Their difference is
\[
 \begin{cases}
 h_{\boldsymbol{\kappa},j}(1,2p-n-1,n-p),&2p\ge n+2,\\
 0,&2p=n+1,\\
 -h_{\boldsymbol{\kappa},j}(1,n-2p+1,p-1),&2p\le n .
 \end{cases}
\]

\textbf{Part (2): The bottom vectors.}
Write \(\|\boldsymbol{\kappa}\|=\sum_a a\boldsymbol{\kappa}_a\). By
Lemma~\ref{lem:sfc-encoding}, both cut counts of
Lemma~\ref{lem:sfc-cut} have deficit
\[
 k=\binom N2-(f-2)-\|\boldsymbol{\kappa}\|-j ,
\]
since \((f+1)-2+(j-1)=(f-2)+j\).
For \(2f=N+2\) their difference at every content is zero by Part (1).
In the other cases the difference is \(\varepsilon h_{\boldsymbol{\kappa},j}
(1,n-1-2m,m)\), with
\[
 (\varepsilon,m)=
 \begin{cases}
 (1,f-2), &2f<N+2,\\
 (-1,N-f),&2f>N+2.
 \end{cases}
\]
By Lemma~\ref{lem:sfc-ends}(2), this is the count with sign
\(\varepsilon\) of vectors \(Z\) with the prefix of \(\cF_m\)
(Definition~\ref{def:bottom}), length \(2m+1+(n-1-2m)=N-1\), and
\[
 \begin{aligned}
 \ar Z&=\|\boldsymbol{\kappa}\|,& \di Z&=j-m-1,\\
 \df Z&=\binom{N-1}{2}-\|\boldsymbol{\kappa}\|-(j-m-1)=k-N+f+m .
 \end{aligned}
\]
At these fixed deficit and dinv values, \(\ar Z\) is fixed by \(\df Z=\binom{N-1}{2}-\ar Z-\di Z\), so summing over the contents gives the required count.
\end{proof}

\section*{Acknowledgments}
We thank Eugenio Cainelli, Lorenzo Luccioli, Alessandro Iraci and Giovanni Paolini, together with their OpenAI collaborators, for sharing the qtBench area--bounce proposal.

\section*{AI declaration}
The arguments for the ordinary \(q,t\)-Catalan case (slope one) were developed primarily through human work, adapting the signed-set method of the qtBench area--bounce proposal. The extensions to rational slopes and nested paths involved extensive dialogue with AI systems, which contributed substantially to the arguments and writing. We also used these systems for exposition, literature searches, computations and figures.

\bibliographystyle{amsplain}
\bibliography{global_chain_decompositions}

@article{ALWsweep,
  author = {Armstrong, Drew and Loehr, Nicholas A. and Warrington, Gregory S.},
  title = {{Sweep maps: a continuous family of sorting algorithms}},
  journal = {Adv. Math.},
  volume = {284},
  year = {2015},
  pages = {159--185},
  doi = {10.1016/j.aim.2015.07.012},
  mrnumber = {3391074},
  eprint = {1406.1196},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1406.1196},
  note = {\href{https://arxiv.org/abs/1406.1196}{arXiv:1406.1196}},
}

@article{ALW,
  author = {Armstrong, Drew and Loehr, Nicholas A. and Warrington, Gregory S.},
  title = {{Rational parking functions and Catalan numbers}},
  journal = {Ann. Comb.},
  volume = {20},
  number = {1},
  year = {2016},
  pages = {21--58},
  doi = {10.1007/s00026-015-0293-6},
  mrnumber = {3461934},
  eprint = {1403.1845},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1403.1845},
  note = {\href{https://arxiv.org/abs/1403.1845}{arXiv:1403.1845}},
}

@misc{BHLYObstruction,
  author = {Baek, Jineon and Hwang, Byung-Hak and La, Joonhyun and Yang, Hongseok},
  title = {{A computational obstruction to swapping area and dinv: an automata-theoretic view of the $q,t$-Catalan symmetry}},
  year = {2026},
  eprint = {2609.05005v1},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2609.05005v1},
  note = {\href{https://arxiv.org/abs/2609.05005v1}{arXiv:2609.05005v1}},
}

@misc{BHLYFormula,
  author = {Baek, Jineon and Hwang, Byung-Hak and La, Joonhyun and Yang, Hongseok},
  title = {{An elementary proof of the Garsia--Haiman formula for the $(q,t)$-Catalan polynomial}},
  year = {2026},
  eprint = {2612.06061v1},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2612.06061v1},
  note = {\href{https://arxiv.org/abs/2612.06061v1}{arXiv:2612.06061v1}},
}

@misc{BHLYBijection,
  author = {Baek, Jineon and Hwang, Byung-Hak and La, Joonhyun and Yang, Hongseok},
  title = {{An area--dinv bijection for the $(q,t)$-Catalan polynomial}},
  year = {2026},
  eprint = {2612.06069v1},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2612.06069v1},
  note = {\href{https://arxiv.org/abs/2612.06069v1}{arXiv:2612.06069v1}},
}

@article{BK,
  author = {Bender, Edward A. and Knuth, Donald E.},
  title = {{Enumeration of plane partitions}},
  journal = {J. Combinatorial Theory Ser. A},
  volume = {13},
  year = {1972},
  pages = {40--54},
  doi = {10.1016/0097-3165(72)90007-6},
  mrnumber = {0299574},
}

@article{BGLX,
  author = {Bergeron, Fran{\c c}ois and Garsia, Adriano and Sergel Leven, Emily and Xin, Guoce},
  title = {{Compositional $(km,kn)$-shuffle conjectures}},
  journal = {Int. Math. Res. Not. IMRN},
  number = {14},
  year = {2016},
  pages = {4229--4270},
  doi = {10.1093/imrn/rnv272},
  mrnumber = {3556418},
  eprint = {1404.4616},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1404.4616},
  note = {\href{https://arxiv.org/abs/1404.4616}{arXiv:1404.4616}},
}

@article{BM,
  author = {Bergeron, Fran{\c c}ois and Mazin, Mikhail},
  title = {{Combinatorics of triangular partitions}},
  journal = {Enumer. Comb. Appl.},
  volume = {3},
  number = {1},
  year = {2023},
  pages = {Paper No. S2R1, 20 pp.},
  doi = {10.54550/eca2023v3s1r1},
  mrnumber = {4528166},
  eprint = {2203.15942},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2203.15942},
  note = {\href{https://arxiv.org/abs/2203.15942}{arXiv:2203.15942}},
}

@article{Bizley,
  author = {Bizley, M. T. L.},
  title = {{Derivation of a new formula for the number of minimal lattice paths from $(0,0)$ to $(km,kn)$ having just $t$ contacts with the line $my=nx$ and having no points above this line; and a proof of Grossman's formula for the number of paths which may touch but do not rise above this line}},
  journal = {J. Inst. Actuar.},
  volume = {80},
  year = {1954},
  pages = {55--62},
  mrnumber = {0061567},
}

@article{BHMPS,
  author = {Blasiak, Jonah and Haiman, Mark and Morse, Jennifer and Pun, Anna and Seelinger, George H.},
  title = {{A shuffle theorem for paths under any line}},
  journal = {Forum Math. Pi},
  volume = {11},
  year = {2023},
  pages = {Paper No. e5, 38 pp.},
  doi = {10.1017/fmp.2023.4},
  mrnumber = {4553914},
  eprint = {2102.07931v4},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2102.07931v4},
  note = {Version of 6 September 2021. \href{https://arxiv.org/abs/2102.07931v4}{arXiv:2102.07931v4}},
}

@article{BHMPSLW,
  author = {Blasiak, Jonah and Haiman, Mark and Morse, Jennifer and Pun, Anna and Seelinger, George H.},
  title = {{Dens, nests and the Loehr--Warrington conjecture}},
  journal = {J. Amer. Math. Soc.},
  volume = {38},
  number = {4},
  year = {2025},
  pages = {1049--1106},
  doi = {10.1090/jams/1057},
  mrnumber = {4930329},
  eprint = {2112.07070v2},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2112.07070v2},
  note = {Citations refer to the preprint of 15 December 2021. \href{https://arxiv.org/abs/2112.07070v2}{arXiv:2112.07070v2}},
}

@misc{CLIP,
  author = {Cainelli, Eugenio and Luccioli, Lorenzo and Iraci, Alessandro and Paolini, Giovanni},
  title = {{AI discovery in combinatorics: from problems to solutions and back to bigger problems}},
  year = {2026},
  eprint = {2610.16555v1},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2610.16555v1},
  note = {\href{https://arxiv.org/abs/2610.16555v1}{arXiv:2610.16555v1}},
}

@article{CM,
  author = {Carlsson, Erik and Mellit, Anton},
  title = {{A proof of the shuffle conjecture}},
  journal = {J. Amer. Math. Soc.},
  volume = {31},
  number = {3},
  year = {2018},
  pages = {661--697},
  doi = {10.1090/jams/893},
  mrnumber = {3787405},
  eprint = {1508.06239},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1508.06239},
  note = {\href{https://arxiv.org/abs/1508.06239}{arXiv:1508.06239}},
}

@article{CDH,
  author = {Ceballos, C{\'e}sar and Denton, Tom and Hanusa, Christopher R. H.},
  title = {{Combinatorics of the zeta map on rational Dyck paths}},
  journal = {J. Combin. Theory Ser. A},
  volume = {141},
  year = {2016},
  pages = {33--77},
  doi = {10.1016/j.jcta.2016.02.002},
  mrnumber = {3479237},
  eprint = {1504.06383v3},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1504.06383v3},
  note = {Version of 18 February 2016. \href{https://arxiv.org/abs/1504.06383v3}{arXiv:1504.06383v3}},
}

@article{GH01,
  author = {Garsia, A. M. and Haglund, J.},
  title = {{A positivity result in the theory of Macdonald polynomials}},
  journal = {Proc. Natl. Acad. Sci. USA},
  volume = {98},
  number = {8},
  year = {2001},
  pages = {4313--4316},
  doi = {10.1073/pnas.071043398},
  mrnumber = {1819133},
}

@article{GH,
  author = {Garsia, A. M. and Haglund, J.},
  title = {{A proof of the $q,t$-Catalan positivity conjecture}},
  journal = {Discrete Math.},
  volume = {256},
  number = {3},
  year = {2002},
  pages = {677--717},
  doi = {10.1016/S0012-365X(02)00343-6},
  mrnumber = {1935784},
}

@article{GH96,
  author = {Garsia, A. M. and Haiman, M.},
  title = {{A remarkable $q,t$-Catalan sequence and $q$-Lagrange inversion}},
  journal = {J. Algebraic Combin.},
  volume = {5},
  number = {3},
  year = {1996},
  pages = {191--244},
  doi = {10.1023/A:1022476211638},
  mrnumber = {1394305},
}

@article{GaMi,
  author = {Garsia, A. M. and Milne, S. C.},
  title = {{A Rogers--Ramanujan bijection}},
  journal = {J. Combin. Theory Ser. A},
  volume = {31},
  number = {3},
  year = {1981},
  pages = {289--339},
  doi = {10.1016/0097-3165(81)90062-5},
  mrnumber = {0635372},
}

@article{GX,
  author = {Garsia, Adriano and Xin, Guoce},
  title = {{Dinv and area}},
  journal = {Electron. J. Combin.},
  volume = {24},
  number = {1},
  year = {2017},
  pages = {Paper No. 1.64, 9 pp.},
  doi = {10.37236/6501},
  mrnumber = {3651946},
  eprint = {1609.04480v2},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1609.04480v2},
  note = {Version of 22 May 2017. \href{https://arxiv.org/abs/1609.04480v2}{arXiv:1609.04480v2}},
}

@misc{Gil20,
  author = {Gillespie, Maria Monks},
  title = {{Two $q,t$-symmetry problems in symmetric function theory}},
  year = {2020},
  month = {January},
  url = {https://realopacblog.wordpress.com/2020/01/12/two-qt-symmetry-problems-in-symmetric-function-theory/},
  howpublished = {Open Problems in Algebraic Combinatorics blog},
  note = {12 January 2020. \href{https://realopacblog.wordpress.com/2020/01/12/two-qt-symmetry-problems-in-symmetric-function-theory/}{Blog post}},
}

@article{GM,
  author = {Gorsky, Evgeny and Mazin, Mikhail},
  title = {{Compactified Jacobians and $q,t$-Catalan numbers, I}},
  journal = {J. Combin. Theory Ser. A},
  volume = {120},
  number = {1},
  year = {2013},
  pages = {49--63},
  doi = {10.1016/j.jcta.2012.07.002},
  mrnumber = {2971696},
  eprint = {1105.1151v2},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1105.1151v2},
  note = {Version of 25 July 2012. \href{https://arxiv.org/abs/1105.1151v2}{arXiv:1105.1151v2}},
}

@article{GM2,
  author = {Gorsky, Evgeny and Mazin, Mikhail},
  title = {{Compactified Jacobians and $q,t$-Catalan numbers, II}},
  journal = {J. Algebraic Combin.},
  volume = {39},
  number = {1},
  year = {2014},
  pages = {153--186},
  doi = {10.1007/s10801-013-0443-z},
  mrnumber = {3144397},
  eprint = {1204.5448},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1204.5448},
  note = {\href{https://arxiv.org/abs/1204.5448}{arXiv:1204.5448}},
}

@article{GMV,
  author = {Gorsky, Eugene and Mazin, Mikhail and Vazirani, Monica},
  title = {{Affine permutations and rational slope parking functions}},
  journal = {Trans. Amer. Math. Soc.},
  volume = {368},
  number = {12},
  year = {2016},
  pages = {8403--8445},
  doi = {10.1090/tran/6584},
  mrnumber = {3551576},
  eprint = {1403.0303},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1403.0303},
  note = {\href{https://arxiv.org/abs/1403.0303}{arXiv:1403.0303}},
}

@article{Hag03,
  author = {Haglund, J.},
  title = {{Conjectured statistics for the $q,t$-Catalan numbers}},
  journal = {Adv. Math.},
  volume = {175},
  number = {2},
  year = {2003},
  pages = {319--334},
  doi = {10.1016/S0001-8708(02)00061-0},
  mrnumber = {1972636},
}

@book{Hag,
  author = {Haglund, James},
  title = {{The $q,t$-Catalan numbers and the space of diagonal harmonics}},
  series = {University Lecture Series},
  volume = {41},
  publisher = {American Mathematical Society},
  address = {Providence, RI},
  year = {2008},
  mrnumber = {2371044},
  isbn = {978-0-8218-4411-3},
  note = {With an appendix on the combinatorics of Macdonald polynomials},
}

@article{HHLRU,
  author = {Haglund, J. and Haiman, M. and Loehr, N. and Remmel, J. B. and Ulyanov, A.},
  title = {{A combinatorial formula for the character of the diagonal coinvariants}},
  journal = {Duke Math. J.},
  volume = {126},
  number = {2},
  year = {2005},
  pages = {195--232},
  doi = {10.1215/S0012-7094-04-12621-1},
  mrnumber = {2115257},
}

@article{HL05,
  author = {Haglund, J. and Loehr, N.},
  title = {{A conjectured combinatorial formula for the Hilbert series for diagonal harmonics}},
  journal = {Discrete Math.},
  volume = {298},
  number = {1-3},
  year = {2005},
  pages = {189--204},
  doi = {10.1016/j.disc.2004.01.022},
  mrnumber = {2163448},
}

@article{Haiman,
  author = {Haiman, Mark},
  title = {{Vanishing theorems and character formulas for the Hilbert scheme of points in the plane}},
  journal = {Invent. Math.},
  volume = {149},
  number = {2},
  year = {2002},
  pages = {371--407},
  doi = {10.1007/s002220200219},
  mrnumber = {1918676},
}

@article{HLLL20,
  author = {Han, Seongjune and Lee, Kyungyong and Li, Li and Loehr, Nicholas A.},
  title = {{Chain decompositions of $q,t$-Catalan numbers via local chains}},
  journal = {Ann. Comb.},
  volume = {24},
  number = {4},
  year = {2020},
  pages = {739--765},
  doi = {10.1007/s00026-020-00512-5},
  mrnumber = {4171302},
  eprint = {2003.03896v1},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2003.03896v1},
  note = {\href{https://arxiv.org/abs/2003.03896v1}{arXiv:2003.03896v1}},
}

@article{HLLL22,
  author = {Han, Seongjune and Lee, Kyungyong and Li, Li and Loehr, Nicholas A.},
  title = {{Chain decompositions of $q,t$-Catalan numbers: tail extensions and flagpole partitions}},
  journal = {Ann. Comb.},
  volume = {26},
  number = {3},
  year = {2022},
  pages = {701--755},
  doi = {10.1007/s00026-022-00590-7},
  mrnumber = {4473898},
  eprint = {2103.12875v2},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2103.12875v2},
  note = {\href{https://arxiv.org/abs/2103.12875v2}{arXiv:2103.12875v2}},
}

@article{Hawkes,
  author = {Hawkes, Graham},
  title = {{A conjectured formula for the rational $q,t$-Catalan polynomial}},
  journal = {Ann. Comb.},
  volume = {28},
  number = {3},
  year = {2024},
  pages = {749--795},
  doi = {10.1007/s00026-023-00662-2},
  mrnumber = {4787906},
  eprint = {2208.00577v2},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2208.00577v2},
  note = {\href{https://arxiv.org/abs/2208.00577v2}{arXiv:2208.00577v2}},
}

@misc{HawkesSkeleton,
  author = {Hawkes, Graham},
  title = {{Dyck symmetric functions and applications to $q,t$-Catalan polynomials}},
  year = {2026},
  eprint = {2605.13003v1},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2605.13003v1},
  note = {\href{https://arxiv.org/abs/2605.13003v1}{arXiv:2605.13003v1}},
}

@misc{HawkesRegion,
  author = {Hawkes, Graham},
  title = {{An involution on Dyck paths in the region $\mathrm{defc}\le\min(\mathrm{area},\mathrm{dinv})$ that interchanges area and dinv}},
  year = {2026},
  eprint = {2609.21403v4},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2609.21403v4},
  note = {\href{https://arxiv.org/abs/2609.21403v4}{arXiv:2609.21403v4}},
}

@misc{HawkesSymmetry,
  author = {Hawkes, Graham},
  title = {{A combinatorial proof of area and dinv symmetry on Dyck paths}},
  year = {2026},
  eprint = {2611.40274v2},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2611.40274v2},
  note = {\href{https://arxiv.org/abs/2611.40274v2}{arXiv:2611.40274v2}},
}

@inproceedings{KL,
  author = {Kaliszewski, Ryan and Li, Huilan},
  title = {{The $(m,n)$-rational $q,t$-Catalan polynomials for $m=3$ and their $q,t$-symmetry}},
  booktitle = {27th International Conference on Formal Power Series and Algebraic Combinatorics (FPSAC 2015)},
  series = {Discrete Math. Theor. Comput. Sci. Proc.},
  year = {2015},
  pages = {769--780},
  doi = {10.46298/dmtcs.2500},
  eprint = {1412.3475},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1412.3475},
  note = {\href{https://arxiv.org/abs/1412.3475}{arXiv:1412.3475}},
}

@article{Knuth70,
  author = {Knuth, Donald E.},
  title = {{Permutations, matrices, and generalized Young tableaux}},
  journal = {Pacific J. Math.},
  volume = {34},
  year = {1970},
  pages = {709--727},
  mrnumber = {0272654},
}

@article{LeeLi,
  author = {Lee, Kyungyong and Li, Li},
  title = {{$q,t$-Catalan numbers and generators for the radical ideal defining the diagonal locus of $(\mathbb C^2)^n$}},
  journal = {Electron. J. Combin.},
  volume = {18},
  number = {1},
  year = {2011},
  pages = {Paper 158, 34 pp.},
  doi = {10.37236/645},
  mrnumber = {2831094},
  eprint = {0909.1612v1},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/0909.1612v1},
  note = {\href{https://arxiv.org/abs/0909.1612v1}{arXiv:0909.1612v1}},
}

@article{LLL13,
  author = {Lee, Kyungyong and Li, Li and Loehr, Nicholas A.},
  title = {{Limits of modified higher $q,t$-Catalan numbers}},
  journal = {Electron. J. Combin.},
  volume = {20},
  number = {3},
  year = {2013},
  pages = {Paper 4, 23 pp.},
  doi = {10.37236/3201},
  mrnumber = {3089708},
  eprint = {1110.5850v2},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1110.5850v2},
  note = {\href{https://arxiv.org/abs/1110.5850v2}{arXiv:1110.5850v2}},
}

@article{LLL14,
  author = {Lee, Kyungyong and Li, Li and Loehr, Nicholas A.},
  title = {{Combinatorics of certain higher $q,t$-Catalan polynomials: chains, joint symmetry, and the Garsia--Haiman formula}},
  journal = {J. Algebraic Combin.},
  volume = {39},
  number = {4},
  year = {2014},
  pages = {749--781},
  doi = {10.1007/s10801-013-0466-5},
  mrnumber = {3199025},
  eprint = {1211.2191v3},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1211.2191v3},
  note = {\href{https://arxiv.org/abs/1211.2191v3}{arXiv:1211.2191v3}},
}

@article{LLL16,
  author = {Lee, Kyungyong and Li, Li and Loehr, Nicholas A.},
  title = {{A combinatorial approach to the symmetry of $q,t$-Catalan numbers}},
  journal = {SIAM J. Discrete Math.},
  volume = {32},
  number = {1},
  year = {2018},
  pages = {191--232},
  doi = {10.1137/16M1059916},
  mrnumber = {3747460},
  eprint = {1602.01126v1},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1602.01126v1},
  note = {Citations refer to the preprint of 2 February 2016. \href{https://arxiv.org/abs/1602.01126v1}{arXiv:1602.01126v1}},
}

@misc{LMP,
  author = {Pons, Viviane and Le Mogne, Lo{\"i}c},
  title = {{Deficit and $(q,t)$-symmetry in triangular partitions}},
  year = {2026},
  eprint = {2604.00245v1},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2604.00245v1},
  note = {Version of 31 March 2026. \href{https://arxiv.org/abs/2604.00245v1}{arXiv:2604.00245v1}},
}

@article{Loehr05,
  author = {Loehr, Nicholas A.},
  title = {{Conjectured statistics for the higher $q,t$-Catalan sequences}},
  journal = {Electron. J. Combin.},
  volume = {12},
  year = {2005},
  pages = {Research Paper 9, 54 pp.},
  doi = {10.37236/1906},
  mrnumber = {2134172},
}

@article{LWnest,
  author = {Loehr, Nicholas A. and Warrington, Gregory S.},
  title = {{Nested quantum Dyck paths and $\nabla(s_\lambda)$}},
  journal = {Int. Math. Res. Not. IMRN},
  number = {5},
  year = {2008},
  pages = {Art. ID rnm157, 29 pp.},
  doi = {10.1093/imrn/rnm157},
  mrnumber = {2418288},
  eprint = {0705.4608v1},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/0705.4608v1},
  note = {\href{https://arxiv.org/abs/0705.4608v1}{arXiv:0705.4608v1}},
}

@article{LW,
  author = {Loehr, Nicholas A. and Warrington, Gregory S.},
  title = {{A continuous family of partition statistics equidistributed with length}},
  journal = {J. Combin. Theory Ser. A},
  volume = {116},
  number = {2},
  year = {2009},
  pages = {379--403},
  doi = {10.1016/j.jcta.2008.07.001},
  mrnumber = {2475023},
  note = {\href{https://gswarrin.w3.uvm.edu/research/ptnv070808.pdf}{Author version of 8 July 2008}},
}

@article{Mellit,
  author = {Mellit, Anton},
  title = {{Toric braids and $(m,n)$-parking functions}},
  journal = {Duke Math. J.},
  volume = {170},
  number = {18},
  year = {2021},
  pages = {4123--4169},
  doi = {10.1215/00127094-2021-0011},
  mrnumber = {4348234},
  eprint = {1604.07456},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1604.07456},
  note = {\href{https://arxiv.org/abs/1604.07456}{arXiv:1604.07456}},
}

@article{TW,
  author = {Thomas, Hugh and Williams, Nathan},
  title = {{Sweeping up zeta}},
  journal = {Selecta Math. (N.S.)},
  volume = {24},
  number = {3},
  year = {2018},
  pages = {2003--2034},
  doi = {10.1007/s00029-018-0408-0},
  mrnumber = {3816497},
  eprint = {1512.01483},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1512.01483},
  note = {\href{https://arxiv.org/abs/1512.01483}{arXiv:1512.01483}},
}

@misc{WXZ,
  author = {Wang, Ying and Xin, Guoce and Zhang, Yingrui},
  title = {{Inverting the general order sweep map}},
  year = {2024},
  eprint = {2307.15357v2},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2307.15357v2},
  note = {Version of 27 June 2024. \href{https://arxiv.org/abs/2307.15357v2}{arXiv:2307.15357v2}},
}

@article{XZ,
  author = {Xin, Guoce and Zhang, Yingrui},
  title = {{The $q,t$-symmetry of the generalized $q,t$-Catalan number $C_{(k_1,k_2,k_3)}(q,t)$}},
  journal = {J. Algebraic Combin.},
  volume = {61},
  number = {1},
  year = {2025},
  pages = {Paper No. 8, 17 pp.},
  doi = {10.1007/s10801-024-01374-3},
  mrnumber = {4833259},
  eprint = {2104.04338},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2104.04338},
  note = {\href{https://arxiv.org/abs/2104.04338}{arXiv:2104.04338}},
}
\end{document}